\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array,enumitem,xcolor,indentfirst}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\usepackage{listings,needspace,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\numberwithin{equation}{section}

\renewcommand{\theHsection}{\arabic{part}.main.\arabic{section}}
\makeatletter
\let\ClusterContentsWrite\addtocontents
\newcommand{\ClusterMainContents}{%
  \begingroup
  \renewcommand{\l@part}[2]{\@dottedtocline{0}{0em}{2em}{##1}{##2}}%
  \tableofcontents
  \endgroup}
\let\ClusterBibliography\thebibliography
\newcommand{\ClusterPartContents}[1]{%
  \renewcommand{\thesection}{\arabic{section}}%
  \renewcommand{\theHsection}{\arabic{part}.main.\arabic{section}}%
  \setcounter{section}{0}%
  \setcounter{subsection}{0}%
  \setcounter{equation}{0}%
  \setcounter{tocdepth}{2}%
  \section*{Contents}%
  \@starttoc{#1}%
  \renewcommand{\addtocontents}[2]{%
    \def\ClusterContentsTarget{##1}\def\ClusterTocExtension{toc}%
    \ifx\ClusterContentsTarget\ClusterTocExtension
      \ClusterContentsWrite{#1}{##2}%
    \else
      \ClusterContentsWrite{##1}{##2}%
    \fi}%
  \renewcommand{\thebibliography}[1]{%
    \ClusterBibliography{##1}%
    \addcontentsline{toc}{section}{\refname}}%
  \renewcommand{\appendix}{%
    \setcounter{section}{0}%
    \setcounter{subsection}{0}%
    \renewcommand{\thesection}{\Alph{section}}%
    \renewcommand{\theHsection}{\arabic{part}.appendix.\Alph{section}}%
  }%
}
\makeatother

\theoremstyle{plain}
\newtheorem{ClusterOnetheorem}{Theorem}[section]
\newtheorem{ClusterOnelemma}[ClusterOnetheorem]{Lemma}
\newtheorem{ClusterOneproposition}[ClusterOnetheorem]{Proposition}
\newtheorem{ClusterOnecorollary}[ClusterOnetheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterOnedefinition}[ClusterOnetheorem]{Definition}
\newtheorem{ClusterOneproblem}[ClusterOnetheorem]{Problem}
\theoremstyle{remark}
\newtheorem{ClusterOneremark}[ClusterOnetheorem]{Remark}
\DeclareMathOperator{\ClusterOneHom}{Hom}
\DeclareMathOperator{\ClusterOneExt}{Ext}
\DeclareMathOperator{\ClusterOneEnd}{End}
\DeclareMathOperator{\ClusterOneTor}{Tor}
\DeclareMathOperator{\ClusterOnerank}{rank}
\DeclareMathOperator{\ClusterOneim}{im}
\DeclareMathOperator{\ClusterOnecoker}{coker}
\DeclareMathOperator{\ClusterOneid}{id}
\DeclareMathOperator{\ClusterOneadd}{add}
\DeclareMathOperator{\ClusterOnetors}{tors}
\DeclareMathOperator{\ClusterOneNC}{NC}
\DeclareMathOperator{\ClusterOneHilb}{Hilb}
\DeclareMathOperator{\ClusterOnediag}{diag}
\newcommand{\ClusterOneZ}{\mathbb Z}
\newcommand{\ClusterOneQ}{\mathbb Q}
\newcommand{\ClusterOneC}{\mathbb C}
\newcommand{\ClusterOneF}{\mathbb F}
\newcommand{\ClusterOneT}{\mathbb T}
\newcommand{\ClusterOneA}{\mathcal A}
\newcommand{\ClusterOnesC}{\mathcal C}
\newcommand{\ClusterOnecL}{\mathcal L}
\newcommand{\ClusterOnecS}{\mathscr S}
\newcommand{\ClusterOneeps}{\varepsilon}
\newcommand{\ClusterOnela}{\Lambda}
\newcommand{\ClusterOneone}{\mathbf 1}
\newcommand{\ClusterOneZZ}[1]{\Z/#1\Z}
\theoremstyle{plain}
\newtheorem{ClusterTwotheorem}{Theorem}[section]
\newtheorem{ClusterTwoproposition}[ClusterTwotheorem]{Proposition}
\newtheorem{ClusterTwolemma}[ClusterTwotheorem]{Lemma}
\newtheorem{ClusterTwocorollary}[ClusterTwotheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterTwodefinition}[ClusterTwotheorem]{Definition}
\newtheorem{ClusterTwoexample}[ClusterTwotheorem]{Example}
\newtheorem{ClusterTworemark}[ClusterTwotheorem]{Remark}
\DeclareMathOperator{\ClusterTwoSpec}{Spec}
\DeclareMathOperator{\ClusterTwoFrac}{Frac}
\DeclareMathOperator{\ClusterTwosgn}{sgn}
\DeclareMathOperator{\ClusterTwodiag}{diag}
\DeclareMathOperator{\ClusterTwoPf}{Pf}
\DeclareMathOperator{\ClusterTwoadj}{adj}
\DeclareMathOperator{\ClusterTwoRes}{Res}
\newcommand{\ClusterTwokk}{\Bbbk}
\newcommand{\ClusterTwoA}{\mathcal A}
\newcommand{\ClusterTwoU}{\mathcal U}
\theoremstyle{plain}
\newtheorem{ClusterThreetheorem}{Theorem}[section]
\newtheorem{ClusterThreelemma}[ClusterThreetheorem]{Lemma}
\newtheorem{ClusterThreeproposition}[ClusterThreetheorem]{Proposition}
\newtheorem{ClusterThreecorollary}[ClusterThreetheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterThreedefinition}[ClusterThreetheorem]{Definition}
\newtheorem{ClusterThreeproblem}[ClusterThreetheorem]{Problem}
\theoremstyle{remark}
\newtheorem{ClusterThreeremark}[ClusterThreetheorem]{Remark}
\newcommand{\ClusterThreeC}{\mathbb C}
\newcommand{\ClusterThreeQ}{\mathbb Q}
\newcommand{\ClusterThreeN}{\mathbb N}
\newcommand{\ClusterThreeZ}{\mathbb Z}
\newcommand{\ClusterThreeg}{\mathfrak g}
\newcommand{\ClusterThreeU}{U}
\newcommand{\ClusterThreeeps}{\varepsilon}
\DeclareMathOperator{\ClusterThreewt}{wt}
\DeclareMathOperator{\ClusterThreeheight}{ht}
\DeclareMathOperator{\ClusterThreeHom}{Hom}
\DeclareMathOperator{\ClusterThreeEnd}{End}
\DeclareMathOperator{\ClusterThreeSpan}{span}
\DeclareMathOperator{\ClusterThreeSpin}{Spin}
\theoremstyle{plain}
\newtheorem{ClusterFourtheorem}{Theorem}[section]
\newtheorem{ClusterFourproposition}[ClusterFourtheorem]{Proposition}
\newtheorem{ClusterFourlemma}[ClusterFourtheorem]{Lemma}
\newtheorem{ClusterFourcorollary}[ClusterFourtheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterFourdefinition}[ClusterFourtheorem]{Definition}
\newtheorem{ClusterFourproblem}[ClusterFourtheorem]{Problem}
\newtheorem{ClusterFourconjecture}[ClusterFourtheorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{ClusterFourremark}[ClusterFourtheorem]{Remark}
\newtheorem{ClusterFourexample}[ClusterFourtheorem]{Example}
\DeclareMathOperator{\ClusterFourExt}{Ext}
\DeclareMathOperator{\ClusterFourHom}{Hom}
\DeclareMathOperator{\ClusterFourEnd}{End}
\DeclareMathOperator{\ClusterFourAut}{Aut}
\DeclareMathOperator{\ClusterFourGr}{Gr}
\DeclareMathOperator{\ClusterFoursoc}{soc}
\DeclareMathOperator{\ClusterFourrad}{rad}
\DeclareMathOperator{\ClusterFourim}{im}
\DeclareMathOperator{\ClusterFourcoker}{coker}
\DeclareMathOperator{\ClusterFourrank}{rank}
\DeclareMathOperator{\ClusterFourSpec}{Spec}
\DeclareMathOperator{\ClusterFourheight}{ht}
\theoremstyle{plain}
\newtheorem{ClusterFivetheorem}{Theorem}[section]
\newtheorem{ClusterFiveproposition}[ClusterFivetheorem]{Proposition}
\newtheorem{ClusterFivelemma}[ClusterFivetheorem]{Lemma}
\newtheorem{ClusterFivecorollary}[ClusterFivetheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterFivedefinition}[ClusterFivetheorem]{Definition}
\newtheorem{ClusterFiveexample}[ClusterFivetheorem]{Example}
\theoremstyle{remark}
\newtheorem{ClusterFiveremark}[ClusterFivetheorem]{Remark}
\newcommand{\ClusterFiveR}{\mathbb R}
\newcommand{\ClusterFiveC}{\mathbb C}
\newcommand{\ClusterFivePj}{\mathbb P}
\newcommand{\ClusterFivecB}{\mathcal B}
\newcommand{\ClusterFivecN}{\mathcal N}
\newcommand{\ClusterFivedd}{\mathrm d}
\newcommand{\ClusterFivediag}{\operatorname{diag}}
\newcommand{\ClusterFiveRes}{\operatorname{Res}}
\newcommand{\ClusterFivesgn}{\operatorname{sgn}}
\newcommand{\ClusterFivecrk}{\operatorname{cr}}
\newcommand{\ClusterFiveadj}{\operatorname{adj}}
\theoremstyle{plain}
\newtheorem{ClusterSixtheorem}{Theorem}[section]
\newtheorem{ClusterSixproposition}[ClusterSixtheorem]{Proposition}
\newtheorem{ClusterSixlemma}[ClusterSixtheorem]{Lemma}
\newtheorem{ClusterSixcorollary}[ClusterSixtheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterSixdefinition}[ClusterSixtheorem]{Definition}
\newtheorem{ClusterSixexample}[ClusterSixtheorem]{Example}
\newtheorem{ClusterSixproblem}[ClusterSixtheorem]{Problem}
\theoremstyle{remark}
\newtheorem{ClusterSixremark}[ClusterSixtheorem]{Remark}
\newcommand{\ClusterSixZ}{\mathbb Z}
\newcommand{\ClusterSixQ}{\mathbb Q}
\newcommand{\ClusterSixC}{\mathbb C}
\newcommand{\ClusterSixGm}{\mathbb G_m}
\newcommand{\ClusterSixA}{\mathcal A}
\newcommand{\ClusterSixD}{\mathsf D}
\newcommand{\ClusterSixq}{\mathfrak q}
\DeclareMathOperator{\ClusterSixSpec}{Spec}
\DeclareMathOperator{\ClusterSixProj}{Proj}
\DeclareMathOperator{\ClusterSixBl}{Bl}
\DeclareMathOperator{\ClusterSixgr}{gr}
\DeclareMathOperator{\ClusterSixord}{ord}
\DeclareMathOperator{\ClusterSixrk}{rank}
\DeclareMathOperator{\ClusterSixim}{im}
\DeclareMathOperator{\ClusterSixcoker}{coker}
\DeclareMathOperator{\ClusterSixsupp}{supp}
\DeclareMathOperator{\ClusterSixFrac}{Frac}
\DeclareMathOperator{\ClusterSixMat}{Mat}
\DeclareMathOperator{\ClusterSixGL}{GL}
\DeclareMathOperator{\ClusterSixSL}{SL}
\theoremstyle{plain}
\newtheorem{ClusterSeventheorem}{Theorem}[section]
\newtheorem{ClusterSevenlemma}[ClusterSeventheorem]{Lemma}
\newtheorem{ClusterSevenproposition}[ClusterSeventheorem]{Proposition}
\newtheorem{ClusterSevencorollary}[ClusterSeventheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterSevendefinition}[ClusterSeventheorem]{Definition}
\newtheorem{ClusterSevenproblem}[ClusterSeventheorem]{Problem}
\theoremstyle{remark}
\newtheorem{ClusterSevenremark}[ClusterSeventheorem]{Remark}
\newcommand{\ClusterSevenR}{\mathbb R}
\newcommand{\ClusterSevenE}{\mathbb E}
\newcommand{\ClusterSevenPprob}{\mathbb P}
\newcommand{\ClusterSevenTP}{\operatorname{TP}}
\newcommand{\ClusterSevenQc}{\mathcal Q_c^+}
\newcommand{\ClusterSevenF}{\mathcal F}
\newcommand{\ClusterSevenCcost}{\mathcal C}
\DeclareMathOperator{\ClusterSevensupp}{supp}
\DeclareMathOperator{\ClusterSevendiag}{diag}
\DeclareMathOperator{\ClusterSeveninterior}{int}
\newcommand{\ClusterSevennorm}[1]{\left\lVert#1\right\rVert}
\theoremstyle{plain}
\newtheorem{ClusterEighttheorem}{Theorem}[section]
\newtheorem{ClusterEightlemma}[ClusterEighttheorem]{Lemma}
\newtheorem{ClusterEightproposition}[ClusterEighttheorem]{Proposition}
\newtheorem{ClusterEightcorollary}[ClusterEighttheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{ClusterEightdefinition}[ClusterEighttheorem]{Definition}
\newtheorem{ClusterEightproblem}[ClusterEighttheorem]{Problem}
\theoremstyle{remark}
\newtheorem{ClusterEightremark}[ClusterEighttheorem]{Remark}
\newcommand{\ClusterEightR}{\mathbb R}
\newcommand{\ClusterEightZ}{\mathbb Z}
\newcommand{\ClusterEightC}{\mathbb C}
\newcommand{\ClusterEightE}{\mathbb E}
\newcommand{\ClusterEightPP}{\mathbb P}
\newcommand{\ClusterEightcE}{\mathcal E}
\newcommand{\ClusterEightcL}{\mathcal L}
\newcommand{\ClusterEightcA}{\mathcal A}
\newcommand{\ClusterEightcV}{\mathcal V}
\newcommand{\ClusterEightnorm}[1]{\left\lVert#1\right\rVert}
\DeclareMathOperator{\ClusterEightconv}{conv}
\DeclareMathOperator{\ClusterEightVol}{Vol}
\DeclareMathOperator{\ClusterEightVar}{Var}
\DeclareMathOperator{\ClusterEightdiver}{div}
\DeclareMathOperator{\ClusterEighttr}{tr}
\DeclareMathOperator{\ClusterEightsupp}{supp}
\DeclareMathOperator{\ClusterEightInv}{Inv}
\DeclareMathOperator{\ClusterEightdiag}{diag}

\theoremstyle{plain}
\newtheorem*{acknowledgments}{Acknowledgments}

\title{New Cluster Phenomena and Cluster Structures (II)\\[.55em]
\large Quantum $K$-Theory, Novikov Peakons, Quantum Electrical Invariants,\\
Curve Singularities, Positive Geometries, Deep Ideals,\\
Heat Kernels, and Cluster Diffusions}
\author{Qiyue Tang}
\date{8 December 2026}
\hypersetup{
  pdftitle={New Cluster Phenomena and Cluster Structures (II)},
  pdfauthor={Qiyue Tang},
  pdfsubject={Quantum K-theory, Novikov peakons, quantum electrical invariants, curve singularities, positive geometries, deep ideals, heat kernels, and cluster diffusions}
}

\begin{document}
\maketitle
\begin{abstract}
We compute integral \(K\)-groups for the quantum parameter fields of principal-coefficient ADE cluster algebras and their cyclic covers.
We give type-\(A\) cluster coordinates and a compatible Poisson bracket for localized Novikov peakon observables.
At non-roots of unity, we construct electrical invariant vectors in finite ADE type and characterize generation by the half-spin columns in type \(D_n\) for \(n\ge4\).
We construct positive intersection-cohomology bases for stable extension algebras of balanced maximal Cohen--Macaulay modules over split \(E_6,E_7,D_n\) curve singularities in sufficiently large characteristic.
We compute canonical forms of directed \(M\)-matrix positive geometries and integral closures of powers of deep ideals in principal-coefficient ADE cluster algebras.
For fixed time and ordered endpoints, we realize small positive multiples of strictly totally positive matrices by Brownian heat kernels with one smooth nonnegative killing potential.
On positive frozen ADE Coxeter-square fibers, we construct reversible diffusions and obtain spectral-gap bounds and Weyl asymptotics.
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}%
\footnotetext{\textbf{Mathematics Subject Classification (2020).}
Primary 13C14, 13F60, 14P10, 15B48, 16G70, 17B37, 35K08, 35P20, 46L80, 60J60, 93B05.
Secondary 13A30, 13B22, 14D20, 14E15, 14F43, 14M10, 16G20, 17B10, 20G42, 22E46, 26D10, 37J38, 52B20, 53D17, 60J65.
\par\textbf{Keywords.} Cluster algebra, noncommutative torus, integral $K$-theory, cyclic cover, torsion class, Novikov peakon, poisson bracket, green matrix, cauchy bimoment, pfaffian, quantum group, electrical invariant, half-spin representation, matrix coefficient, curve singularity, Cohen--Macaulay module, stable extension algebra, quiver Grassmannian, intersection cohomology, positive basis, positive geometry, $M$-matrix, canonical form, strongly connected component, laurent phenomenon algebra, deep ideal, integral closure, principalization, rees algebra, heat kernel, killing potential, total positivity, exact realization, cluster coordinates, positive fiber, reversible diffusion, spectral gap, tropicalization, weyl asymptotics.}%
\endgroup
\ClusterMainContents

\medskip

\begin{acknowledgments}
I thank Mingze Li for suggesting
that I use AI to look for new cluster structures and cluster phenomena.
\end{acknowledgments}

\clearpage
\part{Integral \texorpdfstring{$K$}{K}-theory of quantum cluster fields}
\begingroup
\let\theorem\ClusterOnetheorem
\let\endtheorem\endClusterOnetheorem
\let\lemma\ClusterOnelemma
\let\endlemma\endClusterOnelemma
\let\proposition\ClusterOneproposition
\let\endproposition\endClusterOneproposition
\let\corollary\ClusterOnecorollary
\let\endcorollary\endClusterOnecorollary
\let\definition\ClusterOnedefinition
\let\enddefinition\endClusterOnedefinition
\let\problem\ClusterOneproblem
\let\endproblem\endClusterOneproblem
\let\remark\ClusterOneremark
\let\endremark\endClusterOneremark
\let\Hom\ClusterOneHom
\let\Ext\ClusterOneExt
\let\End\ClusterOneEnd
\let\Tor\ClusterOneTor
\let\rank\ClusterOnerank
\let\im\ClusterOneim
\let\coker\ClusterOnecoker
\let\id\ClusterOneid
\let\add\ClusterOneadd
\let\tors\ClusterOnetors
\let\NC\ClusterOneNC
\let\Hilb\ClusterOneHilb
\let\diag\ClusterOnediag
\let\Z\ClusterOneZ
\let\Q\ClusterOneQ
\let\C\ClusterOneC
\let\F\ClusterOneF
\let\T\ClusterOneT
\let\A\ClusterOneA
\let\sC\ClusterOnesC
\let\cL\ClusterOnecL
\let\cS\ClusterOnecS
\let\eps\ClusterOneeps
\let\la\ClusterOnela
\let\one\ClusterOneone
\let\ZZ\ClusterOneZZ
\setlist{itemsep=3pt,topsep=5pt}
\lstset{basicstyle=\ttfamily\footnotesize,columns=fullflexible,keepspaces=true,breaklines=true,showstringspaces=false,frame=single}
\ClusterPartContents{cpart1}

\section{Introduction}\label{IIp1:sec:intro}

Let $\Phi$ be a finite simply laced root system of rank $n\geq1$.
Write $\T=\{z\in\C:|z|=1\}$.
We consider the cluster algebra of type $\Phi$ with principal coefficients,
with all frozen variables inverted, and its standard compatible quantum
form. Its normalized joint Laurent realization has a continuous
$C^*$-algebra field over the quantum parameter circle. We use the
commutation parameter $q$ and write $\A$ for its section algebra.
For $\ell\geq1$, let $\A^{(\ell)}$ be its pullback by
$z\mapsto z^\ell$. Section~\ref{IIp1:sec:field} gives the defining section
algebra, including the identification of the two Weyl parameters
$\xi$ and $-\xi$ for $q=\xi^2$.

Cluster algebras were introduced by Fomin and Zelevinsky
\cite{IIp1:FZ1} in connection with canonical bases and total positivity.
Their finite type classification \cite{IIp1:FZ2} identifies the exchange
patterns of finite type with the finite root systems. The associated
cluster complexes and generalized associahedra were developed in
\cite{IIp1:FZAss}; their face enumeration was extended by Fomin and Reading
\cite{IIp1:FR}. Berenstein and Zelevinsky \cite{IIp1:BZ} introduced quantum
cluster algebras through compatible pairs of exchange and skew forms.
Principal coefficients \cite{IIp1:FZ4} and tropical duality \cite{IIp1:NZ}
provide the integral changes of coordinates used below. In the
skew-symmetric case, the required sign coherence is a theorem
\cite{IIp1:DWZ}.

The operator-algebraic input has a separate history. The exact sequence
of Pimsner and Voiculescu \cite{IIp1:PV} computes the $K$-theory of crossed
products by $\Z$ and, by iteration, the $K$-groups of noncommutative
tori. Rieffel constructed their projective modules \cite{IIp1:Rieffel88}
and studied continuous fields obtained from group cocycles
\cite{IIp1:Rieffel89}. Echterhoff, Nest and Oyono-Oyono
\cite{IIp1:ENOO} computed the integral monodromy of principal
noncommutative torus bundles. In exterior coordinates it is a product
of integral elementary contractions. These results determine the
local lattices and their transport in the present field.

The compact cluster boundary and the joint quantum field were
constructed in \cite[Part~III, Sections~3--9]{IIp1:TangI}. The boundary is
a product of a torus with the toric complex of the cluster complex.
Toric complexes and their exterior face rings belong to the theory
developed, in particular, by Papadima and Suciu \cite{IIp1:PS}.
At a nonresonant parameter the joint quantum fiber is a product of
seed tori; at resonance it is the commutative boundary algebra.
The endpoint restriction therefore has a proper image in the direct
sum of local $K$-lattices. The interaction of this image with quantum
transport is the issue addressed here. Nikolaev's cluster
$C^*$-algebras \cite{IIp1:Nikolaev} are AF algebras constructed from
mutation diagrams. The parameter fields considered here arise from
the compact quantum torus realizations and have both even and odd
$K$-theory.

Write $\Delta$ for the cluster complex, $f_k$ for its number of
$k$-element faces, and put
\begin{equation}\label{IIp1:eq:fv}
 f=\sum_{k=0}^n f_k,\qquad c=f_n,\qquad
 h=2^{n-1}f,\qquad v=2^{2n-1}c.
\end{equation}
The empty face is included, so $f_0=1$.
Let $W_\Phi$ be the Weyl group, $c_\Phi$ a Coxeter element, and
$\ell_T$ reflection length. The absolute order is defined by
$x\leq_T y$ if
$\ell_T(x)+\ell_T(x^{-1}y)=\ell_T(y)$, and
$\NC(W_\Phi,c_\Phi)=[1,c_\Phi]$ denotes its noncrossing interval.
Define
\begin{equation}\label{IIp1:eq:bdef}
 b_d=\#\{w\in\NC(W_\Phi,c_\Phi):w^2=1,\ \ell_T(w)=d\}.
\end{equation}
Coxeter elements in a finite Weyl group are conjugate, so these
numbers are independent of $c_\Phi$.

Parity subscripts are read modulo $2$. For $\nu\in\{0,1\}$ set
\begin{equation}\label{IIp1:eq:kappaintro}
 \kappa_\nu=\sum_{d=0}^n b_d
 \binom{2(n-d)}{n-d-\one_{\nu\not\equiv n\pmod2}}.
\end{equation}
Here and throughout, a binomial coefficient with lower index outside
$\{0,\ldots,a\}$ is zero when its upper index is $a\geq0$.
For integers $r\geq0$ and $j\geq1$, put
\begin{equation}\label{IIp1:eq:Mintro}
 M(r,j)=
 \begin{cases}
 2\binom r{r/2-j},&r\text{ even and }1\leq j\leq r/2,\\
 \binom{r+1}{(r+1)/2-j},&r\text{ odd and }1\leq j\leq(r+1)/2,\\
 0,&\text{otherwise},
 \end{cases}
\end{equation}
and define
\begin{equation}\label{IIp1:eq:mintro}
 m_{\nu,j}=
 \sum_{\substack{0\leq d\leq n,\ 0\leq s\leq n-d\\
                 d+s\equiv\nu+1\pmod2}}
 b_d\binom{n-d}{s}2^s M(n-d-s,j).
\end{equation}

\begin{theorem}\label{IIp1:thm:main}
For every principal cluster algebra of finite simply laced type,
every positive normalization point, and every $\ell\geq1$,
\begin{equation}\label{IIp1:eq:main}
 K_\nu(\A^{(\ell)})\cong
 \Z^{\,\ell(v-h)+\kappa_0+\kappa_1}
 \oplus
 \bigoplus_{j=1}^{\lceil n/2\rceil}
 (\ZZ{\ell j})^{m_{\nu,j}},\qquad \nu=0,1.
\end{equation}
The initial seed may be any seed of the finite type pattern. The
convention $\ZZ1=0$ is understood.
\end{theorem}

Here $\Tor$ denotes the torsion subgroup.
The two $K$-groups have the same free rank. Formula
\eqref{IIp1:eq:main} is a cyclic direct sum decomposition; an invariant
factor decomposition is obtained by sorting the exponents separately
at each prime and then aligning them with zeros on the left.
For example, in type $E_6$ the common free rank is
$1\,444\,320\ell+34\,476$, and
\begin{align}
 \Tor K_0(\A^{(\ell)})
 &\cong(\ZZ\ell)^{18256}\oplus
       (\ZZ{2\ell})^{2824}\oplus(\ZZ{3\ell})^{48},\label{IIp1:eq:E6intro0}\\
 \Tor K_1(\A^{(\ell)})
 &\cong(\ZZ\ell)^{16542}\oplus
       (\ZZ{2\ell})^{1068}\oplus(\ZZ{3\ell})^2.\label{IIp1:eq:E6intro1}
\end{align}
At $\ell=1$ the common free rank is $1\,478\,796$.

The structural result behind this calculation concerns the endpoint
lattice
\[
 H=\la_\Z(a_1,\ldots,a_n)\otimes\Z\langle\Delta\rangle
 \ \subset\ V=\bigoplus_{s\in\cS}\la_\Z\Z^{2n}.
\]
Here $\cS$ is the finite set of clusters and
$\Z\langle\Delta\rangle$ is the exterior face ring. The embedding
is restriction to the cluster tori. Quantum transport is denoted by
$T$; its contraction operator is $N$, with $T=\exp(-N)$ over $\Q$.
We prove that the stable endpoint lattice
$\sC=\{h\in H:Nh\in H\}$ satisfies
\[
 \sC=H\cap T^{-1}H,\qquad T\sC=\sC,
 \qquad H+TH\text{ is saturated in }V.
\]
Moreover, $\sC$ has an integral direct sum decomposition into shifted
symplectic exterior lattices, with $b_d$ copies in shift $d$.
The decomposition commutes with contraction and multiplication by
the symplectic form. It gives integral bases for $\sC$ and
$\ker(N|_H)$.

The proof uses the torsion-class order of a Dynkin quiver.
The correspondence between torsion classes, support tilting, and
cluster chambers is part of tilting theory and $\tau$-tilting theory
\cite{IIp1:IT,IIp1:AIR}. The brick labels and rank-two polygon intervals of
Demonet, Iyama, Reading, Reiten and Thomas \cite{IIp1:DIRRT} supply the
order needed for an integral extension argument. Its wall modules
are $\ker\eps_e\cap\ker\iota_e$ inside a symplectic exterior
lattice. Pairwise compatible affine cosets of these modules admit
an integral simultaneous extension for the incoming Dynkin walls.
This gives split restriction maps on the original chamber prefixes,
commuting with both symplectic operators and compatible with
reduction modulo every prime.

Graph Morse theory gives criteria for bases built from ordered
vertex data \cite{IIp1:GZ}. Generalized Chinese remainder theorems
give simultaneous lifting for distributive families of subgroups
\cite{IIp1:Maszczyk}. Vertex labels subject to edge restrictions
also occur in generalized spline theory \cite{IIp1:GTV}.
Recent work on splines over integer
modules \cite{IIp1:DA} constructs bases through graph reduction.
The extension proved here uses the particular exterior wall modules
and the Dynkin torsion order, and retains the symplectic operators
and the integral endpoint embedding. These features are what allow
the passage from a basis to the saturation and covering formulas.
The block multiplicities come from the wide-category/noncrossing
correspondence of Ingalls and Thomas \cite{IIp1:IT}. Their type $A$ and
$D$ evaluations use classical noncrossing partition enumeration
\cite{IIp1:Kreweras,IIp1:AR}.

Integral computations on a single symplectic exterior lattice
have earlier precedents in the cohomology and $K$-theory of
Heisenberg groups. Aslaksen, Lee and Packer \cite{IIp1:ALP} used
incidence matrices to compute their integral $K$-groups;
Lee and Packer \cite{IIp1:LP99} treated the associated group
$C^*$-algebras. Faulkner Valiente and Miller Eismeier
\cite{IIp1:FVME} constructed an integral Lefschetz filtration and
compared the cokernels of contraction by the symplectic form
and its exponential. The integer-parameter triangular
conjugacy of Han, Hekmati, Kato and Mathai
\cite[Lemma~4.4]{IIp1:HHKM} gives the blockwise equivalence
of $T^\ell-1$ and $-\ell N$ used here.
The remaining matrices are the adjacent inclusion matrices of
a Boolean lattice. Their integer diagonal forms are due to
Wilson and Bier \cite{IIp1:Wilson,IIp1:Bier}; a further treatment is
given in \cite{IIp1:GKKM}. The aggregated multiplicities $M(r,j)$
in \eqref{IIp1:eq:Mintro} are those of
\cite[Theorem~2.10]{IIp1:ALP}. We give the block calculation and
the needed integer basis argument explicitly, then apply them
to the endpoint decomposition \eqref{IIp1:eq:coredecomp}.
Finally, we construct the finite-cover
transfer on the actual section algebras and identify both covering
maps on a common quotient lattice. Pullback is injective on torsion,
transfer is surjective, and the direct limit under pullback is
$(\Q/\Z)^{r_\nu}$, where $r_\nu=\sum_jm_{\nu,j}$.
\section{The parameter field}\label{IIp1:sec:field}

\subsection{Cluster data and phase coordinates}

First choose an acyclic Dynkin exchange matrix $B_0$ of type $\Phi$.
Proposition~\ref{IIp1:prop:reroot} removes this choice of root seed.
For a real number $r$ put $[r]_+=\max(r,0)$, and apply this
notation coordinatewise to vectors. A positive normalization
point is a real character of the cluster algebra taking positive
values on all mutable and frozen variables; it is specified by
positive values of the initial mutable and frozen variables,
since every exchange relation preserves positivity.
The initial extended matrix and compatible form are
\begin{equation}\label{IIp1:eq:initialpair}
 \widetilde B_0=\binom{B_0}{I_n},\qquad
 \Lambda_0=\begin{pmatrix}0&-I_n\\ I_n&-B_0\end{pmatrix}.
\end{equation}
At a seed $s$, write $\widetilde B_s=(B_s;C_s)$, and denote its
$g$-matrix by $G_s$. We use the principal grading
$\deg x_i=e_i$, $\deg y_j=-B_0e_j$. Thus a cluster variable $x$
has a well-defined degree $g_x\in\Z^n$, and $G_s$ has the $g_x$
of that cluster as columns. Tropical duality and sign coherence give
\begin{equation}\label{IIp1:eq:tropical}
 G_s^{\mathsf T}C_s=I_n,\qquad
 B_s=C_s^{\mathsf T}B_0C_s,\qquad C_s\in\mathrm{GL}_n(\Z).
\end{equation}
Each column of $C_s$ has entries of one sign. The cones spanned by
the $g$-vectors of clusters form a complete unimodular simplicial
fan. Its underlying simplicial complex is $\Delta$. For the acyclic
Dynkin root this follows from the cluster/support-tilting
correspondence \cite{IIp1:IT,IIp1:AIR} and the integral basis, cone-intersection,
and finite-fan results in \cite[Theorem~2.7, Corollary~6.7, and
Section~5]{IIp1:DIJ}.

Let $\mathcal X$ be the vertex set of $\Delta$. Define
\[
 T_\Delta=\bigcup_{F\in\Delta}
 \{(z_x)\in\T^{\mathcal X}:z_x=1\text{ for }x\notin F\},
 \qquad S=\T^n\times T_\Delta.
\]
The copy of $\T^n\times\T^s$ associated with a cluster $s$ is
denoted by $S_s$. Write $a_i$ and $\eta_x$ for the coordinate
characters of the two factors, restricted to any piece where they
are nonconstant. We also use these letters for their degree-one
complex $K$-classes.

The characters $(a_1,\ldots,a_n,\eta_x:x\in s)$ are related to
the original mutable and frozen characters of seed $s$ by the
column matrix
\begin{equation}\label{IIp1:eq:Ps}
 P_s=\begin{pmatrix}C_s^{\mathsf T}&B_s\\0&C_s\end{pmatrix}.
\end{equation}
This specifies an isomorphism from the phase torus of the seed to
$S_s$: a column of $P_s$ is the exponent vector of the corresponding
new character in the old characters. Its determinant is
$(\det C_s)^2=1$.

For completeness, these coordinates agree with the intrinsic phase
coordinates of the cluster boundary. The common grading torus has
cocharacters
\[
 h\longmapsto(G_s^{\mathsf T}h,B_0h),\qquad h\in\Z^n.
\]
For a variable $x$ in position $k$ of $s$, the cocharacter
$(0,g_x)$ pairs to $\delta_{jk}$ with the $j$th exchange column
$\beta_{s,j}$ of $\widetilde B_s$. It therefore splits the quotient
circle associated with $x$. If a mutation preserves $x$, sign
coherence makes the two exchange monomials have the same phase on
this circle: their exponent difference is $\beta_{s,j}$, and
$c_{s,j}^{\mathsf T}g_x=0$ for $j\ne k$. The circle consequently
has the same description after mutation. The exchange graph of
clusters containing $x$ is connected, so this construction is
independent of the containing seed. On a face $F$ the
corresponding circles, together with the
grading torus, give $\T^n\times\T^F$. Evaluation of
\eqref{IIp1:eq:Ps} on these cocharacters gives respectively the standard
characters on the two factors.

\subsection{Quantum tori and the antipodal isomorphism}

For $\xi\in\T$ the seed torus $D_s(\xi)$ has Weyl unitaries
$U_{s,a}$, $a\in\Z^{2n}$, with
\begin{equation}\label{IIp1:eq:weyl}
 U_{s,a}U_{s,b}=\xi^{a^{\mathsf T}\Lambda_sb}U_{s,a+b},
 \qquad U_{s,a}^*=U_{s,-a}.
\end{equation}
We take the regular, equivalently universal, $C^*$-completion.
Let $\mathfrak D_s$ be the continuous section algebra generated by
the central coordinate $\xi$ and these unitary sections. Continuity
of this cocycle field is the standard torus-field theorem
\cite{IIp1:Rieffel89}. It also follows from the regular representation and
F\o lner approximation for $\Z^{2n}$.

\begin{lemma}\label{IIp1:lem:lambda}
At every principal seed,
\begin{equation}\label{IIp1:eq:lambda}
 \Lambda_s=
 \begin{pmatrix}0&-C_s^{-1}\\C_s^{-\mathsf T}&-B_0\end{pmatrix}.
\end{equation}
\end{lemma}
\begin{proof}
Initially this is \eqref{IIp1:eq:initialpair}. In a mutation at $k$ the
new $k$th lattice vector is
$-e_k+[\beta_{s,k}]_+$. Its frozen part is either $c_{s,k}$ or
zero, by sign coherence. For $i\ne k$, compatibility gives
$e_i^{\mathsf T}\Lambda_s\beta_{s,k}=0$. Since the mutable block
is zero, the new vector has zero pairing with every other mutable
vector. The mutable block therefore remains zero, and the frozen
block remains $-B_0$. If the upper-right block is $X$, the first
block of
$\widetilde B_s^{\mathsf T}\Lambda_s=(I_n,0)$ is
$-C_s^{\mathsf T}X^{\mathsf T}=I_n$, giving
$X=-C_s^{-1}$. The second block is compatible because of
\eqref{IIp1:eq:tropical}.
\end{proof}

At the initial seed choose the quadratic refinement
$\chi_0:\Z^{2n}\to\F_2$ of $\Lambda_0$ with
\[
 \chi_0(e_i)=0\ (i\leq n),\qquad
 \chi_0(e_{n+i})=1\ (i\leq n),\qquad
 \chi_0(a+b)=\chi_0(a)+\chi_0(b)+a^{\mathsf T}\Lambda_0b\pmod2.
\]
Transport it by the integer lattice change in quantum mutation.

\begin{lemma}\label{IIp1:lem:signs}
The refinements $\chi_s$ are consistent with quantum mutation.
They satisfy
\[
 \chi_s(\beta_{s,j})=1,\qquad
 \chi_s(a)=0\quad\text{for every mutable lattice vector }a.
\]
The maps
\begin{equation}\label{IIp1:eq:psi}
 \Psi_{s,\xi}:D_s(\xi)\longrightarrow D_s(-\xi),\qquad
 U_{s,a}\longmapsto(-1)^{\chi_s(a)}U_{s,a}
\end{equation}
are continuous $*$-isomorphisms, with
$\Psi_{s,-\xi}\Psi_{s,\xi}=\id$.
\end{lemma}
\begin{proof}
The refinement identity verifies multiplication in
\eqref{IIp1:eq:psi}; it also verifies adjoints. Initially
$\chi_0(\beta_{0,j})=1$, since the mutable part has refinement
zero and its pairing with the frozen $e_j$ is
$-(B_0)_{jj}=0$.

Use the mutation matrix $E$ whose $k$th column is
$\alpha=-e_k+[\beta_k]_+$ and whose other columns are unchanged.
It has $E^2=I$. The other exchange exponent is
$\gamma=-e_k+[-\beta_k]_+$, so $\alpha-\gamma=\beta_k$.
Compatibility gives
$\beta_k^{\mathsf T}\Lambda_s\gamma=\gamma_k=-1$.
Consequently
\[
 \chi_s(\alpha)+\chi_s(\gamma)
 =\chi_s(\beta_k)+\alpha^{\mathsf T}\Lambda_s\gamma=0.
\]
Thus both exchange terms have the same sign, and the new refinement
is $\chi_{s'}=\chi_s\circ E$.

We check that the exchange-column condition is preserved. Write
$\widetilde B_{s'}=E\widetilde B_sF$, where $F$ agrees with
the identity matrix except in row $k$: $F_{kk}=-1$ and
$F_{kj}=[-b_{kj}]_+$ for $j\ne k$.
For $j\ne k$, the $j$th column of
$\widetilde B_sF$ is $\beta_j+c\beta_k$, where
$c=[-b_{kj}]_+$. Hence its refinement is
$1+c+c b_{jk}$ modulo $2$. If $c=0$ this is $1$; if $c>0$,
then $b_{jk}=c$, so $c+c^2$ is even. The $k$th column is
$-\beta_k$, also of refinement $1$. This proves the condition
at $s'$.

Suppose the mutable restriction of $\chi_s$ is zero. By
Lemma~\ref{IIp1:lem:lambda} its polar form on that lattice is zero.
Sign coherence makes one of $\alpha,\gamma$ purely mutable,
so that exponent has refinement zero. The preceding equality
gives the same value for the other exponent. Thus
$\chi_{s'}(e_k)=0$, while the other mutable basis values are
unchanged. The frozen basis vectors are fixed by $E$, so their
refinement values remain one. Induction proves the assertion.
The values zero on mutable basis vectors and one on frozen
basis vectors, together with the polar form $\Lambda_s$, uniquely
determine $\chi_s$. Hence the refinement is independent of the
mutation path. The maps in \eqref{IIp1:eq:psi} act by fixed signs
on dense Fourier sections, which proves continuity and the
involution identity.
\end{proof}

Let $\iota_+:C(S)\to\prod_sD_s(1)$ be restriction to the pieces
$S_s$, expressed in the original seed characters through
\eqref{IIp1:eq:Ps}. Define $\iota_-=(\prod_s\Psi_{s,1})\iota_+$.
The Weyl-circle section algebra is
\begin{equation}\label{IIp1:eq:fielddefinition}
 \mathfrak E=
 \left\{(f_s)\in\prod_{s\in\cS}\mathfrak D_s:
       f(1)\in\iota_+C(S),\ f(-1)\in\iota_-C(S)\right\}.
\end{equation}
This formula defines all endpoint identifications, as well as the
section norm. It is the section algebra of the normalized joint
quantum Laurent field of \cite[Part~III, Theorem~9.2]{IIp1:TangI}.
More explicitly, for a positive point $P$, write $p_s$ for its
seed coordinates and $w_x=x(P)$. If the quantum Laurent expansion
of $x$ in seed $s$ is $\sum_a c_{x,s,a}(\xi)X_s^a$, its normalized
joint section is
\begin{equation}\label{IIp1:eq:jointgenerators}
 z_x(\xi)=
 \left(w_x^{-1}\sum_a c_{x,s,a}(\xi)p_s^aU_{s,a}(\xi)\right)_s.
\end{equation}
The cited field theorem states that the $C^*$-algebra generated by
these sections, the frozen inverses, and the central functions is
exactly \eqref{IIp1:eq:fielddefinition}. At $\xi\ne\pm1$ its fiber is
the entire product of the seed tori; at $\xi=\pm1$ it is the indicated
copy of $C(S)$. The phase-coordinate construction above identifies
its classical boundary with $S$ and makes
\eqref{IIp1:eq:fielddefinition} independent of $P$.

The product of the maps $\Psi_{s,\xi}$ preserves
\eqref{IIp1:eq:fielddefinition}. Put
\[
 (\sigma f)(\xi)=\Psi_{-\xi}(f(-\xi)),\qquad
 \A=\mathfrak E^\sigma.
\]
Then $\sigma^2=1$, and $\A$ is a $C(\T_q)$-algebra for
$q=\xi^2$.

\begin{proposition}\label{IIp1:prop:descent}
The algebra $\A$ is a continuous field with one resonant fiber
$\A_1=C(S)$. Its pullback along $\xi\mapsto\xi^2$ is
$\mathfrak E$. Its other fibers are the products of the seed
quantum tori.
\end{proposition}
\begin{proof}
Let $U\subset\T_q$ be an open arc on which the double cover has a
continuous lift $r$. A $\sigma$-invariant section is uniquely
determined on $r(U)$; its values on the other lift are obtained by
$\Psi$. Conversely a section supported compactly in $r(U)$
extends to an invariant section on the two lifts and then by zero.
Therefore
$C_0(U)\A\cong C_0(r(U))\mathfrak E$, isometrically on every
fiber. This proves continuity and the fiber description. On these
arcs the map
$C(\T_\xi)\otimes_{C(\T_q)}\A\to\mathfrak E$,
$f\otimes a\mapsto fa$, is an isomorphism on each of the two
lifts. A finite arc cover and a partition of unity give its global
surjectivity and isometry.
\end{proof}

\subsection{Changing the initial seed}

\begin{proposition}\label{IIp1:prop:reroot}
Changing the principal root seed gives a
$C(\T_q)$-linear $*$-isomorphism of the parameter fields, compatible
with every cyclic pullback.
\end{proposition}
\begin{proof}
Re-root at an old seed $t$. The new root exchange matrix is $B_t$.
Between its principal lattice and the old lattice at $t$, use
$A_t=\diag(I_n,C_t)$. Equations \eqref{IIp1:eq:tropical} and
\eqref{IIp1:eq:lambda} give
\[
 A_t\binom{B_t}{I_n}=\binom{B_t}{C_t},\qquad
 A_t^{\mathsf T}\Lambda_tA_t
   =\begin{pmatrix}0&-I_n\\I_n&-B_t\end{pmatrix}.
\]
Thus $U_a\mapsto U_{A_ta}$ is an isomorphism of root quantum tori
and of their fraction fields.

We verify its continuation through mutation. Suppose an integer
matrix
$A=\left(\begin{smallmatrix}I&0\\ W&R\end{smallmatrix}\right)$
relates two seeds, with
$A\widetilde B_n=\widetilde B_o$ and
$A^{\mathsf T}\Lambda_oA=\Lambda_n$. The letters $o,n$ refer to
the old and new patterns. For a mutation at $k$, put
$\alpha_\bullet=-e_k+[\beta_{\bullet,k}]_+$ and
$\gamma_\bullet=-e_k+[-\beta_{\bullet,k}]_+$.
The differences
\[
 A\alpha_n-\alpha_o=A\gamma_n-\gamma_o=:w
\]
are equal because $A\beta_{n,k}=\beta_{o,k}$; they are purely
frozen because the top block of $A$ is $(I,0)$ and the top exchange
matrices agree. Compatibility gives
$w^{\mathsf T}\Lambda_o\beta_{o,k}=0$.
Consequently the two images of the new exchange monomials have
the same Weyl factor relative to the old ones. Their sum is the
old mutated variable times a frozen monomial and a central Weyl
power. The updated lattice matrix is
\[
 A'=E_oAE_n,
\]
again of the displayed block form. Indeed the top mutable
blocks of $E_o,E_n$ are the same involution $E_B$, so the
top block of $A'$ is $(E_B^2,0)=(I,0)$. The column mutation
matrices also coincide, say $F_o=F_n=F$, and $E_o^2=E_n^2=I$.
It follows directly that
\[
 A'\widetilde B_n'
 =E_oAE_nE_n\widetilde B_nF
 =E_o\widetilde B_oF=\widetilde B_o',
\]
and
\[
 (A')^{\mathsf T}\Lambda_o'A'
 =E_n^{\mathsf T}A^{\mathsf T}\Lambda_oAE_n
 =E_n^{\mathsf T}\Lambda_nE_n=\Lambda_n'.
\]
This proves the assertion by induction.
All paths describe the same initial fraction-field isomorphism,
so the result is independent of the chosen path.

Every cluster generator in one pattern is thus a frozen Laurent
monomial times the corresponding generator of the other pattern,
with its prescribed Weyl factor. Since the frozen variables are
invertible, these transformations and their inverses generate the
same joint $C^*$-algebra. Under the transformed positive point,
the positive monomial factors cancel in the normalization
\eqref{IIp1:eq:jointgenerators}. On the regular Hilbert spaces the
integer lattice changes are implemented by
$\delta_a\mapsto\delta_{Aa}$. They are isometric for every $\xi$
and preserve continuous Fourier sections. They therefore give an
isomorphism of the actual Weyl-circle fields.

We finally verify descent with the standard refinements. At seed
$t$ Lemma~\ref{IIp1:lem:signs} gives zero on the mutable lattice and
$\chi_t(\beta_{t,j})=1$. Moreover
\[
 (B_te_j,0)^{\mathsf T}\Lambda_t(0,C_te_j)=-(B_t)_{jj}=0.
\]
It follows that $\chi_t(0,C_te_j)=1$. Hence
$\chi_t\circ A_t$ is exactly the new standard refinement.
If $\chi_o\circ A=\chi_n$ before mutation, then
\[
 \chi_o'\circ A'
 =\chi_o\circ E_oE_oAE_n
 =\chi_n\circ E_n=\chi_n'.
\]
Thus the field isomorphism commutes with $\sigma$, restricts to
the fixed algebras, and remains an isomorphism after every
base-circle pullback.
\end{proof}
\section{The endpoint lattice and its transport}\label{IIp1:sec:endpoint}

\subsection{The integral restriction map}

The exterior face ring is
\[
 \Z\langle\Delta\rangle
 =\la_\Z(\eta_x:x\in\mathcal X)\big/
   (\eta_{x_1}\cdots\eta_{x_r}:
           \{x_1,\ldots,x_r\}\notin\Delta).
\]
Fix an order of $\mathcal X$ to specify signs of face monomials.
All generators $a_i,\eta_x$ have exterior degree one. We write
$H^r$ for exterior degree $r$ and $H_\nu$ for the direct sum of
degrees congruent to $\nu$ modulo $2$. We use the same degree
and parity notation for the other graded lattices below.

\begin{proposition}\label{IIp1:prop:endpoint}
There is an integral ring identification
\[
 K^*(S)=H:=\la_\Z(a_1,\ldots,a_n)\otimes\Z\langle\Delta\rangle.
\]
Restriction to the pieces gives a split injection
\begin{equation}\label{IIp1:eq:j}
 j:H\longrightarrow V:=\bigoplus_{s\in\cS}\la_\Z
         \langle a_1,\ldots,a_n,\eta_x:x\in s\rangle,
 \quad
 (j(a_I\eta_F))_s=
 \begin{cases}a_I\eta_F,&F\subseteq s,\\0,&F\nsubseteq s.
 \end{cases}
\end{equation}
For either parity, $\rank H_\nu=h$ and $\rank V_\nu=v$.
\end{proposition}
\begin{proof}
Give every circle one zero-cell and one one-cell. The induced CW
structure on $T_\Delta$ has one cell in dimension $|F|$ for each
face $F$; all cellular boundary maps are zero. Its integral
cohomology is the exterior face ring, with the indicated coordinate
degree-one classes. One can see the product directly on the torus
pieces, or use the cellular diagonal of the product of circles.

The Atiyah--Hirzebruch spectral sequence for complex $K$-theory
\cite{IIp1:Atiyah} has
this free cohomology as its $E_2$ page, in even coefficient rows.
The Chern character makes every differential zero after tensoring
with $\Q$. A homomorphism between free abelian groups that is zero
over $\Q$ is zero; induction on the page therefore makes every
integral differential zero. Products of the coordinate $K^1$
classes have these cellular monomials as their leading filtration
classes. They consequently form an integral basis of $K^*(T_\Delta)$:
induction over the finite filtration proves spanning and independence.

The square of each coordinate class is zero by pullback from the
circle. If $F$ is a nonface, the coordinate map
$T_\Delta\to\T^F$ lands in the fat wedge, where at least one
coordinate equals the basepoint. The product of the $|F|$ circle
classes is the image of the external relative product in
$K^*(\T^F,\text{fat wedge})$, and restricts to zero on the fat
wedge. Its pullback is therefore zero. This proves the ring
presentation, including its integral relations. Taking the product
with $\T^n$ gives the displayed presentation of $K^*(S)$.

Restriction of a coordinate character is the same character if its
vertex belongs to $s$, and is constant otherwise. This gives
\eqref{IIp1:eq:j}. For each face $F$, choose once a cluster $s(F)$
containing it. Recover the coefficient of $a_I\eta_F$ by reading
that coefficient in the $s(F)$ component of $V$. These coefficient
maps together form an integer left inverse of $j$. Finally the
exterior algebra on the $n\geq1$ generators $a_i$ has $2^{n-1}$
elements of each parity, whereas each seed torus contributes
$2^{2n-1}$ elements of each parity. This gives \eqref{IIp1:eq:fv}.
\end{proof}

We henceforth regard $H$ as the sublattice $j(H)$ of $V$.
Define global degree-one elements
\begin{equation}\label{IIp1:eq:vartheta}
 \vartheta_i=\sum_{x\in\mathcal X}(g_x)_i\eta_x,
 \qquad 1\leq i\leq n,
\end{equation}
and let $W$ be their span together with the $a_i$.
On seed $s$, the relation $\vartheta=G_s\eta$ is unimodular.
Thus restriction identifies $W$ with the degree-one lattice of
every seed, and identifies $V$ with $\bigoplus_s\la W$.

By \eqref{IIp1:eq:lambda} and \eqref{IIp1:eq:Ps}, the quantum skew form in
the local $(a,\eta)$ basis is
\begin{equation}\label{IIp1:eq:localform}
 P_s^{\mathsf T}\Lambda_sP_s
 =\begin{pmatrix}0&-C_s\\C_s^{\mathsf T}&B_s\end{pmatrix}.
\end{equation}
In the common $(a,\vartheta)$ basis it is the fixed unimodular form
\begin{equation}\label{IIp1:eq:J}
 J=\begin{pmatrix}0&-I_n\\I_n&B_0\end{pmatrix}.
\end{equation}
We write $\{u,v\}=u^{\mathsf T}Jv$ for its pairing. On $\la W$,
let $\eps_u$ denote exterior multiplication by $u$, and let
$\iota_u$ be the degree $-1$ derivation with
$\iota_u(v)=\{u,v\}$. Define the degree $-2$ contraction $N$ by
\[
 N(w_1\wedge\cdots\wedge w_r)=
 \sum_{i<j}(-1)^{j-i-1}\{w_i,w_j\}\,
 w_1\wedge\cdots\widehat{w_i}\cdots\widehat{w_j}\cdots\wedge w_r.
\]
The same operator acts componentwise on $V$. Put
\begin{equation}\label{IIp1:eq:Omega}
 \Omega=-\sum_i a_i\vartheta_i
        -\sum_{i<j}(B_0)_{ij}a_i a_j\in H^2,
 \qquad \cL(h)=\Omega\wedge h.
\end{equation}
The coefficient matrix of $\Omega$ is $-J^{-1}$. In an integer
Darboux basis $(e_i,f_i)$ with $\{e_i,f_j\}=\delta_{ij}$,
$\Omega=\sum_i e_if_i$ and $N=\sum_i N_i$, where $N_i$ deletes
the pair $e_if_i$. In particular
\begin{equation}\label{IIp1:eq:sl2}
 [N,\cL]|_{\la^rW}=(n-r)\id.
\end{equation}
The existence of an integer Darboux basis follows by choosing a
primitive vector $e$, choosing $f$ with $\{e,f\}=1$ by
unimodularity, and splitting off their plane; induction finishes
the construction.

\subsection{Piecewise exterior forms}

Give the real $g$-fan coordinates $\theta_1,\ldots,\theta_n$.
For each ray $x$, let $\varphi_x$ be the piecewise linear function
that is one on $g_x$ and zero on the other rays of every containing
cone, and is zero on cones not containing $x$.
Unimodularity makes its coefficients integral. On a maximal cone,
$d\varphi_x$ is the dual basis to its rays, and
\[
 d\theta_i=\sum_x(g_x)_i\,d\varphi_x.
\]
Identify $\eta_x$ with $d\varphi_x$, $\vartheta_i$ with
$d\theta_i$, and keep the $a_i$ as additional global exterior
directions.

\begin{lemma}\label{IIp1:lem:piecewise}
Under these identifications, $H$ consists exactly of the
chamberwise constant exterior forms with equal tangential
restrictions on common faces. This statement holds over $\Z$ and
after base change to any field.
\end{lemma}
\begin{proof}
On a chamber $s$ expand a form uniquely in the basis
$a_I\prod_{x\in F}d\varphi_x$, $F\subseteq s$.
On the face spanned by $F$, a term involving a ray outside $F$
restricts to zero. The coefficient of
$a_I\prod_{x\in F}d\varphi_x$ can therefore be read from the
restriction to that face. Equality of restrictions makes this
coefficient independent of the containing chamber. Conversely,
one coefficient for each pair $(I,F)$ produces equal face
restrictions. This is precisely \eqref{IIp1:eq:j}. The local coordinate
changes are unimodular, so the same argument works after any
base change.

It is enough to check codimension-one walls. The chambers
containing a face form the chamber graph of its link, which is
connected for the complete cluster fan. Equality across successive
walls in this star gives equality on the given face.
\end{proof}

\subsection{Integral monodromy}

Exterior products here are taken in the commuting endpoint tori.
Transport gives additive coordinates on the quantum $K$-groups.

For a fixed ordered basis $w_1,\ldots,w_{2n}$ let $N_{ij}$ delete
$w_i,w_j$ with sign $(-1)^{\#\{k\in F:i<k<j\}}$ from a basis
monomial $w_F$, and be zero if the pair is absent. These operators
commute and square to zero. If $J_{ij}$ is the matrix of the
pairing in this basis, define
\begin{equation}\label{IIp1:eq:T}
 T=\prod_{i<j}(1-J_{ij}N_{ij}).
\end{equation}
This is an integral automorphism; over $\Q$ it is $\exp(-N)$.
In Darboux coordinates it is $\prod_i(1-N_i)$, with inverse
$\prod_i(1+N_i)$.

\begin{proposition}\label{IIp1:prop:transport}
The positive $q$-circle transport on each seed $K$-lattice is
\eqref{IIp1:eq:T}.
\end{proposition}
\begin{proof}
We recall the integral monodromy calculation of \cite{IIp1:ENOO},
specifying the sign for \eqref{IIp1:eq:weyl}. Start with
$UV=e^{2\pi i\theta}VU$, $0\leq\theta\leq1$, and set
$t=1+\theta$. The standard Heisenberg right-module family
\cite{IIp1:Rieffel88,IIp1:Connes} has actions
\[
 (\zeta U)(s)=\zeta(s+t),\qquad
 (\zeta V)(s)=e^{-2\pi is}\zeta(s).
\]
Indeed $(\zeta U)V=e^{2\pi it}(\zeta V)U$. This continuous
finitely generated projective module has trace dimension $t$.
The connections
$\nabla_1=-2\pi is/t$ and $\nabla_2=-d/ds$ satisfy
\[
 \nabla_1(\zeta U)-(\nabla_1\zeta)U=2\pi i\zeta U,
 \qquad
 \nabla_2(\zeta V)-(\nabla_2\zeta)V=2\pi i\zeta V,
\]
and the other two coordinate Leibniz differences are zero.
Their curvature is $-2\pi i/t$, so the traced first Chern number
is $-1$. If $\beta$ is the reduced torus class whose Chern
character is the positive ordered area class, the two commuting
endpoint classes are $[1]-\beta$ and $2[1]-\beta$. Transport
fixes $[1]$ and therefore sends $\beta$ to $\beta-[1]$.
It fixes the two coordinate $K^1$ classes, which have global
unitary representatives. Thus this basic loop acts by $1-N_{12}$.

The universal ordered-unitary parameter space has one circle
coordinate for each pair $i<j$. On a basic coordinate loop the
field is the preceding two-dimensional family tensored with the
remaining commutative torus, giving $1-N_{ij}$ by the integral
K\"unneth formula. Transport is invariant under homotopies of
paths fixing endpoints: on an interval or a square, this torus
field is an iterated crossed product by $\Z$, and the
Pimsner--Voiculescu naturality argument of
Lemma~\ref{IIp1:lem:interval} below makes every point evaluation a
$K$-isomorphism. Restriction to homotopic boundary paths then
commutes with those isomorphisms.

Along $\xi=e^{\pi it}$ the ordered commutation parameters wind
$J_{ij}$ times. The path is homotopic to the concatenation of
the corresponding basic loops. Since
$(1-N_{ij})^a=1-aN_{ij}$ for every integer $a$, their product
is \eqref{IIp1:eq:T}. The constant signs at the endpoint in
\eqref{IIp1:eq:psi} rotate coordinate unitaries and act trivially on
the integral torus $K$-groups.
\end{proof}

\subsection{The actual boundary complex}

\begin{lemma}\label{IIp1:lem:interval}
For a seed torus field over a closed contractible interval, every
point evaluation is an integral $K$-isomorphism. Its restriction
to a half-open interval has zero $K$-groups. For a closed oriented
interval with endpoint transport $T$, the endpoint connecting map
can be identified with $(a,b)\mapsto Ta-b$.
\end{lemma}
\begin{proof}
The ordered-unitary field over an interval $I$ is an iterated
crossed product
$C(I)\rtimes\Z\rtimes\cdots\rtimes\Z$.
At each stage the new action multiplies each earlier generator
by its continuous scalar commutation function. Evaluation is
equivariant. It is a $K$-isomorphism before the first crossed
product. Naturality of the Pimsner--Voiculescu six-term sequence
and the five lemma prove the assertion inductively at every
stage. The same reasoning starts from $C_0(I)$ for a half-open
interval, whose $K$-groups vanish. It also applies to a closed
square, as used in Proposition~\ref{IIp1:prop:transport}.

Write $D[0,1]$ for the closed-interval section algebra. In
\[
 0\longrightarrow D(0,1)\longrightarrow D[0,1]
 \longrightarrow D_0\oplus D_1\longrightarrow0
\]
the last map is onto: lift each prescribed endpoint separately
and multiply by scalar cutoff functions. On $K$-groups the image
of the middle algebra is exactly $\{(a,Ta)\}$. This graph map
is injective. Exactness shows that the connecting map $\delta$
is onto and that $b\mapsto\delta(0,b)$ is an isomorphism: its
kernel is zero by the graph description, and
$\delta(a,b)=\delta(0,b-Ta)$. Using the negative of this
isomorphism to identify its target gives $Ta-b$.
\end{proof}

The pullback $\A^{(\ell)}$ has $\ell$ resonant points and $\ell$
open arcs. Label them cyclically by $0,\ldots,\ell-1$, starting
at $z=1$ and using the positive orientation. Each arc maps once
around the $q$-circle. The extension obtained by evaluating at
the resonant points is surjective, by the same cutoff argument
inside \eqref{IIp1:eq:fielddefinition}. Its ideal is the direct sum
of the full seed fields on the open arcs. Lemma~\ref{IIp1:lem:interval}
and naturality give the integral boundary maps
\begin{equation}\label{IIp1:eq:actualboundary}
 D_{\ell,\nu}:H_\nu^\ell\longrightarrow V_\nu^\ell,
 \qquad D_{\ell,\nu}(h)_i=Th_i-h_{i+1},
\end{equation}
where indices are taken modulo $\ell$. In particular, the
six-term sequence gives
\begin{equation}\label{IIp1:eq:Kexact}
 0\longrightarrow\coker D_{\ell,\nu+1}
 \longrightarrow K_\nu(\A^{(\ell)})
 \longrightarrow\ker D_{\ell,\nu}\longrightarrow0.
\end{equation}
The kernel is free, being a subgroup of a finite free abelian
group, so this sequence splits as a sequence of abelian groups.
\section{The stable endpoint lattice}\label{IIp1:sec:core}

Define
\[
 \sC=\{h\in H:Nh\in H\}.
\]
It is a saturated sublattice of $H$: it is the kernel of
$H\xrightarrow{N}V\to V/H$, and $V/H$ is free by
Proposition~\ref{IIp1:prop:endpoint}. For $e\in W$ put
\begin{equation}\label{IIp1:eq:Ae}
 A_e=\ker\eps_e\cap\ker\iota_e\subseteq\la W.
\end{equation}
If $e$ is primitive, choose $f$ with $\{e,f\}=1$ and write
$W=\langle e,f\rangle\perp U$. Then
\begin{equation}\label{IIp1:eq:Aeform}
 A_e=e\wedge\la U.
\end{equation}
Indeed, writing an element in the four plane components
$1,e,f,ef$, exterior multiplication by $e$ removes the first and
third components, and contraction by $e$ removes the fourth.
Both $N$ and $\cL$ preserve $A_e$; on it they are the corresponding
operators of $U$, with exterior degree shifted by one.

\begin{lemma}\label{IIp1:lem:stablewall}
The lattice $\sC$ is the set of chamberwise exterior forms whose
jump across a wall of normal $e$ belongs to $A_e$. Moreover
\begin{equation}\label{IIp1:eq:coreintersection}
 H\cap T^{-1}H=\sC,\qquad T\sC=\sC,
 \qquad N\sC\subseteq\sC,\qquad\cL\sC\subseteq\sC.
\end{equation}
These assertions also hold after replacing $\Z$ by any field,
with $T$ defined by the integral product \eqref{IIp1:eq:T}.
\end{lemma}
\begin{proof}
Tangential compatibility across the wall says that the jump of
$h\in H$ is divisible by its primitive normal $e$. In the
Darboux splitting above it has a unique expression
$e\beta+ef\gamma$, $\beta,\gamma\in\la U$. Its image under $N$
has tangential restriction $\gamma$. Thus $Nh$ is compatible
across this wall exactly when $\gamma=0$.

Let $T_U=\prod(1-N_i)$ over the Darboux planes of $U$. Directly,
\[
 T(e\beta+ef\gamma)=eT_U\beta+(ef-1)T_U\gamma.
\]
Its tangential restriction is $-T_U\gamma$, which vanishes exactly
when $\gamma=0$. This proves the intersection equality by
Lemma~\ref{IIp1:lem:piecewise}. The modules $e\la U$ are preserved by
$T$, $T^{-1}$, $N$, and $\cL$, proving all the stability claims.
The calculation uses only integral Darboux changes and the
invertible product $T_U$, and is valid over any field.
\end{proof}

\subsection{An integral extension lemma}

The Clifford identity is
\begin{equation}\label{IIp1:eq:clifford}
 \iota_u\eps_v+\eps_v\iota_u=\{u,v\}\id.
\end{equation}
If $\{u,v\}=\pm1$, it implies $A_u\cap A_v=0$.
If independent $e_1,\ldots,e_d$ span a saturated isotropic
sublattice $L\subset W$, they extend to an integer Darboux basis.
To see this, unimodularity and saturation make the restriction
map $W\to L^*$ onto. Choose $f_j$ with
$\{e_i,f_j\}=\delta_{ij}$, and put $K_{ij}=\{f_i,f_j\}$.
Let $A_{ij}=K_{ij}$ for $i<j$ and $A_{ij}=0$ for $i\geq j$.
Replacing $f_j$ by $f_j+\sum_r A_{rj}e_r$ changes their mutual
pairing to $K_{ij}-A_{ij}+A_{ji}=0$ and leaves the dual
pairings unchanged. Split off these hyperbolic planes.
With $\det L=\la^dL$ and
$L^\perp=\{w\in W:\{w,L\}=0\}$, this gives
\begin{equation}\label{IIp1:eq:intersectionAe}
 \bigcap_{i=1}^d A_{e_i}
 =e_1\cdots e_d\la U
 \cong\det L\otimes\la(L^\perp/L),
\end{equation}
where $U$ is the symplectic orthogonal complement of those planes.

\begin{lemma}\label{IIp1:lem:triple}
Suppose $\{e,f\}=1$ and $\{u,e\}=0$. Then
\[
 A_u\cap(A_e+A_f)
 =(A_u\cap A_e)+(A_u\cap A_f).
\]
Consequently three pairwise intersecting affine cosets of
$A_e,A_f,A_u$ have a common integral point.
\end{lemma}
\begin{proof}
Write $W=\langle e,f\rangle\perp U$ and $u=ae+v$ with
$v\in U$. An element of $A_e+A_f$ is uniquely
$e\alpha+f\beta$, $\alpha,\beta\in\la U$.
If $a\ne0$, the $ef$ component of
$u\wedge(e\alpha+f\beta)$ is $a\beta$. Its vanishing forces
$\beta=0$, since the lattice is torsion free. The remaining
exterior and contraction conditions are
$v\wedge\alpha=0$ and $\iota_v\alpha=0$; hence $e\alpha\in A_u$.
If $a=0$, the same two conditions separate for $\alpha$ and
$\beta$. This proves the equality, including $v=0$.

Translate the unique intersection of the first two affine cosets
to zero. The third coset meets $A_e$ in an element $x$ and $A_f$
in an element $y$, so $x-y\in A_u\cap(A_e+A_f)$. Decompose this
difference using the equality just proved. Uniqueness of its
$A_e\oplus A_f$ decomposition shows $x\in A_u$ and
$y\in A_u$. Thus the third coset contains zero.
\end{proof}

\begin{lemma}\label{IIp1:lem:helly}
Let $e_1,\ldots,e_d$ be independent primitive vectors spanning a
saturated sublattice of $W$. Suppose their nonzero-pairing graph
has no triangle, and every nonzero pairing is $\pm1$.
Pairwise intersecting affine cosets $v_i+A_{e_i}$ have a common
integral point. This point can be chosen by an integer linear map
of the compatible tuple $(v_i)$, preserving exterior degree and
commuting with $N$ and $\cL$.
\end{lemma}
\begin{proof}
If the graph has an edge, change a sign to arrange pairing $1$
for its endpoints $e,f$. The two corresponding cosets have a
unique common point. Every other vector is orthogonal to at
least one of $e,f$, since the graph has no triangle.
Lemma~\ref{IIp1:lem:triple} makes that unique point belong to every
other coset. It is an integer linear function: the difference of
the two endpoint values lies in $A_e\oplus A_f$, and its two
components are read by the integral Darboux projections. Since
all $A_{e_i}$ are invariant under $N$ and $\cL$, applying either
operator to the unique point gives the unique point for the
transformed tuple. The map therefore commutes with both.

If the graph has no edge, choose simultaneous Darboux planes
$(e_i,f_i)$. Let $P_i$ retain only the $e_i$ component in the
plane basis $1,e_i,f_i,e_if_i$, acting as the identity on the
other factors. Its image is $A_{e_i}$. The projections commute
with one another and with $N,\cL$: the plane parts of the latter
operators connect only $1$ and $e_if_i$. Put $R_i=1-P_i$.
Pairwise coset compatibility gives
$R_iR_jv_i=R_iR_jv_j$. Set
\begin{equation}\label{IIp1:eq:extension}
 v=\sum_{i=1}^d P_1\cdots P_{i-1}R_iv_i.
\end{equation}
For a fixed $k$, terms with $i>k$ are killed by $R_k$.
For $i\leq k$, compatibility replaces $v_i$ by $v_k$ after
applying $R_kR_i$. Since
$\sum_{i=1}^kP_1\cdots P_{i-1}R_i=1-P_1\cdots P_k$,
we obtain $R_kv=R_kv_k$. Thus $v$ is in every coset. Formula
\eqref{IIp1:eq:extension} is integral, degree preserving, and commutes
with both symplectic operators. For $d=0$ take $v=0$.
\end{proof}

These proofs work over every field as well. In the proof of
Lemma~\ref{IIp1:lem:triple}, the scalar $a$ is either zero or invertible
over the field. A fixed integral Darboux basis remains a basis
after reduction. The nonzero graph edges $\pm1$ remain nonzero.

\subsection{The Dynkin chamber order}

Choose a Dynkin quiver $Q$ with $B_0=E-E^{\mathsf T}$, where
$E_{ij}=\delta_{ij}-\#\{\text{arrows }i\to j\}$ is its Euler
matrix. Work in the category of finite-dimensional complex
representations of $Q$. A torsion class is a full subcategory
closed under quotients and extensions. A brick is an object whose
endomorphism ring is $\C$. A semibrick is a set of pairwise
nonisomorphic bricks with zero Hom in both directions between
distinct members.

The finite lattice $\tors(\C Q)$ parametrizes the cluster
chambers. Its cover relations are exchange edges. For a torsion
class $\mathcal T$, let $\mathcal S(\mathcal T)$ be the labels
of all its downward covers and put
$d(\mathcal T)=|\mathcal S(\mathcal T)|$.
We use the following precise consequences of tilting and
brick-label theory \cite{IIp1:AIR,IIp1:IT,IIp1:DIRRT}:

\begin{enumerate}[label=\textup{(\roman*)}]
\item The labels $\mathcal S(\mathcal T)$ form a semibrick.
Every semibrick occurs for exactly one $\mathcal T$.
\item The dimension vectors of these labels are, up to sign,
the corresponding columns of the chamber's $C$-matrix.
\item Any two downward covers of $\mathcal T$ lie in a rank-two
polygon interval with top $\mathcal T$. All other vertices of
the polygon are strictly below $\mathcal T$.
\end{enumerate}
For (i) and (iii), the required statements are
\cite[Propositions~4.10, 4.17, 4.20, and 4.21]{IIp1:DIRRT}.
Here is a direct verification of the normal-vector assertion in
(ii) in the hereditary case. For the common partial support
tilting pair $(M,P)$ of an exchange edge, its brick label $X$
lies in
$M^\perp\cap{}^\perp(\tau M)\cap P^\perp$
\cite[Proposition~4.13]{IIp1:DIRRT}. Here $\tau$ is the
Auslander--Reiten translate, $M^\perp$ denotes the objects $Y$
with $\Hom(M,Y)=0$, and ${}^\perp(\tau M)$ denotes those with
$\Hom(Y,\tau M)=0$. Thus
$\Hom(M,X)=\Ext^1(M,X)=\Hom(P,X)=0$, using hereditary
Auslander--Reiten duality. The Euler identity makes $\dim X$
orthogonal to every common $g$-column. It is therefore on the
line of the remaining dual $c$-column. Both vectors are primitive:
the $c$-column is part of an integer basis, and $\dim X$ is a
positive root. They consequently differ only by sign. This is
the normal to the corresponding wall of the $g$-fan. A vector
$\alpha\in\Z^n$ is represented in $W$ by
$\sum_i\alpha_i\vartheta_i$.

\begin{lemma}\label{IIp1:lem:forest}
The nonzero-pairing graph of the downward wall normals at any
chamber is a forest, with every edge pairing equal to $\pm1$.
It has no edges exactly when all labels in
$\mathcal S(\mathcal T)$ are pairwise $\Ext^1$-orthogonal.
\end{lemma}
\begin{proof}
Write $\alpha_i$ for their dimension vectors. Their independence
follows from (ii). The restriction of the positive definite
Cartan form $E+E^{\mathsf T}$ has diagonal entries $2$ and
off-diagonal entries
\[
 -\dim\Ext^1(X_i,X_j)-\dim\Ext^1(X_j,X_i),
\]
because the two Hom spaces vanish. A total Ext multiplicity at
least $2$ would make a two-by-two principal block nonpositive.
A cycle of length $r$ would give a vector with coefficients one
on its vertices and zero elsewhere, whose squared length is
at most $2r-2r=0$. Both contradict positive definiteness.
Thus the graph is a forest and each total multiplicity is one.
The alternating pairing of the normals is
$\alpha_i^{\mathsf T}(E-E^{\mathsf T})\alpha_j$, up to their
chosen signs. It is the difference of the two Ext dimensions.
This proves both assertions.
\end{proof}

\begin{theorem}\label{IIp1:thm:core}
Let $\mathfrak I_Q$ be the torsion classes for which the labels
in $\mathcal S(\mathcal T)$ are pairwise $\Ext^1$-orthogonal,
and let $L_\mathcal T\subset W$ be the lattice spanned by their
wall normals. There is a degree-preserving integral isomorphism
\begin{equation}\label{IIp1:eq:coredecomp}
 \sC\cong
 \bigoplus_{\mathcal T\in\mathfrak I_Q}
 \det L_\mathcal T\otimes
 \la_\Z(L_\mathcal T^\perp/L_\mathcal T),
\end{equation}
commuting with $N$ and $\cL$, and hence with $T$.
The determinant factor is placed in degree $d(\mathcal T)$.
Each quotient is a unimodular symplectic lattice of rank
$2(n-d(\mathcal T))$.
The isomorphism gives an explicit integral basis after choosing
a linear extension of the torsion order and the Darboux
complements in Lemma~\ref{IIp1:lem:helly}.
\end{theorem}
\begin{proof}
Order the chambers $\mathcal T_1,\ldots,\mathcal T_c$ by a linear
extension of inclusion. Let $C_j$ be the lattice of values in
$\la W$ on the first $j$ chambers whose jumps on the edges between
them lie in the corresponding $A_e$. Put $C_0=0$.
All neighbors of $\mathcal T_j$ occurring earlier are precisely
its downward covers.

We show that any element of $C_{j-1}$ extends. For each downward
cover with normal $e_i$ and already assigned value $v_i$, its
possible value at $\mathcal T_j$ is the coset $v_i+A_{e_i}$.
Consider two such covers. By (iii) they bound a rank-two polygon
below $\mathcal T_j$. In simply laced type it is a square or a
pentagon. In a square the normal lines along the other boundary
path are the two lines $e_i,e_k$. In a pentagon they are
$e_i,e_k,e_i\pm e_k$, with $\{e_i,e_k\}=\pm1$ after choosing
signs. In the associated Darboux splitting,
\[
 A_{e_i\pm e_k}=(e_i\pm e_k)\la U
 \subseteq A_{e_i}+A_{e_k}.
\]
Every vertex on that other path is already assigned. Summing its
wall jumps gives $v_i-v_k\in A_{e_i}+A_{e_k}$. Thus the two
cosets intersect integrally.

The downward normals are a subset of a $c$-basis, hence span a
saturated lattice. Lemma~\ref{IIp1:lem:forest} and
Lemma~\ref{IIp1:lem:helly} now give a common integral value, chosen
linearly and commuting with $N,\cL$. Consequently restriction
$C_j\to C_{j-1}$ has an integral degree-preserving section
commuting with these operators. Its kernel is supported at the
single new chamber and equals $\bigcap_iA_{e_i}$. If there is
an edge in the pairing graph this is zero by
\eqref{IIp1:eq:clifford}. Otherwise \eqref{IIp1:eq:intersectionAe}
identifies it with
$\det L_{\mathcal T_j}\otimes
\la(L_{\mathcal T_j}^\perp/L_{\mathcal T_j})$.
For the smallest torsion class the normal set is empty and the
kernel is all of $\la W$.

Splitting these finite exact sequences successively proves
\eqref{IIp1:eq:coredecomp}, since $C_c=\sC$ by
Lemma~\ref{IIp1:lem:stablewall}. More explicitly, choose an exterior
basis of each displayed kernel. Put its vector at its first
chamber and zero at every earlier chamber, then propagate it
through all later chambers using the fixed sections. The resulting
vectors form a basis: restriction to the first nonzero chamber
proves independence, and successive subtraction proves spanning
over $\Z$.

On an isotropic kernel the full symplectic operators restrict
to those of $L^\perp/L$: terms involving one of the removed
planes vanish on its determinant factor. The sections commute
with these operators, so the resulting isomorphism does too.
Over $\Q$ it then commutes with $\exp(-N)$. Both resulting
matrices are integral, proving commutation with $T$ over $\Z$.
\end{proof}

\begin{proposition}\label{IIp1:prop:saturation}
For every prime $p$, let $H_{\F_p}=H\otimes\F_p$ inside
$V\otimes\F_p$. Then the embedded core satisfies
\begin{equation}\label{IIp1:eq:corebasechange}
 \sC\otimes\F_p
 =H_{\F_p}\cap T^{-1}H_{\F_p}\subseteq V\otimes\F_p.
\end{equation}
The lattice $H+TH$ is saturated in $V$.
\end{proposition}
\begin{proof}
Fix all the integer choices in the preceding proof. On each
prefix, the wall normals remain independent modulo $p$, because
they are part of an integer basis. Nonzero pairings remain
units, the Darboux projections remain integral projections, and
the same square or pentagon paths give pairwise compatible
cosets. The edge case of Lemma~\ref{IIp1:lem:helly} has its unique
intersection over the field; the isotropic case has the same
formula \eqref{IIp1:eq:extension}. Its kernel is the reduction of
the displayed integral exterior kernel. Induction on $j$
therefore identifies $C_j\otimes\F_p$ with the full compatible
space on that prefix, in the specified ambient coordinates.
At the last prefix, Lemma~\ref{IIp1:lem:stablewall} gives
\eqref{IIp1:eq:corebasechange}.

For each parity $\nu$, consider the integer map
$H_\nu\oplus H_\nu\to V_\nu$, $(x,y)\mapsto x+Ty$. By
\eqref{IIp1:eq:coreintersection}, $H_\nu\cap TH_\nu=\sC_\nu$.
The map's rational rank is $2h-\rank\sC_\nu$.
Equation~\eqref{IIp1:eq:corebasechange} gives
the same rank modulo every prime. If a nonzero Smith factor
of this map had a prime divisor, its rank would drop modulo
that prime. All its nonzero Smith factors are therefore one.
This is exactly the saturation of $H+TH$.
\end{proof}

Let $b_d(Q)$ count the members of $\mathfrak I_Q$ with
$d(\mathcal T)=d$. Theorem~\ref{IIp1:thm:core} already yields
\begin{equation}\label{IIp1:eq:corehilbert}
 \Hilb(\sC;t)=\sum_{d=0}^n b_d(Q)t^d(1+t)^{2(n-d)}.
\end{equation}
Section~\ref{IIp1:sec:enumeration} identifies $b_d(Q)$ with
\eqref{IIp1:eq:bdef}. Section~\ref{IIp1:sec:boolean} constructs the
primitive integral bases inside each exterior summand.

\begin{proposition}\label{IIp1:prop:frozenaction}
Let $\zeta_i=\vartheta_i+\sum_j(B_0)_{ij}a_j$, the degree-one
class of the $i$th frozen character. Exterior multiplication
by $\zeta_i$ and contraction by $\zeta_i$ preserve $\sC$.
\end{proposition}
\begin{proof}
Solving the character change \eqref{IIp1:eq:Ps} gives
$[y_i]=-\sum_j(B_0)_{ji}a_j+\vartheta_i=\zeta_i$.
The matrix \eqref{IIp1:eq:J} gives
$\{\zeta_i,\vartheta_j\}=0$ and
$\{\zeta_i,a_j\}=\delta_{ij}$. Since each local $\eta_x$ is a
linear combination of the $\vartheta_j$, contraction by
$\zeta_i$ is precisely exterior differentiation with respect
to $a_i$ on $H$. It therefore preserves $H$, as does exterior
multiplication by the global class $\zeta_i$.
The exterior identities
$[N,\iota_{\zeta_i}]=0$ and
$[N,\eps_{\zeta_i}]=\iota_{\zeta_i}$ then give, for $h\in\sC$,
\[
 N\iota_{\zeta_i}h=\iota_{\zeta_i}Nh\in H,\qquad
 N\eps_{\zeta_i}h=\eps_{\zeta_i}Nh+\iota_{\zeta_i}h\in H.
\]
Both resulting elements thus belong to $\sC$.
\end{proof}
\section{The block multiplicities}\label{IIp1:sec:enumeration}

\subsection{Euler-orthogonal roots and noncrossing involutions}

Retain the acyclic Dynkin quiver $Q$ and Euler matrix $E$.
Let $A_\Phi=E+E^{\mathsf T}$ be its Cartan matrix and
$\Phi^+$ its positive roots in the simple-root basis. Gabriel's
theorem \cite{IIp1:Gabriel} identifies these roots with the dimension
vectors of the indecomposable representations $X_\alpha$.

\begin{lemma}\label{IIp1:lem:euler}
For distinct positive roots $\alpha,\beta$,
\begin{equation}\label{IIp1:eq:eulerzero}
 \alpha^{\mathsf T}E\beta=\beta^{\mathsf T}E\alpha=0
\end{equation}
if and only if both Hom and both $\Ext^1$ spaces between
$X_\alpha$ and $X_\beta$ vanish.
\end{lemma}
\begin{proof}
For Dynkin indecomposables $X,Y$, the spaces $\Hom(X,Y)$ and
$\Ext^1(X,Y)$ cannot both be nonzero. For $X=Y$ this follows
from rigidity; for projective $X$ the Ext group is zero. In the
other cases, nonzero Ext gives a nonzero map $Y\to\tau X$ by
Auslander--Reiten duality. A nonzero nonisomorphism between
indecomposables gives an oriented path of irreducible maps in
the finite Auslander--Reiten quiver: expand it through powers
of the radical, whose sufficiently high powers vanish in finite
representation type. A nonzero map $X\to Y$ would therefore
give a path $X\to Y\to\tau X$. The almost split sequence ending
at $X$ supplies a path $\tau X\to X$, contradicting the
acyclicity of the Dynkin Auslander--Reiten quiver
\cite{IIp1:ARS}. An isomorphism
at one step is simply a path of length zero.

The Euler identity
\[
 \alpha^{\mathsf T}E\beta
 =\dim\Hom(X_\alpha,X_\beta)
  -\dim\Ext^1(X_\alpha,X_\beta)
\]
is thus zero exactly when its two terms are zero. Apply it in
both directions to obtain \eqref{IIp1:eq:eulerzero}.
\end{proof}

\begin{proposition}\label{IIp1:prop:bd}
The number $b_d(Q)$ in \eqref{IIp1:eq:corehilbert} equals $b_d$ in
\eqref{IIp1:eq:bdef}. Equivalently, it counts $d$-cliques in the graph
on $\Phi^+$ with adjacency \eqref{IIp1:eq:eulerzero}.
\end{proposition}
\begin{proof}
The downward-label bijection and Lemma~\ref{IIp1:lem:euler} give the
clique description. To identify it with \eqref{IIp1:eq:bdef}, let
$\mathcal S$ be a set with all four pairwise Hom and Ext groups
zero. Its additive category $\add\mathcal S$ is semisimple and
wide: matrices of morphisms split into blocks for each simple
object, so kernels and cokernels stay in this additive category,
and every extension splits. Its rank is $|\mathcal S|$.

The wide-category correspondence
\cite[Theorems~3.13 and 3.16]{IIp1:IT} sends this category to the
product of its simple-root reflections in
$\NC(W_\Phi,c_\Phi)$. These reflections commute, since their
roots are orthogonal for $A_\Phi$, so their product is an
involution of reflection length $|\mathcal S|$.

Conversely take an involution in that interval and its
corresponding wide category. The simple objects have positive
definite symmetrized Euler form. Its connected components are
finite simply laced Dynkin types, and the associated reflection
product restricts to their Coxeter transformations. An irreducible
Coxeter transformation has order its Coxeter number, which is
greater than two except for type $A_1$. The involution condition
therefore makes every component $A_1$. The wide category is
semisimple, and its simple objects have precisely the vanishing
conditions of Lemma~\ref{IIp1:lem:euler}. The two constructions are
inverse, since a semisimple category has a unique set of simple
objects. This proves the claim and its independence of the
orientation of $Q$.
\end{proof}

It follows that \eqref{IIp1:eq:coredecomp} has exactly $b_d$ copies
of a symplectic exterior lattice of rank $2(n-d)$, shifted by
$d$.

\subsection{The classical types}

\begin{proposition}\label{IIp1:prop:classicalb}
For $n\geq1$ and $n\geq4$, respectively,
\begin{align}
 b_d(A_n)&=\frac{(n+1)!}{(n+1-2d)!\,d!\,(d+1)!},\label{IIp1:eq:bA}\\
 b_d(D_n)&=\frac{n!}{(n-2d)!\,(d!)^2}
       +\frac{(n-1)!}{(n-2d+2)!\,(d-2)!\,(d-1)!}.
       \label{IIp1:eq:bD}
\end{align}
An entire summand is zero if any factorial in its denominator
has a negative argument.
\end{proposition}
\begin{proof}
In type $A_n$, noncrossing involutions of the symmetric group
on $n+1$ letters consist of singletons and $d$ noncrossing
transpositions. Choose their $2d$ endpoints, then a noncrossing
perfect matching on them. The latter are counted by
$\frac1{d+1}\binom{2d}d$: the partner of the first endpoint
splits a matching into two smaller matchings, giving the
Catalan recurrence $C_d=\sum_{i=0}^{d-1}C_iC_{d-1-i}$ with
$C_0=1$. Its generating function satisfies $C=1+uC^2$, so
$C=(1-\sqrt{1-4u})/(2u)$. The binomial expansion gives
$C_d=\binom{2d}{d}/(d+1)$.
Multiplying by $\binom{n+1}{2d}$ gives \eqref{IIp1:eq:bA}.

For type $D_n$, use the signed noncrossing partitions of
\cite{IIp1:AR}. Nonzero blocks occur in pairs $B,-B$; a zero block,
when present, has size $2m$ with $m\geq2$. The group
identification in \cite[Theorem~1.1]{IIp1:AR} sends nonzero block
pairs to paired cycles. A zero block gives one balanced cycle
on $n$ and one on the remaining $m-1$ signed coordinates.
Thus an involution has only singleton or two-element nonzero
blocks, and its zero block is either absent or has size four.
The latter contributes reflection length two.

Here are the two required substitutions in the refined
enumeration of \cite[Theorem~1.3]{IIp1:AR}. For nonzero block sizes
$\lambda$, let $r_i$ be the number of pairs of size $i$,
$k=\sum_i r_i$, and $m_\lambda=\prod_i r_i!$.
When the zero block is absent, the count is
\[
 \frac{(r_1+2(n-k))(n-1)!}{m_\lambda(n-k)!}.
\]
Put $r_2=d$, $r_1=n-2d$, and $k=n-d$. This gives the first
summand of \eqref{IIp1:eq:bD}. With a zero block of size four the
same theorem gives
\[
 \frac{(n-1)!}{m_\lambda(n-k-1)!}.
\]
Now put $r_2=d-2$, $r_1=n-2d+2$, and again $k=n-d$.
This gives the second summand. The two cases are disjoint and
exhaust all involutions.
\end{proof}

\subsection{Exceptional types and face counts}

The exceptional multiplicities can be computed by a finite
integer recurrence with at most $120$ vertices. Start with the
simple roots and close under the reflections
\begin{equation}\label{IIp1:eq:rootrecurrence}
 s_i(\alpha)=\alpha-(A_\Phi\alpha)_i e_i.
\end{equation}
This terminates because $\Phi$ is finite and gives all roots;
every root is a Weyl translate of a simple root. Retain the
nonzero vectors with all coordinates nonnegative. Form their
graph using \eqref{IIp1:eq:eulerzero} and give the vertices an order.
For a candidate set $R$ define its clique polynomial recursively by
\begin{equation}\label{IIp1:eq:cliquerecurrence}
 F(R;u)=1+u\sum_{x\in R}
 F(\{y\in R:y>x,\ y\sim x\};u).
\end{equation}
Every nonempty clique has a unique least vertex, so induction
on $|R|$ proves this recurrence counts each clique exactly once.
The coefficients of $F(\Phi^+;u)$ are the $b_d$.
The simple-reflection and clique recurrences give
\begin{center}
\begin{tabular}{c r l}
\toprule
Type&$|\Phi^+|$&$\sum_d b_du^d$\\
\midrule
$E_6$&36&$1+36u+108u^2+72u^3$\\
$E_7$&63&$1+63u+315u^2+336u^3+63u^4$\\
$E_8$&120&$1+120u+945u^2+1575u^3+675u^4$\\
\bottomrule
\end{tabular}
\end{center}
Section~\ref{IIp1:sec:computation} specifies the diagrams and includes
an exact Sage implementation of these recurrences.

The face numbers needed in \eqref{IIp1:eq:fv} are the classical
cluster-complex numbers \cite[Section~8]{IIp1:FR}:
\begin{align}
 f_k(A_n)&=\frac1{k+1}\binom nk\binom{n+k+2}k,\label{IIp1:eq:facesA}\\
 f_k(D_n)&=\binom nk\binom{n+k-1}k
       +\binom{n-2}{k-2}\binom{n+k-2}k.\label{IIp1:eq:facesD}
\end{align}
For an irreducible system with Coxeter number $h_\Phi$, they also
satisfy \cite[Proposition~8.3]{IIp1:FR}
\begin{equation}\label{IIp1:eq:facerecurrence}
 f_k(\Phi)=\frac{h_\Phi+2}{2k}
       \sum_{i=1}^n f_{k-1}(\Phi\setminus\{i\}),\qquad k\geq1,
\end{equation}
with $f_0=1$. Here $\Phi\setminus\{i\}$ denotes the standard
parabolic root system obtained by deleting vertex $i$ from the
Dynkin diagram. On a disjoint union of diagrams the face generating
polynomial is the product of the component polynomials. Thus
\eqref{IIp1:eq:facerecurrence}, beginning with the empty diagram,
is a complete recursive specification. For $E_6,E_7,E_8$ use
$h_\Phi=12,18,30$. The resulting vectors $(f_0,\ldots,f_n)$ are
\begin{align*}
 E_6:&\quad(1,42,399,1547,2856,2499,833),\\
 E_7:&\quad(1,70,945,5180,14105,20202,14560,4160),\\
 E_8:&\quad(1,128,2408,17936,67488,140448,163856,100320,25080).
\end{align*}
Both $\sum b_du^d$ and $\sum f_ku^k$ multiply over irreducible
components. All formulas therefore include reducible simply
laced root systems.
\section{Integral diagonal forms and primitive bases}\label{IIp1:sec:boolean}

\subsection{An integral conjugacy}

The following calculation is the square-zero-algebra conjugacy
of \cite[Lemma~4.4]{IIp1:HHKM}, written for contraction and the
parameter $-\ell$. The case of one circuit also appears in
\cite[Propositions~2.3 and 2.6]{IIp1:ALP} and
\cite[Proposition~3.7(a)]{IIp1:FVME}.

Let $W_m$ be a standard symplectic lattice with pairs
$(e_i,f_i)$, $1\leq i\leq m$, and let $N=\sum_iN_i$ be its
contraction. Decompose $\la W_m$ by specifying the planes on
which a monomial contains exactly one of $e_i,f_i$, and which
one it contains. If there are $s$ such planes, there are
$\binom ms2^s$ choices. The other $r=m-s$ planes have basis
$1,e_if_i$. Each resulting summand has constant parity $s$ and
is identified with the free abelian group of
\[
 R_r=\Z[x_1,\ldots,x_r]/(x_1^2,\ldots,x_r^2).
\]
The variables commute because their exterior degrees are even.
Since the $N_i$ commute and satisfy $N_i^2=0$, one has
$T^\ell=\prod_i(1-\ell N_i)$.
After complementing subsets of $\{1,\ldots,r\}$,
$N$ becomes multiplication
by $x_1+\cdots+x_r$, and $T^\ell-1$ becomes multiplication by
$\prod_i(1-\ell x_i)-1$.

\begin{lemma}\label{IIp1:lem:conjugacy}
On each such summand, $T^\ell-1$ is integrally conjugate to
$-\ell N$. The conjugacy preserves parity.
\end{lemma}
\begin{proof}
Define a ring endomorphism of $R_r$ by
\begin{equation}\label{IIp1:eq:phi}
 \phi_\ell(x_i)=x_i\prod_{j<i}(1-\ell x_j).
\end{equation}
The images square to zero, so the map is well defined. Every
squarefree monomial is sent to itself plus terms of larger
degree. Its matrix in degree-ordered monomials is therefore
integer triangular with diagonal one. It is an automorphism
over $\Z$. Alternatively, the variables can be recovered
successively, since each $1-\ell x_j$ has inverse $1+\ell x_j$.
The telescoping identity
\[
 \prod_{i=1}^r(1-\ell x_i)-1
 =-\ell\sum_{i=1}^r x_i\prod_{j<i}(1-\ell x_j)
 =-\ell\phi_\ell(x_1+\cdots+x_r)
\]
gives, for multiplication operators,
\[
 m_{\prod(1-\ell x_i)-1}
 =\phi_\ell\,m_{-\ell\sum x_i}\,\phi_\ell^{-1}.
\]
Undo the complement permutation to obtain the assertion.
Every change of monomial degree in this calculation changes
exterior degree by an even number.
\end{proof}

\subsection{The Boolean inclusion matrices}

Write $V_k(r)$ for the free abelian group on the $k$-subsets of
$[r]=\{1,\ldots,r\}$. For $1\leq k\leq r$, its downward
incidence map is
\[
 D_k:V_k(r)\longrightarrow V_{k-1}(r),\qquad
 D_k(B)=\sum_{b\in B}(B\setminus\{b\}).
\]
The following integer basis proof gives the adjacent-layer case
of the Wilson--Bier diagonal form \cite{IIp1:Wilson,IIp1:Bier,IIp1:GKKM}.

Call $A=\{a_1<\cdots<a_i\}\subseteq[r]$ standard if
$a_j\geq2j$ for all $j$. For a standard $A$ with
$|A|\leq\min(k,r-k)$ put
\[
 v_A^{(k)}=\sum_{\substack{B\supseteq A\\|B|=k}}B,
 \qquad P_k(r)_{B,A}=\one_{A\subseteq B}.
\]
The matrix $P_k(r)$ has these vectors as columns.

\begin{lemma}\label{IIp1:lem:bierbasis}
For every $0\leq k\leq r$, the matrix $P_k(r)$ is square and
unimodular. The number of standard $i$-subsets is
$\binom ri-\binom r{i-1}$ for $0\leq i\leq r/2$.
\end{lemma}
\begin{proof}
Represent a subset by a path that takes an up step at its
elements and a right step elsewhere. Standardness says that
no prefix has more up than right steps. For a nonstandard
$i$-subset, interchange the two types of steps up to the first
prefix with one more up step. This lowers its total number of
up steps by one and gives an arbitrary $(i-1)$-subset. The
inverse interchanges steps up to the first prefix with one
more right step. Such a prefix exists since $i\leq r/2$.
This is a bijection between the nonstandard $i$-subsets and
all $(i-1)$-subsets, proving the count. Summing it to
$\min(k,r-k)$ gives $\binom rk$ columns.

We prove unimodularity by induction on $r$, starting with
$P_0(0)=(1)$. First suppose $k\leq r/2$. Split rows and columns
according to whether they contain $r$. If $r>2k$, the
columns without $r$ are the standard subsets of $[r-1]$ of
size at most $k$. If $r=2k$, none of them has size $k$,
because its last element would have to be at least $2k$.
In either case these are exactly the columns of $P_k(r-1)$.
The columns containing $r$, after deleting it, are exactly
the standard subsets of size at most $k-1$ in $[r-1]$.
Thus the matrix has block form
\[
 \begin{pmatrix}P_k(r-1)&0\\ *&P_{k-1}(r-1)\end{pmatrix},
\]
where the absent block for $k=0$ is omitted. Both diagonal
blocks are unimodular by induction, including the upper-half
matrix $P_k(r-1)$ when $r=2k$.

Now suppose $k>r/2$ and complement each row subset, writing
it as $[r]\setminus B$ with $|B|=r-k$. Its entry becomes
\[
 \one_{A\cap B=\varnothing}
 =\sum_{D\subseteq A}(-1)^{|D|}\one_{D\subseteq B}.
\]
Every subset of a standard set is standard. The column
transformation in this equality is triangular under inclusion
with diagonal $(-1)^{|A|}$. It is unimodular and transforms
the already proved matrix $P_{r-k}(r)$ into the complemented
matrix. This proves the remaining case.
\end{proof}

\begin{proposition}\label{IIp1:prop:booleanSNF}
Put $t(r,k)=\min(k,r-k+1)$. For $1\leq k\leq r$ an integer
diagonal form of $D_k$ has nonzero entries
\begin{equation}\label{IIp1:eq:diagonal}
 t(r,k)-i\quad\text{with multiplicity}\quad
 \binom ri-\binom r{i-1},\qquad 0\leq i<t(r,k).
\end{equation}
Both left and right changes of basis are unimodular.
\end{proposition}
\begin{proof}
Let $U_k=D_k^{\mathsf T}$. If $2k\leq r+1$, direct counting
gives
\[
 U_kv_A^{(k-1)}=(k-|A|)v_A^{(k)}:
\]
for each $k$-subset containing $A$, there are exactly
$k-|A|$ ways to remove an element while still containing $A$.
The labels in the source basis are all standard sets of size
at most $k-1$. The target has these same labels, and, when
$2k\leq r$, also the labels of size $k$. Hence
\begin{equation}\label{IIp1:eq:bierdiagonal}
 P_{k-1}(r)^{\mathsf T}D_kP_k(r)^{-\mathsf T}
 =\begin{bmatrix}\diag(k-|A|)&0\end{bmatrix}.
\end{equation}
Lemma~\ref{IIp1:lem:bierbasis} supplies the multiplicities and the
integral inverse matrices. If $2k>r+1$, complementing subsets
identifies $D_k$ with the transpose of $D_{r-k+1}$, which is
in the preceding range. This proves \eqref{IIp1:eq:diagonal}.
\end{proof}

The full Boolean contraction is the direct sum of these adjacent
maps, together with the degree-zero zero map. Independent integer
basis changes in its domain and codomain give a diagonal form
of the full matrix. Summing \eqref{IIp1:eq:diagonal} over $k$,
the multiplicity of a nonzero entry $j$ is exactly $M(r,j)$
in \eqref{IIp1:eq:Mintro}, the formula of
\cite[Theorem~2.10]{IIp1:ALP}. Indeed, for $r=2a$ the value
$t(r,k)$ takes each value $1,\ldots,a$ twice, giving
\[
 2\sum_{t=j}^a\left(\binom r{t-j}-\binom r{t-j-1}\right)
 =2\binom r{a-j}.
\]
For $r=2a+1$, values $1,\ldots,a$ occur twice and $a+1$
occurs once, giving
\[
 2\binom r{a-j}
 +\binom r{a+1-j}-\binom r{a-j}
 =\binom{r+1}{a+1-j}.
\]
Empty or out-of-range sums have the convention already stated.

\subsection{Integral primitive bases}

An exterior form is called primitive if it is killed by $N$.

In the lower range $2k\leq r$, equation
\eqref{IIp1:eq:bierdiagonal} gives an explicit integer basis of
$\ker D_k$: take the columns of $P_k(r)^{-\mathsf T}$ whose
labels are standard sets of size $k$. For $2k=r+1$ the matrix
is square with nonzero diagonal and its kernel is zero. For
$2k>r+1$ it has full column rank by complement and transpose,
so again its kernel is zero. In degree zero the kernel is
generated by the empty subset.

Apply this construction on each singleton summand of
$\la W_m$. Multiply the resulting vectors by its specified
singleton factors. This gives an integer basis of every
degree of $\ker N$. Its degree-$r$ rank is
\begin{equation}\label{IIp1:eq:primitiveW}
 \rank\ker(N:\la^rW_m\to\la^{r-2}W_m)
 =\begin{cases}
 \binom{2m}r-\binom{2m}{r-2},&0\leq r\leq m,\\
 0,&r>m.
 \end{cases}
\end{equation}
To justify the rank directly, fix $s$ singleton factors, so
$r=s+2k$ and the Boolean rank is $m-s$. If $r\leq m$,
then $2k\leq m-s$, and $D_k$ is rationally onto its target.
If $r>m$, it is rationally injective. Taking the direct sum
over all singleton choices proves \eqref{IIp1:eq:primitiveW}.

Multiplying these kernel bases by the determinant factors in
\eqref{IIp1:eq:coredecomp} and propagating them by the fixed prefix
sections gives an integral basis of $\ker(N:H\to V)$.
Indeed every vector killed by $N$ belongs to $\sC$, and
the decomposition commutes with $N$. In degree $r\leq n$ its
rank is consequently
\begin{equation}\label{IIp1:eq:primitiveH}
 \sum_{d=0}^r b_d\left[
 \binom{2(n-d)}{r-d}-\binom{2(n-d)}{r-d-2}\right],
\end{equation}
and it is zero for $r>n$. Summing the binomial differences in
one parity telescopes and gives exactly $\kappa_\nu$ in
\eqref{IIp1:eq:kappaintro}.
\section{The integral groups of all cyclic covers}\label{IIp1:sec:groups}

We first reduce the actual boundary \eqref{IIp1:eq:actualboundary}
over $\Z$. All decompositions in this section are made separately
in each parity.

\begin{lemma}\label{IIp1:lem:elimination}
Let $U=T|_\sC$. Then
\begin{align}
 \ker D_{\ell,\nu}&\cong\ker(U^\ell-1|_{\sC_\nu}),
       \label{IIp1:eq:kernelreduction}\\
 \coker D_{\ell,\nu}&\cong
 \Z^{\ell(v-h)}\oplus\coker(U^\ell-1|_{\sC_\nu}).
       \label{IIp1:eq:cokerreduction}
\end{align}
The inclusion of the core complex induces an injection of its
cokernel into $\coker D_{\ell,\nu}$ with free quotient.
\end{lemma}
\begin{proof}
Choose an integer complement $H=\sC\oplus A$. Since
$T\sC=\sC$ and $H\cap TH=\sC$, we have
$H+TH=\sC\oplus A\oplus TA$. Proposition~\ref{IIp1:prop:saturation}
then permits an integer complement $B$ with
\begin{equation}\label{IIp1:eq:Vsplit}
 V=\sC\oplus A\oplus TA\oplus B.
\end{equation}
The boundary splits into the core cyclic matrix and the
noncore matrix. An input $a_i\in A$ has its own unit pivot
$Ta_i$ in the $TA$ coordinate of output $i$, and a coordinate
$-a_i$ in the $A$ part of output $i-1$. Its pivot does not
occur in any other $A$ input. These columns can therefore be
completed to an integer basis, eliminating the whole $A$
domain without torsion or kernel. They leave
$\ell(\rank A+\rank B)=\ell(v-h)$ free target directions.

On the core the equations are $Uh_i-h_{i+1}$. Successively
use their $-I$ blocks to eliminate $h_1,\ldots,h_{\ell-1}$.
The remaining block is $U^\ell-1$. The kernel is explicitly
$h_i=U^ih_0$ with $(U^\ell-1)h_0=0$. The cokernel map is
\begin{equation}\label{IIp1:eq:qell}
 (v_0,\ldots,v_{\ell-1})\longmapsto
 \sum_{i=0}^{\ell-1}U^{\ell-1-i}v_i
       \pmod{(U^\ell-1)\sC}.
\end{equation}
For a boundary, this sum telescopes to $(U^\ell-1)h_0$.
The same unit eliminations show it is a cokernel isomorphism.
All operations are integral. The noncore cokernel just computed
is free, which also proves the assertion about the natural
core inclusion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{IIp1:thm:main}]
On the core, $U=\exp(-N)$ over $\Q$ and $N$ is nilpotent.
The polynomial
$U^\ell-1=-\ell N(1+\text{a polynomial in }N\text{ with zero constant term})$
has the same rational kernel as $N$, because the factor with
constant term one is invertible. Intersecting this equality
with the integral core lattice gives the same integer kernel.
Its rank is $\kappa_\nu$, by \eqref{IIp1:eq:primitiveH} and its
parity sum. The cokernel of this square integer matrix has
the same free rank $\kappa_\nu$.

Consider a summand in \eqref{IIp1:eq:coredecomp} with determinant
shift $d$ and $m=n-d$ symplectic planes. Choosing $s$ singleton
planes gives $\binom{n-d}s2^s$ Boolean blocks of rank
$r=n-d-s$. Their parity, including the determinant factor,
is $d+s$. By Lemma~\ref{IIp1:lem:conjugacy} and
Proposition~\ref{IIp1:prop:booleanSNF}, $U^\ell-1$ on each such
block has nonzero integer diagonal entries $\ell j$ with
multiplicity $M(r,j)$. There are $b_d$ copies of the symplectic
summand. Thus the torsion of the core cokernel in parity
$\nu+1$ is
\[
 \bigoplus_{j=1}^{\lceil n/2\rceil}(\ZZ{\ell j})^{m_{\nu,j}}.
\]
The parity shift is the one in \eqref{IIp1:eq:Kexact}.
Combining \eqref{IIp1:eq:Kexact} and Lemma~\ref{IIp1:lem:elimination}
gives the free rank
$\ell(v-h)+\kappa_{\nu+1}+\kappa_\nu$ and the claimed torsion.

The proof so far used an acyclic Dynkin root. Proposition
\ref{IIp1:prop:reroot} transports the result to any principal
root seed and every pullback. The defining section algebra
\eqref{IIp1:eq:fielddefinition} is independent of the positive
normalization point. This proves all the stated cases.
\end{proof}

\subsection{The degree-two image}

\begin{corollary}\label{IIp1:cor:degree2}
The image of $N:H^2\to V^0$ is saturated. Its rank is
\begin{equation}\label{IIp1:eq:degree2rank}
 \rho_2=1+f_2-b_2-\binom n2-(n-2)b_1,
\end{equation}
and its cokernel is $\Z^{c-\rho_2}$.
\end{corollary}
\begin{proof}
Here $H^0=\Z\one$ is the diagonal constant lattice in $V^0$,
and
$\sC^2=\{h\in H^2:Nh\in H^0\}$.
A global integer Darboux pair $e,f\in W$ gives
$ef\in\sC^2$ with $N(ef)=\one$. Thus
$N:\sC^2\to H^0$ is onto over $\Z$ and every field.
Every vector killed by $N:H^2\to V^0$ lies in $\sC^2$.
Proposition~\ref{IIp1:prop:saturation} identifies this core degree
after reduction modulo every prime, so the kernel has dimension
$\rank\sC^2-1$ over $\Q$ and over every $\F_p$.
The rank of the original $N$ matrix is therefore constant
over these fields. Its nonzero Smith factors are all one.

The dimensions are
\[
 \rank H^2=\binom n2+nf_1+f_2,\qquad
 \rank\sC^2=\binom{2n}2+2(n-1)b_1+b_2.
\]
The equality $f_1=n+b_1$ follows from the almost-positive-root
description of cluster vertices and the positive-root
description of $b_1$. Subtracting the kernel rank gives
\eqref{IIp1:eq:degree2rank}. Finally $V^0$ has rank $c$.
\end{proof}

The pairs $(\rho_2,c-\rho_2)$ for $E_6,E_7,E_8$ are
$(133,700)$, $(295,3865)$, and $(716,24364)$.

\subsection{Explicit exceptional groups}

The parameters of the three exceptional types are
\begin{center}
\begin{tabular}{c r r r r}
\toprule
Type&$f$&$c$&$\kappa_0$&$\kappa_1$\\
\midrule
$E_6$&8177&833&18996&15480\\
$E_7$&59223&4160&138810&165804\\
$E_8$&517665&25080&1742040&1488790\\
\bottomrule
\end{tabular}
\end{center}
Write $R_\ell=\ell(v-h)+\kappa_0+\kappa_1$ for the common free
rank. In particular,
\begin{align*}
 R_\ell(E_6)&=1\,444\,320\ell+34\,476,\\
 R_\ell(E_7)&=30\,288\,448\ell+304\,614,\\
 R_\ell(E_8)&=755\,560\,320\ell+3\,230\,830.
\end{align*}
All exceptional torsion groups, for every cover, are specified
by the following multiplicities in
$\Tor K_\nu=\bigoplus_j(\ZZ{\ell j})^{m_{\nu,j}}$:
\begin{center}
\begin{tabular}{c c r r r r}
\toprule
Type&$\nu$&$m_{\nu,1}$&$m_{\nu,2}$&$m_{\nu,3}$&$m_{\nu,4}$\\
\midrule
$E_6$&0&18256&2824&48&0\\
     &1&16542&1068&2&0\\
$E_7$&0&161546&16016&154&0\\
     &1&170597&32949&1163&1\\
$E_8$&0&1897453&433058&24531&136\\
     &1&1847846&248590&5490&2\\
\bottomrule
\end{tabular}
\end{center}

For the single $q$-circle in type $E_6$, this gives
\begin{align*}
 K_0(\A)&\cong\Z^{1\,478\,796}
       \oplus(\ZZ2)^{2824}\oplus(\ZZ3)^{48},\\
 K_1(\A)&\cong\Z^{1\,478\,796}
       \oplus(\ZZ2)^{1068}\oplus(\ZZ3)^2.
\end{align*}
The Weyl-circle field is the pullback with $\ell=2$ and has
common free rank $2\,923\,116$. Its torsion groups are
\begin{align*}
 \Tor K_0(\mathfrak E)&\cong
 (\ZZ2)^{18304}\oplus(\ZZ4)^{2824}\oplus(\ZZ3)^{48},\\
 \Tor K_1(\mathfrak E)&\cong
 (\ZZ2)^{16544}\oplus(\ZZ4)^{1068}\oplus(\ZZ3)^2.
\end{align*}

In the rank-one case, $b_0=b_1=1$, $f=3$, $c=2$, so
$h=3$, $v=4$, $\kappa_0=1$, and $\kappa_1=3$.
There is one nonzero torsion multiplicity, $m_{1,1}=1$.
Consequently
\[
 K_0(\A^{(\ell)}_{A_1})\cong\Z^{\ell+4},\qquad
 K_1(\A^{(\ell)}_{A_1})\cong\Z^{\ell+4}\oplus\ZZ\ell.
\]
\section{Pullback, transfer, and torsion limits}\label{IIp1:sec:transfers}

For $d,\ell\geq1$, the covering $w=z^d$ gives
$p_d^*:\A^{(\ell)}\to\A^{(d\ell)}$. We first construct its
transfer on the actual algebras. Write
$A=\A^{(\ell)}$ and $B=\A^{(d\ell)}$ in this construction.
The pullback identity is
\[
 B=C(\T_z)\otimes_{C(\T_w)}A,\qquad w=z^d.
\]
The conditional expectation $E:B\to A$ is the average of the
$d$ deck transformations. The right Hilbert $A$-module $B_A$,
with inner product $\langle b,c\rangle=E(b^*c)$, has the
orthonormal basis $1,z,\ldots,z^{d-1}$. Indeed, finite Fourier
projection under the deck group decomposes every element into
these $d$ character spaces, and the $j$th space is $z^jA$.
Left multiplication gives a $*$-homomorphism
\[
 B\longrightarrow\End_A(B_A)\cong M_d(A).
\]
Its map on $K$-theory, followed by matrix stability, defines
\[
 p_{d,!}:K_\nu(B)\longrightarrow K_\nu(A).
\]
The restriction of left multiplication to $A$ is the diagonal
action, so
\begin{equation}\label{IIp1:eq:transferdegree}
 p_{d,!}p_d^*=d\id.
\end{equation}
For the reverse composition, let
$\mu_d=\{g\in\T:g^d=1\}$ and denote the deck actions by
$\gamma_g$, $g\in\mu_d$. There is a unitary isomorphism of
right Hilbert $B$-modules
\[
 B\otimes_A B\longrightarrow\bigoplus_{g\in\mu_d}B,
 \qquad b_1\otimes b_2\longmapsto
 d^{-1/2}(\gamma_g(b_1)b_2)_g.
\]
It preserves inner products because the sum of the component
inner products is $b_2^*E(b_1^*c_1)c_2$.
Its surjectivity follows from Fourier inversion: the images
of $z^j\otimes z^{-j}$ are the $d$ character vectors, which
span all the coordinate vectors. Left multiplication by $b$
becomes multiplication by $\gamma_g(b)$ on component $g$.
It follows that
\begin{equation}\label{IIp1:eq:transferdeck}
 p_d^*p_{d,!}=\sum_{g\in\mu_d}(\gamma_g)_*.
\end{equation}

We now describe the entire torsion subgroups and their maps.
Fix $\nu\in\{0,1\}$ and set
\begin{gather*}
 L=\sC_{\nu+1},\qquad U=T|_L,\qquad F=L\otimes\Q,\\
 \mathcal K=\ker(U-I:F\to F),\qquad
 \mathcal I=(U-I)F,\qquad \mathcal J=\mathcal I\cap L,\\
 \overline F=F/\mathcal K,\qquad
 \overline L=\im(L\to\overline F),\qquad
 r_\nu=\dim\overline F.
\end{gather*}
These are determined by the chosen starting resonance and
positive transport convention. The lattice $\mathcal J$ and
the kernel lattice $L\cap\mathcal K$ are saturated in $L$,
and $\overline L$ is a full lattice in $\overline F$.
For later use put
\begin{equation}\label{IIp1:eq:norm}
 A_\ell=U^\ell-I,\qquad
 S_{d,\ell}=I+U^\ell+\cdots+U^{(d-1)\ell}.
\end{equation}
Since $U$ is unipotent, $S_{d,\ell}$ is invertible over $\Q$,
with all eigenvalues $d$. It preserves $\mathcal J$,
$\mathcal K$, and $\overline L$.

\begin{theorem}\label{IIp1:thm:transfer}
There are natural identifications, relative to these markings,
\begin{equation}\label{IIp1:eq:torsionlattice}
 \Tor K_\nu(\A^{(\ell)})\cong\mathcal J/A_\ell L.
\end{equation}
Under them,
\begin{equation}\label{IIp1:eq:torsionmaps}
 p_d^*[x]=[S_{d,\ell}x],\qquad p_{d,!}[x]=[x].
\end{equation}
In particular pullback is injective on torsion and transfer is
surjective. There are exact sequences
\begin{align}
 0\longrightarrow\Tor K_\nu(\A^{(\ell)})
 &\xrightarrow{p_d^*}\Tor K_\nu(\A^{(d\ell)})
 \longrightarrow\mathcal J/S_{d,\ell}\mathcal J
 \longrightarrow0,\label{IIp1:eq:pullbackexact}\\
 0\longrightarrow\overline L/S_{d,\ell}\overline L
 &\longrightarrow\Tor K_\nu(\A^{(d\ell)})
 \xrightarrow{p_{d,!}}\Tor K_\nu(\A^{(\ell)})
 \longrightarrow0.\label{IIp1:eq:transferexact}
\end{align}
Each newly appearing finite group has order $d^{r_\nu}$.
\end{theorem}
\begin{proof}
First identify the maps on the actual boundary complexes.
Pullback repeats an $\ell$-tuple periodically $d$ times.
Transfer sums the $d$ components with the same phase, both at
resonances and on open arcs. To verify the latter statement on
algebras, restrict the cover to an open arc; its $d$ sheets are
disjoint copies of that arc and left multiplication is their
direct sum. This gives precisely the sum map on $K$-groups.
These descriptions commute with the endpoint maps and hence
with \eqref{IIp1:eq:Kexact}.

The core complex is a natural subcomplex. By
Lemma~\ref{IIp1:lem:elimination} its cokernel embeds in the full
cokernel with free quotient. Equation~\eqref{IIp1:eq:Kexact}
has free right-hand term. Thus the torsion of the core
cokernel is naturally the torsion of the whole $K$-group.
The reduction \eqref{IIp1:eq:qell}, written $q_\ell$, satisfies
\[
 q_{d\ell}(\operatorname{repeat}_d v)
 =S_{d,\ell}q_\ell(v).
\]
Indeed the exponent weights of successive $\ell$-blocks differ
by $U^\ell$. If instead we sum equal phases, then modulo
$A_\ell L$ every $U^\ell$ equals the identity, and
\[
 q_\ell(\operatorname{sum}_{\rm phase}v)
 \equiv q_{d\ell}(v)\pmod{A_\ell L}.
\]
This proves the directions in \eqref{IIp1:eq:torsionmaps} on core
coinvariants.

The identity $A_\ell=(U-I)S_{\ell,1}$ and rational
invertibility of $S_{\ell,1}$ give
$\ker A_\ell=\mathcal K$ and $\im A_\ell=\mathcal I$
over $\Q$. The torsion of $L/A_\ell L$ is therefore precisely
$\mathcal J/A_\ell L$, proving \eqref{IIp1:eq:torsionlattice}.

Write $S=S_{d,\ell}$. Since
\begin{equation}\label{IIp1:eq:normfactorization}
 A_{d\ell}=SA_\ell=A_\ell S,
\end{equation}
both displayed maps are well defined. If $Sx\in A_{d\ell}L$
then $Sx\in SA_\ell L$, and rational injectivity of $S$ gives
$x\in A_\ell L$. Pullback is therefore injective. The
transfer is the surjective quotient map associated with
$A_{d\ell}L\subseteq A_\ell L$.

The first cokernel is $\mathcal J/S\mathcal J$, with quotient
map induced by the identity of $\mathcal J$.
The transfer kernel is $A_\ell L/A_{d\ell}L$.
The map $A_\ell:\overline L\to A_\ell L$ is an integer
group isomorphism and commutes with $S$. It identifies that
kernel with $\overline L/S\overline L$; the left arrow in
\eqref{IIp1:eq:transferexact} is explicitly
$[\bar y]\mapsto[A_\ell y]$ for any lift $y\in L$.
This proves both exact sequences with all their maps.

The rational spaces $\mathcal I$ and $\overline F$ have
dimension $r_\nu$. All eigenvalues of $S$ on them equal $d$,
so its determinant on either full lattice is $d^{r_\nu}$.
The two quotient lattices consequently have the stated orders.
\end{proof}

\begin{theorem}\label{IIp1:thm:limit}
Order positive integers by divisibility and use actual covering
pullbacks. Then
\begin{equation}\label{IIp1:eq:limit}
 \varinjlim_{\ell\mid m}\Tor K_\nu(\A^{(\ell)})
 \cong\overline F/\overline L
 \cong(\Q/\Z)^{r_\nu}.
\end{equation}
Moreover
\begin{equation}\label{IIp1:eq:growth}
 r_\nu=\sum_jm_{\nu,j}
 =\rank\sC_{\nu+1}-\kappa_{\nu+1},\qquad
 |\Tor K_\nu(\A^{(\ell)})|
 =\ell^{r_\nu}|\Tor K_\nu(\A)|.
\end{equation}
\end{theorem}
\begin{proof}
The map $A_\ell$ induces a rational isomorphism
$\overline F\to\mathcal I$. Define the full lattice
$\Lambda_\ell=A_\ell^{-1}(\mathcal J)\subseteq\overline F$.
It contains $\overline L$, and
\eqref{IIp1:eq:torsionlattice} identifies the torsion group with
$\Lambda_\ell/\overline L$. Equation
\eqref{IIp1:eq:normfactorization} shows that pullback is the
inclusion $\Lambda_\ell\subseteq\Lambda_{d\ell}$:
the element represented by $A_\ell y$ is sent to the one
represented by $A_{d\ell}y$. Transfer in this model is
$y\mapsto S_{d,\ell}y$.

We prove $\bigcup_\ell\Lambda_\ell=\overline F$. Choose a
representative $u\in F$ of any $y\in\overline F$, and an
integer $m\geq1$ with $mu\in L$. Write $V_0=U-I$ and choose
$h\geq1$ with $V_0^h=0$. Take $\ell$ to be a positive
multiple of $m h!$. For $1\leq j<h$, the integer
\[
 \binom\ell j=\frac\ell j\binom{\ell-1}{j-1}
\]
is divisible by $m$, since $\ell/j$ is an integer multiple
of $m$. Therefore
\[
 A_\ell u=\sum_{j=1}^{h-1}\binom\ell j V_0^ju\in L.
\]
It also belongs to $\mathcal I$, hence to $\mathcal J$.
Thus $y\in\Lambda_\ell$, proving the union claim and the
first isomorphism in \eqref{IIp1:eq:limit}. A basis of the full
lattice $\overline L$ gives the second.

The number $r_\nu$ is the rational rank of $U-I$ on $L$,
which is $\rank L-\kappa_{\nu+1}$. It is also the number
of nonzero integer diagonal entries in the Boolean reduction,
namely $\sum_jm_{\nu,j}$. Taking orders in
\eqref{IIp1:eq:pullbackexact} with initial level one gives the
last equality in \eqref{IIp1:eq:growth}.
\end{proof}

For $E_6,E_7,E_8$ respectively, the pairs $(r_0,r_1)$ are
\[
 (21\,128,17\,612),\qquad
 (177\,716,204\,710),\qquad
 (2\,355\,178,2\,101\,928).
\]
The transfer was constructed on the entire $K$-groups.
The quotient-lattice identifications in this section specify
its action, and the action of pullback, on all torsion elements.
\section{Exact finite computations}\label{IIp1:sec:computation}

For the exceptional diagrams, label vertices $0,\ldots,n-1$.
Use the chain edges $(i,i+1)$, $0\leq i\leq n-3$, and the
additional edge $(2,n-1)$. Orient each listed edge from its
first entry to its second. The Cartan matrix has diagonal two
and entry $-1$ on each edge; the Euler matrix has diagonal one
and entry $-1$ on each oriented edge. These diagrams have types
$E_6,E_7,E_8$ for $n=6,7,8$.

The following SageMath program implements
\eqref{IIp1:eq:rootrecurrence} and \eqref{IIp1:eq:cliquerecurrence}.
All arithmetic is integral. The queue closes the simple roots
under every simple reflection. In the recursive function,
\texttt{candidates} consists of vertices larger than the last
chosen vertex and adjacent to every chosen vertex. Incrementing
\texttt{counts[size]} counts that clique, including the empty
one; recursive calls partition its possible nonempty
extensions by their least new vertex. The final assertions
compare the computed values with the table in
Section~\ref{IIp1:sec:enumeration}.

\begin{lstlisting}[language=Python]
from collections import deque

def exceptional_coefficients(n):
    assert n in (6, 7, 8)
    edges = [(i, i+1) for i in range(n-2)] + [(2, n-1)]
    C = 2*identity_matrix(ZZ, n)
    E = identity_matrix(ZZ, n)
    for i, j in edges:
        C[i,j] = C[j,i] = -1
        E[i,j] = -1
    simple = [tuple(ZZ(i == j) for j in range(n))
              for i in range(n)]
    roots = set(simple)
    queue = deque(simple)
    while queue:
        a = queue.popleft()
        for i in range(n):
            b = list(a)
            b[i] -= sum(C[i,j]*a[j] for j in range(n))
            b = tuple(b)
            if b not in roots:
                roots.add(b)
                queue.append(b)
    positive = sorted(a for a in roots if min(a) >= 0)
    assert len(roots) == 2*len(positive)
    vectors = [vector(ZZ, a) for a in positive]
    assert all(a*C*a == 2 for a in vectors)
    images = [E*a for a in vectors]
    adj = [set() for a in positive]
    for i in range(len(positive)):
        for j in range(i):
            if vectors[i]*images[j] == vectors[j]*images[i] == 0:
                adj[i].add(j)
                adj[j].add(i)
    counts = [ZZ(0)]*(n+1)
    def visit(size, candidates):
        assert size <= n
        counts[size] += 1
        while candidates:
            i = min(candidates)
            candidates.remove(i)
            visit(size+1, candidates.intersection(adj[i]))
    visit(0, set(range(len(positive))))
    return counts

for n, expected in [(6, [1,36,108,72]),
                    (7, [1,63,315,336,63]),
                    (8, [1,120,945,1575,675])]:
    actual = exceptional_coefficients(n)
    assert actual == expected + [0]*(n+1-len(expected))
    print('E'+str(n), actual)
\end{lstlisting}

The supplementary source \href{https://github.com/tqyqiqi1509/quantum-cluster-k-theory-verification/blob/5d31f0bfc70b71aa14d7667a93d355a25ca0dcf8/verify_ade.sage}{\texttt{verify\_ade.sage}} additionally
constructs the cluster compatibility graph from almost positive
roots, computes the face vectors, evaluates the group formulas,
and constructs the Boolean monodromy and conjugacy matrices.
It checks their integer diagonal forms with unimodular
transformations. The general proofs of the core decomposition,
conjugacy, and diagonal forms are given in
Sections~\ref{IIp1:sec:core} and \ref{IIp1:sec:boolean}; the finite
recurrence above supplies the exceptional block multiplicities.


\endgroup

\clearpage
\part{Cluster coordinates for Novikov peakons}
\begingroup
\let\theorem\ClusterTwotheorem
\let\endtheorem\endClusterTwotheorem
\let\proposition\ClusterTwoproposition
\let\endproposition\endClusterTwoproposition
\let\lemma\ClusterTwolemma
\let\endlemma\endClusterTwolemma
\let\corollary\ClusterTwocorollary
\let\endcorollary\endClusterTwocorollary
\let\definition\ClusterTwodefinition
\let\enddefinition\endClusterTwodefinition
\let\example\ClusterTwoexample
\let\endexample\endClusterTwoexample
\let\remark\ClusterTworemark
\let\endremark\endClusterTworemark
\let\Spec\ClusterTwoSpec
\let\Frac\ClusterTwoFrac
\let\sgn\ClusterTwosgn
\let\diag\ClusterTwodiag
\let\Pf\ClusterTwoPf
\let\adj\ClusterTwoadj
\let\Res\ClusterTwoRes
\let\kk\ClusterTwokk
\let\A\ClusterTwoA
\let\U\ClusterTwoU
\ClusterPartContents{cpart2}

\section{Introduction}

Camassa and Holm \cite{IIp2:CH} exhibited an integrable shallow-water equation
with peaked travelling waves. Its finite peakon ansatz replaces the field
by positions and amplitudes and leads to a finite-dimensional Hamiltonian
system. Novikov's classification of integrable equations of Camassa--Holm
type \cite{IIp2:Novikov} includes the cubic equation
\begin{equation}\label{IIp2:eq:pde}
 M_t+u^2M_x+3uu_xM=0,\qquad M=u-u_{xx}.
\end{equation}
Here the letter $M$ denotes the momentum field; particle amplitudes will be
denoted by $m_i$. Hone and Wang \cite{IIp2:HW} gave a Lax pair and Hamiltonian
structures for this equation, including its peakon Poisson bracket.
They conjectured Liouville integrability for an arbitrary number of
peakons after equation (25); Hone, Lundmark and Szmigielski
\cite[Theorem 4.7]{IIp2:HLS} proved it.
For the ansatz $u(x,t)=\sum_{i=1}^n m_i(t)e^{-|x-q_i(t)|}$,
the finite bracket is noncanonical and its coefficients depend on pair
separations.

Lundmark and Szmigielski \cite{IIp2:LS} developed the discrete cubic-string
inverse problem for Degasperis--Procesi peakons. Their Lemma 4.10 already
contains the bimoment determinant-square identity used in this note.
Kohlenberg, Lundmark and Szmigielski \cite{IIp2:KLS} obtained the related
unshifted and twice-shifted determinant evaluations for the discrete
cubic string. These formulas precede their application to Novikov peakons.
Hone, Lundmark and Szmigielski \cite{IIp2:HLS} solved the positive multipeakon
inverse problem through the dual cubic string. Their Theorems 4.2 and 4.7
give the spectral coefficients as sums of all minors of a symmetric Green
matrix and establish their independence and Poisson commutation. Appendix
A.3 of that paper records the classical factorization of minors of a
single-pair matrix. This provides the determinant formula used below.
Chang, Hu, Li and Zhao \cite{IIp2:CHLZ} expressed the same inverse formulas in
Pfaffian variables and related their evolution to the finite Toda lattice
of BKP type. Chang \cite{IIp2:Chang22} developed the corresponding
Hermite--Pad\'e description and determinant--Pfaffian identities. These
works supply the spectral interpretation of the functions considered here.

The cluster-algebra background begins with Fomin and Zelevinsky
\cite{IIp2:FZI,IIp2:FZII}. For a polygon, triangulations give the type-$A$ seeds,
and a flip is the two-row Pl\"ucker relation. Scott \cite{IIp2:Scott} established
the broader Grassmannian coordinate-ring construction. Gekhtman, Shapiro
and Vainshtein \cite{IIp2:GSVP} developed compatible Poisson structures for
cluster algebras. Gekhtman, Shapiro, Stolin and Vainshtein \cite{IIp2:GSSV}
described the compatible Grassmannian brackets by a standard bracket and
torus actions. In another inverse-spectral setting, Gekhtman, Shapiro and
Vainshtein \cite{IIp2:GSVT} constructed a cluster structure on a ring of rational
Weyl functions for Coxeter--Toda flows. That ring is defined by its own
coprimality and localization conditions.

The calculations in this note put the Novikov exponential observables,
the Green determinants, and the specified Bures--Cauchy functions in one
coordinate ring. The polygon model is the classical two-row model. The
polynomial Poisson bracket is explicitly the standard Grassmannian bracket
with a column-torus term, as in \cite{IIp2:GSSV}. The Green factorization is the
formula in \cite[Remark A.10]{IIp2:HLS}, and the determinant--Pfaffian square
already occurs in \cite[Lemma 4.10]{IIp2:LS} and
\cite[Lemma 8.3]{IIp2:HLS}, with a Pfaffian formulation in
\cite[Theorem 2.9]{IIp2:Chang22}. We give direct proofs of the algebraic
statements, including the full localized-ring identification and the
nondegeneracy locus. The physical identification with spectral data uses
the published inverse formulas \cite[Theorem 9.1]{IIp2:HLS} and
\cite[Theorem 2.1]{IIp2:CHLZ}.

\subsection{Objects and results}

Let $\kk$ be a field of characteristic zero and let $n\geq1$. Start with
algebraically independent variables $h_1,\ldots,h_n,g_1,\ldots,g_n$.
Set
\begin{equation}\label{IIp2:eq:ring}
\begin{gathered}
 D_{ij}=h_i g_j-h_jg_i\quad(1\leq i<j\leq n),\qquad
 d_i=D_{i,i+1}\quad(1\leq i<n),\\
 F=g_1h_n\prod_{i=1}^{n-1}d_i,\qquad
 R_n=\kk[h_1,\ldots,h_n,g_1,\ldots,g_n,F^{-1}].
\end{gathered}
\end{equation}
Empty products are $1$. Inverting $F$ is equivalent to inverting each of
$g_1,h_n,d_1,\ldots,d_{n-1}$: for example $g_1^{-1}$ is the product of
the remaining factors divided by $F$. Denote the common rational function
field by $\mathcal K=\kk(h_1,\ldots,h_n,g_1,\ldots,g_n)$.

Write $\A$ and $\U$ for the cluster algebra and upper cluster algebra
defined in Section~\ref{IIp2:sec:polygon}; $\widetilde B$ and $\Lambda$ denote
the extended exchange matrix and the logarithmic Poisson matrix defined
in Section~\ref{IIp2:sec:poisson}.

\begin{theorem}\label{IIp2:thm:main}
The following statements hold for every $n\geq1$.
\begin{enumerate}
\item The fan has mutable variables $h_1,\ldots,h_{n-1}$ and frozen
variables $h_n,g_1,d_1,\ldots,d_{n-1}$. With all frozen variables
invertible, it generates an ordinary
type-$A_{n-1}$ cluster algebra satisfying
$\A=\U=R_n$. Its seeds are the triangulations of the $(n+2)$-gon described
in Section~\ref{IIp2:sec:polygon}. For $n=1$ this is a rank-zero cluster algebra.
\item The native Novikov bracket, expressed in
$h_i=m_i e^{q_i}$ and $g_i=m_i e^{-q_i}$ on the ordered positive chamber,
extends to the polynomial Poisson bracket of
Section~\ref{IIp2:sec:poisson}. Every seed is log-canonical, with compatibility
matrix $\widetilde B^T\Lambda=4[I_{n-1}\mid0]$. If $\mathsf P$ is its
coefficient matrix in $(h_1,\ldots,h_n,g_1,\ldots,g_n)$, then
\[
 \det\mathsf P=4^n F^2.
\]
Thus $\Spec R_n$ is exactly the nondegeneracy locus of this polynomial tensor.
\item Put $K_{ij}=g_{\min(i,j)}h_{\max(i,j)}$. Every minor of $K$ which
is not identically zero is a cluster monomial. For
\[
 H_r=\sum_{\substack{I,J\subseteq\{1,\ldots,n\}\\|I|=|J|=r}}
          \det K_{I,J}\qquad(1\leq r\leq n),
\]
each $H_r$ has a Laurent expression with nonnegative integer coefficients
in every seed. Moreover $H_n=F$.
\item On the rational function field of jointly free spectral variables
$\lambda_1,\ldots,\lambda_n,b_1,\ldots,b_n$, the functions $U_i,Z_i,W_i$
defined in Section~\ref{IIp2:sec:tau} generate a ring
\[
 \mathcal S_n=\kk[U_1^{\pm1},\ldots,U_n^{\pm1},Z_n^{\pm1},
                  Z_1,\ldots,Z_{n-1},W_1,\ldots,W_{n-1}]
\]
isomorphic to $R_n$. A presentation is given by the relations
$Z_iW_i=Z_{i+1}W_{i-1}+U_i^4$ for $1\leq i<n$, with $W_0=1$.
The ordinary type-$A_{n-1}$ seed pattern transfers to this presentation.
\end{enumerate}
\end{theorem}

Parts (1)--(3) are proved in Sections~\ref{IIp2:sec:polygon}--\ref{IIp2:sec:green}.
The last two sections prove part (4), first at the level of formal rings
and then for the actual spectral functions. All Poisson brackets are
$\kk$-bilinear. Frozen coordinates are functions on the phase space;
their frozen status specifies the mutation rule.

\subsection{The positive chamber}

For real $q_1>\cdots>q_n$ and $m_i>0$, the observables above satisfy
\[
 h_i>0,\qquad g_i>0,\qquad
 D_{ij}=2m_i m_j\sinh(q_i-q_j)>0\quad(i<j).
\]
Conversely $h_i,g_i,d_i>0$ give
$m_i=\sqrt{h_i g_i}$ and $q_i=\tfrac12\log(h_i/g_i)$; the inequalities
$d_i>0$ imply the required strict ordering. This is a real analytic
bijection between the two positive chambers.

Over a characteristic-zero field, the algebraic torus map
$(m_i,z_i)\mapsto(h_i,g_i)=(m_i z_i,m_i/z_i)$, with $z_i=e^{q_i}$ in the
real interpretation, has degree $2^n$. Its exponent matrix consists of
$n$ blocks of determinant $-2$, and its kernel is $(\mu_2)^n$, where
$\mu_2$ denotes the group of square roots of $1$.
For $n\geq2$, the polynomial open set $\Spec R_n$ additionally contains
points at which some individual $h_i$ or $g_i$ vanish.

\section{Polygon coordinates and the coordinate ring}\label{IIp2:sec:polygon}

Let $N=n+1$ and use a convex polygon with cyclically ordered vertices
$0,1,\ldots,n,N$. Set
\begin{equation}\label{IIp2:eq:plucker}
 p_{0N}=1,\quad p_{0i}=g_i,\quad p_{iN}=h_i,\quad
 p_{ij}=D_{ij}\quad(1\leq i<j\leq n).
\end{equation}
These are the two-row minors of the matrix with columns
\[
(1,0)^T,(h_1,g_1)^T,\ldots,(h_n,g_n)^T,(0,1)^T.
\]
For an unoriented arc use $p_{ji}=p_{ij}$ when $i<j$.
Expansion of the determinants gives, for four cyclically ordered vertices,
\begin{equation}\label{IIp2:eq:ptolemy}
 p_{ac}p_{bd}=p_{ab}p_{cd}+p_{ad}p_{bc}.
\end{equation}
For increasing indices the degree-four monomials cancel in pairs
after expansion.
A cyclic change of the four indices leaves the three unoriented pairings
unchanged, so the displayed positive signs apply in every quadrilateral.

\subsection{Seeds and flips}

For a triangulation $T$, its internal diagonals are mutable, and its sides
are frozen, with $p_{0N}=1$. Associate a directed triangle
\[
 (a,b)\longrightarrow(a,c)\longrightarrow(b,c)
          \longrightarrow(a,b)
\]
to each triangle with cyclically ordered vertices $a,b,c$. Add these
arrows and cancel opposite pairs. Delete the row for $(0,N)$ and keep
columns for internal diagonals. The resulting integer matrix is
$\widetilde B_T$; its $(e,f)$ entry counts arrows $e\to f$ minus arrows
$f\to e$.

The exchange of an internal diagonal is exactly \eqref{IIp2:eq:ptolemy}.
To check matrix mutation as well, label the sides of its quadrilateral
$a,b,c,d$ and its old diagonal $x$. The two triangles have arrows
$a\to x\to b\to a$ and $x\to d\to c\to x$.
Mutation at $x$ reverses its four arrows and creates
$a\to b,a\to d,c\to b,c\to d$. The first and last cancel existing
arrows. The remaining arrows are the triangle cycles
$a\to d\to x'\to a$ and $b\to x'\to c\to b$ of the new diagonal.
Arrows outside the quadrilateral remain unchanged. This is the usual
integer matrix mutation rule, including rows corresponding to frozen sides.

Every triangulation can be connected to the fan at $N$. Indeed, if the
triangles incident with $N$ do not fill the polygon, an edge on the
boundary of their union is an internal diagonal not incident with $N$.
The triangle on its other side supplies a quadrilateral in which flipping
this edge introduces one new diagonal from $N$. The number of diagonals
incident with $N$ strictly increases. Repetition ends at the fan.
Every polygon diagonal occurs in a seed: split the polygon along that
diagonal and triangulate each of the two resulting polygons.

The fan coordinates are
\begin{equation}\label{IIp2:eq:fan}
 (h_1,\ldots,h_{n-1};h_n,g_1,d_1,\ldots,d_{n-1}).
\end{equation}
They are algebraically independent. In fact
\begin{equation}\label{IIp2:eq:reconstruct}
 g_{i+1}=\frac{h_{i+1}g_i+d_i}{h_i}\qquad(1\leq i<n)
\end{equation}
recovers the entire field $\mathcal K$ from these $2n$ elements. The
field has transcendence degree $2n$, so these elements form a
transcendence basis. Each flip is an involutive rational transformation,
and consequently every seed tuple is a transcendence basis as well.
The fan exchanges are
\begin{equation}\label{IIp2:eq:fanexchange}
 h_1g_2=h_2g_1+d_1,\qquad
 h_iD_{i-1,i+1}=h_{i-1}d_i+h_{i+1}d_{i-1}\quad(2\leq i<n).
\end{equation}
The first equality is used for $n\geq2$.

\subsection{Laurent positivity}

Two arcs cross when their relative interiors intersect. For a fixed
triangulation $T$, let $C_T(\gamma)$ be the set of its internal diagonals
crossing $\gamma$.

\begin{lemma}\label{IIp2:lem:crossing}
Suppose $\gamma=(a,c)$ crosses $e=(b,d)\in T$, with $a,b,c,d$ cyclically
ordered. Each side $\eta$ of this quadrilateral satisfies
$C_T(\eta)\subseteq C_T(\gamma)\setminus\{e\}$.
\end{lemma}
\begin{proof}
Let $f$ be a seed diagonal crossing $\eta$. It does not cross $e$.
Place one endpoint $u$ of $f$ in the indicated circular open interval.
The other endpoint $v$ is then restricted as follows:
\[
\begin{array}{c|c|c}
\eta&u&v\\\hline
(a,b)&(a,b)&[d,a)\\
(b,c)&(b,c)&(c,d]\\
(c,d)&(c,d)&[b,c)\\
(d,a)&(d,a)&(a,b]
\end{array}
\]
For the first row, an endpoint $v$ in $(b,d)$ would force $f$ to cross
$e$. Endpoints $a,b$ would make $f$ share an endpoint with $(a,b)$,
contrary to crossing. The remaining possible interval is $[d,a)$.
For the second row $u\in(b,d)$, so noncrossing with $e$ requires
$v\in[b,d]$; crossing $(b,c)$ then leaves $(c,d]$. The third and fourth
rows follow by the same two tests after a half-turn of the labels.
In every row the endpoints of $f$ lie on opposite open sides of $a,c$,
so $f$ crosses $\gamma$. The side $\eta$ does not cross $e$, hence
$f\ne e$. Closed endpoints in the table include shared endpoints with
$e$.
\end{proof}

\begin{proposition}\label{IIp2:prop:positive}
For every triangulation $T$, every $p_{ij}$ is a Laurent polynomial with
nonnegative integer coefficients in the coordinates of $T$.
\end{proposition}
\begin{proof}
Induct on $|C_T(\gamma)|$. If this number is zero, maximality of a
triangulation implies that $\gamma$ is one of its sides or diagonals.
It is therefore already a seed coordinate or the constant $1$.
Otherwise choose $e=(b,d)\in C_T(\gamma)$ and write $\gamma=(a,c)$
with cyclically ordered endpoints. Equation~\eqref{IIp2:eq:ptolemy} gives
\[
 p_{ac}=p_{bd}^{-1}(p_{ab}p_{cd}+p_{ad}p_{bc}).
\]
All four numerator factors have strictly fewer seed crossings by
Lemma~\ref{IIp2:lem:crossing}. The induction hypothesis applies to them, and
$p_{bd}$ is a coordinate of the fixed seed $T$. Thus each step uses
addition, multiplication, and division by a fixed seed variable. These
operations preserve the nonnegative integer Laurent semiring.
\end{proof}

Define $\A$ to be the subalgebra of $\mathcal K$ generated by all mutable
cluster variables and by the frozen variables and their inverses.
Define $\U$ to be the intersection in $\mathcal K$ of the Laurent rings
of all seed tuples. These definitions use the invertible-frozen convention.

\begin{proposition}\label{IIp2:prop:coordinate}
$\A=\U=R_n$.
\end{proposition}
\begin{proof}
Every polygon coordinate is a polynomial in $h,g$. Conversely each $h_i$
and $g_i$ occurs as a polygon coordinate and hence as a mutable or frozen
variable. The frozen inverses are exactly those in \eqref{IIp2:eq:ring}.
This proves $\A=R_n$. Proposition~\ref{IIp2:prop:positive} gives
$R_n=\A\subseteq\U$.

Let $f\in\U$. Its Laurent expression in the fan belongs to
$R_n[h_1^{-1},\ldots,h_{n-1}^{-1}]$. Since $R_n$ is a localization of a
polynomial ring, it is a unique factorization domain. Any prime factor
of a reduced denominator of $f$ must therefore be one of $h_i$, $i<n$.
Each such $h_i$ is prime and noninvertible in $R_n$: none of the inverted
factors $g_1,h_n,d_j$ is divisible by $h_i$.

At the prime ideal $(h_i)$, use the fan with its $i$th diagonal flipped.
The new coordinate is $g_2$ if $i=1$ and $D_{i-1,i+1}$ if $i>1$.
Neither polynomial is divisible by $h_i$. All other seed coordinates
are also nonzero modulo $(h_i)$. The quotient by $h_i$ before localization
is a polynomial domain, and all the inverted factors have nonzero images,
so the same assertions hold after localization. Every coordinate of this
adjacent seed is therefore a unit in the local ring $R_{n,(h_i)}$.
The Laurent expression for $f$ in that seed gives $f\in R_{n,(h_i)}$.
Thus its reduced denominator contains no $h_i$. It is a unit of $R_n$,
and $f\in R_n$. For $n=1$ there is a single rank-zero Laurent ring and
the assertion follows directly.
\end{proof}

Positive values of the fan coordinates reconstruct positive $g_i$ by
\eqref{IIp2:eq:reconstruct}. Each positive flip and its inverse preserve
positivity by \eqref{IIp2:eq:ptolemy}; hence every positive seed torus
parametrizes the same positive physical chamber.

\section{The native Poisson bracket}\label{IIp2:sec:poisson}

On the positive ordered physical chamber write
$s_{ij}=\sgn(q_i-q_j)$ and $E_{ij}=e^{-|q_i-q_j|}$.
The native bracket of \cite[eq.~(25)]{IIp2:HW} and \cite[eq.~(3.5)]{IIp2:HLS} is
\begin{equation}\label{IIp2:eq:native}
 \{q_i,q_j\}=s_{ij}(1-E_{ij}^2),\qquad
 \{q_i,m_j\}=E_{ij}^2m_j,\qquad
 \{m_i,m_j\}=s_{ij}E_{ij}^2m_i m_j.
\end{equation}
The diagonal mixed bracket is $\{q_i,m_i\}=m_i$.

\begin{lemma}\label{IIp2:lem:polynomial}
In the observables $h_i=m_i e^{q_i}$ and $g_i=m_i e^{-q_i}$,
the bracket is
\begin{equation}\label{IIp2:eq:polybracket}
\begin{aligned}
 \{h_i,h_j\}&=h_i h_j,& \{g_i,g_j\}&=g_i g_j&& (i<j),\\
 \{g_i,h_j\}&=-g_i h_j,&
 \{h_i,g_j\}&=4g_i h_j-h_i g_j&& (i<j),\\
 \{h_i,g_i\}&=2h_i g_i.&&
\end{aligned}
\end{equation}
It defines a polynomial Poisson bracket on $\kk[h,g]$ and its localization
$R_n$.
\end{lemma}
\begin{proof}
For $i<j$, put $a_i=\log m_i$ and $r=e^{-2(q_i-q_j)}$ on the real
chamber. Equation~\eqref{IIp2:eq:native} gives
\[
 \{a_i,a_j\}=r,\quad \{q_i,a_j\}=r,\quad
 \{a_i,q_j\}=-r,\quad \{q_i,q_j\}=1-r.
\]
Since $\log h_i=a_i+q_i$ and $\log g_i=a_i-q_i$, their four brackets
are respectively $1,1,-1,4r-1$ in the order displayed in
\eqref{IIp2:eq:polybracket}. The identity
$r h_i g_j=g_i h_j$ gives its mixed polynomial entry. On the diagonal
$\{a_i+q_i,a_i-q_i\}=2$, giving the last entry.

Define a skew biderivation on the polynomial ring by
\eqref{IIp2:eq:polybracket}. The next lemma shows that its matrix in the fan
function field is a constant logarithmic matrix. A constant logarithmic
bracket satisfies Jacobi: on Laurent monomials $x^u,x^v$ its coefficient
is the skew bilinear form $u^T\Lambda v$, and the three coefficients in
the Jacobi sum cancel by bilinearity. Since the fan is a transcendence
basis, Jacobi holds on the whole rational function field and hence on
the polynomial ring. A biderivation extends uniquely to a localization
by $\{a^{-1},f\}=-a^{-2}\{a,f\}$, proving the assertion about $R_n$.
\end{proof}

\begin{lemma}\label{IIp2:lem:endpoint}
With $\delta$ denoting the Kronecker symbol, one has
\begin{align}
 \{h_j,d_i\}&=(\delta_{j,i+1}-\delta_{j,i})h_jd_i,
 &\{g_j,d_i\}&=(\delta_{j,i+1}-\delta_{j,i})g_jd_i,\label{IIp2:eq:endpoint}\\
 \{d_i,d_j\}&=(\delta_{i,j+1}-\delta_{i+1,j})d_id_j.\label{IIp2:eq:dd}
\end{align}
\end{lemma}
\begin{proof}
For any generator $v$, the product rule reads
\[
 \{v,d_i\}=\{v,h_i\}g_{i+1}+h_i\{v,g_{i+1}\}
       -\{v,h_{i+1}\}g_i-h_{i+1}\{v,g_i\}.
\]
For $v=h_j$ and $j<i$, its four contributions are
\[
 h_jh_i g_{i+1},\quad
 4h_i g_j h_{i+1}-h_i h_jg_{i+1},\quad
 -h_jh_{i+1}g_i,\quad
 -4h_{i+1}g_jh_i+h_{i+1}h_jg_i,
\]
which sum to zero. For $j>i+1$ they cancel in the two pairs
$-h_jh_i g_{i+1}+h_i g_{i+1}h_j$ and
$h_jh_{i+1}g_i-h_{i+1}g_i h_j$.
For $v=g_j$ and $j<i$, the pairs are
$-g_jh_i g_{i+1}+h_i g_jg_{i+1}$ and
$g_jh_{i+1}g_i-h_{i+1}g_jg_i$.
For $j>i+1$, the four contributions are
\[
 (h_i g_j-4g_i h_j)g_{i+1},\quad
 -h_i g_jg_{i+1},\quad
 -(h_{i+1}g_j-4g_{i+1}h_j)g_i,\quad
 h_{i+1}g_jg_i,
\]
and again cancel. At the two endpoints, direct substitution gives
\[
\begin{array}{c|c}
v&\{v,d_i\}\\\hline
h_i&h_i h_{i+1}g_i-h_i^2g_{i+1}=-h_id_i\\
h_{i+1}&h_i h_{i+1}g_{i+1}-h_{i+1}^2g_i=h_{i+1}d_i\\
g_i&h_{i+1}g_i^2-h_i g_i g_{i+1}=-g_i d_i\\
g_{i+1}&h_i g_{i+1}^2-h_{i+1}g_i g_{i+1}=g_{i+1}d_i.
\end{array}
\]
This proves \eqref{IIp2:eq:endpoint}. Applying it to
$d_j=h_jg_{j+1}-h_{j+1}g_j$ shows that the coefficient of $d_i d_j$ is
\[
 (\delta_{j,i}-\delta_{j,i+1})+
 (\delta_{j+1,i}-\delta_{j+1,i+1})
 =\delta_{i,j+1}-\delta_{i+1,j},
\]
which proves \eqref{IIp2:eq:dd}.
\end{proof}

For nonzero rational functions put
$\langle f,g\rangle=\{f,g\}/(fg)$. This is notation for a rational
function, so logarithms are unnecessary over $\kk$.
In the order \eqref{IIp2:eq:fan}, the constant matrix $\Lambda$ is
\begin{equation}\label{IIp2:eq:Lambda}
\begin{gathered}
 \Lambda(h_i,h_j)=\sgn(j-i),\qquad
 \Lambda(h_i,g_1)=1+\delta_{i1},\qquad
 \Lambda(h_i,d_j)=\delta_{i,j+1}-\delta_{i,j},\\
 \Lambda(g_1,d_j)=-\delta_{j1},\qquad
 \Lambda(d_i,d_j)=\delta_{i,j+1}-\delta_{i+1,j}.
\end{gathered}
\end{equation}
Unlisted entries follow by skew-symmetry or are zero.

\subsection{Compatibility under every mutation}

Let $e_v$ denote the coordinate vector indexed by the fan variable $v$.
The columns of $\widetilde B$ are
\begin{equation}\label{IIp2:eq:B}
 b_1=e_{d_1}-e_{h_2}-e_{g_1},\qquad
 b_i=e_{h_{i-1}}+e_{d_i}-e_{h_{i+1}}-e_{d_{i-1}}\quad(2\leq i<n).
\end{equation}
The first formula applies for $n\geq2$.

\begin{proposition}\label{IIp2:prop:compatible}
$\widetilde B^T\Lambda=4[I_{n-1}\mid0]$, and every polygon seed is
log-canonical for the polynomial bracket.
\end{proposition}
\begin{proof}
For $2\leq i<n$, pairing $b_i$ with $h_j$ gives
\[
 \sgn(j-i+1)-\sgn(j-i-1)
       +2\delta_{ij}-\delta_{j,i-1}-\delta_{j,i+1}=4\delta_{ij}.
\]
Indeed the sign difference is $2$ at $j=i$, $1$ at $j=i\pm1$, and
zero elsewhere. Pairing with $g_1$ gives
$\delta_{i-1,1}-\delta_{i-1,1}=0$.
For $d_j$ the four terms are
\[
 (\delta_{i-1,j+1}-\delta_{i-1,j})
 +(\delta_{i,j+1}-\delta_{i+1,j})
 -(\delta_{i+1,j+1}-\delta_{i+1,j})
 -(\delta_{i-1,j+1}-\delta_{i,j})=0.
\]
At $i=1$, the pairing with $h_j$ is
$2\delta_{j1}-\delta_{j2}-\sgn(j-2)+1=4\delta_{j1}$.
The pairing with $g_1$ is $1-1=0$, and the pairing with $d_j$ is
$-\delta_{j2}-\delta_{j1}+\delta_{j2}+\delta_{j1}=0$.
This proves the matrix identity, including the frozen coordinate $h_n$.

Here is the mutation calculation. For an extended seed tuple
$x=(x_1,\ldots,x_m)$ with $r$ mutable variables, assume
$\widetilde B^T\Lambda=4[I_r\mid0]$. For a mutable direction $k$, set
\[
 M_+=\prod_i x_i^{[b_{ik}]_+},\qquad
 M_-=\prod_i x_i^{[-b_{ik}]_+},\qquad
 x'_k=(M_++M_-)/x_k,
\]
where $[a]_+=\max(a,0)$. For $j\ne k$, compatibility says
$\sum_i b_{ik}\Lambda_{ij}=0$. Thus $M_+$ and $M_-$ have the same
logarithmic bracket with $x_j$, and
\[
 \langle x'_k,x_j\rangle
 =-\Lambda_{kj}+\sum_i[b_{ik}]_+\Lambda_{ij}.
\]
Define $E$ to be the identity matrix with column $k$ replaced by
$-e_k+\sum_{i\ne k}[b_{ik}]_+e_i$. Then the new logarithmic matrix is
$\Lambda'=E^T\Lambda E$ and $E^2=I_m$.
Let $G$ be the $r\times r$ identity matrix with row $k$ replaced by
a row whose $k$th entry is $-1$ and whose $j$th entry for $j\ne k$ is
$[-b_{kj}]_+$. For $i,j\ne k$, matrix multiplication gives
\[
 (E\widetilde B G)_{ij}
 =b_{ij}+[b_{ik}]_+b_{kj}+b_{ik}[-b_{kj}]_+
 =b_{ij}+[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+.
\]
The $k$th row and column change sign. Thus
$\widetilde B'=E\widetilde B G$ is the usual mutation rule.
Skew-symmetry of the mutable part implies
$G^T[I_r\mid0]E=[I_r\mid0]$. Therefore
\[
 (\widetilde B')^T\Lambda'
 =G^T\widetilde B^T\Lambda E
 =4[I_r\mid0].
\]
Induction proves the result along every mutation word. The polygon model
in Section~\ref{IIp2:sec:polygon} identifies these words with flips.
\end{proof}

\subsection{The standard Grassmannian bracket}

In the row order $Y_{1i}=g_i,Y_{2i}=h_i$, the standard bracket in
\cite[eq.~(4.1)]{IIp2:GSSV} is
\[
 \{Y_{ai},Y_{bj}\}_{\rm st}
 =\tfrac12\bigl(\sgn(b-a)-\sgn(j-i)\bigr)Y_{aj}Y_{bi}.
\]
The column-torus bracket is
$\{Y_{ai},Y_{bj}\}_{\rm col}=-\sgn(j-i)Y_{ai}Y_{bj}$.
Let $\pi_{\rm Nov},\pi_{\rm st},\pi_{\rm col}$ denote the Poisson tensors
of the native, standard, and column-torus brackets, respectively.
For $i<j$, the same-row standard coefficient is $-1/2$, the
$(g_i,h_j)$ standard bracket is zero, and the $(h_i,g_j)$ standard
bracket is $-g_i h_j$. For $i=j$, the $(h_i,g_i)$ standard bracket is
$-h_i g_i/2$. Substituting in every case gives the exact identity
\begin{equation}\label{IIp2:eq:oldclass}
 \pi_{\rm Nov}=-4\pi_{\rm st}+\pi_{\rm col}.
\end{equation}
This identifies the concrete native bracket with the compatible
Grassmannian family of \cite{IIp2:GSSV}.

\subsection{The nondegeneracy locus}

\begin{proposition}\label{IIp2:prop:symplectic}
The polynomial coefficient matrix $\mathsf P$ of
\eqref{IIp2:eq:polybracket} satisfies $\det\mathsf P=4^nF^2$.
\end{proposition}
\begin{proof}
On the fan torus put
\[
 c_i=(g_1d_1\cdots d_{i-1})^{-1}.
\]
This is a unimodular change of the $n$ coordinates $g_1,d_1,\ldots,d_{n-1}$:
its inverse is $g_1=c_1^{-1}$, $d_i=c_i/c_{i+1}$.
Equation~\eqref{IIp2:eq:Lambda} gives
\begin{equation}\label{IIp2:eq:hc}
 \langle h_i,h_j\rangle=\sgn(j-i),\qquad
 \langle c_i,c_j\rangle=-\sgn(j-i),\qquad
 \langle h_i,c_j\rangle=-1-\delta_{ij}.
\end{equation}
For the last formula, the sum of the $d_a$ coefficients for $a<j$ is
$\delta_{ij}-\delta_{i1}$, which cancels the endpoint contribution.
For the middle formula with $i<j$, use
$c_j=c_i/(d_i\cdots d_{j-1})$. Among these factors the logarithmic
bracket with $c_i$ is $1$ exactly at $d_i$ and is zero at the others,
so the result is $-1$.

Set $X_i=h_i c_i$, $Y_i=h_i/c_i$, $Q_i=Y_i/Y_{i-1}$ with $Y_0=1$.
Adding the four entries in \eqref{IIp2:eq:hc} yields
\[
 \langle X_i,X_j\rangle=\langle Y_i,Y_j\rangle=0,\qquad
 \langle X_i,Y_j\rangle=2\sgn(j-i)+2+2\delta_{ij}
                         =4\mathbf1_{i\leq j}.
\]
Consequently $\langle X_i,Q_j\rangle=4\delta_{ij}$ and
$\langle Q_i,Q_j\rangle=0$.
The exponent matrix from $(h,c)$ to $(X,Y)$ is
$\begin{psmallmatrix}I&I\\I&-I\end{psmallmatrix}$, with determinant
$(-2)^n$, whereas $Y\mapsto Q$ is unimodular. The logarithmic bracket
matrix in $(X,Q)$ is
$\begin{psmallmatrix}0&4I\\-4I&0\end{psmallmatrix}$ and has determinant
$4^{2n}$. The transformation law for a logarithmic matrix therefore
gives $\det\Lambda=4^n$ in the fan.

Write $z=(h_1,\ldots,h_n,g_1,d_1,\ldots,d_{n-1})$ and let $J$ be its
Jacobian matrix with respect to $(h,g)$. The lower right $n\times n$
block has diagonal $1,h_1,\ldots,h_{n-1}$: its first row differentiates
$g_1$, and the following rows differentiate
$d_i=h_i g_{i+1}-h_{i+1}g_i$. Thus
\[
 \det J=\prod_{i<n}h_i,\qquad
 \prod_a z_a=\Bigl(\prod_{i<n}h_i\Bigr)F.
\]
Since $\mathsf P_z=J\mathsf P J^T=\diag(z)\Lambda\diag(z)$, taking
determinants gives
\[
 \Bigl(\prod_{i<n}h_i\Bigr)^2\det\mathsf P
 =4^n\Bigl(\prod_{i<n}h_i\Bigr)^2F^2.
\]
Cancel the nonzero polynomial factor. This is a polynomial identity,
so it holds on all of affine $2n$-space, including zeros of the fan
coordinates.
\end{proof}

The locus $F\ne0$ is consequently the exact nondegeneracy locus.
On it the inverse matrix defines a regular two-form. Differentiating
the identity $\mathsf P\mathsf P^{-1}=I$ expresses its cyclic exterior
derivative as the contraction of three copies of $\mathsf P^{-1}$
with the Jacobi tensor of $\mathsf P$. This tensor vanishes, so the
two-form is closed and $\Spec R_n$ is symplectic.
The monomial map from the fan torus to the $(X,Q)$ torus above is a
finite \mbox{\'etale} map of degree $2^n$, as follows from its exponent
determinant.

\section{Green minors and spectral coefficients}\label{IIp2:sec:green}

The symmetric matrix
\begin{equation}\label{IIp2:eq:Green}
 K_{ij}=g_{\min(i,j)}h_{\max(i,j)}
\end{equation}
becomes $m_i m_j e^{-|q_i-q_j|}$ on the physical chamber.
The following is the single-pair-matrix formula recalled in
\cite[Remark A.10]{IIp2:HLS}.

\begin{proposition}\label{IIp2:prop:minor}
Let $1\leq r\leq n$, and let $I=(i_1<\cdots<i_r)$ and
$J=(j_1<\cdots<j_r)$ be increasing
subsets of $\{1,\ldots,n\}$. Put $a_s=\min(i_s,j_s)$ and
$b_s=\max(i_s,j_s)$. Then
\begin{equation}\label{IIp2:eq:minor}
 \det K_{I,J}=
 \begin{cases}
 g_{a_1}h_{b_r}\displaystyle\prod_{s=1}^{r-1}D_{b_s,a_{s+1}},
                  & b_s<a_{s+1}\text{ for every }s<r,\\
 0,               &\text{otherwise}.
 \end{cases}
\end{equation}
Every minor in the first case is a cluster monomial.
\end{proposition}
\begin{proof}
First work in the rational function field and put $t_i=g_i/h_i$, $t_0=0$.
Let $L$ be the lower triangular matrix with $L_{ij}=1$ for $j\leq i$.
Entrywise summation gives
\[
 K=\diag(h)L\diag(t_s-t_{s-1})L^T\diag(h).
\]
For an increasing set $S=(u_1<\cdots<u_r)$, the determinant
$\det L_{I,S}$ is $1$ precisely when
\[
 u_1\leq i_1<u_2\leq i_2<\cdots<u_r\leq i_r,
\]
and is zero otherwise. To verify this, subtract successive selected
rows from bottom to top. Row $1$ then has entries supported on
columns $s\leq i_1$, and row $a>1$ on $i_{a-1}<s\leq i_a$.
These disjoint intervals must each contain exactly one selected column
for the determinant to be nonzero; in that case the transformed matrix
is the identity.

Cauchy--Binet applied to the two factors of $L$ now gives
\[
 \det K_{I,J}
 =\Bigl(\prod_{s=1}^r h_{i_s}h_{j_s}\Bigr)
   \sum_S \det L_{I,S}\det L_{J,S}
              \prod_{s=1}^r(t_{u_s}-t_{u_s-1}).
\]
The simultaneous nonzero conditions are the independent ranges
$b_{s-1}<u_s\leq a_s$, with $b_0=0$.
An empty range makes the whole sum zero. Otherwise the indices are
automatically increasing, since $a_s\leq b_s<u_{s+1}$, and the sum
factors as
\[
 t_{a_1}\prod_{s=2}^r(t_{a_s}-t_{b_{s-1}}).
\]
Since
$t_a-t_b=D_{b,a}/(h_a h_b)$ for $b<a$ and
$\prod_s h_{i_s}h_{j_s}=\prod_s h_{a_s}h_{b_s}$,
cancelling the denominators leaves exactly \eqref{IIp2:eq:minor}.
Both sides are polynomials in $h,g$, so the formula extends across
zeros of the individual $h_i$.

In the nonzero case the factors in \eqref{IIp2:eq:minor} correspond to arcs
\[
 (0,a_1),(b_1,a_2),\ldots,(b_{r-1},a_r),(b_r,N).
\]
Their endpoints satisfy
$0<a_1\leq b_1<a_2\leq b_2<\cdots<a_r\leq b_r<N$.
The endpoint intervals are disjoint apart from possible common
endpoints, so no two arcs cross. Cutting along them gives convex
subpolygons; triangulating each of these completes the arcs to a
single triangulation. Their product is thus a monomial in the
variables of one seed, with boundary factors counted as frozen.
\end{proof}

\begin{corollary}\label{IIp2:cor:spectral}
The functions $H_r$ of Theorem~\ref{IIp2:thm:main} have nonnegative integer
Laurent coefficients in every seed. Moreover
\begin{equation}\label{IIp2:eq:hamiltonian}
 H_n=F,\qquad
 H=\tfrac12H_1=\tfrac12\sum_i h_i g_i+\sum_{i<j}g_i h_j.
\end{equation}
The Laurent coefficients of $H$ are nonnegative rational numbers.
\end{corollary}
\begin{proof}
Each nonzero summand defining $H_r$ is the cluster monomial just
described. Apply Proposition~\ref{IIp2:prop:positive} to its factors in any
fixed seed, and then add the resulting Laurent expressions. Multiplicities
add positive integers; in particular the pairs $(I,J)$ and $(J,I)$
both occur when $I\ne J$. For $r=n$, the unique minor in
\eqref{IIp2:eq:minor} is $g_1h_n d_1\cdots d_{n-1}$. For $r=1$ the sum is
the sum of all entries of the symmetric matrix $K$, giving
\eqref{IIp2:eq:hamiltonian}.
\end{proof}

The physical identification of these $H_r$ as the Novikov spectral
coefficients, and their Poisson commutation and functional independence,
are \cite[Theorems 4.2 and 4.7]{IIp2:HLS}. The Hamiltonian is $H$ in
\eqref{IIp2:eq:hamiltonian}. Frozen coordinates evolve under this flow:
\begin{equation}\label{IIp2:eq:endflow}
 \dot h_n=\{h_n,H\}=h_n^2\sum_jg_j,\qquad
 \dot g_1=\{g_1,H\}=-g_1^2\sum_jh_j.
\end{equation}
For the first identity, each diagonal term $h_jg_j$ with $j<n$ has
zero bracket with $h_n$, as does each $g_i h_j$ with $j<n$.
The remaining terms contribute $h_n^2g_n$ and $h_n^2g_i$ for $i<n$.
For the second identity, the terms with both indices greater than $1$
cancel, leaving $-g_1^2h_1$ and $-g_1^2h_j$ for $j>1$.

\begin{example}\label{IIp2:ex:boundary}
For $n=2$, take $h_1=g_2=0$ and $h_2=g_1=1$.
Then $d_1=-1$ and $\det\mathsf P=16$. This is a point of the
symplectic open set $\Spec R_2$. Its two type-$A_1$ mutable coordinates
$h_1$ and $g_2$ both vanish, so the point belongs to neither seed torus.
The equality of the coordinate and upper cluster rings in
Proposition~\ref{IIp2:prop:coordinate} holds at this point as well.
\end{example}

\section{Bures--Cauchy identities}\label{IIp2:sec:tau}

Let
\[
 \mathcal F=\Bbbk(\lambda_1,\ldots,\lambda_n,b_1,\ldots,b_n),
\]
where all $2n$ parameters are algebraically independent over the
characteristic-zero field $\Bbbk$. For integers $i,j\geq0$, put
\begin{equation}\label{IIp2:eq:tau-moments}
 \beta_i=\sum_{a=1}^n b_a\lambda_a^i,
 \qquad
 I_{ij}=\sum_{a,b=1}^n
       \frac{b_ab_b\lambda_a^i\lambda_b^j}{\lambda_a+\lambda_b}.
\end{equation}
Thus $I_{ij}=I_{ji}$. For $a,b,r\geq0$, define
\[
 F_r^{ab}=\det(I_{a+i,b+j})_{0\leq i,j<r},\qquad F_0^{ab}=1.
\]
For a subset $J\subseteq\{1,\ldots,n\}$, set
\[
 \Delta_J=\prod_{\substack{a<b\\a,b\in J}}(\lambda_b-\lambda_a),
 \qquad
 \Gamma_J=\prod_{\substack{a<b\\a,b\in J}}(\lambda_a+\lambda_b).
\]
All empty products equal $1$. The functions used below are
\begin{equation}\label{IIp2:eq:tau-UZW}
 U_r=\sum_{|J|=r}\frac{\Delta_J^2}{\Gamma_J}\prod_{a\in J}b_a,
 \qquad Z_r=2^rF_r^{00},\qquad W_r=2^rF_r^{11}.
\end{equation}
In particular $U_0=Z_0=W_0=1$, and $U_r=Z_r=W_r=0$ for $r>n$.
The determinant evaluations in this section occur in
\cite[Lemma~4.10]{IIp2:LS}, \cite[Appendix~B]{IIp2:KLS}, and
\cite[Lemma~8.3]{IIp2:HLS}. Their Pfaffian formulation appears in
\cite[Proposition~2.6 and Theorem~2.9]{IIp2:Chang22}.
We give the algebraic details needed for the ring presentation.

\subsection{Pfaffian identities}

For a $2s\times2s$ skew-symmetric matrix $C$, the Pfaffian
$\operatorname{Pf}C$ is the signed sum over perfect matchings of its
ordered indices. The convention is
$\operatorname{Pf}\bigl(\begin{smallmatrix}0&a\\-a&0\end{smallmatrix}\bigr)=a$;
the Pfaffian of the empty matrix is $1$.

\begin{lemma}\label{IIp2:lem:tau-pfaffian-linear-algebra}
If $M$ is a $2s\times N$ matrix and $C$ is an $N\times N$
skew-symmetric matrix, then
\begin{equation}\label{IIp2:eq:tau-pfaffian-minor-sum}
 \operatorname{Pf}(MCM^T)
 =\sum_{\substack{J\subseteq\{1,\ldots,N\}\\|J|=2s}}
       \det(M_{[:,J]})\operatorname{Pf}(C_{J,J}).
\end{equation}
Here $M_{[:,J]}$ contains all rows of $M$ and the columns indexed by $J$
in increasing order.
For an even square skew-symmetric matrix $C$,
\begin{equation}\label{IIp2:eq:tau-pfaffian-square}
 \det C=(\operatorname{Pf}C)^2.
\end{equation}
\end{lemma}

\begin{proof}
Let $e_1,\ldots,e_N$ be a basis and write
$\omega=\sum_{a<b}C_{ab}e_a\wedge e_b$. Expanding the exterior power
gives
\[
 \frac{\omega^s}{s!}
 =\sum_{|J|=2s}\operatorname{Pf}(C_{J,J})
           e_{j_1}\wedge\cdots\wedge e_{j_{2s}},
 \qquad j_1<\cdots<j_{2s}.
\]
Substitute $e_a\mapsto\sum_iM_{ia}f_i$ and compare the coefficient of
$f_1\wedge\cdots\wedge f_{2s}$. The left coefficient is
$\operatorname{Pf}(MCM^T)$ and the right coefficient is the sum in
\eqref{IIp2:eq:tau-pfaffian-minor-sum}. In particular, for square $M$,
\begin{equation}\label{IIp2:eq:tau-pfaffian-congruence}
 \operatorname{Pf}(MCM^T)=\det(M)\operatorname{Pf}(C).
\end{equation}

To prove \eqref{IIp2:eq:tau-pfaffian-square}, first take a generic $C$ and
work in the rational function field of its upper-triangular entries.
Write $a=C_{12}$, which is then invertible. For $j\geq3$, replace the
$j$th basis vector by
\[
 e_j+\frac{C_{2j}}a e_1-\frac{C_{1j}}a e_2.
\]
This transformation has determinant $1$ and makes the matrix of the
alternating form a direct sum
\[
 \begin{pmatrix}0&a\\-a&0\end{pmatrix}\oplus C'.
\]
Equation \eqref{IIp2:eq:tau-pfaffian-congruence} and the matching definition
give Pfaffian $a\operatorname{Pf}C'$; the determinant is $a^2\det C'$.
Induction, starting with the empty matrix, proves the assertion for
generic $C$. Both expressions are polynomials in the entries, so the
identity holds for every $C$.
\end{proof}

\begin{lemma}[Schur's Pfaffian identity]\label{IIp2:lem:tau-schur}
For even $m$, let $C_{ab}=(x_b-x_a)/(x_a+x_b)$ for $a\ne b$ and
$C_{aa}=0$. Then
\begin{equation}\label{IIp2:eq:tau-schur-even}
 \operatorname{Pf}C=\prod_{a<b}\frac{x_b-x_a}{x_a+x_b}.
\end{equation}
For odd $m$, with the same $m\times m$ matrix $C$,
\begin{equation}\label{IIp2:eq:tau-schur-odd}
 \operatorname{Pf}
 \begin{pmatrix}0&\mathbf 1^T\\-\mathbf 1&C\end{pmatrix}
 =\prod_{a<b}\frac{x_b-x_a}{x_a+x_b},
\end{equation}
where $\mathbf 1$ is the column of $m$ ones.
\end{lemma}

\begin{proof}
Multiply the left side of \eqref{IIp2:eq:tau-schur-even} by
$\prod_{a<b}(x_a+x_b)$. The result is a homogeneous polynomial of
degree $m(m-1)/2$. Exchanging two variables changes its sign, so it
is divisible by $\prod_{a<b}(x_b-x_a)$. The degrees agree; the quotient
is a constant. Substitute $x_a=t^a$ and compare leading terms in the
rational function field $\Bbbk(t)$. Every upper-triangular entry of
$C$ has leading value $1$, and so does every factor on the right.
The skew matrix with all upper-triangular entries $1$ has Pfaffian
$1$: expansion in its first row reduces this assertion to
$\sum_{j=2}^{m}(-1)^j=1$ and induction on $m$. The constant is
therefore $1$. Applying the even identity to the ordered parameters
$0,x_1,\ldots,x_m$ proves \eqref{IIp2:eq:tau-schur-odd}, since all factors
involving the new first parameter are $1$.
\end{proof}

\begin{proposition}\label{IIp2:prop:tau-square}
For every integer $r\geq0$,
\begin{equation}\label{IIp2:eq:tau-square-identity}
 F_r^{10}=2^{-r}U_r^2.
\end{equation}
\end{proposition}

\begin{proof}
Fix $r\geq1$ and use indices $0\leq i,j<r$. Set
\[
 A=(I_{i+1,j}),\qquad
 J=(I_{i,j+1}-I_{i+1,j}),\qquad
 \beta=(\beta_0,\ldots,\beta_{r-1})^T.
\]
Directly from \eqref{IIp2:eq:tau-moments},
\[
 I_{i+1,j}+I_{i,j+1}
 =\sum_{a,b}b_ab_b\lambda_a^i\lambda_b^j
 =\beta_i\beta_j.
\]
Consequently $J^T=-J$ and $2A=\beta\beta^T-J$.
For every square matrix $D$ and columns $u,v$, column multilinearity
gives
\begin{equation}\label{IIp2:eq:tau-rank-one}
 \det(D+uv^T)=\det D+v^T\operatorname{adj}(D)u.
\end{equation}
Terms choosing two columns from $uv^T$ vanish because these columns
are proportional; the one-column terms are precisely the displayed
cofactor sum. Thus this identity also applies to singular $D$.

If $r$ is even, $\operatorname{adj}(-J)$ is skew-symmetric. Indeed,
transpose commutes with adjugation and
$\operatorname{adj}(-J)=(-1)^{r-1}\operatorname{adj}J$.
The rank-one term in \eqref{IIp2:eq:tau-rank-one} vanishes, and hence
\begin{equation}\label{IIp2:eq:tau-square-even-step}
 2^rF_r^{10}=\det(-J)=\det J=(\operatorname{Pf}J)^2.
\end{equation}
If $r$ is odd, skew-symmetry gives $\det J=0$, while
$\operatorname{adj}(-J)=\operatorname{adj}J$. In this case
\[
 2^rF_r^{10}=\beta^T\operatorname{adj}(J)\beta
 =\det\widehat J,
 \qquad
 \widehat J=\begin{pmatrix}0&\beta^T\\-\beta&J\end{pmatrix}.
\]
The second equality is a cofactor identity. It follows by taking
the Schur complement for a generic invertible lower-right block
and then extending the polynomial identity to every block. The
matrix $\widehat J$ is even and skew-symmetric, so
\begin{equation}\label{IIp2:eq:tau-square-odd-step}
 2^rF_r^{10}=(\operatorname{Pf}\widehat J)^2.
\end{equation}

To evaluate these Pfaffians, let $M$ be the $r\times n$ matrix
$M_{ia}=b_a\lambda_a^i$, with $0\leq i<r$, and let
\[
 C_{ab}=\frac{\lambda_b-\lambda_a}{\lambda_a+\lambda_b}\quad(a\ne b),
 \qquad C_{aa}=0.
\]
Entrywise multiplication gives $J=MCM^T$ and $M\mathbf 1=\beta$.
For even $r$, Lemmas~\ref{IIp2:lem:tau-pfaffian-linear-algebra} and
\ref{IIp2:lem:tau-schur} yield
\[
 \operatorname{Pf}J
 =\sum_{|S|=r}\det M_{[:,S]}\operatorname{Pf}C_{S,S}
 =\sum_{|S|=r}
     \left(\Delta_S\prod_{a\in S}b_a\right)
     \frac{\Delta_S}{\Gamma_S}
 =U_r.
\]
Here the Vandermonde determinant uses the increasing order of $S$,
which also fixes the Pfaffian sign.

For odd $r$, put
\[
 \widehat M=\begin{pmatrix}1&0\\0&M\end{pmatrix},\qquad
 \widehat C=\begin{pmatrix}0&\mathbf 1^T\\-\mathbf 1&C\end{pmatrix}.
\]
The dimensions are $(r+1)\times(n+1)$ and $(n+1)\times(n+1)$,
respectively, and $\widehat J=\widehat M\widehat C\widehat M^T$.
Label the added first index by $*$. In the Pfaffian minor sum,
a column subset omitting $*$ contributes zero because the first
row of the selected submatrix of $\widehat M$ vanishes. A subset
$\{*\}\cup S$, with $|S|=r$, contributes
\[
 \det M_{[:,S]}
 \operatorname{Pf}
 \begin{pmatrix}0&\mathbf 1^T\\-\mathbf 1&C_{S,S}\end{pmatrix}
 =\left(\Delta_S\prod_{a\in S}b_a\right)
       \frac{\Delta_S}{\Gamma_S}.
\]
Thus $\operatorname{Pf}\widehat J=U_r$. Substitution into
\eqref{IIp2:eq:tau-square-even-step} and \eqref{IIp2:eq:tau-square-odd-step}
proves the proposition. For $r=0$ both sides are $1$; for $r>n$ the
subset sums are empty and the moment determinants vanish by rank.
\end{proof}

\begin{proposition}\label{IIp2:prop:tau-quartic}
For every $r\geq1$,
\begin{equation}\label{IIp2:eq:tau-quartic}
 Z_rW_r=Z_{r+1}W_{r-1}+U_r^4.
\end{equation}
In particular $Z_nW_n=U_n^4$.
\end{proposition}

\begin{proof}
Apply the Desnanot--Jacobi identity to
$(I_{ij})_{0\leq i,j\leq r}$, using its first and last rows and
columns. This gives
\[
 F_r^{00}F_r^{11}-F_r^{01}F_r^{10}
 =F_{r+1}^{00}F_{r-1}^{11}.
\]
Here is the Schur-complement proof with its signs. For $r\geq2$,
let $A=(I_{ij})_{1\leq i,j\leq r-1}$ and first assume $A$ is
invertible. Eliminating this central block leaves a $2\times2$
Schur complement $S=(s_{ab})_{a,b\in\{0,r\}}$, with the remaining
indices ordered as $0,r$. The four minors are
\[
 \begin{aligned}
 F_r^{00}&=(\det A)s_{00},&
 F_r^{11}&=(\det A)s_{rr},\\
 F_r^{01}&=(-1)^{r-1}(\det A)s_{0r},&
 F_r^{10}&=(-1)^{r-1}(\det A)s_{r0}.
 \end{aligned}
\]
For each off-diagonal minor, moving its single first boundary
index past the $r-1$ central indices gives the indicated sign.
For a diagonal minor the row and column signs cancel.
The full determinant is $(\det A)\det S$ and
$F_{r-1}^{11}=\det A$. Substitution gives the asserted identity
from $s_{00}s_{rr}-s_{0r}s_{r0}=\det S$; the two off-diagonal signs
cancel in their product. Both sides are polynomials in the
original entries, so the identity extends to singular $A$.
For $r=1$ it is the $2\times2$ determinant formula itself.

Symmetry of $I$ gives $F_r^{01}=F_r^{10}$. Multiplying by $2^{2r}$
and using Proposition~\ref{IIp2:prop:tau-square}, we obtain
\[
 Z_rW_r-Z_{r+1}W_{r-1}
 =2^{2r}(F_r^{10})^2
 =2^{2r}(2^{-r}U_r^2)^2=U_r^4.
\]
The moment matrix has rank at most $n$, so $Z_{n+1}=0$.
\end{proof}

The rational identities above admit every specialization for which
their displayed denominators are nonzero. On the positive real locus
$0<\lambda_1<\cdots<\lambda_n$ and $b_a>0$, the inverse spectral
formulas in \cite[Theorem~9.1]{IIp2:HLS} and \cite[Theorem~2.1]{IIp2:CHLZ},
with positions numbered from right to left, read
\begin{equation}\label{IIp2:eq:tau-physical-inverse}
 q_i=\frac12\log\frac{Z_i}{W_{i-1}},\qquad
 m_i=\frac{\sqrt{Z_iW_{i-1}}}{U_iU_{i-1}}.
\end{equation}
Multiplication by $e^{q_i}$ and $e^{-q_i}$ gives
$h_i=Z_i/(U_iU_{i-1})$ and $g_i=W_{i-1}/(U_iU_{i-1})$.
The normalization of $Z_i,W_i$ agrees with
\cite[eq.~(8.7)]{IIp2:HLS}; the equivalent Pfaffian combinations in
\cite{IIp2:CHLZ} are related to these determinants by
\cite[Theorem~2.9]{IIp2:Chang22}.
The next section proves the associated ring statement directly from
the rational functions.

\section{The spectral observable ring}\label{IIp2:sec:tau-ring}

Define the subring of the free spectral function field $\mathcal F$ by
\begin{equation}\label{IIp2:eq:tau-actual-ring}
 \mathcal S_n=\Bbbk[
 U_1^{\pm1},\ldots,U_n^{\pm1},Z_n^{\pm1},
 Z_1,\ldots,Z_{n-1},W_1,\ldots,W_{n-1}].
\end{equation}
The parameters $\lambda_a,b_a$ vary jointly, as specified in
Section~\ref{IIp2:sec:tau}. To separate functions from formal generators,
write
\begin{equation}\label{IIp2:eq:tau-formal-ring}
 \mathcal T_n=
 \frac{\Bbbk[
 \mathsf U_1^{\pm1},\ldots,\mathsf U_n^{\pm1},\mathsf Z_n^{\pm1},
 \mathsf Z_1,\ldots,\mathsf Z_{n-1},
 \mathsf W_1,\ldots,\mathsf W_{n-1}]}
 {(\mathsf Z_i\mathsf W_i-\mathsf Z_{i+1}\mathsf W_{i-1}
                         -\mathsf U_i^4:1\leq i<n)},
\end{equation}
where $\mathsf U_0=\mathsf W_0=1$.

\begin{theorem}\label{IIp2:thm:tau-ring-isomorphism}
The assignments
\begin{equation}\label{IIp2:eq:tau-phase-map}
 h_i\longmapsto\frac{\mathsf Z_i}{\mathsf U_i\mathsf U_{i-1}},
 \qquad
 g_i\longmapsto\frac{\mathsf W_{i-1}}{\mathsf U_i\mathsf U_{i-1}}
 \qquad(1\leq i\leq n)
\end{equation}
give an isomorphism $R_n\simeq\mathcal T_n$.
Evaluation of the formal generators at the functions in
\eqref{IIp2:eq:tau-UZW} gives an isomorphism
$\mathcal T_n\simeq\mathcal S_n$.
\end{theorem}

\begin{proof}[Proof of the first isomorphism]
Let $\Phi$ denote \eqref{IIp2:eq:tau-phase-map}. The defining relations
of $\mathcal T_n$ give
\begin{align}
 \Phi(g_1)&=\mathsf U_1^{-1},&
 \Phi(h_n)&=\frac{\mathsf Z_n}{\mathsf U_n\mathsf U_{n-1}},
 \label{IIp2:eq:tau-end-units}\\
 \Phi(d_i)
 &=\frac{\mathsf Z_i\mathsf W_i-
             \mathsf Z_{i+1}\mathsf W_{i-1}}
            {\mathsf U_i^2\mathsf U_{i-1}\mathsf U_{i+1}}
 =\frac{\mathsf U_i^2}{\mathsf U_{i-1}\mathsf U_{i+1}}
 &&(1\leq i<n).\label{IIp2:eq:tau-d-units}
\end{align}
Every displayed image is a unit. Thus $\Phi$ extends to the specified
localization $R_n$.

In $R_n$, put
\begin{equation}\label{IIp2:eq:tau-u-images}
 u_0=1,\qquad
 u_i=g_1^{-i}\prod_{j=1}^{i-1}d_j^{-(i-j)}\quad(1\leq i\leq n).
\end{equation}
All $u_i$ are units, and their exponents give
\begin{equation}\label{IIp2:eq:tau-u-recursion}
 u_1=g_1^{-1},\qquad
 d_i u_{i-1}u_{i+1}=u_i^2\quad(1\leq i<n).
\end{equation}
Define a reverse homomorphism on formal generators by
\[
\begin{aligned}
 \Psi(\mathsf U_i)&=u_i,&
 \Psi(\mathsf Z_i)&=h_i u_i u_{i-1}&& (1\leq i\leq n),\\
 \Psi(\mathsf W_i)&=g_{i+1}u_i u_{i+1}&&&& (1\leq i<n).
\end{aligned}
\]
The image of $\mathsf Z_n$ is a unit. Moreover,
\[
 \Psi(\mathsf Z_i\mathsf W_i-
             \mathsf Z_{i+1}\mathsf W_{i-1})
 =d_i u_i^2u_{i-1}u_{i+1}=u_i^4,
\]
where the case $i=1$ uses $g_1=u_1^{-1}$ and
$\mathsf W_0=1$. Hence $\Psi$ respects every relation and inverse
in \eqref{IIp2:eq:tau-formal-ring}.

The composite $\Psi\Phi$ fixes every $h_i$ and $g_i$ by substitution.
For the other composite, \eqref{IIp2:eq:tau-end-units} gives
$\Phi\Psi(\mathsf U_1)=\mathsf U_1$, and
\eqref{IIp2:eq:tau-d-units} together with
$\mathsf U_{i+1}=\mathsf U_i^2/
(\Phi(d_i)\mathsf U_{i-1})$ proves inductively that it fixes every
$\mathsf U_i$. The formulas for $\Psi(\mathsf Z_i)$ and
$\Psi(\mathsf W_i)$ then show that it fixes these generators as well.
The two maps are inverse. In particular $\mathcal T_n$ is a smooth
integral $\Bbbk$-algebra of dimension $2n$, since $R_n$ is a
localization of a polynomial ring in $2n$ independent variables.
\end{proof}

The proof of the second isomorphism uses leading forms. We first
record the determinant calculation that fixes their constants.

\begin{lemma}\label{IIp2:lem:tau-cauchy}
For algebraically independent $x_1,\ldots,x_r,y_1,\ldots,y_r$,
\begin{equation}\label{IIp2:eq:tau-cauchy-determinant}
 \det\left(\frac1{x_a+y_b}\right)_{a,b=1}^r
 =\frac{\prod_{a<b}(x_b-x_a)(y_b-y_a)}
        {\prod_{a,b}(x_a+y_b)}.
\end{equation}
Consequently
\begin{equation}\label{IIp2:eq:tau-symmetric-cauchy}
 \det\left(\frac1{\lambda_a+\lambda_b}\right)_{a,b\in J}
 =\frac{\Delta_J^2}
        {2^{|J|}(\prod_{a\in J}\lambda_a)\Gamma_J^2}.
\end{equation}
\end{lemma}

\begin{proof}
Multiplication of the determinant by $\prod_{a,b}(x_a+y_b)$
produces a polynomial of degree $r(r-1)$. It is alternating in the
$x$ variables and in the $y$ variables, so it is divisible by the
two Vandermonde products in \eqref{IIp2:eq:tau-cauchy-determinant}.
Degree comparison leaves a constant $c_r$. Multiply the proposed
identity by $x_1+y_1$ and set $x_1=-y_1$. In the determinant
expansion, only the term using the $(1,1)$ entry survives; its
remaining determinant has size $r-1$. In the proposed product,
the factors $x_a+y_1$ for $a>1$ and $y_b-y_1$ for $b>1$ cancel
between numerator and denominator. Thus $c_r=c_{r-1}$, and
$c_1=1$ proves \eqref{IIp2:eq:tau-cauchy-determinant}.
Setting the two parameter lists equal yields
\eqref{IIp2:eq:tau-symmetric-cauchy}, since the diagonal factors of the
denominator are $2\lambda_a$ and each off-diagonal pair occurs twice.
\end{proof}

\begin{lemma}\label{IIp2:lem:tau-independence}
The functions $U_1,\ldots,U_n,Z_1,\ldots,Z_n$ are algebraically
independent over $\Bbbk$.
\end{lemma}

\begin{proof}
Assign strictly increasing positive integer weights
$w_1<\cdots<w_n$ to $b_1,\ldots,b_n$ and weight zero to the
$\lambda_a$. Work in $\Bbbk(\lambda_1,\ldots,\lambda_n)[b_1,\ldots,b_n]$
and take the term of least weight. For $J_r=\{1,\ldots,r\}$, put
\[
 C_r=\frac{\Delta_{J_r}^2}{\Gamma_{J_r}},\qquad
 L_r=C_r\prod_{a=1}^r b_a,\qquad C_0=L_0=1.
\]
The subset $J_r$ uniquely minimizes $\sum_{a\in J}w_a$ among all
$r$-element subsets, so the leading form of $U_r$ is $L_r$.

Write $V_{ia}=\lambda_a^i$ for $0\leq i<r$, let
$B=\operatorname{diag}(b_1,\ldots,b_n)$, and let
$C=(1/(\lambda_a+\lambda_b))_{a,b=1}^n$. Then
$(I_{ij})_{0\leq i,j<r}=VBCBV^T$. Applying Cauchy--Binet twice gives
\[
 F_r^{00}
 =\sum_{\substack{|A|=r\\|D|=r}}
     \Delta_A\Delta_D
     \left(\prod_{a\in A}b_a\right)
     \left(\prod_{d\in D}b_d\right)\det C_{A,D}.
\]
The unique least-weight pair is $A=D=J_r$. By
\eqref{IIp2:eq:tau-symmetric-cauchy}, the leading form of $Z_r$ is
\begin{equation}\label{IIp2:eq:tau-leading-Z}
 M_r=2^r\Delta_{J_r}^2\left(\prod_{a=1}^r b_a^2\right)
          \det C_{J_r,J_r}
     =\frac{L_r^2}{\lambda_1\cdots\lambda_r}.
\end{equation}

These $2n$ leading forms generate $\mathcal F$ as a field. Indeed,
define $\rho_0=1$ and $\rho_r=M_r/L_r^2$. Then
\[
 \lambda_r=\frac{\rho_{r-1}}{\rho_r},\qquad
 b_r=\frac{L_r}{L_{r-1}}\frac{C_{r-1}}{C_r}.
\]
The first formulas recover all $\lambda_r$, so the factors $C_r$
in the second formulas are already recovered. Since
$\operatorname{trdeg}_{\Bbbk}\mathcal F=2n$, the $2n$ functions
$L_1,\ldots,L_n,M_1,\ldots,M_n$ are algebraically independent over
$\Bbbk$.

Suppose a nonzero polynomial $P$ over $\Bbbk$ vanished at
$(U_1,\ldots,U_n,Z_1,\ldots,Z_n)$. Give its corresponding variables
weights $w_1+\cdots+w_r$ and $2(w_1+\cdots+w_r)$. Let $P_d$ be
its nonzero part of least weighted degree. The leading form of the
substituted expression is
$P_d(L_1,\ldots,L_n,M_1,\ldots,M_n)$, which is nonzero by the
independence just proved. This contradicts the assumed relation.
\end{proof}

\begin{proof}[Proof of the second isomorphism in
Theorem~\ref{IIp2:thm:tau-ring-isomorphism}]
Proposition~\ref{IIp2:prop:tau-quartic} defines the evaluation surjection
$\mathcal T_n\to\mathcal S_n$. The first part of the theorem shows
that $\mathcal T_n$ is an integral domain of transcendence degree
$2n$. In its fraction field, the chain relations recover the
$\mathsf W_i$ successively from the $\mathsf U_i,\mathsf Z_i$:
\[
 \mathsf W_i
 =\frac{\mathsf Z_{i+1}\mathsf W_{i-1}+\mathsf U_i^4}{\mathsf Z_i},
 \qquad 1\leq i<n.
\]
Each $\mathsf Z_i$ is nonzero because its image under $\Psi$ is
$h_i u_i u_{i-1}$. Hence these $2n$ generators generate the fraction
field, and their number and transcendence degree show that they
are algebraically independent.

Lemma~\ref{IIp2:lem:tau-independence} now gives a field embedding
\[
 \Bbbk(\mathsf U_1,\ldots,\mathsf U_n,
               \mathsf Z_1,\ldots,\mathsf Z_n)
 \longrightarrow\mathcal F
\]
by evaluation. The recursive formulas for the actual $W_i$ agree
with those for $\mathsf W_i$, because they satisfy
\eqref{IIp2:eq:tau-quartic} and $W_0=1$. Thus the restriction of this
field embedding to $\mathcal T_n$ is exactly the evaluation
surjection. It is injective, completing the proof.
\end{proof}

\begin{remark}\label{IIp2:rem:tau-end-ranks}
For $n=1$, the presentation has no relations and gives
$\mathcal T_1=\Bbbk[\mathsf U_1^{\pm1},\mathsf Z_1^{\pm1}]$.
The actual functions are $U_1=b_1$ and $Z_1=b_1^2/\lambda_1$.
For general $n$, the single pair of subsets of size $n$ in the
Cauchy--Binet formula gives
$Z_n=U_n^2/(\lambda_1\cdots\lambda_n)$.
The ring in \eqref{IIp2:eq:tau-actual-ring} therefore describes jointly
varying spectral positions and weights. Specializing the positions
gives the corresponding quotient relations.
\end{remark}

\subsection{All mutations in the spectral normalization}

We identify $R_n$, $\mathcal T_n$, and $\mathcal S_n$ by
Theorem~\ref{IIp2:thm:tau-ring-isomorphism} and use the function notation
$U_i,Z_i,W_i$ in the common ring. The frozen change of variables is
\begin{equation}\label{IIp2:eq:tau-frozen-dictionary}
 \begin{gathered}
 g_1=U_1^{-1},\qquad
 d_i=\frac{U_i^2}{U_{i-1}U_{i+1}},\qquad
 h_n=\frac{Z_n}{U_nU_{n-1}},\\
 U_r=g_1^{-r}\prod_{j=1}^{r-1}d_j^{-(r-j)},\qquad
 Z_n=h_nU_nU_{n-1}.
 \end{gathered}
\end{equation}
Both directions use integer exponents. Thus this is an invertible
change of the frozen character lattice, and the coefficient ring
remains the full Laurent ring in the frozen variables.

\begin{lemma}\label{IIp2:lem:tau-unit-rescaling}
Consider two geometric-type seeds with the same mutable principal
matrix. Identify their frozen Laurent rings by an invertible
integer monomial transformation. Suppose their mutable variables
are related by $\bar x_i=v_i x_i$, where each $v_i$ is a frozen
Laurent monomial. For a column $j$ of an extended exchange matrix,
write
\[
 \widehat y_j=\prod_a x_a^{b_{aj}},
\]
where the product includes frozen variables. If the two seeds have
the same $\widehat y_j$, then corresponding mutable variables
after any mutation word differ by frozen Laurent monomials.
Corresponding seed Laurent rings, cluster algebras, and upper
cluster algebras are equal inside the identified function field.
\end{lemma}

\begin{proof}
For mutation in direction $i$, let the exchange numerators be
$M_++M_-$ and $\bar M_++\bar M_-$. Equality of the principal
matrices implies that after substituting $\bar x_j=v_jx_j$, their
mutable exponents agree term by term. Hence
$\bar M_+=w_+M_+$ and $\bar M_-=w_-M_-$ for frozen Laurent
monomials $w_+,w_-$. The equality of exchange ratios
$\widehat y_i=M_+/M_-$ gives $w_+=w_-=:w$. Consequently
\[
 \bar x_i'=\frac{\bar M_++\bar M_-}{\bar x_i}
           =\frac{w}{v_i}x_i'.
\]
The unchanged variables retain their stated relation.

To continue the induction, the exchange ratios have the mutation
rule
\[
 \widehat y_i'=\widehat y_i^{-1},\qquad
 \widehat y_j'=\widehat y_j\widehat y_i^{[b_{ij}]_+}
                       (1+\widehat y_i)^{-b_{ij}}\quad(j\ne i),
\]
where $[a]_+=\max(a,0)$. This follows by substituting
$x_i'=M_-(1+\widehat y_i)/x_i$ into the mutated extended matrix:
for each row $a\ne i$, the additional exponent of $x_a$ is
\[
 -[-b_{ai}]_+b_{ij}
 +[b_{ai}]_+[b_{ij}]_+
 -[-b_{ai}]_+[-b_{ij}]_+
 =b_{ai}[b_{ij}]_+.
\]
The formula depends only on the principal matrix and the current
exchange ratios, so the two new seeds again have the same ratios.
Induction proves the assertion for every finite mutation word.
Since all frozen Laurent monomials are units in the common
coefficient ring, the corresponding seed Laurent rings coincide.
Their intersection gives equality of the upper algebras; their
mutable generators give equality of the cluster algebras.
\end{proof}

For $n\geq2$, take mutable variables $Z_1,\ldots,Z_{n-1}$ and
frozen variables $U_1,\ldots,U_n,Z_n$. Their exchange numerators are
\begin{equation}\label{IIp2:eq:tau-exchange-numerators}
 E_1=Z_2+U_1^4,\qquad
 E_i=Z_{i-1}U_i^4+Z_{i+1}U_{i-1}^4\quad(2\leq i<n).
\end{equation}
Here $E_i$ denotes an exchange numerator, while $F_r^{ab}$ retains
its determinant meaning. The principal matrix is the same oriented
$A_{n-1}$ path as in the $h$-fan. The ratios match because
\[
 \frac{d_1}{h_2g_1}=\frac{U_1^4}{Z_2},\qquad
 \frac{h_{i-1}d_i}{h_{i+1}d_{i-1}}
 =\frac{Z_{i-1}U_i^4}{Z_{i+1}U_{i-1}^4}\quad(2\leq i<n).
\]
Moreover $Z_i=h_iU_iU_{i-1}$. Lemma~\ref{IIp2:lem:tau-unit-rescaling}
therefore identifies every subsequent mutation with a polygon flip
and a frozen Laurent monomial rescaling. The established equality
$\mathcal A=\mathcal U=R_n$ gives
\[
 \mathcal A=\mathcal U=\mathcal S_n\simeq\mathcal T_n
\]
in the spectral normalization. The powers $U_i^4$ are powers of
frozen variables in ordinary geometric-type exchanges.

The first mutation in direction $1$ is $W_1=E_1/Z_1$. For
$2\leq i<n$, it is
\begin{equation}\label{IIp2:eq:tau-first-mutation}
 Z_i'=\frac{E_i}{Z_i}=Z_{i-1}W_i-Z_{i+1}W_{i-2}.
\end{equation}
Indeed the two neighboring chain relations give
\begin{align*}
 Z_i(Z_{i-1}W_i-Z_{i+1}W_{i-2})
 &=Z_{i-1}(Z_{i+1}W_{i-1}+U_i^4)
                   -Z_{i+1}Z_iW_{i-2}\\
 &=Z_{i-1}U_i^4
       +Z_{i+1}(Z_{i-1}W_{i-1}-Z_iW_{i-2})\\
 &=Z_{i-1}U_i^4+Z_{i+1}U_{i-1}^4.
\end{align*}
Division takes place in the fraction field of the integral ring,
and the polynomial expression on the right of
\eqref{IIp2:eq:tau-first-mutation} belongs to the ring itself.
The case $n=1$ has rank zero and no mutation directions.


\endgroup

\clearpage
\part{Quantum electrical invariants and half-spin generators}
\begingroup
\let\theorem\ClusterThreetheorem
\let\endtheorem\endClusterThreetheorem
\let\lemma\ClusterThreelemma
\let\endlemma\endClusterThreelemma
\let\proposition\ClusterThreeproposition
\let\endproposition\endClusterThreeproposition
\let\corollary\ClusterThreecorollary
\let\endcorollary\endClusterThreecorollary
\let\definition\ClusterThreedefinition
\let\enddefinition\endClusterThreedefinition
\let\problem\ClusterThreeproblem
\let\endproblem\endClusterThreeproblem
\let\remark\ClusterThreeremark
\let\endremark\endClusterThreeremark
\let\C\ClusterThreeC
\let\Q\ClusterThreeQ
\let\N\ClusterThreeN
\let\Z\ClusterThreeZ
\let\g\ClusterThreeg
\let\U\ClusterThreeU
\let\eps\ClusterThreeeps
\let\wt\ClusterThreewt
\let\height\ClusterThreeheight
\let\Hom\ClusterThreeHom
\let\End\ClusterThreeEnd
\let\Span\ClusterThreeSpan
\let\Spin\ClusterThreeSpin
\ClusterPartContents{cpart3}

\section{Introduction}

Electrical Lie algebras arose from operations on circular planar electrical
networks. Lam and Pylyavskyy~\cite{IIp3:LP} related these operations to a deformation
of the Serre relations, identified the even-rank type \(A\) electrical Lie
algebra with a symplectic Lie algebra, and developed analogues of the
decompositions used in total positivity. Their construction also led to
electrical Lie algebras attached to other Dynkin diagrams. Su~\cite{IIp3:Su}
proved the expected dimension formula in the classical types and studied
the structure of the resulting Lie algebras. Gorbounov and
Talalaev~\cite{IIp3:GT} studied the relation between electrical varieties and
Lusztig varieties through a vertex model.

Berenstein, Gainutdinov and Gorbounov~\cite{IIp3:BGG} introduced vertex and edge
versions of generalized electrical Lie algebras for Kac--Moody algebras.
The vertex version is realized inside the ambient Lie algebra by deformed
Chevalley generators and gives a flat deformation of its positive nilpotent
subalgebra. Their edge realizations in classical types made it possible
to compare different parameterizations of these subalgebras. The associated
invariant-vector problem asks whether each simple highest-weight module
continues to contain a distinguished line when the positive nilpotent
subalgebra is electrically deformed.

Gorbounov's lecture, reporting joint work with Berenstein, formulated
the existence and uniqueness of this line for arbitrary
finite-dimensional simple modules and all electrical parameters, together
with a prescribed polynomial dependence on the parameters
\cite[slides~13--15]{IIp3:Gorbounov}. The same lecture announced the result for
the classical Lie algebras and for minuscule and quasi-minuscule modules
in all finite types. Zhou~\cite[Theorems~5.2 and~5.4]{IIp3:Zhou}
established the classical statement in every finite type through model
wonderful varieties. His theorem gives a one-dimensional invariant space
for every dominant integral highest weight and every edge parameter,
including zero parameters; the vector normalized by its highest component
depends polynomially on those parameters. In the simply laced cases
considered here, polynomial conjugation
between the vertex and edge realizations transfers the statement to the
vertex description \cite[Corollary~3.5]{IIp3:Zhou}.
Multiplication of sections on model wonderful varieties was studied by Bravi, Gandini and
Maffei~\cite{IIp3:BGM}.

For \(\mathrm{SL}_n\), Gorbounov~\cite[slides~17--18]{IIp3:Gorbounov}
conjectured that the classical electrical invariant algebra carries a
cluster structure deforming the standard cluster structure on the algebra
of maximal unipotent invariants. The lecture reports that the case
\(n=4\) was completed.

Nehme and Stroppel~\cite{IIp3:NS} introduced electrical KLR superalgebras and a
quantum electrical algebra in their work on categorification of Fock space.
Algethami, Mudrov and Stukopin~\cite[\S3.1]{IIp3:AMS} constructed electrical
coideal subalgebras in the quantum general linear setting from triangular
solutions of the reflection equation. Their generators are the type \(A\)
instances of the operators studied here. Let \(\g\) be a finite-dimensional
complex semisimple Lie algebra of simply laced type, let \(I\) index its
simple roots, and let \(q\in\C^\times\) be a non-root of unity. For the standard
generators \(E_i,F_i,K_i^{\pm1}\) of \(U_q(\g)\) and electrical parameters
\(a=(a_i)_{i\in I}\in\C^I\), set
\[
 X_i(a)=E_i-a_i^2q^{-2}F_iK_i-a_i\frac{K_i-1}{q-1}.
\]
Our convention \(K_iF_i=q^{-2}F_iK_i\) identifies this expression with the
one in~\cite{IIp3:AMS}. The coproduct makes the simultaneous kernel compatible
with ordered tensor products.

For nonzero electrical parameters, the Chevalley involution identifies
the unital algebra generated by these operators with a character shift of
a split quantum symmetric pair coideal.
The corresponding scalar character belongs to the nonclassical branch
classified by Schl\"osser~\cite[\S5]{IIp3:Schlosser}.
Character shifts and their quasi-\(K\)-matrices are treated by
Kolb and Yakimov~\cite[\S2.3 and Corollary~5.13]{IIp3:KY}.
The common-kernel question then concerns the occurrence of a fixed
character in its tensor product with a simple quantum-group module.
An early instance appears in Iorgov's decomposition of the tensor product
of the vector representation with a nonclassical representation of
\(U'_q(\mathfrak{so}_N)\subset U_q(\mathfrak{sl}_N)\)
\cite[\S8]{IIp3:Iorgov}. Taking the nonclassical factor to be one-dimensional
gives the type \(A\) vector example.
Meereboer's work~\cite{IIp3:Meereboer} develops the related
theory of spherical functions associated with integrable characters.
Watanabe~\cite[\S5.2]{IIp3:Watanabe} introduced integrable modules for quantum
symmetric pair coideal subalgebras and identified their matrix-coefficient
space with the coideal's quantized coordinate algebra under specified
parameter assumptions. Meereboer~\cite{IIp3:MeereboerBased} proved compatibility
of character projections with based-module structures for Hermitian
quantum symmetric pairs, and Meereboer
and Schl\"osser~\cite{IIp3:MeereboerSchlosser} developed matrix spherical
functions and quantum commutative triples.

Theorem~\ref{IIp3:thm:kernel} proves that every finite-dimensional type~\(1\)
simple \(U_q(\g)\)-module has a unique simultaneous \(X_i(a)\)-kernel vector
with a specified highest component. It applies to all finite \(A,D,E\)
types, every dominant integral highest weight, every fixed non-root of
unity \(q\), and all electrical parameters. Its polynomial form is
determined by the root grading: the component at a weight \(\mu\) carries
the parameter monomial prescribed by the difference between the highest
weight and \(\mu\). This dependence also describes the vectors at zero
parameters. The vector and quantum exterior-power models give elementary
examples in type \(A\); the argument below treats all simply laced types
uniformly.

The proof uses the cyclic presentation of a simple highest-weight module.
Its validity at each fixed non-root of unity follows from the quantum
highest-weight theory and the BGG resolution
\cite{IIp3:Jantzen,IIp3:HK}. We turn the defining positive Serre relations into an
explicit compatibility condition for equations \(E_iw=y_i\) with a
prescribed tuple \((y_i)_{i\in I}\).
A transpose of the corresponding module extension reduces solvability
to the negative highest-weight presentation. The only possible exceptional
weights lie on the simple-root axes, where an explicit
\(U_q(\mathfrak{sl}_2)\) calculation supplies the solution.
The electrical Serre relations then permit an induction on parameter
degree. This constructs the kernel vector in the actual simple module
at the chosen value of \(q\).

In type \(D_n\), \(n\ge4\), we evaluate ordered tensor projections of the
two half-spin kernel vectors. Wenzl~\cite[\S4.2]{IIp3:Wenzl} describes complementary
spin weights and their quantum height coefficients in his study of
centralizer algebras. McNamara and Savage~\cite[\S5.5]{IIp3:MS} give the
corresponding pairings in the quantum spin Brauer category.
We compute the values of the normalized projection maps on the
electrical vectors. For an exterior constituent of degree \(k\), with
\(0\le k\le n-2\), put \(m=n-k\). Theorem~\ref{IIp3:thm:fusion} gives the
coefficient
\[
 \prod_{j=1}^{m-1}\bigl(1+(-q^{-1})^j\bigr)
\]
times an explicit parameter monomial. The normalization is specified
for each tensor order, and the formula includes zero electrical
parameters.

These projection values determine generators of the full right
electrical invariant algebra in
\(\mathcal O_q(\operatorname{Spin}(2n))\).
A kernel column consists of all matrix coefficients obtained by fixing
the normalized kernel vector and varying the linear functional.
Theorem~\ref{IIp3:thm:generation} proves that the two half-spin columns generate
this algebra precisely when
\[
 a_2a_3\cdots a_n\ne0.
\]
Here we use the \(D_n\) numbering with vector node \(1\) and half-spin
nodes \(n-1,n\); the parameter \(a_1\) is arbitrary.
The nonzero fusion coefficients extract every other fundamental column.
Cartan projection and the Peter--Weyl decomposition then give all simple
columns. Necessity follows by testing the vector-representation component
of every word in the half-spin columns. The final problems concern
defining relations, generators on the remaining parameter strata, and
quantum cluster structures.

\section{Quantum-group conventions}\label{IIp3:sec:prelim}

Let \(\g\) be a complex semisimple Lie algebra of finite simply laced type.
Index its simple roots by \(I\), writing them as \(\alpha_i\) and their
coroots as \(\alpha_i^\vee\). Let \(C=(c_{ij})_{i,j\in I}\) be its
Cartan matrix, \(P\) its weight lattice, and \(P_+\) the dominant
integral weights. Put
\[
 Q_+=\sum_{i\in I}\N\alpha_i,\qquad
 \height\Bigl(\sum_i b_i\alpha_i\Bigr)=\sum_i b_i,
 \qquad \N=\{0,1,2,\ldots\}.
\]
Throughout, \(q\in\C^\times\) is not a root of unity. In particular,
\(q-q^{-1}\), \(q-1\), and \(1+q^r\) for \(r\ge1\) are nonzero.

The algebra \(U=U_q(\g)\) has generators \(E_i,F_i,K_i^{\pm1}\) and relations
\begin{gather}
 K_iK_j=K_jK_i,\qquad K_iK_i^{-1}=K_i^{-1}K_i=1,\notag\\
 K_iE_jK_i^{-1}=q^{c_{ij}}E_j,\qquad
 K_iF_jK_i^{-1}=q^{-c_{ij}}F_j,\qquad
 [E_i,F_j]=\delta_{ij}\frac{K_i-K_i^{-1}}{q-q^{-1}}.
 \label{IIp3:eq:quantum-relations}
\end{gather}
For \(c_{ij}=0\), the distinct positive generators commute, as do the
distinct negative generators. For \(c_{ij}=-1\), the relations are
\begin{equation}\label{IIp3:eq:serre}
 E_i^2E_j-(q+q^{-1})E_iE_jE_i+E_jE_i^2=0,
 \qquad
 F_i^2F_j-(q+q^{-1})F_iF_jF_i+F_jF_i^2=0.
\end{equation}
Here \([x,y]=xy-yx\). We use the coproduct
\begin{equation}\label{IIp3:eq:coproduct}
 \Delta E_i=E_i\otimes1+K_i\otimes E_i,\quad
 \Delta F_i=F_i\otimes K_i^{-1}+1\otimes F_i,\quad
 \Delta K_i=K_i\otimes K_i.
\end{equation}
The counit satisfies \(\epsilon(E_i)=\epsilon(F_i)=0\) and
\(\epsilon(K_i)=1\). Let \(U^+\) and \(U^-\) be the subalgebras generated by
the \(E_i\) and the \(F_i\), respectively.
Triangular decomposition identifies these subalgebras with the algebras
presented by their respective Serre and nonadjacent commuting relations
\cite[Chapter~4]{IIp3:Jantzen}.

By a type-1 module we mean a module \(M=\bigoplus_{\mu\in P}M_\mu\), where
\[
 M_\mu
 =\{v:K_iv=q^{\langle\mu,\alpha_i^\vee\rangle}v
          \text{ for every }i\}.
\]
For \(\lambda\in P_+\), let \(V_\lambda\) be the finite-dimensional type-1
simple module with highest weight \(\lambda\), and fix a nonzero highest
vector \(v_\lambda^+\).
Write \(\wt(M)=\{\mu:M_\mu\ne0\}\) for the weight set of a type-1 module
\(M\). All weights of \(V_\lambda\) belong to \(\lambda-Q_+\).
We use the following standard
finite-type facts: the category of finite-dimensional type-1 modules is
semisimple, its simple modules have the usual highest-weight characters,
and, with \(\ell_i=\langle\lambda,\alpha_i^\vee\rangle\),
\begin{equation}\label{IIp3:eq:cyclic-presentation}
 U^-\Big/\sum_{i\in I}U^-F_i^{\ell_i+1}
 \ \xrightarrow{\ \sim\ }\ V_\lambda,\qquad
 [u]\longmapsto uv_\lambda^+ .
\end{equation}
This is an isomorphism of graded left \(U^-\)-modules when the class of
\(1\) has weight \(\lambda\). These statements hold at each of the specified
complex values of \(q\); see \cite[Chapters 4--5]{IIp3:Jantzen} and
\cite[\S3.4]{IIp3:HK}. The presentation is the first exact step of the quantum
BGG resolution: in the Verma module with highest vector \(m_\lambda^+\),
the simple-root singular vectors are \(F_i^{\ell_i+1}m_\lambda^+\),
and triangular decomposition identifies their generated submodules with the left ideals in
\eqref{IIp3:eq:cyclic-presentation}.

We shall also use
\begin{equation}\label{IIp3:eq:highest-kernel}
 \bigcap_i\ker(E_i|V_\lambda)=\C v_\lambda^+.
\end{equation}
Indeed, a singular weight vector below \(\lambda\) generates, by triangular
decomposition, a highest-weight submodule whose weights are below its own
weight. Such a submodule cannot contain \(v_\lambda^+\), contradicting
simplicity. Distinct weight components of a singular vector are singular,
which proves \eqref{IIp3:eq:highest-kernel}.

For electrical parameters \(a=(a_i)_{i\in I}\), define
\begin{equation}\label{IIp3:eq:electrical}
 X_i(a)=E_i-a_i^2q^{-2}F_iK_i-a_i\frac{K_i-1}{q-1}.
\end{equation}
For \(\beta=\sum_i b_i\alpha_i\in Q_+\), the notation
\(a^\beta\) means \(\prod_i a_i^{b_i}\); a factor with exponent zero is \(1\),
also when its parameter is zero.

\section{Electrical relations}\label{IIp3:sec:relations}

Put \(\tau=q+q^{-1}\), and for elements \(x,z\) of an associative algebra set
\[
 \mathcal S(x,z)=x^2z-\tau xzx+zx^2.
\]

\begin{lemma}\label{IIp3:lem:electrical-relations}
The operators \eqref{IIp3:eq:electrical} satisfy
\begin{equation}\label{IIp3:eq:electrical-coproduct}
 \Delta X_i=X_i\otimes1+K_i\otimes X_i.
\end{equation}
For \(c_{ij}=0\), they commute. For \(c_{ij}=-1\), they satisfy
\begin{equation}\label{IIp3:eq:electrical-serre}
 \mathcal S(X_i,X_j)
 =-\frac{q-1}{q}\bigl(a_i(X_iX_j+X_jX_i)+a_jX_i^2\bigr)
   +\frac{2a_ia_j}{q}X_i .
\end{equation}
These identities hold over the polynomial ring in the \(a_i\).
\end{lemma}

\begin{proof}
The coproduct follows from
\[
 \Delta(F_iK_i)=F_iK_i\otimes1+K_i\otimes F_iK_i,\qquad
 \Delta(K_i-1)=(K_i-1)\otimes1+K_i\otimes(K_i-1).
\]
For nonadjacent vertices, every generator with index \(i\) commutes with
every generator with index \(j\), proving the assertion.

Fix an adjacent ordered pair \(i,j\). Write
\[
 G_r=F_rK_r,\qquad D_i=\frac{K_i^2-1}{q-q^{-1}} .
\]
The relations needed below are
\begin{equation}\label{IIp3:eq:ranktwo-basic}
 K_iE_i=q^2E_iK_i,\qquad K_iG_i=q^{-2}G_iK_i,\qquad
 E_iG_i=q^{-2}G_iE_i+D_i .
\end{equation}
For the last equality, multiply
\(E_iF_i=F_iE_i+(K_i-K_i^{-1})/(q-q^{-1})\) on the right by \(K_i\).
The cross relations are
\[
\begin{array}{c|ccc}
 Z&E_j&G_j&K_j\\ \hline
 K_iZ&q^{-1}ZK_i&qZK_i&ZK_i\\
 G_iZ&q^{-1}ZG_i&\text{---}&q^{-1}ZG_i\\
 E_iZ&\text{---}&qZE_i&qZE_i
\end{array}
\]
where the unlisted entries will use the Serre relations. Moving the
commuting \(K\)-factors to the right gives
\[
 G_i^2G_j=F_i^2F_jK_i^2K_j,\quad
 G_iG_jG_i=F_iF_jF_iK_i^2K_j,\quad
 G_jG_i^2=F_jF_i^2K_i^2K_j.
\]
For example, \(G_i^2=q^{-2}F_i^2K_i^2\) and
\(K_i^2F_j=q^2F_jK_i^2\); for the middle term,
\(K_iF_j=qF_jK_i\) and \(K_iK_jF_i=q^{-1}F_iK_iK_j\).
These identities prove \(\mathcal S(G_i,G_j)=0\).
If \(xz=rzx\), then
\[
 \mathcal S(x,z)=(r^2-\tau r+1)zx^2,
\]
which vanishes for \(r=q^{\pm1}\). Consequently all pure terms are
\begin{equation}\label{IIp3:eq:ranktwo-pure}
\begin{array}{c|ccc}
 &E_j&G_j&K_j\\ \hline
 \mathcal S(E_i,Z)&0&0&0\\
 \mathcal S(G_i,Z)&0&0&0\\
 \mathcal S(K_i,Z)&0&0&(2-\tau)K_i^2K_j .
\end{array}
\end{equation}

For the mixed terms define
\[
 \mathcal T(x,y;z)
 =(xy+yx)z-\tau(xzy+yzx)+z(xy+yx).
\]
Using \(G_iE_j=q^{-1}E_jG_i\) and then
\eqref{IIp3:eq:ranktwo-basic}, we obtain
\begin{align*}
 \mathcal T(E_i,G_i;E_j)
 &=-qE_iE_jG_i+G_iE_iE_j+E_jE_iG_i-q^{-2}E_jG_iE_i\\
 &=E_jD_i-q^2D_iE_j=qE_j.
\end{align*}
The last equality follows from \(K_i^2E_j=q^{-2}E_jK_i^2\):
\[
 E_jD_i-q^2D_iE_j
 =\frac{E_jK_i^2-E_j-q^2(q^{-2}E_jK_i^2-E_j)}
         {q-q^{-1}}=qE_j.
\]
Similarly, using \(E_iG_j=qG_jE_i\),
\begin{align*}
 \mathcal T(E_i,G_i;G_j)
 &=E_iG_iG_j-q^{-1}G_iG_jE_i-q^2G_jE_iG_i+G_jG_iE_i\\
 &=D_iG_j-q^2G_jD_i=qG_j,
\end{align*}
since \(K_i^2G_j=q^2G_jK_i^2\). For \(Z=K_j\) both cross
relations are scalar, and hence
\begin{align*}
 \mathcal T(E_i,G_i;K_j)
 &=(2-\tau q)K_jE_iG_i+(2-\tau q^{-1})K_jG_iE_i\\
 &=(1-q^2)K_j(E_iG_i-q^{-2}G_iE_i)\\
 &=q(1-K_i^2)K_j.
\end{align*}

All mixed terms containing \(K_i\) vanish. To check all six, suppose
\(K_iW=tWK_i\) and \(K_iZ=rZK_i\). Moving \(K_i\) to the right yields
\begin{equation}\label{IIp3:eq:polarization-K}
 \mathcal T(W,K_i;Z)
 =\bigl(r(1+t)-\tau\bigr)WZK_i
  +\bigl(1+t-\tau rt\bigr)ZWK_i .
\end{equation}
For \((W,Z)=(E_i,E_j)\), take \(t=q^2,r=q^{-1}\); for
\((W,Z)=(G_i,G_j)\), take \(t=q^{-2},r=q\). Both coefficients
in \eqref{IIp3:eq:polarization-K} are then zero.
For each remaining pair, write \(WZ=kZW\). The coefficient of \(ZWK_i\) is
\(k(r(1+t)-\tau)+1+t-\tau rt\), with values
\[
\begin{array}{c|l}
 (W,Z)& k(r(1+t)-\tau)+1+t-\tau rt\\ \hline
 (E_i,G_j)&q(q^3-q^{-1})+1-q^4=0\\
 (G_i,E_j)&q^{-1}(q^{-3}-q)+1-q^{-4}=0\\
 (E_i,K_j)&q(1+q^2-\tau)+1+q^2-\tau q^2=0\\
 (G_i,K_j)&q^{-1}(1+q^{-2}-\tau)+1+q^{-2}-\tau q^{-2}=0 .
\end{array}
\]
Thus \(\mathcal T(E_i,K_i;Z)=\mathcal T(G_i,K_i;Z)=0\) for
\(Z=E_j,G_j,K_j\).

For scalar coefficients \(c,s\), set \(Y=E_i+cG_i+sK_i\).
Expanding its square gives
\begin{align*}
 \mathcal S(Y,Z)
 ={}&\mathcal S(E_i,Z)+c^2\mathcal S(G_i,Z)+s^2\mathcal S(K_i,Z)\\
 &+c\mathcal T(E_i,G_i;Z)+s\mathcal T(E_i,K_i;Z)
       +cs\mathcal T(G_i,K_i;Z).
\end{align*}
The preceding calculations therefore give
\begin{align}
 \mathcal S(Y,E_j)&=qcE_j,\qquad
 \mathcal S(Y,G_j)=qcG_j,\notag\\
 \mathcal S(Y,K_j)&=qcK_j+
            \bigl((2-\tau)s^2-qc\bigr)K_i^2K_j.
 \label{IIp3:eq:ranktwo-shifted-expansion}
\end{align}
Now put
\[
 Y_r=E_r-a_r^2q^{-2}G_r-\frac{a_r}{q-1}K_r
     =X_r-\frac{a_r}{q-1}.
\]
Since \(2-\tau=-(q-1)^2/q\), the parenthesis in
\eqref{IIp3:eq:ranktwo-shifted-expansion} vanishes when
\(c=-a_i^2q^{-2}\), \(s=-a_i/(q-1)\). Linearity in the second argument gives
\begin{equation}\label{IIp3:eq:shifted-serre}
 \mathcal S(Y_i,Y_j)=-\frac{a_i^2}{q}Y_j.
\end{equation}
For scalars \(t,u\), direct expansion of the three words gives
\[
\begin{split}
 \mathcal S(x-t,z-u)=\mathcal S(x,z)+(2-\tau)\bigl(
 &-t(xz+zx)-ux^2\\
 &+t^2z+2tux-t^2u\bigr).
\end{split}
\]
Apply this with \(x=X_i,z=X_j,t=a_i/(q-1),u=a_j/(q-1)\).
It becomes
\[
\begin{split}
 \mathcal S(Y_i,Y_j)=\mathcal S(X_i,X_j)
 &+\frac{q-1}{q}\bigl(a_i(X_iX_j+X_jX_i)+a_jX_i^2\bigr)\\
 &-\frac{a_i^2}{q}X_j-\frac{2a_ia_j}{q}X_i
   +\frac{a_i^2a_j}{q(q-1)}.
\end{split}
\]
The last display and \eqref{IIp3:eq:shifted-serre} give
\eqref{IIp3:eq:electrical-serre} after cancellation. Every calculation is
polynomial in the electrical parameters.
\end{proof}

\section{The normalized common kernel}\label{IIp3:sec:kernel}

\begin{theorem}\label{IIp3:thm:kernel}
Let \(\g\) have finite ADE type and let \(q\in\C^\times\) be any number
which is not a root of unity. For every \(\lambda\in P_+\), there is a
polynomial
\begin{equation}\label{IIp3:eq:boundary-polynomial}
 b_\lambda(a)=\sum_{\beta\in Q_+}a^\beta b_{\lambda,\beta},
 \qquad
 b_{\lambda,\beta}\in(V_\lambda)_{\lambda-\beta},\qquad
 b_{\lambda,0}=v_\lambda^+,
\end{equation}
such that, for every \(a\in\C^I\),
\[
 \bigcap_{i\in I}\ker(X_i(a)|V_\lambda)=\C b_\lambda(a).
\]
In particular, \(b_\lambda(a)\) is the unique vector in the common kernel
with highest component \(v_\lambda^+\). The sum in
\eqref{IIp3:eq:boundary-polynomial} is finite.
\end{theorem}

\subsection{Compatible positive equations}

\begin{lemma}\label{IIp3:lem:compatibility}
Let \(\nu\in P\), and suppose \(y_i\in(V_\lambda)_{\nu+\alpha_i}\) satisfy
\begin{align}
 E_iy_j-E_jy_i&=0 &&(c_{ij}=0),\label{IIp3:eq:compatible-commute}\\
 (-\tau E_iE_j+E_jE_i)y_i+E_i^2y_j&=0 &&(c_{ij}=-1).
 \label{IIp3:eq:compatible-serre}
\end{align}
The second equation is imposed for every ordered adjacent pair.
If
\begin{equation}\label{IIp3:eq:exceptional-weights}
 \nu\ne\lambda-(\ell_i+1)\alpha_i\quad\text{for every }i,
\end{equation}
then there exists \(w\in(V_\lambda)_\nu\) such that \(E_iw=y_i\) for all \(i\).
If also \(\nu\ne\lambda\), this vector is unique.
\end{lemma}

\begin{proof}
Adjoin one vector \(e\) of weight \(\nu\) to \(V_\lambda\), and set
\(E_ie=y_i\). Relations \eqref{IIp3:eq:compatible-commute} and
\eqref{IIp3:eq:compatible-serre} say precisely that the defining relations of
\(U^+\) hold on \(e\). They already hold on \(V_\lambda\), so this defines a
graded \(U^+\)-module \(W=V_\lambda\oplus\C e\) and an exact sequence
\begin{equation}\label{IIp3:eq:positive-extension}
 0\longrightarrow V_\lambda\longrightarrow W
    \longrightarrow\C_\nu\longrightarrow0.
\end{equation}
Here \(\C_\nu\) is the one-dimensional graded module at weight \(\nu\),
with all positive generators acting by zero.

For a finite-dimensional graded positive module \(M\), define
\[
 M^\dagger=\bigoplus_\mu M_\mu^*,
 \qquad (F_if)(v)=f(E_iv),
\]
assigning weight \(\mu\) to \(M_\mu^*\). Thus \(F_i\) decreases the label by
\(\alpha_i\). Reversal of words preserves the positive Serre and commuting
relations and gives their negative counterparts. Hence \(M^\dagger\) is
a graded \(U^-\)-module. Finite-dimensional linear duality transforms
\eqref{IIp3:eq:positive-extension} into
\begin{equation}\label{IIp3:eq:negative-extension}
 0\longrightarrow\C_\nu\longrightarrow W^\dagger
    \longrightarrow V_\lambda^\dagger\longrightarrow0.
\end{equation}

There is a graded \(U^-\)-isomorphism \(V_\lambda^\dagger\simeq V_\lambda\).
To see this, use the algebra anti-automorphism \(\sigma\) of \(U\) defined by
\(\sigma(E_i)=F_i\), \(\sigma(F_i)=E_i\), and
\(\sigma(K_i)=K_i\). The action
\((x f)(v)=f(\sigma(x)v)\) makes the full linear dual a type-1 module with
the same weight labels as \(V_\lambda\). It is simple: the annihilator
in \(V_\lambda\) of any submodule is stable under \(U\), so a proper
nonzero submodule would contradict the simplicity of \(V_\lambda\).
Its maximal weight is \(\lambda\). The classification of simple
highest-weight modules therefore identifies it with \(V_\lambda\).
Its restriction to \(U^-\) is the transpose used in
\eqref{IIp3:eq:negative-extension}.

Choose a homogeneous lift \(\widetilde v_\lambda^+\) of the highest
vector in \(W^\dagger\). For every \(i\), the vector
\(F_i^{\ell_i+1}\widetilde v_\lambda^+\) maps to zero in \(V_\lambda\),
and has weight \(\lambda-(\ell_i+1)\alpha_i\).
The kernel of the quotient in \eqref{IIp3:eq:negative-extension} is supported
only at \(\nu\). Condition \eqref{IIp3:eq:exceptional-weights} therefore gives
\(F_i^{\ell_i+1}\widetilde v_\lambda^+=0\).
The cyclic presentation \eqref{IIp3:eq:cyclic-presentation} now gives a
graded section \(V_\lambda\to W^\dagger\), sending the highest vector to
\(\widetilde v_\lambda^+\). Its composition with the quotient is the
identity because it fixes a cyclic vector.

Transposing the section gives a graded \(U^+\)-retraction \(r:W\to V_\lambda\).
Put \(w=r(e)\). Then
\[
 E_iw=r(E_ie)=r(y_i)=y_i.
\]
If two such vectors exist, their difference is in
\eqref{IIp3:eq:highest-kernel}. For \(\nu\ne\lambda\) that difference is zero.
\end{proof}

\subsection{The simple-root axes}

Write
\[
 [r]_q=\frac{q^r-q^{-r}}{q-q^{-1}},\qquad
 [r]_q!=\prod_{j=1}^r[j]_q,\qquad
 F_i^{(r)}=\frac{F_i^r}{[r]_q!},
\]
with \([0]_q!=1\).

\begin{lemma}\label{IIp3:lem:rank-one}
Fix \(i\), and put \(\ell=\ell_i\).
On the \(i\)-string through \(v_\lambda^+\), the vector
\begin{equation}\label{IIp3:eq:rank-one-vector}
 \sum_{k=0}^{\ell}a_i^k c_{\ell,k}F_i^{(k)}v_\lambda^+,
 \qquad
 c_{\ell,k}=q^{k(\ell-k)}
       \prod_{j=1}^k\frac{1+q^j}{1+q^{\ell-k+j}},
\end{equation}
is killed by \(X_i(a_i)\). With every other electrical parameter set to
zero, it is killed by every \(X_j\).
\end{lemma}

\begin{proof}
Set \(v_k=F_i^{(k)}v_\lambda^+\), \(0\le k\le\ell\).
The rank-one relations give
\[
 K_iv_k=q^{\ell-2k}v_k,\quad
 E_iv_k=[\ell-k+1]_qv_{k-1},\quad
 F_iv_k=[k+1]_qv_{k+1},
\]
where the vectors outside the stated range are zero.
The coefficient of \(a_i^{k+1}v_k\) in the electrical equation is
\begin{equation}\label{IIp3:eq:rank-one-recurrence}
 [\ell-k]_q c_{\ell,k+1}
 -q^{\ell-2k}[k]_q c_{\ell,k-1}
 -\frac{q^{\ell-2k}-1}{q-1}c_{\ell,k}.
\end{equation}
Absent terms are taken to be zero.
For \(0<k<\ell\), the product in \eqref{IIp3:eq:rank-one-vector} gives
\[
 \frac{c_{\ell,k+1}}{c_{\ell,k}}
 =q^{\ell-2k-1}\frac{1+q^{k+1}}{1+q^{\ell-k}},
 \qquad
 \frac{c_{\ell,k-1}}{c_{\ell,k}}
 =q^{-\ell+2k-1}\frac{1+q^{\ell-k+1}}{1+q^k}.
\]
The first two terms of \eqref{IIp3:eq:rank-one-recurrence}, divided by
\(c_{\ell,k}\), therefore equal
\[
 \frac{q^{-k}}{q^2-1}
 \left((q^{\ell-k}-1)(1+q^{k+1})
              -(q^k-1)(1+q^{\ell-k+1})\right).
\]
The parenthesis is
\[
 q^{\ell-k}+q^{\ell+1}-1-q^{k+1}
   -q^k-q^{\ell+1}+1+q^{\ell-k+1}
 =(1+q)(q^{\ell-k}-q^k).
\]
The preceding expression is thus
\((q^{\ell-2k}-1)/(q-1)\), proving that
\eqref{IIp3:eq:rank-one-recurrence} vanishes.

For \(\ell\ge1\), \(c_{\ell,0}=c_{\ell,\ell}=1\) and
\[
 c_{\ell,1}=c_{\ell,\ell-1}
      =q^{\ell-1}\frac{1+q}{1+q^\ell}.
\]
The two endpoint equations are
\[
 [\ell]_q c_{\ell,1}=\frac{q^\ell-1}{q-1},
 \qquad
 q^{-\ell}[\ell]_q c_{\ell,\ell-1}
      =\frac{1-q^{-\ell}}{q-1}.
\]
They follow by factoring \(q^{2\ell}-1\).
If \(\ell=0\), the string has \(E_i=F_i=0\) and \(K_i=1\), so the
assertion holds as well. Every denominator used above is nonzero on
the stated domain.
Finally, for \(j\ne i\),
\(E_jF_i^k v_\lambda^+=F_i^kE_jv_\lambda^+=0\).
When \(a_j=0\), this is the required \(j\)-th electrical equation.
\end{proof}

\subsection{Polynomial construction and uniqueness}

\begin{proof}[Proof of Theorem \ref{IIp3:thm:kernel}]
We first construct \eqref{IIp3:eq:boundary-polynomial} with the \(a_i\)
indeterminate over \(\C\), at the fixed value of \(q\).
Set \(b_{\lambda,\gamma}=0\) when \(\gamma\notin Q_+\). The coefficient
of \(a^\beta\) in \(X_i(a)b_\lambda(a)\) is
\begin{equation}\label{IIp3:eq:residual-coefficient}
 E_i b_{\lambda,\beta}
 -q^{-2}F_iK_i b_{\lambda,\beta-2\alpha_i}
 -\frac{K_i-1}{q-1}b_{\lambda,\beta-\alpha_i}
 \ \in (V_\lambda)_{\lambda-\beta+\alpha_i}.
\end{equation}
Only previously chosen smaller degrees occur after its first term.

We record the compatibility operator for these equations. For a tuple
\(z=(z_i)_{i\in I}\), let \(\mathcal D(a)z\) have the row
\(X_i z_j-X_jz_i\) for each nonadjacent pair, and the row
\begin{equation}\label{IIp3:eq:deformed-compatible-row}
\begin{split}
 &\left[-\tau X_iX_j+X_jX_i
       +\frac{q-1}{q}(a_iX_j+a_jX_i)-\frac{2a_ia_j}{q}\right]z_i\\
 &\hspace{35mm}
       +\left[X_i^2+\frac{q-1}{q}a_iX_i\right]z_j
\end{split}
\end{equation}
for each ordered adjacent pair. Grouping
\eqref{IIp3:eq:electrical-serre} by the last generator, together with the
commuting relations, gives the polynomial identity
\begin{equation}\label{IIp3:eq:residual-closed}
 \mathcal D(a)(X_i(a)u)_{i\in I}=0
\end{equation}
for every vector-valued polynomial \(u\).
At \(a=0\), its rows are precisely
\eqref{IIp3:eq:compatible-commute}--\eqref{IIp3:eq:compatible-serre}.

Suppose the coefficients of height less than \(m\) have been chosen
and all residuals of those degrees vanish. Let \(u\) be that truncation.
For \(\height(\beta)=m\), write \(r_{\beta,i}\) for the coefficient of
\(a^\beta\) in \(X_i(a)u\).
Extract degree \(\beta\) from \eqref{IIp3:eq:residual-closed}.
Every positive-degree coefficient of \(\mathcal D(a)\) multiplies a
residual of height less than \(m\), hence contributes zero. We obtain
\[
 \mathcal D(0)(r_{\beta,i})_i=0.
\]
If \(\beta\) has at least two nonzero simple-root coefficients, then
\(\nu=\lambda-\beta\) satisfies \eqref{IIp3:eq:exceptional-weights}.
Lemma \ref{IIp3:lem:compatibility} supplies the unique
\(b_{\lambda,\beta}\in(V_\lambda)_{\lambda-\beta}\) with
\(E_i b_{\lambda,\beta}=-r_{\beta,i}\) for all \(i\).
This cancels exactly the degree-\(\beta\) residual.

If \(\beta=k\alpha_i\), take
\[
 b_{\lambda,k\alpha_i}
 =c_{\ell_i,k}F_i^{(k)}v_\lambda^+
 \quad(0\le k\le\ell_i),
 \qquad b_{\lambda,k\alpha_i}=0\quad(k>\ell_i).
\]
Triangular decomposition shows that the pure-axis weight spaces are
exactly this rank-one string: a monomial in the negative generators of
degree \(k\alpha_i\) can only use \(F_i\).
Restriction to the \(i\)-axis removes every mixed parameter monomial.
All its lower coefficients are already those of
\eqref{IIp3:eq:rank-one-vector}. Lemma \ref{IIp3:lem:rank-one} therefore cancels the
current pure-axis residual, including the degree
\((\ell_i+1)\alpha_i\) excluded in Lemma \ref{IIp3:lem:compatibility}.
Different \(\beta\) of the same height do not affect one another in
\eqref{IIp3:eq:residual-coefficient}. The induction begins at
\(b_{\lambda,0}=v_\lambda^+\), whose degree-zero residual is zero.

Let
\[
 M=\max\{\height(\beta):(V_\lambda)_{\lambda-\beta}\ne0\}.
\]
All coefficients of height greater than \(M\) lie in zero weight spaces.
Continue the preceding induction through heights \(M+1\) and \(M+2\).
At those heights the compatible mixed tuples vanish by
Lemma \ref{IIp3:lem:compatibility}, since their possible solution space is zero;
the pure-axis residuals vanish by Lemma \ref{IIp3:lem:rank-one}.
The constructed vector has degree at most \(M\), and each \(X_i(a)\)
has parameter degree at most two. Thus its residual has no degree
greater than \(M+2\), proving that the finite polynomial is killed by
all \(X_i(a)\).

Now specialize to any \(a\in\C^I\). The constructed vector has highest
component \(v_\lambda^+\). Suppose that a common-kernel vector \(w\)
has highest component zero and is nonzero. Let \(m>0\) be the smallest
height of a nonzero component of \(w\), and let \(w_m\) be the sum of
its components at that height. The height-\((m-1)\) part of
\(X_i(a)w=0\) is \(E_iw_m=0\): the diagonal term would require height
\(m-1\), and the lowering term height \(m-2\), both absent.
Equation \eqref{IIp3:eq:highest-kernel} contradicts \(w_m\ne0\).
Subtracting the highest coefficient times \(b_\lambda(a)\) from any
kernel vector proves the stated one-dimensionality and normalization.
\end{proof}

\begin{proposition}\label{IIp3:prop:base-change}
Let \(R\) be a commutative \(\C\)-algebra, and let \(a_i\in R\).
On \(V_\lambda\otimes_\C R\),
\[
 \bigcap_i\ker X_i(a)=R\,b_\lambda(a).
\]
The same statement holds over \(K=\Q(q)\), with \(q\) indeterminate,
and any commutative \(K\)-algebra \(R\).
\end{proposition}

\begin{proof}
The polynomial identity proved above gives the inclusion from right to
left. For the reverse inclusion, take a kernel vector and subtract its
highest coefficient times \(b_\lambda(a)\).
On every positive-height subspace, the field-linear map
\(v\mapsto(E_iv)_i\) is injective by \eqref{IIp3:eq:highest-kernel}.
Tensoring an injective linear map over a field with \(R\) preserves
injectivity. The minimum-height argument in the proof of
Theorem \ref{IIp3:thm:kernel} therefore applies over \(R\) and makes the
difference zero. The polynomial construction and the
highest-weight facts \eqref{IIp3:eq:cyclic-presentation}--\eqref{IIp3:eq:highest-kernel}
also hold over \(\Q(q)\) by \cite[\S3.4]{IIp3:HK}, so the same proof applies
there.
\end{proof}

\begin{remark}\label{IIp3:rem:scaling}
The weight homogeneity in \eqref{IIp3:eq:boundary-polynomial} also describes
the parameter dependence directly. Let \(\mathbf1=(1)_{i\in I}\).
If all \(a_i\ne0\), let \(T_a\) act on
\((V_\lambda)_{\lambda-\beta}\) as multiplication by \(a^\beta\).
Checking the raising, diagonal, and lowering terms separately gives
\[
 X_i(a)T_a=a_iT_aX_i(\mathbf1).
\]
It follows that \(b_\lambda(a)=T_ab_\lambda(\mathbf1)\).
Each weight component is multiplied by a parameter monomial with
nonnegative exponents, so the formula extends polynomially to arbitrary
zero parameters.
\end{remark}

\section{Half-spin projections}\label{IIp3:sec:spin}

Let \(n\ge4\), and use the following simple roots of \(D_n\), written
in an orthonormal basis \(\eps_1,\ldots,\eps_n\) of \(\mathbb R^n\):
\begin{equation}\label{IIp3:eq:D-roots}
 \alpha_i=\eps_i-\eps_{i+1}\quad(1\le i<n),
 \qquad \alpha_n=\eps_{n-1}+\eps_n.
\end{equation}
The fundamental weights needed below are
\[
 \omega_k=\eps_1+\cdots+\eps_k\quad(1\le k\le n-2),
 \qquad
 \lambda_\delta=
 \frac12\left(\eps_1+\cdots+\eps_{n-1}
                      +(1-2\delta)\eps_n\right)
 \quad(\delta=0,1).
\]
Thus \(\lambda_0=\omega_n\) and \(\lambda_1=\omega_{n-1}\).
Write \(S^\delta=V_{\lambda_\delta}\), and put
\[
 \nu_0=0,\qquad \nu_k=\omega_k\quad(1\le k\le n-2).
\]
We choose \(V_{\nu_0}=\C\) and \(v_{\nu_0}^+=1\).
Throughout this section, \(\U=U_q(\mathfrak{so}_{2n})\) for a fixed
non-root-of-unity \(q\in\C^\times\).

\subsection{The half-spin vectors}

The standard weight realization of \(S^\delta\) has basis
\[
 \left\{u_\mu:
 \mu=\frac12\sum_{j=1}^n s_j\eps_j,\quad
 s_j\in\{1,-1\},\quad
 \#\{j:s_j=-1\}\equiv\delta\pmod2\right\}.
\]
Choose \(u_{\lambda_\delta}=v_{\lambda_\delta}^+\).
The action is
\begin{align}
 K_i u_\mu&=q^{\langle\mu,\alpha_i^\vee\rangle}u_\mu,
 \nonumber\\
 E_i u_\mu&=
 \begin{cases}
  u_{\mu+\alpha_i},&\mu+\alpha_i\in\wt(S^\delta),\\
  0,&\text{otherwise},
 \end{cases}
 &
 F_i u_\mu&=
 \begin{cases}
  u_{\mu-\alpha_i},&\mu-\alpha_i\in\wt(S^\delta),\\
  0,&\text{otherwise}.
 \end{cases}
 \label{IIp3:eq:spin-action}
\end{align}
These are the usual minuscule formulas; see also
\cite{IIp3:Wenzl,IIp3:MS}.
Every simple coroot has value \(0,1\), or \(-1\) on these weights.
The operators \(E_i\) and \(F_i\) act, respectively, precisely at
coroot values \(-1\) and \(1\).
On the two weights of an \(i\)-string, \([E_i,F_i]\) acts by \(1\)
and \(-1\); on an isolated \(i\)-weight it acts by zero.
These are the eigenvalues of
\((K_i-K_i^{-1})/(q-q^{-1})\).
The Cartan relations follow from the change of weight in
\eqref{IIp3:eq:spin-action}.

If \(i\) and \(j\) are nonadjacent, changing a weight by
\(\pm\alpha_j\) preserves its \(i\)-coroot value. Thus the permitted
operations at \(i\) and \(j\) commute, with coefficient \(1\) when
both are permitted. If \(i,j\) are adjacent, \(E_iF_j\) could be
nonzero only if the original \(i\)-coroot value were \(-2\), while
\(F_jE_i\) could be nonzero only if the original \(j\)-coroot value
were \(2\). Hence both compositions vanish. This proves
\([E_i,F_j]=0\) for \(i\ne j\).
Moreover, \(E_i^2=F_i^2=0\).
In a possible sequence \(E_i,E_j,E_i\) with adjacent \(i,j\),
the first operation changes the \(i\)-coroot value from \(-1\)
to \(1\), and the second changes it to \(0\), so the last operation
vanishes. The same argument with all signs reversed gives
\(F_iF_jF_i=0\). The quantum Serre relations follow.

The weight graph for either parity is connected.
Raising at a consecutive root replaces \((-,+)\) by \((+,-)\);
this moves a minus sign to the right. After moving all minus
signs to the right, raising at \(\alpha_n\) removes the last pair
\((-,-)\). Repeating these operations reaches the all-plus
pattern for \(\delta=0\), and the pattern with only the final
sign negative for \(\delta=1\).
Each weight is therefore obtained from \(\lambda_\delta\) by
simple lowerings, so
\(\lambda_\delta-\mu\in Q_+\).
The joint \(K_i\)-eigencharacters of distinct weights are distinct.
Any nonzero submodule contains a weight vector, and connectedness
then gives every basis vector. Thus this realization is the simple
module of highest weight \(\lambda_\delta\).

\begin{lemma}\label{IIp3:lem:spin-vector}
For every \(a\in\C^n\),
\begin{equation}\label{IIp3:eq:spin-vector}
 b_{\lambda_\delta}(a)
   =\sum_{\mu\in\wt(S^\delta)}
                  a^{\lambda_\delta-\mu}u_\mu .
\end{equation}
\end{lemma}

\begin{proof}
On an \(i\)-string with upper and lower basis vectors \(u_+,u_-\),
the matrix of \(X_i(a)\) is
\[
 \begin{pmatrix}
  -a_i&1\\
  -a_i^2q^{-1}&a_iq^{-1}
 \end{pmatrix}.
\]
It annihilates \(c_+u_++c_-u_-\) exactly when
\(c_-=a_i c_+\).
The two coefficients in \eqref{IIp3:eq:spin-vector} satisfy this
identity, since the two weights differ by \(\alpha_i\).
At an isolated \(i\)-weight, \(E_i,F_i\), and \(K_i-1\) all vanish.
Consequently every \(X_i(a)\) annihilates the displayed vector.
Its highest coefficient is \(1\), so Theorem~\ref{IIp3:thm:kernel}
identifies it with \(b_{\lambda_\delta}(a)\).
\end{proof}

\subsection{Highest output rows}

Fix \(0\le k\le n-2\), set \(m=n-k\), and take
\(\delta_1,\delta_2\in\{0,1\}\) such that
\begin{equation}\label{IIp3:eq:spin-parity}
 \delta_1+\delta_2\equiv m\pmod2.
\end{equation}
For \(W=S^{\delta_1}\otimes S^{\delta_2}\), a basis of
\(W_{\nu_k}\) consists of
\begin{equation}\label{IIp3:eq:complementary-pairs}
 z_\mu=u_\mu\otimes u_{\nu_k-\mu}.
\end{equation}
Both factors have positive signs in positions \(1,\ldots,k\);
their last \(m\) signs are complementary.
The first tail has parity \(\delta_1\), and the complementary
tail has parity \(m-\delta_1\), which is \(\delta_2\) by
\eqref{IIp3:eq:spin-parity}. Conversely, these conditions describe
every weight pair summing to \(\nu_k\).
There are \(2^{m-1}\) such pairs.

For the first tail \(s=(s_1,\ldots,s_m)\), let
\begin{equation}\label{IIp3:eq:tail-height}
 h(s)=\sum_{\substack{1\le r\le m\\s_r=-1}}(m-r),
 \qquad H=\frac{m(m-1)}2.
\end{equation}
For a weight \(\mu\) in \eqref{IIp3:eq:complementary-pairs}, write \(h(\mu)\)
for the height of its tail.
Every simple lowering in the tail increases \(h\) by \(1\).
At a consecutive root, the negative sign moves from position
\(r+1\) to position \(r\), increasing its contribution from
\(m-r-1\) to \(m-r\).
At the terminal sum root, the change \((+,+)\) to \((-,-)\)
adds \(1+0\).
The lowest first tail has its first \(m-1\) signs negative;
the last sign is determined by its parity. Its height is \(H\).

\begin{lemma}\label{IIp3:lem:highest-row}
There is a unique \(\U\)-homomorphism
\[
 P_k:S^{\delta_1}\otimes S^{\delta_2}\longrightarrow V_{\nu_k}
\]
whose highest output coefficient on the pair with lowest first
tail is \(1\).
Its highest output row \(\eta:W_{\nu_k}\to\C\) is
\begin{equation}\label{IIp3:eq:highest-row}
 \eta(z_\mu)=(-q)^{h(\mu)-H}.
\end{equation}
In particular, \(V_{\nu_k}\) has multiplicity one in \(W\).
\end{lemma}

\begin{proof}
For a tail root \(i\in\{k+1,\ldots,n\}\), suppose
\(\mu-\alpha_i\) is a weight of the first factor.
The corresponding source of weight \(\nu_k+\alpha_i\) is
\(u_\mu\otimes u_{\nu_k-\mu+\alpha_i}\).
Its two \(i\)-coroot values are both \(1\):
their sum is \(2\), and each value is at most \(1\).
Therefore the prescribed coproduct gives
\begin{equation}\label{IIp3:eq:tail-lowering}
 \Delta(F_i)
 (u_\mu\otimes u_{\nu_k-\mu+\alpha_i})
     =q^{-1}z_{\mu-\alpha_i}+z_\mu.
\end{equation}
Every basis vector of \(W_{\nu_k+\alpha_i}\) has this form.
A highest output row must consequently satisfy
\[
 q^{-1}\eta(z_{\mu-\alpha_i})+\eta(z_\mu)=0.
\]
The tail graph of each parity is connected, by the raising
argument above, also when \(m=2\).
Together with its value at the lowest first tail, the recurrence
determines the row uniquely. Since each lowering increases \(h\)
by \(1\), formula~\eqref{IIp3:eq:highest-row} satisfies every recurrence.

For \(1\le i\le k\), the coefficient of \(\eps_i\) in
\(\nu_k+\alpha_i\) is \(2\).
Every coordinate of every weight of \(W\) is in \(\{-1,0,1\}\).
Thus \(W_{\nu_k+\alpha_i}=0\).
We have proved
\begin{equation}\label{IIp3:eq:row-annihilation}
 \eta\left(\sum_{i=1}^n F_iW_{\nu_k+\alpha_i}\right)=0
\end{equation}
for all simple roots of \(D_n\).

To extend this row to a homomorphism, let \(M\) be any
finite-dimensional semisimple type-1 \(\U\)-module and let
\(\nu\) be dominant. Define
\[
 Q_\nu(M)=M_\nu\Big/\sum_i F_iM_{\nu+\alpha_i}.
\]
On a simple summand \(V_\gamma\), this quotient has dimension
one if \(\gamma=\nu\), and zero otherwise.
Indeed, if \(\nu\ne\gamma\) is a weight of \(V_\gamma\), every
vector at that weight is a sum of nonempty words in the \(F_i\)
applied to \(v_\gamma^+\).
Extracting the leftmost letter of each word places the vector
in \(\sum_iF_i(V_\gamma)_{\nu+\alpha_i}\).
At \(\nu=\gamma\), the higher weight spaces vanish and the
highest weight space is one-dimensional.
Decomposing \(M\) into simple summands now proves that taking
the coefficient of \(v_\nu^+\) induces an isomorphism
\begin{equation}\label{IIp3:eq:row-hom}
 \Hom_{\U}(M,V_\nu)\ \longrightarrow\ Q_\nu(M)^*.
\end{equation}
On each summand isomorphic to \(V_\nu\), both sides record the
scalar of its map to the chosen \(V_\nu\).

Apply \eqref{IIp3:eq:row-hom} with \(M=W\) and \(\nu=\nu_k\).
The row in \eqref{IIp3:eq:highest-row} is nonzero and satisfies
\eqref{IIp3:eq:row-annihilation}, so it gives a homomorphism \(P_k\).
Every row annihilating that sum obeys the same connected
recurrence, hence is a scalar multiple of \(\eta\).
This proves existence, uniqueness with the prescribed
normalization, and multiplicity one.
The semisimplicity used here holds at the fixed chosen \(q\)
\cite{IIp3:Jantzen}.
\end{proof}

\subsection{The fusion coefficient}

For \(m\ge2\), put
\begin{equation}\label{IIp3:eq:kappa}
 \kappa_m(q)=\prod_{j=1}^{m-1}\bigl(1+(-q^{-1})^j\bigr).
\end{equation}
This scalar is nonzero at every non-root-of-unity \(q\):
a zero factor would give \(q^j=(-1)^{j+1}\), and therefore
\(q^{2j}=1\).

\begin{theorem}[Half-spin fusion]
\label{IIp3:thm:fusion}\label{IIp3:thm:fusion-full}
Let \(n\ge4\), \(0\le k\le n-2\), \(m=n-k\), and let
\(\delta_1,\delta_2\in\{0,1\}\) satisfy
\eqref{IIp3:eq:spin-parity}.
Normalize \(P_k\) as in Lemma~\ref{IIp3:lem:highest-row}.
For every \(a\in\C^n\),
\begin{equation}\label{IIp3:eq:fusion}
 P_k\bigl(b_{\lambda_{\delta_1}}(a)\otimes
             b_{\lambda_{\delta_2}}(a)\bigr)
       =a^\beta\kappa_m(q)b_{\nu_k}(a),
\end{equation}
where
\begin{align}
 \beta&=\lambda_{\delta_1}+\lambda_{\delta_2}-\nu_k
 \nonumber\\
 &=\sum_{i=k+1}^{n-2}(i-k)\alpha_i
  +\frac{m+\delta_1+\delta_2-2}{2}\alpha_{n-1}
  +\frac{m-\delta_1-\delta_2}{2}\alpha_n.
 \label{IIp3:eq:fusion-beta}
\end{align}
\end{theorem}

\begin{proof}
The difference of the three weights is
\[
 \beta=\eps_{k+1}+\cdots+\eps_{n-1}
                    +(1-\delta_1-\delta_2)\eps_n.
\]
For a vector \(\sum_{j=1}^n x_j\eps_j=\sum_{i=1}^n d_i\alpha_i\),
solving \eqref{IIp3:eq:D-roots} gives
\begin{equation}\label{IIp3:eq:root-coordinates}
 \begin{split}
 d_i&=\sum_{j=1}^i x_j\quad(1\le i\le n-2),\\
 d_{n-1}&=\frac{x_1+\cdots+x_{n-1}-x_n}{2},\qquad
 d_n=\frac{x_1+\cdots+x_{n-1}+x_n}{2}.
 \end{split}
\end{equation}
Substitution gives \eqref{IIp3:eq:fusion-beta}.
The parity condition makes the last two coefficients integers.
Since \(m\ge2\) and \(0\le\delta_1+\delta_2\le2\), all
coefficients are nonnegative.

By Lemma~\ref{IIp3:lem:spin-vector}, every pair
\eqref{IIp3:eq:complementary-pairs} has the same coefficient in the
weight-\(\nu_k\) component of the invariant tensor, namely
\[
 a^{\lambda_{\delta_1}-\mu}
 a^{\lambda_{\delta_2}-(\nu_k-\mu)}=a^\beta.
\]
Its highest output coefficient is consequently
\[
 a^\beta\sum_\mu(-q)^{h(\mu)-H}.
\]
The last tail position contributes zero to \(h\).
Any choice of signs in the first \(m-1\) positions determines
the last sign uniquely by parity. Thus, for either parity,
\begin{equation}\label{IIp3:eq:height-product}
 \sum_\mu t^{h(\mu)}=\prod_{j=1}^{m-1}(1+t^j).
\end{equation}
The right side has degree \(H\) and satisfies
\[
 t^{-H}\prod_{j=1}^{m-1}(1+t^j)
       =\prod_{j=1}^{m-1}(1+t^{-j}).
\]
Taking \(t=-q\) evaluates the highest output coefficient as
\(a^\beta\kappa_m(q)\).

The coproduct formula
\(\Delta X_i=X_i\otimes1+K_i\otimes X_i\) shows that the tensor
in \eqref{IIp3:eq:fusion} is annihilated by all \(X_i\).
Its image under \(P_k\) has the same property.
By Theorem~\ref{IIp3:thm:kernel}, that image is its highest output
coefficient times \(b_{\nu_k}(a)\), proving the formula.
\end{proof}

The construction applies to each ordered pair
\((\delta_1,\delta_2)\).
For \(m=2\), the two row coefficients, from lowest to highest
first tail, are \(1,-q^{-1}\), giving
\(\kappa_2(q)=1-q^{-1}\).
For \(k=0\), the same row construction gives the scalar pairing
to \(V_0=\C\).

\begin{corollary}\label{IIp3:cor:kappa-order}
The Laurent polynomial \(\kappa_m(q)\) vanishes at \(q=1\) to order
\(\lfloor m/2\rfloor\). More precisely, for \(r\ge1\),
\begin{align*}
 \kappa_{2r+1}(q)
   &=\frac{(2r)!}{r!}(q-1)^r+O((q-1)^{r+1}),\\
 \kappa_{2r}(q)
   &=\frac{(2r)!}{2\,r!}(q-1)^r+O((q-1)^{r+1}).
\end{align*}
\end{corollary}

\begin{proof}
An odd factor indexed by \(j\) is
\(1-q^{-j}=j(q-1)+O((q-1)^2)\).
An even factor has constant term \(2\).
For \(m=2r+1\), there are \(r\) odd and \(r\) even factors,
so the leading coefficient is
\[
 2^r\prod_{s=1}^r(2s-1)=\frac{(2r)!}{r!}.
\]
For \(m=2r\), there are \(r\) odd and \(r-1\) even factors,
so the leading coefficient is
\[
 2^{r-1}\prod_{s=1}^r(2s-1)=\frac{(2r)!}{2\,r!}.\qedhere
\]
\end{proof}

\section{The invariant algebra}\label{IIp3:sec:algebra}

Keep the \(D_n\) conventions of Section~\ref{IIp3:sec:spin}.
For a finite-dimensional type-1 \(\U\)-module \(V\),
\(v\in V\), and \(\phi\in V^*\), define
\[
 c_{\phi,v}(u)=\phi(uv)\qquad(u\in\U).
\]
Let \(\mathcal O_q(\Spin(2n))\) be the linear span of these
matrix coefficients inside the algebraic dual \(\U^*\).
Its product is induced by the coproduct of \(\U\):
\[
 (fg)(u)=(f\otimes g)(\Delta u).
\]
This is the coefficient algebra for the full integral weight
lattice, so it contains both half-spin coefficient spaces.
For \(x\in\U\), define
\[
 (R_xf)(u)=f(ux),\qquad
 A_a=\{f\in\mathcal O_q(\Spin(2n)):
                         R_{X_i(a)}f=0\text{ for all }i\}.
\]
Evaluation on \(u\) gives
\begin{equation}\label{IIp3:eq:coefficient-action-product}
 R_xc_{\phi,v}=c_{\phi,xv},
 \qquad
 c_{\phi,v}c_{\psi,w}
       =c_{\phi\otimes\psi,v\otimes w}.
\end{equation}
The tensor product in the second identity has the indicated
order.
Using \(\Delta X_i=X_i\otimes1+K_i\otimes X_i\), we also obtain
\[
 R_{X_i}(fg)=(R_{X_i}f)g+(R_{K_i}f)(R_{X_i}g).
\]
Thus \(A_a\) is a unital subalgebra; the unit is the coefficient
of the trivial module.

\subsection{Columns and Cartan multiplication}

For each dominant integral \(\lambda\), write
\[
 \mathcal C_\lambda(a)
    =\{c_{\phi,b_\lambda(a)}:\phi\in V_\lambda^*\}.
\]
We call this space the column of \(b_\lambda(a)\).

\begin{proposition}\label{IIp3:prop:invariant-columns}
For every \(a\in\C^n\), the coefficient map gives the algebraic
direct sum
\begin{equation}\label{IIp3:eq:invariant-PW}
 A_a=\bigoplus_{\lambda\in P_+}\mathcal C_\lambda(a)
     \cong\bigoplus_{\lambda\in P_+}V_\lambda^*
                                  \otimes\C b_\lambda(a).
\end{equation}
If \((\phi_{\lambda,j})_j\) is a basis of \(V_\lambda^*\) for
each \(\lambda\), then the functions
\(c_{\phi_{\lambda,j},b_\lambda(a)}\), over all \(\lambda,j\),
form a vector-space basis of \(A_a\).
\end{proposition}

\begin{proof}
The type-1 Peter--Weyl decomposition at the chosen \(q\) is
\begin{equation}\label{IIp3:eq:PW}
 \mathcal O_q(\Spin(2n))
       \cong\bigoplus_{\lambda\in P_+}V_\lambda^*\otimes V_\lambda
       \quad\text{via }\phi\otimes v\longmapsto c_{\phi,v};
\end{equation}
see \cite[Chapter~7]{IIp3:Jantzen}.
The direct sum is algebraic: every coefficient belongs to a
finite sum of simple coefficient spaces.
Each \(R_{X_i}\) preserves every summand and acts on its second
factor by \eqref{IIp3:eq:coefficient-action-product}.
Theorem~\ref{IIp3:thm:kernel} identifies the common kernel in that
factor with \(\C b_\lambda(a)\), proving
\eqref{IIp3:eq:invariant-PW}.
The coefficient map on a fixed column is
injective: \(b_\lambda(a)\ne0\), so
\(\U b_\lambda(a)=V_\lambda\) by simplicity.
If \(c_{\phi,b_\lambda(a)}=0\), then \(\phi\) vanishes on
\(\U b_\lambda(a)\), hence \(\phi=0\).
The stated basis now follows from the direct sum.
\end{proof}

\begin{proposition}\label{IIp3:prop:fundamental-generation}
For every \(a\in\C^n\), the fundamental columns
\(\mathcal C_{\omega_i}(a)\), \(1\le i\le n\), generate \(A_a\).
\end{proposition}

\begin{proof}
Let \(\lambda=\sum_i d_i\omega_i\) with \(d_i\in\N\).
When \(\lambda=0\), its column consists of scalars.
Otherwise, form the ordered tensor product
\[
 W_\lambda=\bigotimes_{i=1}^n V_{\omega_i}^{\otimes d_i}.
\]
Its weight-\(\lambda\) space is one-dimensional, spanned by
the tensor of the chosen highest vectors.
Indeed, each factor weight is its highest weight minus an
element of \(Q_+\), and a sum of such elements is zero only
when every element is zero.
Semisimplicity therefore gives a unique Cartan projection
\[
 P_\lambda:W_\lambda\longrightarrow V_\lambda
\]
normalized by sending the highest tensor to \(v_\lambda^+\).
Here uniqueness follows because the constituent of highest
weight \(\lambda\) has multiplicity one.

For a tensor product with \(t\ge1\) factors, iteration of the
coproduct gives
\begin{equation}\label{IIp3:eq:iterated-X}
 \Delta^{(t-1)}X_i
   =\sum_{\ell=1}^t
      K_i^{\otimes(\ell-1)}\otimes X_i
                            \otimes1^{\otimes(t-\ell)}.
\end{equation}
Consequently the tensor
\[
 \bigotimes_{i=1}^n b_{\omega_i}(a)^{\otimes d_i}
\]
is annihilated by every \(X_i\).
Its highest component is the highest tensor with coefficient
\(1\). Applying \(P_\lambda\) and
Theorem~\ref{IIp3:thm:kernel} yields
\begin{equation}\label{IIp3:eq:Cartan-boundary}
 P_\lambda\left(\bigotimes_{i=1}^n
                         b_{\omega_i}(a)^{\otimes d_i}\right)
        =b_\lambda(a).
\end{equation}
For \(\phi\in V_\lambda^*\), expand the functional
\(P_\lambda^*\phi=\phi\circ P_\lambda\) as a finite sum of
pure tensor functionals on \(W_\lambda\).
Repeated use of \eqref{IIp3:eq:coefficient-action-product} and
\eqref{IIp3:eq:Cartan-boundary} expresses
\(c_{\phi,b_\lambda(a)}\) as a finite sum of ordered products
of fundamental column functions.
Proposition~\ref{IIp3:prop:invariant-columns} proves generation.
\end{proof}

\subsection{The exact parameter locus}

Let \(B_a\) be the unital subalgebra generated by
\(\mathcal C_{\omega_n}(a)\) and
\(\mathcal C_{\omega_{n-1}}(a)\).

\begin{theorem}[Half-spin generators]
\label{IIp3:thm:generation}\label{IIp3:thm:generation-full}
For \(n\ge4\), every non-root-of-unity \(q\in\C^\times\), and
every \(a\in\C^n\),
\begin{equation}\label{IIp3:eq:exact-locus}
 B_a=A_a\quad\Longleftrightarrow\quad a_2a_3\cdots a_n\ne0.
\end{equation}
On this parameter locus, choosing a basis in each half-spin
dual gives a family of \(2^n\) algebra generators.
\end{theorem}

\begin{proof}
Suppose first that \(a_2,\ldots,a_n\) are nonzero.
For \(1\le k\le n-2\), choose
\(\delta_1,\delta_2\) with
\(\delta_1+\delta_2\equiv n-k\pmod2\).
The exponent \(\beta\) in \eqref{IIp3:eq:fusion-beta} has
nonnegative integer coefficients and zero \(\alpha_1\)
coefficient. Hence \(a^\beta\ne0\), independently of \(a_1\).
Also \(\kappa_{n-k}(q)\ne0\).
For \(\phi\in V_{\omega_k}^*\), write
\[
 P_k^*\phi=\sum_\ell\phi_\ell\otimes\psi_\ell.
\]
Here \(\phi_\ell\in(S^{\delta_1})^*\) and
\(\psi_\ell\in(S^{\delta_2})^*\).
Theorem~\ref{IIp3:thm:fusion} and
\eqref{IIp3:eq:coefficient-action-product} give the identity
\begin{equation}\label{IIp3:eq:quadratic-extraction}
 c_{\phi,b_{\omega_k}(a)}
  =\frac{1}{a^\beta\kappa_{n-k}(q)}
       \sum_\ell
        c_{\phi_\ell,b_{\lambda_{\delta_1}}(a)}
        c_{\psi_\ell,b_{\lambda_{\delta_2}}(a)}.
\end{equation}
To check the identity directly, evaluate its numerator at
\(u\in\U\). The result is
\[
 (P_k^*\phi)
 \bigl(u(b_{\lambda_{\delta_1}}(a)
                \otimes b_{\lambda_{\delta_2}}(a))\bigr)
 =\phi\bigl(u\,P_k(b_{\lambda_{\delta_1}}(a)
                \otimes b_{\lambda_{\delta_2}}(a))\bigr),
\]
because \(P_k\) is a \(\U\)-homomorphism.
Substitution of \eqref{IIp3:eq:fusion} proves
\eqref{IIp3:eq:quadratic-extraction}.
It follows that \(B_a\) contains every fundamental column.
Proposition~\ref{IIp3:prop:fundamental-generation} gives \(B_a=A_a\).
Each half-spin module has \(2^{n-1}\) weights, all of
multiplicity one, so the indicated two bases supply \(2^n\)
generators.

Conversely, suppose \(a_j=0\) for some \(2\le j\le n\).
Consider any word of length \(t\) in half-spin column
functions, in its actual order.
By \eqref{IIp3:eq:coefficient-action-product}, it is a coefficient
\(c_{\theta,b_W}\), where
\[
 W=S^{\delta_1}\otimes\cdots\otimes S^{\delta_t},
 \qquad
 b_W=b_{\lambda_{\delta_1}}(a)\otimes\cdots
                         \otimes b_{\lambda_{\delta_t}}(a).
\]
Let \(r\) be the number of factors \(S^0\) and \(s\) the number
of factors \(S^1\), so \(t=r+s\).
For \(t=0\), the coefficient is scalar.
For \(t=1\), its simple coefficient space is one of the two
half-spin spaces. In either case its
\(V_{\omega_1}^*\otimes V_{\omega_1}\) component in
\eqref{IIp3:eq:PW} is zero: the highest weights \(0,\omega_n\),
\(\omega_{n-1}\), and \(\omega_1\) are distinct for \(n\ge4\).
In \(D_4\) the three fundamental modules in this list also
remain nonisomorphic as modules for the fixed \(\U\).

Assume \(t\ge2\). The largest weight of \(W\) is
\[
 \Lambda=r\omega_n+s\omega_{n-1}
       =\frac t2\sum_{h=1}^{n-1}\eps_h
                           +\frac{r-s}{2}\eps_n.
\]
If \(W_{\omega_1}=0\), then \((b_W)_{\omega_1}=0\).
Otherwise \(\beta=\Lambda-\omega_1\) belongs to \(Q_+\).
Every tensor basis term \(u_{\mu_1}\otimes\cdots\otimes u_{\mu_t}\)
with \(\sum_{\ell=1}^t\mu_\ell=\omega_1\) has, by
\eqref{IIp3:eq:spin-vector}, parameter coefficient
\begin{equation}\label{IIp3:eq:word-monomial}
 \prod_{\ell=1}^t
             a^{\lambda_{\delta_\ell}-\mu_\ell}
       =a^{\Lambda-\omega_1}=a^\beta.
\end{equation}
Write \([\beta]_{\alpha_i}\) for the coefficient of \(\alpha_i\)
in the simple-root expansion of \(\beta\).
Using \eqref{IIp3:eq:root-coordinates} for
\[
 \beta=\left(\frac t2-1\right)\eps_1
             +\frac t2\sum_{h=2}^{n-1}\eps_h
             +\frac{r-s}{2}\eps_n
\]
gives the simple-root coefficients
\begin{equation}\label{IIp3:eq:word-root-coordinates}
 \begin{split}
 [\beta]_{\alpha_i}
      &=\frac{it}{2}-1\quad(1\le i\le n-2),\\
 [\beta]_{\alpha_{n-1}}
      &=\frac{(n-2)r+ns-2}{4},\\
 [\beta]_{\alpha_n}
      &=\frac{nr+(n-2)s-2}{4}.
 \end{split}
\end{equation}
For \(2\le i\le n-2\),
\[
 [\beta]_{\alpha_i}\ge i-1\ge1.
\]
For the last two roots,
\[
 [\beta]_{\alpha_{n-1}},[\beta]_{\alpha_n}
       \ge\frac{(n-2)t-2}{4}
       \ge\frac{n-3}{2}>0.
\]
All these numbers are integers because \(\beta\in Q_+\).
In particular, \([\beta]_{\alpha_j}\ge1\), so the monomial
in \eqref{IIp3:eq:word-monomial} vanishes. We have proved, in both
cases,
\begin{equation}\label{IIp3:eq:word-vector-weight-zero}
 (b_W)_{\omega_1}=0.
\end{equation}

Let \(P:W\to V_{\omega_1}\) be any \(\U\)-homomorphism.
Equation~\eqref{IIp3:eq:iterated-X} makes \(b_W\) a common-kernel
vector, so \(P(b_W)\) is a common-kernel vector as well.
The map \(P\) preserves weights; therefore
\eqref{IIp3:eq:word-vector-weight-zero} makes the highest component
of \(P(b_W)\) zero. Theorem~\ref{IIp3:thm:kernel} gives \(P(b_W)=0\).

To account for all multiplicities, choose a semisimple
decomposition
\[
 W\cong\bigoplus_{\gamma\in P_+}V_\gamma\otimes M_\gamma,
\]
where the finite-dimensional multiplicity space \(M_\gamma\)
has trivial \(\U\)-action.
A basis of \(M_{\omega_1}^*\) gives all coordinate projections
from the vector isotypic summand to \(V_{\omega_1}\).
Each of these projections annihilates \(b_W\), so the whole
\(V_{\omega_1}\otimes M_{\omega_1}\) component of \(b_W\) is
zero. Every coefficient \(c_{\theta,b_W}\) consequently has
zero \(V_{\omega_1}^*\otimes V_{\omega_1}\) component in
\eqref{IIp3:eq:PW}.
This holds for every word, and hence for every finite linear
combination of words.

The algebra \(A_a\) contains the nonzero column
\(\mathcal C_{\omega_1}(a)\) by
Proposition~\ref{IIp3:prop:invariant-columns}.
That column has zero intersection with \(B_a\).
Thus \(B_a\ne A_a\), completing the converse.
\end{proof}

\subsection{The parameter ring}

The same constructions are defined over \(K=\Q(q)\), with
\(q\) indeterminate and the split highest-weight modules over
\(K\). Alternatively, let \(K=\C\) and keep \(q\) fixed as
above. In either case put
\[
 R=K[a_1,a_2^{\pm1},\ldots,a_n^{\pm1}],
 \qquad
 \mathcal O_R=\mathcal O_q(\Spin(2n))\otimes_K R,
\]
and define
\[
 A_R=\{f\in\mathcal O_R:R_{X_i(a)}f=0
                                  \text{ for all }i\}.
\]
The operators and coefficients are extended \(R\)-linearly.

\begin{corollary}\label{IIp3:cor:relative-generation}
The \(R\)-algebra \(A_R\) is generated by the two half-spin
columns. Moreover,
\[
 A_R\cong
 \bigoplus_{\lambda\in P_+}
       (V_\lambda^*\otimes_KR)\otimes_R Rb_\lambda(a).
\]
\end{corollary}

\begin{proof}
Proposition~\ref{IIp3:prop:base-change} gives
\[
 \bigcap_i\ker\bigl(X_i(a)|_{V_\lambda\otimes_KR}\bigr)
                  =Rb_\lambda(a).
\]
Scalar extension of \eqref{IIp3:eq:PW}, followed by the
coefficient-action identity, proves the displayed
decomposition of \(A_R\).
The highest-row construction and Cartan projections are
defined over \(K\).
For \(k\ge1\), the exponent in
\eqref{IIp3:eq:quadratic-extraction} involves only
\(a_2,\ldots,a_n\), so \(a^\beta\) is a unit of \(R\).
The nonzero scalar \(\kappa_{n-k}(q)\) is a unit of \(K\).
Thus \eqref{IIp3:eq:quadratic-extraction} places every fundamental
column in the \(R\)-algebra generated by the two half-spin
columns.
The Cartan argument of
Proposition~\ref{IIp3:prop:fundamental-generation}, applied over
\(R\), then gives every summand of \(A_R\).
\end{proof}

\section{Further problems}\label{IIp3:sec:problems}

\begin{problem}[Defining relations]
Assume \(a_2\cdots a_n\ne0\), and choose a basis in each half-spin dual.
Let \(g_1,\ldots,g_{2^n}\) be the corresponding column functions.
Determine the kernel of the surjective homomorphism
\[
 \C\langle z_1,\ldots,z_{2^n}\rangle\longrightarrow A_a,\qquad
 z_j\longmapsto g_j.
\]
Can its relations be expressed using the ordered tensor projections
among the two half-spin modules?
\end{problem}

\begin{problem}[Zero parameters]
For each parameter vector \(a\), determine the inclusion-minimal subsets
of the fundamental columns \(\mathcal C_{\omega_i}(a)\) which generate
\(A_a\). Describe these subsets on each stratum specified by the zero
set \(\{i:a_i=0\}\).
\end{problem}

The following problem asks for the counterpart of Gorbounov's classical
cluster structure conjecture in the quantum type \(D_n\) half-spin model.

\begin{problem}[Quantum \(D_n\) electrical cluster structures]
Work over \(K=\Q(q)\), with electrical parameters in \(K\) satisfying
\(a_2\cdots a_n\ne0\). Determine whether an Ore localization of \(A_a\)
admits a quantum seed \(\Sigma\), in the sense of \cite{IIp3:BZ}, for which
the localized algebra equals the quantum cluster algebra
\(\mathcal A_q(\Sigma)\) or the upper quantum cluster algebra
\(\mathcal U_q(\Sigma)\). Specify the localization, toric frame,
and compatible integer exchange matrix.
\end{problem}

\endgroup

\clearpage
\part{IC bases for simple curve singularities}
\begingroup
\let\theorem\ClusterFourtheorem
\let\endtheorem\endClusterFourtheorem
\let\proposition\ClusterFourproposition
\let\endproposition\endClusterFourproposition
\let\lemma\ClusterFourlemma
\let\endlemma\endClusterFourlemma
\let\corollary\ClusterFourcorollary
\let\endcorollary\endClusterFourcorollary
\let\definition\ClusterFourdefinition
\let\enddefinition\endClusterFourdefinition
\let\problem\ClusterFourproblem
\let\endproblem\endClusterFourproblem
\let\conjecture\ClusterFourconjecture
\let\endconjecture\endClusterFourconjecture
\let\remark\ClusterFourremark
\let\endremark\endClusterFourremark
\let\example\ClusterFourexample
\let\endexample\endClusterFourexample
\let\Ext\ClusterFourExt
\let\Hom\ClusterFourHom
\let\End\ClusterFourEnd
\let\Aut\ClusterFourAut
\let\Gr\ClusterFourGr
\let\soc\ClusterFoursoc
\let\rad\ClusterFourrad
\let\im\ClusterFourim
\let\coker\ClusterFourcoker
\let\rank\ClusterFourrank
\let\Spec\ClusterFourSpec
\let\height\ClusterFourheight
\setlist{topsep=4pt,itemsep=2pt}
\ClusterPartContents{cpart4}

\section{Introduction}
\label{IIp4:sec:introduction}

Finite Cohen--Macaulay type makes it possible to describe a curve singularity through finitely many indecomposable maximal Cohen--Macaulay modules. Over a finite field, these modules also give finite extension spaces. We construct an integral positive basis for the algebra obtained by counting their stable extensions, with the normalization supplied by finite-colength quotient operators on the original curve.

\subsection{Background}

The classification of curve singularities of finite Cohen--Macaulay type and the calculation of their Auslander--Reiten quivers were developed in the 1980s. Kiyek--Steinke treated simple curve singularities in arbitrary characteristic \cite{IIp4:KS85}; Dieterich--Wiedemann determined their Auslander--Reiten quivers \cite{IIp4:DW86}. The work of Buchweitz--Greuel--Schreyer \cite{IIp4:BGS87} connects finite Cohen--Macaulay representation type with the geometry of hypersurface singularities. Eisenbud's matrix-factorization theorem gives the two-periodicity of maximal Cohen--Macaulay modules over hypersurfaces \cite{IIp4:Eisenbud1980}. The resulting stable categories and their mesh presentations are treated in \cite{IIp4:Skowronski06,IIp4:LW12}. We use this classification to identify the actual modules and mesh algebras for the curves considered here.

Burban--Iyama--Keller--Reiten connect one-dimensional hypersurface singularities with cluster-tilting theory \cite{IIp4:BIKR2008}. Over an algebraically closed field of characteristic zero, their classification distinguishes the existence of maximal rigid objects from that of cluster-tilting objects: the two notions differ in type $E_7$ and odd $D_n$, whereas even $D_n$ admits cluster-tilting objects. The algebra studied here records all balanced stable module classes. Its relation to a cluster algebra is formulated in Problem~\ref{IIp4:prob:cluster}.

Hall multiplication relates extension counting to quantum algebra. Ringel's construction realizes positive parts of quantum groups using Hall algebras of Dynkin quivers \cite{IIp4:Ringel1990}. Lusztig's geometric construction replaces counting functions by complexes of sheaves and produces canonical bases from simple perverse sheaves \cite{IIp4:Lusztig1991}. Schiffmann constructs canonical bases from equivariant coherent sheaves and Quot schemes on smooth projective curves \cite{IIp4:Schiffmann2006}. Recent work of Fang--He obtains multiplication positivity for canonical bases of modified quantum groups from comultiplication \cite{IIp4:FangHe2026}. For Hom-finite Frobenius categories, Gorsky's semi-derived Hall algebra has a basis indexed by stable classes over the quantum torus of projective-injective objects \cite[Theorem~3.7]{IIp4:Gorsky2014}. In the local curve setting the spaces of module homomorphisms are usually infinite, whereas stable homomorphism and extension spaces have finite length. A construction of the native algebra must therefore account for the free summands and their asymptotic contribution to quotient counts. The bilinear normalization in this paper is obtained from Hom colengths before introducing a quantum torus.

Nakajima's graded and cyclic quiver varieties relate intersection cohomology to the characters of finite-dimensional quantum loop representations \cite{IIp4:Nakajima2004}. Hernandez gives an algebraic construction of $t$-analogs of $q$-characters at roots of unity \cite{IIp4:Hernandez2004}. Qin develops quantum algebra constructions from cyclic quiver varieties \cite{IIp4:Qin2016}. Scherotzke's generalized quiver varieties describe fibers by submodules of a finite-dimensional injective module and express the relevant extension spaces through intermediate Kan extension \cite{IIp4:Scherotzke2019}. Scherotzke--Sibilla construct restriction operations and Hall algebra structures in this setting; Proposition~4.8 of \cite{IIp4:SS2016} is a direct antecedent of the IC restriction mechanism used here. Mozgovoy studies translation quiver varieties, their torus fixed loci, and their motivic classes \cite{IIp4:Mozgovoy2021}. These constructions provide the geometric setting for the present curve algebras.

For a geometric positive basis, the local systems in the decomposition theorem must be controlled over the strata used in the construction. This issue appears explicitly in Lu--Wang's Hypothesis~3.18 \cite{IIp4:LuWang2021} and in Lu--Pan's Hypothesis~4.11 \cite{IIp4:LuPan2026}. Their quantum symmetric-pair configurations give the broader context for this question. In the cyclic cases, triviality is already part of Nakajima's theory, as noted after Hypothesis~3.18 in \cite{IIp4:LuWang2021}. The configurations here arise from the actual curve translation quivers with every vertex framed. Over each regular stratum we construct an algebraic family of injective modules and its frame torsor. We then identify the entire inverse image of the stratum with the associated quiver Grassmannian family. The connected structure group makes every fiber-cohomology local system constant. This supplies the family statement required for the IC construction on these particular models.

Local quotient operators also occur in the recent work of Huang--Jiang on flag Quot and Coh zeta functions \cite{IIp4:HuangJiang2026}. Their stabilization theorem gives a general connection between quotient and module counts. Oblomkov studies normalized lattice counts and their stable limits for plane branches \cite{IIp4:Oblomkov2026}. For the formal cusp, Huang--Jiang's Theorem~1.10 describes the stable positive Hecke algebra generated by operators summed over quotient length. We retain each stable maximal Cohen--Macaulay type as a separate label. The resulting algebra records all balanced stable colors, and its multiplication retains the Hom-colength normalization of the curve. The relation between this algebra and the subalgebra generated by the length sums is a separate generation problem.

The abstract sources of positivity are the decomposition theorem, hyperbolic localization, and purity \cite{IIp4:BBD1982,IIp4:Braden2003,IIp4:Saito1990}. The additional work here is the identification of their output with the native curve algebra. This identification includes the integral balanced lattice, the actual right-to-left module convention, a uniform arithmetic character formula, the associated family over every regular component, and descent from the geometric parameter $t$ to the counting parameter $Q=t^2$. For $E_7$ and even $D_n$, the quantum Frobenius decomposition of Frenkel--Mukhin \cite{IIp4:FM2002} then gives a description of the center and a free basis over it.

\subsection{The native algebra and the main theorem}

Let $k=\mathbb F_q$. We consider the following split complete local rings:
\begin{equation}\label{IIp4:eq:intro-rings}
\begin{array}{c|c|c}
\text{type}&R&\operatorname{char}k\\ \hline
E_6&k[[z^3,z^4]]&>5\\
E_7&k[[Y,Z]]/(Y^3+YZ^3)&>5\\
D_n\ (n\geq4)&k[[x,y]]/(y(x^2-y^{n-2}))&>2n.
\end{array}
\end{equation}
A maximal Cohen--Macaulay $R$-module is called \emph{balanced} if it has the same generic rank on every irreducible branch. Two such modules are stably isomorphic if they become isomorphic after adjoining free summands. Choose the actual nonfree indecomposable modules $T_i$, indexed by a finite set $I$. A stable object has a unique representative
\[
X_a=\bigoplus_{i\in I}T_i^{\oplus a_i},\qquad a\in\mathbb N^I.
\]
The generic-rank differences define an integral lattice $K\subseteq\mathbb Z^I$; the balanced labels form $K_+=K\cap\mathbb N^I$. Section~\ref{IIp4:sec:models} gives the modules, the lattice, and the mesh data explicitly. Here and throughout, $\mathbb N$ includes zero.

Write $\ell_R$ for module length. For balanced modules $M,X$ of ranks $r,s$, choose a finite-colength embedding $X\hookrightarrow R^s$ and set
\begin{equation}\label{IIp4:eq:intro-b}
b(M,X)=
\ell_R\bigl(\Hom_R(M,R^s)/\Hom_R(M,X)\bigr)
-r\ell_R(R^s/X).
\end{equation}
Section~\ref{IIp4:sec:native} proves that this is independent of the embedding and of free summands. It defines an integral bilinear form $b$ on $K$. For $a,b,c\in K_+$, write
\[
\Ext^1_R(X_a,X_b)_{X_c}
=\{\xi\in\Ext^1_R(X_a,X_b):\text{the middle term of }\xi
\text{ is stably isomorphic to }X_c\}.
\]

Let $Q$ be an indeterminate. The coefficient ring of the native algebra is $\mathbb Z[Q,Q^{-1}]$.

\begin{theorem}\label{IIp4:thm:main}
For each family in \eqref{IIp4:eq:intro-rings}, the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are polynomials $E_{ab}^c(Q)\in\mathbb Z[Q]$, independent of the finite field in the stated range, such that
\[
E_{ab}^c(q)=\#\Ext^1_R(X_a,X_b)_{X_c}.
\]
For fixed $a,b$, only finitely many $c$ occur. The multiplication
\begin{equation}\label{IIp4:eq:intro-product}
L_aL_b=Q^{b(a,b)}\sum_{c\in K_+}E_{ab}^c(Q)L_c
\end{equation}
makes
\[
\mathcal A_R=\bigoplus_{a\in K_+}\mathbb Z[Q,Q^{-1}]L_a
\]
a unital associative algebra with unit $L_0$.
\item The quiver varieties of the actual stable mesh algebra determine a basis
$\{B_a:a\in K_+\}$ of $\mathcal A_R$. For the positive integral height $\height$ specified in Section~\ref{IIp4:sec:models},
\[
B_a=L_a+\sum_{\height(c)<\height(a)}\beta_{ac}(Q)L_c,
\qquad \beta_{ac}(Q)\in\mathbb Z[Q,Q^{-1}].
\]
Every sum is finite.
\item In this basis,
\begin{equation}\label{IIp4:eq:intro-positive}
B_aB_b=\sum_{c\in K_+}p_{ab}^c(Q)B_c,
\qquad p_{ab}^c(Q)\in\mathbb N[Q,Q^{-1}].
\end{equation}
\end{enumerate}
\end{theorem}

The geometric construction uses $t$ with $Q=t^2$. Set $\Lambda=b-b^{\mathsf T}$ on $K$, and let $\mathbb T$ be the quantum torus with basis $W^u$, $u\in K$, and multiplication
\[
W^uW^v=t^{\Lambda(u,v)}W^{u+v}.
\]
The actual mesh convention gives an involution $D$ of $I$ and a faithful anti-homomorphism $\iota$ from $\mathcal A_R\otimes_{\mathbb Z[Q,Q^{-1}]}\mathbb Z[t,t^{-1}]$ to $\mathbb T$. If $C_a$ denotes the normalized IC character with leading term $W^a$, then
\begin{equation}\label{IIp4:eq:intro-native-basis}
B_a=t^{-b(a,a)}\iota^{-1}(C_{Da}).
\end{equation}
The label in \eqref{IIp4:eq:intro-native-basis} makes the leading native term equal to $L_a$. The parity argument in Section~\ref{IIp4:sec:positivity} proves that this expression belongs to the original coefficient ring.

\subsection{Central factors}

For $E_7$ and even $D_n$, the actual stable mesh has two layers indexed by a Dynkin diagram with $N=7$ and $N=n$, respectively. Denote the two labels over vertex $i$ by $(i,0),(i,1)$, and put
\[
g_i=e_{i,0}+e_{i,1}\in K_+\qquad(1\leq i\leq N).
\]
Here $e_{i,k}$ is the standard coordinate vector at $(i,k)$.
A label $s\in K_+$ is \emph{restricted} if
$\min(s_{i,0},s_{i,1})=0$ for every $i$. Each $a\in K_+$ has a unique decomposition
\begin{equation}\label{IIp4:eq:intro-pair-min}
a=s+\gamma,\qquad
\gamma=\sum_{i=1}^N\min(a_{i,0},a_{i,1})g_i,
\end{equation}
with $s$ restricted.

\begin{theorem}\label{IIp4:thm:center-intro}
For $E_7$ and even $D_n$, the center of the formal algebra is
\[
Z(\mathcal A_R)=\mathbb Z[Q,Q^{-1}][B_{g_1},\ldots,B_{g_N}],
\]
a polynomial ring over $\mathbb Z[Q,Q^{-1}]$. For the decomposition
\eqref{IIp4:eq:intro-pair-min},
\[
B_sB_\gamma=B_\gamma B_s=Q^{b(s,\gamma)}B_{s+\gamma}.
\]
Moreover,
\[
\mathcal A_R=\bigoplus_{s\text{ restricted}} Z(\mathcal A_R)B_s.
\]
\end{theorem}

The spectral parameter used in this application of quantum Frobenius is the complex number $\epsilon=i$. It is separate from the finite-field cardinality $q$, the formal counting parameter $Q$, and the geometric deformation parameter $t$.

The proof starts with the quotient-operator construction and the integral mesh lattices. It then establishes the arithmetic character, constructs the relative Grassmannian families, and derives the IC basis and its multiplication. The central factorization is proved in Section~\ref{IIp4:sec:center}. The final section formulates generation and cluster questions for the resulting native algebras.

\section{The native stable extension algebra}\label{IIp4:sec:native}

For finite-length modules, we write $\ell$ for the $R$-length, which
equals the $k$-dimension. If $R$ is one of
\eqref{IIp4:eq:intro-rings}, let $F(R)$ be its total ring of fractions and let
$\widetilde R$ be its normalization.  A maximal Cohen--Macaulay $R$-module
is a finitely generated torsion-free module.  It is \emph{balanced} if its
ranks at all minimal primes are equal.  We call their common value its
rank.  Every balanced module of rank $r$ embeds with finite colength in
$R^r$: choose an identification after tensoring with $F(R)$, clear a
common regular denominator, and use that the resulting quotient is
supported at the closed point.  Stable isomorphism means isomorphism
after adjoining finite free summands.  Krull--Schmidt and cancellation
for the complete local ring give a unique representative without free
summands in each stable class. Write $\mathfrak m$ for the maximal
ideal of $R$. The syzygy $\Omega M$ is the kernel of a minimal free
cover of $M$; its stable class is independent of the cover.

\subsection{The covolume form}

A full $R$-lattice in $F(R)^d$ is a finitely generated $R$-submodule
spanning that space over $F(R)$. For two such lattices $U,V$, put
\[
 [U:V]=\ell(U/H)-\ell(V/H),
\]
where $H$ is a full lattice contained in $U\cap V$.  A further common
sublattice shows that this is independent of $H$.  It satisfies
$[U:V]+[V:W]=[U:W]$.  Write $v(U)=[R^d:U]$ in fixed fraction-field
coordinates.  If $g\in\operatorname{GL}_d(F(R))$, then
\begin{equation}\label{IIp4:eq:lattice-determinant}
 v(gU)-v(U)=\sum_{\nu}\operatorname{ord}_{\nu}(\det g_{\nu}).
\end{equation}
Here $\nu$ runs over the branches, $g_\nu$ is the branch component of
$g$, and $\operatorname{ord}_\nu$ is the normalized discrete valuation
on that branch. Every normalization branch has residue field $k$.
To verify the formula, insert the normalization lattice on both sides.  The
terms comparing $U$ with $\widetilde R^d$ cancel under $g$, and the
remaining calculation over each discrete valuation ring is the
Smith normal form formula.

Let $M,X$ have ranks $r,s$, and choose a finite-colength embedding
$X\hookrightarrow R^s$.  Define
\begin{equation}\label{IIp4:eq:native-b}
 b(M,X)=\ell\bigl(\operatorname{Hom}_R(M,R^s)/
                         \operatorname{Hom}_R(M,X)\bigr)
              -r\ell(R^s/X).
\end{equation}
The quotients are finite: after passing to $F(R)$ the two Hom modules
are the same matrix space.  Replacing the embedding by its composite
with $g\in\operatorname{GL}_s(F(R))$ changes the second length by
the determinant valuation in \eqref{IIp4:eq:lattice-determinant} and the
first by $r$ times that integer.
Indeed, postcomposition on $\operatorname{Hom}_{F(R)}(F(R)^r,F(R)^s)$
has determinant $(\det g)^r$.  Thus \eqref{IIp4:eq:native-b} is independent
of the embedding.  It is additive in each variable and vanishes when
either variable is free, so it is defined on stable classes.

The following coordinate formula will also be useful:
\begin{equation}\label{IIp4:eq:b-volume}
 b(M,X)=v\bigl(\operatorname{Hom}_R(M,X)\bigr)+s\,v(M)-r\,v(X).
\end{equation}
For completeness, $R$-duality on maximal Cohen--Macaulay modules gives
\begin{equation}\label{IIp4:eq:dual-volume}
 v(M^*)=-v(M),\qquad M^*=\operatorname{Hom}_R(M,R).
\end{equation}
For $M\subset R^r$, apply $\operatorname{Hom}_R(-,R)$ to
$0\to M\to R^r\to T\to0$.  Gorenstein duality gives
$\operatorname{Hom}_R(T,R)=0$, $\operatorname{Ext}^1_R(M,R)=0$, and
$\ell\operatorname{Ext}^1_R(T,R)=\ell T$.  This proves
\eqref{IIp4:eq:dual-volume}; multiplication by a common denominator proves
it for every lattice.  Since
$v\operatorname{Hom}_R(M,R^s)=s\,v(M^*)$, formula
\eqref{IIp4:eq:b-volume} now follows from \eqref{IIp4:eq:native-b}.

\begin{lemma}\label{IIp4:lem:b-symmetry}
If $M,X$ are balanced, then
\begin{align}
 b(M,X)+b(X,M)&=-\dim_k\underline{\operatorname{Hom}}_R(M,X),
                    \label{IIp4:eq:b-symmetric-part}\\
 b(M,\Omega X)&=b(X,M).\label{IIp4:eq:b-syzygy}
\end{align}
Here the underline denotes maps modulo maps factoring through finite
free modules.  For the hypersurfaces under consideration,
$\Omega^2\simeq1$ stably by the matrix-factorization theorem \cite{IIp4:Eisenbud1980}; hence the right side of
\eqref{IIp4:eq:b-symmetric-part} also equals
$-\dim_k\operatorname{Ext}^1_R(M,X)$.
\end{lemma}
\begin{proof}
Let $P(M,X)$ be the lattice of maps factoring through free modules.
Under the matrix trace pairing its $R$-dual is
$\operatorname{Hom}_R(X,M)$.  In fact $P(M,X)$ is generated by rank-one
operators $x\otimes f$, with $x\in X$ and $f\in M^*$.  A fraction-field
map $g:X_{F(R)}\to M_{F(R)}$ pairs integrally with all these operators
exactly when $f(gx)\in R$ for all $f,x$.  This is equivalent to
$gx\in M^{**}=M$.  All the lattices here are maximal Cohen--Macaulay
over the one-dimensional Gorenstein ring, so duality is involutive.
Consequently
\[
 \dim_k\underline{\operatorname{Hom}}_R(M,X)
 =v(P(M,X))-v\operatorname{Hom}_R(M,X)
 =-v\operatorname{Hom}_R(X,M)-v\operatorname{Hom}_R(M,X).
\]
Equation \eqref{IIp4:eq:b-volume} gives \eqref{IIp4:eq:b-symmetric-part}.
For a free cover $0\to\Omega X\to F\to X\to0$, the cokernel of
$\operatorname{Hom}_R(M,F)\to\operatorname{Hom}_R(M,X)$ is the stable
Hom space: every map through a free module lifts through $F\to X$.
Additivity of lattice covolumes therefore gives
\[
 b(M,\Omega X)+b(M,X)
       =-\dim_k\underline{\operatorname{Hom}}_R(M,X).
\]
This proves \eqref{IIp4:eq:b-syzygy}.  It also implies
$b(\Omega M,\Omega X)=b(M,X)$.  Applying $\operatorname{Hom}_R(-,X)$
to a free cover of $M$ gives
$b(\Omega M,X)+b(M,X)=-\dim_k\operatorname{Ext}^1_R(M,X)$.
Use $\Omega^2\simeq1$ and \eqref{IIp4:eq:b-syzygy} to finish.
\end{proof}

\begin{lemma}\label{IIp4:lem:covolume-defect}
For an exact sequence $0\to X\to E\to Y\to0$ of balanced modules and
a balanced module $M$, let
\[
 U_M=\operatorname{im}\bigl(\operatorname{Hom}_R(M,Y)
                              \longrightarrow\operatorname{Ext}^1_R(M,X)\bigr).
\]
Then
\begin{equation}\label{IIp4:eq:covolume-defect}
 b(M,E)-b(M,X)-b(M,Y)=\dim_k U_M.
\end{equation}
\end{lemma}
\begin{proof}
Choose compatible fraction-field coordinates for the sequence.
If $H$ is the image of $\operatorname{Hom}_R(M,E)$ in
$\operatorname{Hom}_R(M,Y)$, then
\[
 v(H)=v\operatorname{Hom}_R(M,Y)+\dim_kU_M,
\quad
 v\operatorname{Hom}_R(M,E)=v\operatorname{Hom}_R(M,X)+v(H).
\]
Also $v(E)=v(X)+v(Y)$ and $\operatorname{rk}E=\operatorname{rk}X+
\operatorname{rk}Y$.  Substitution in \eqref{IIp4:eq:b-volume} cancels all
terms other than $\dim_kU_M$.
\end{proof}

\subsection{Finite quotients and the stable limit}

Let $\mathcal S$ be the set of balanced stable classes, choose its
representatives $M_s$, and write $r_s=\operatorname{rk}M_s$.  On the
vector space $V=\bigoplus_{s\in\mathcal S}\mathbb Qe_s$ use right
operators.  For $d\ge r_s$ put $M_s^{(d)}=M_s\oplus R^{d-r_s}$.
For a finite-length module $T$, of length $m$, let
\[
 H_T^{(d)}(s,u)=\#\{N\subset M_s^{(d)}:
                  M_s^{(d)}/N\simeq T,\ [N]_{\rm st}=u\}.
\]
For sufficiently large $d$ every stable type in this formula has a
representative of rank at most $d$.

Choose a minimal free cover
$0\to X_T\to R^\mu\to T\to0$, where
$\mu=\dim_kT/\mathfrak mT$.  Since $\operatorname{Ext}^1_R(M_s,R)=0$,
the connecting map
\[
 \operatorname{Hom}_R(M_s,T)\longrightarrow
                         \operatorname{Ext}^1_R(M_s,X_T)
\]
is onto.  Each fibre has cardinality
\begin{equation}\label{IIp4:eq:connecting-fibre}
 q^{\ell(\operatorname{Hom}_R(M_s,R^\mu)/
                        \operatorname{Hom}_R(M_s,X_T))}
          =q^{r_sm+b(M_s,X_T)}.
\end{equation}
Write $d=r_s+d_0$. The number of surjections $R^{d_0}\to T$ is
\begin{equation}\label{IIp4:eq:free-surjections}
 N_{d_0}(T)=q^{(m-\mu)d_0}\prod_{j=0}^{\mu-1}(q^{d_0}-q^j).
\end{equation}
Indeed, reduction modulo $\mathfrak m$ must be onto by Nakayama's
lemma. There are $\prod_{j<\mu}(q^{d_0}-q^j)$ full-rank matrices on the
quotient, and each has $q^{(m-\mu)d_0}$ lifts. Thus
$q^{-md_0}N_{d_0}(T)\to1$.

A surjection $(\phi,\psi):M_s\oplus R^{d_0}\to T$ with $\psi$ onto has
kernel stably equal to the middle term of the extension represented
by the connecting image of $\phi$.  To see this, a change of basis of
$R^{d_0}$ identifies $\psi$ with the chosen minimal free cover followed by
$d_0-\mu$ zero columns. The kernel is the pullback extension plus a
free summand.  Kernels with $\psi$ not onto contribute at most
\[
 |\operatorname{Hom}_R(M_s,T)|\bigl(q^{md_0}-N_{d_0}(T)\bigr)
\]
surjections before division by $|\operatorname{Aut}_RT|$.  Dividing
by $q^{m(r_s+d_0)}|\operatorname{Aut}_RT|$ makes this error tend to zero.
Using \eqref{IIp4:eq:connecting-fibre}, we obtain
\begin{equation}\label{IIp4:eq:stable-hecke-limit}
 \rho_T(s,u):=\lim_{d\to\infty}q^{-md}H_T^{(d)}(s,u)
 =\frac{q^{b(M_s,X_T)}}{|\operatorname{Aut}_RT|}
                \#\operatorname{Ext}^1_R(M_s,X_T)_u.
\end{equation}
The subscript records the stable type of the middle term.

The supports in this limit are uniformly finite.  In fact, for an
arbitrary map $\psi:R^{d_0}\to T$, its image $U\subset T$ has only finitely
many possibilities.  A free change of basis writes the surjection to
$U$ as a fixed minimal cover $R^{\mu(U)}\to U$ and zero columns.
There are finitely many maps $M_s\to T$.  Each kernel is therefore a
free summand plus one of the finitely many kernels of maps
$M_s\oplus R^{\mu(U)}\to T$.  The same argument successively controls
the supports of any fixed finite product of such correspondences.

\begin{proposition}\label{IIp4:prop:native-operators}
The row-finite operators
\begin{equation}\label{IIp4:eq:L-action}
 e_M L_X=\sum_N q^{b(M,X)}\#\operatorname{Ext}^1_R(M,X)_N\,e_N
\end{equation}
are linearly independent and span a unital associative algebra.  Its
multiplication is
\begin{equation}\label{IIp4:eq:native-product-q}
 L_XL_Y=q^{b(X,Y)}\sum_Z\#\operatorname{Ext}^1_R(X,Y)_Z\,L_Z.
\end{equation}
Its unit is $L_0$, where $0$ denotes the free stable class.
\end{proposition}
\begin{proof}
Finite-length quotient correspondences compose by counting two-step
chains of kernels.  If $g_{T,U}^F$ counts submodules of $F$ isomorphic
to $U$ with quotient $T$, then
$H_T^{(d)}H_U^{(d)}=\sum_Fg_{T,U}^FH_F^{(d)}$.  The lengths add, and
there are finitely many modules of each fixed length over the finite
residue field: such a module is annihilated by a fixed power of
$\mathfrak m$ and has bounded dimension over $k$.  Multiplying by
$q^{-d(\ell T+\ell U)}$ and using the uniform finite support proves
the same identity for the limits $\rho$.

Equation \eqref{IIp4:eq:stable-hecke-limit} says
$\rho_T=|\operatorname{Aut}_RT|^{-1}L_{X_T}$.  Conversely, any balanced
$X$ embeds with finite colength in a free module, so its stable class
is $X_T$ for the finite quotient $T$.  Thus the $L_X$ span the image
of this associative finite-length correspondence algebra.  Finally,
$e_0L_X=e_X$, so the $L_X$ are independent.  Applying a product to
$e_0$ and using \eqref{IIp4:eq:L-action} yields
\eqref{IIp4:eq:native-product-q}.  A free extension target contributes only
the split stable type, giving the unit assertion.
\end{proof}

The generic coefficient ring will be $\mathbb Z[Q,Q^{-1}]$.  The
existence of its structure constants as polynomials in $Q$ is proved
in Section~\ref{IIp4:sec:counting}; the preceding construction supplies
the actual algebra at each allowed finite field.

\section{Modules, meshes, and the balanced lattice}\label{IIp4:sec:models}

\subsection{The translation mesh}

Let $I$ index the nonfree indecomposable modules $T_i$, and put
$T=\bigoplus_{i\in I}T_i$ and
$\Gamma=\underline{\operatorname{End}}_R(T)$.  The permutation induced
by $\Omega$ is denoted by $\sigma$; it is an involution.  We use the
same symbol for its permutation matrix on $\mathbb Z^I$.

Here is a common convention for the quivers.  Start with a forest
$\mathcal Q$ on $I$ and an involution $\sigma$ preserving its arrows.
For every cut arrow $a:i\to j$, add an arrow $a^*:\sigma j\to i$.
Composition of paths is written from right to left.  The mesh relation
at $i$, from $\sigma i$ to $i$, is
\begin{equation}\label{IIp4:eq:mesh-relations}
 r_i=\sum_{a:j\to i}aa^*+
                \sum_{a:i\to j}a^*\sigma a=0.
\end{equation}
All sums in this display run over cut arrows.  These all-plus relations
are isomorphic to the usual signed relations: a bipartite sign on the
vertices, followed by scaling the reverse arrows, changes one
convention to the other.

The four choices of cut are as follows.  The function $h:I\to\mathbb Z$
is $\sigma$-invariant and satisfies $h_j=h_i-1$ on each cut arrow.
\begin{enumerate}
\item In type $E_6$, order the vertices as $(I_1,J_1,K_2,O,A,X)$.
The cut arrows are
\[
 I_1\to O,\quad J_1\to A,\quad O\to X,\quad A\to X,\quad K_2\to X.
\]
The involution is $(I_1\ J_1)(O\ A)$ and fixes $K_2,X$.
\item In type $E_7$, there are two copies of the tree
\[
 1\to2\to3\to4\to5\to6,\qquad 3\to7.
\]
Write their vertices $(i,0),(i,1)$; the cut has these arrows in each
copy, and $\sigma(i,0)=(i,1)$.
\item In type $D_n$ with $n$ even, take two copies of
\[
 1\to2\to\cdots\to n-2,\qquad n-2\to n-1,\quad n-2\to n,
\]
and let $\sigma$ exchange the copies.
\item In type $D_n$ with $n$ odd, put $\ell=n-2$.  Take two chains
$(1,\epsilon)\to\cdots\to(\ell,\epsilon)$, $\epsilon=0,1$, and
arrows $(\ell,0)\to f$, $(\ell,1)\to f$.  The involution exchanges
the chains and fixes $f$.  This cut is a tree of type $A_{2\ell+1}$.
\end{enumerate}

\begin{table}[ht]
\centering
\begin{tabular}{c|c}
Type&$\sigma$-invariant cut height\\ \hline
$E_6$&$(0,0,-1,-1,-1,-2)$\\
$E_7$&$(0,-1,-2,-3,-4,-5,-3)$ on each copy\\
$D_n$, $n$ even&$h_i=n-i$ on the chain; $h_{n-1}=h_n=1$\\
$D_n$, $n$ odd&$h_{i,\epsilon}=-i$; $h_f=-\ell-1$
\end{tabular}
\caption{Cut heights.}\label{IIp4:tab:cut-heights}
\end{table}

We use the classification of simple curve modules and their
Auslander--Reiten quivers in \cite{IIp4:DW86,IIp4:KS85}, in the form recorded in
\cite[Theorem~5.9]{IIp4:Skowronski06}.  Geometric mesh standardness is the
identification of the stable Auslander algebra with the corresponding
mesh algebra; see \cite[p.~219]{IIp4:BES12}.  These are inputs over an
algebraically closed field in the stated characteristic range.  The
module labels and the descent to the original finite field are
specified next.

\subsection{Representatives and rank labels}

For $E_6$, put $O=k[[z]]$.  Representatives for the six vertices are
\begin{equation}\label{IIp4:eq:e6-representatives}
\begin{gathered}
 I_1=R+zR,\qquad J_1=R+z^5R,\qquad K_2=R+z^2R,\\
 A=R^2+R(z,-z^2),\\
 X=Re_1+Rz^2e_1+Re_2+R(ze_1+z^2e_2).
\end{gathered}
\end{equation}
Here $e_1,e_2$ are the standard basis vectors of $F(R)^2$.
In the customary labels of \cite[Examples~4.1--4.2 and
Table~2]{IIp4:DFI15}, $(I_1,J_1,K_2,O)$ are $(N_1,M_1,M_2,B)$.
The syzygies are $\Omega I_1=J_1$, $\Omega O=A$, and the other two
vertices are fixed.  The two-generator presentations give
$(R:z)=z^3J_1$, $(R:z^5)=z^3I_1$, and $(R:z^2)=z^4K_2$, proving the
first and third assertions directly.  The kernel of
$R^3\to O$, $(u,v,w)\mapsto u+zv+z^2w$, projects to
$\{(v,w)\in R^2:zv+z^2w\in R\}$.  This lattice is generated by
$g_1=(z^3,0),g_2=(-z^4,z^3),g_3=(0,z^4)$.
Indeed its defining conditions are $v_0=w_0=0$ and $v_4+w_3=0$ in
power-series coefficients.  Modulo $z^6O^2$ these three generators
span all solutions.  Their span also contains $z^6O^2$: the vectors
$z^3g_1,z^4g_1,-z^4g_2+z^3g_3$ are $(z^6,0),(z^7,0),(z^8,0)$,
and $z^3g_2+z^4g_1,z^3g_3,z^4g_3$ are the corresponding vectors
in the second coordinate.  Since $z^6,z^7,z^8$ generate $z^6O$ over
$R$, this proves the claim.  The matrix
$\left(\begin{smallmatrix}-z^4&-z^3\\z^3&0\end{smallmatrix}\right)$
sends $e_1,e_2,(z,-z^2)$ to the second, the negative first, and the
third generators, respectively.  Its determinant is $z^6$, so it
identifies this kernel with $A$.
The explicit module $X$ is the other rank-two class in the
classification. Here is a direct verification. Modulo $z^6O^2$, its
four generators and their $R$-multiples give
\[
 X=\{(a,b)\in O^2:b_1=0,\ a_1=b_2\},
 \qquad a=\sum_{j\geq0}a_jz^j,\quad b=\sum_{j\geq0}b_jz^j.
\]
Indeed, $Re_1+Rz^2e_1$ supplies first-coordinate degrees
$0,2,3,4,5$, and $Re_2$ supplies second-coordinate degrees $0,3,4$.
The fourth generator supplies the coupled degrees $(1,2)$;
its multiple by $z^3$, together with $z^4e_1$, supplies $z^5e_2$.
Both conductor summands $z^6Oe_i$ are already present.
An endomorphism extends to $O^2$, since $OX=O^2$.
Write its matrix as $\begin{pmatrix}a&b\\c&d\end{pmatrix}$.
Applying it to $e_1,e_2,z^2e_1,ze_1+z^2e_2$ and using the displayed
membership conditions gives
\[
c_1=0,\ a_1=c_2,\quad d_1=0,\ b_1=d_2,\quad c_0=0,\quad a_0=d_0.
\]
Its constant matrix therefore has the form
$\begin{pmatrix}\lambda&\mu\\0&\lambda\end{pmatrix}$.
If the endomorphism is idempotent, then $\lambda^2=\lambda$ and
$(2\lambda-1)\mu=0$, so its constant matrix is zero or the identity.
An idempotent in $z\operatorname{Mat}_2(O)$ belongs to
$z^m\operatorname{Mat}_2(O)$ for every $m$, and is zero. Applying this
to the idempotent or its complement proves that $X$ is
indecomposable over every extension of $k$.
The four displayed generators are independent modulo $\mathfrak mX$:
all elements of $\mathfrak mX$ have both coordinates of order at least
three, whereas their degree-zero, degree-one and degree-two
coefficients are independent. Thus $X$ needs four generators.
The same low-degree argument gives three generators for $A$.
The two modules are distinct, and the classified list has exactly
these two rank-two classes.

The stable Auslander--Reiten middle terms, in our vertex order, are
\begin{equation}\label{IIp4:eq:e6-ar-table}
 (A, O, X, I_1\oplus X, J_1\oplus X, K_2\oplus O\oplus A).
\end{equation}
The sequence ending in $J_1$ also has one free middle summand.
Thus these labels give precisely the first cut above.  All modules
are balanced because the curve is irreducible.

For $E_7$ the normalization is
\[
 k[[s]]\times k[[z]],\qquad Y=(0,z^3),\quad Z=(s,-z^2).
\]
Its conductor is $(s^3,z^5)$.  Indeed, modulo this ideal the ring is
spanned by $1,Z,Z^2,Y$; the expressions $YZ$ and $Z^3+Y^2$ produce
$z^5$ on the second branch and $s^3$ on the first.  The images of
$s^2$ and $z^4$ are still coupled, so neither conductor exponent
can be reduced.
The fourteen geometric classes form seven syzygy pairs.  Label the
long-arm endpoint $(6,0)$ by the actual branch module $R/(Y)$, and
choose the other phases along the tree so that the cut arrows preserve
the second coordinate.  This prescription is unique because the tree
has no cycles.  In \cite[Appendix, case $E_7$]{IIp4:CurtoMorrison13}, the
successive tree labels are $2',3',4,3,2,1$, with $2''$ attached to $4$;
the endpoint labelled $1$ has the scalar factorization
$(-Y^2-Z^3,Y)$, whose first image is $R/(Y)$.

Let $E$ be the identity minus the adjacency matrix of the seven-vertex
cut, with source as row and target as column.  The defect matrix is
\begin{equation}\label{IIp4:eq:two-layer-C}
 C=\begin{pmatrix}E&E^t\\E^t&E\end{pmatrix}.
\end{equation}
Put $\delta=(0,0,0,1,0,1,-1)$.  The computations below show that the
left kernel of $C$ is generated by $(\delta,-\delta)$.  Rank difference
between the two branches kills every stable Auslander--Reiten column:
a free middle summand has equal ranks on both branches.  Its value at
$(6,0)=R/(Y)$ is one.  Therefore the actual balanced lattice is
\begin{equation}\label{IIp4:eq:E7-K}
 K=\{(a^0,a^1)\in\mathbb Z^7\oplus\mathbb Z^7:
                        \delta\cdot(a^0-a^1)=0\}.
\end{equation}
This determines the rank condition without a choice of phases for all
fourteen matrix factorizations.

We describe the $D_n$ labels uniformly.  Write $d=n-2$, and set
\[
 A_0=k[[x]],\quad B_0=k[[y,z]]/(z^2-y^d),\qquad
 R\subset A_0\times B_0,\quad x=(x,z),\quad y=(0,y).
\]
For the ranges indicated below, let
\begin{equation}\label{IIp4:eq:D-representatives}
\begin{gathered}
 \mathsf Q_s=k[[y,z/y^s]],\qquad \mathsf P_s=\Omega \mathsf Q_s,\qquad \mathsf P_0=A_0,\\
 \mathsf U_i=R+R(0,z/y^{i-1})=A_0\times_k \mathsf Q_{i-1},\qquad
 \mathsf V_i=\Omega \mathsf U_i\simeq(x,y^i).
\end{gathered}
\end{equation}
The letters $\mathsf U_i,\mathsf V_i$ distinguish these fixed modules from the general
module $X_a=\bigoplus_jT_j^{a_j}$.
For $n=2m$, take $0\le s\le m-2$ and $1\le i\le m-1$;
there are additionally the two branch modules
\[
 D_1=R/(x-y^{m-1}),\quad D_2=R/(x+y^{m-1}),\qquad F_a=\Omega D_a.
\]
The top and bottom labels are
\begin{equation}\label{IIp4:eq:Deven-labels}
\begin{array}{c|cc}
\text{node}&T_{i,0}&T_{i,1}\\ \hline
2s+1&\mathsf Q_s&\mathsf P_s\\
2i&\mathsf V_i&\mathsf U_i\\
n-1&D_1&F_1\\
n&D_2&F_2.
\end{array}
\end{equation}
For $n=2m+1$, take $0\le s\le m-1$ and $1\le i\le m$.
The last pair coincides:
\[
 Z_0=\mathsf U_m\simeq \mathsf V_m,\qquad \Omega Z_0\simeq Z_0.
\]
Indeed, $x^{-1}(x,y^m)=R+R(0,z/y^{m-1})$ because
$z^2=y^{2m-1}$.  Use the odd and even chain labels in
\eqref{IIp4:eq:Deven-labels} for $i\le n-2$, and put $T_f=Z_0$.
The complete classification gives $2n$ nonfree classes for even $n$
and $2n-3$ for odd $n$.

Here is a direct check fixing the arrows between the two layers.
Write $S=k[[y]]$ and $u=z/y^s$.  Since the elements of $R$ supported
on $B_0$ form $yB_0$,
\[
 \operatorname{Hom}_R(\mathsf Q_s,R)\mathsf Q_s
 =y(B_0:\mathsf Q_s)\mathsf Q_s
 =y^{s+1}S\oplus yzS.
\]
For the middle equality, $(B_0:\mathsf Q_s)=y^sS\oplus zS$; multiplication by
$\mathsf Q_s=S\oplus uS$ gives $y^sS\oplus zS$, since $d\ge2s+1$.
Consequently
\begin{equation}\label{IIp4:eq:Q-stable-end}
 \underline{\operatorname{End}}_R(\mathsf Q_s)
       =k[y,u]/(y^{s+1},u^2-y^{d-2s}).
\end{equation}
It has basis $y^j,uy^j$ for $0\le j\le s$ and socle spanned by
$y^su=z$.  Multiplication by $y$ kills only the top two basis vectors;
multiplication by $u$ kills a combination of these only when its
$y^s$ coefficient is zero.  This proves the socle assertion also when
$d-2s=1$.

Auslander--Reiten duality identifies the connecting map of the
Auslander--Reiten triangle ending in $\mathsf Q_s$ with a nonzero socle
endomorphism; it can therefore be multiplication by $x$, restricting
to $z$ on $\mathsf Q_s$.  A presentation has kernel
\[
 \operatorname{im}\Phi_s,\qquad
 \Phi_s=\begin{pmatrix}x&y^{d-s}\\-y^s&-x\end{pmatrix}.
\]
Pushout along multiplication by $x$ gives the actual middle lattice
\begin{align*}
 \operatorname{im}\Phi_s+xR^2
 &=\langle(x,-y^s),(y^{d-s},-x),(x,0),(0,x)\rangle\\
 &=(x,y^{d-s})\oplus(x,y^s)\simeq\mathsf U_{s+1}\oplus(x,y^s).
\end{align*}
The first equality embeds the pushout because $x$ is regular on both
$R$ and $\mathsf Q_s$.  Subtracting the third generator from the first and
adding the fourth to the second proves the second equality.
Multiplication by $x^{-1}$ identifies the first ideal with
$R+R(0,z/y^s)$. For $s>0$ the second ideal is $\mathsf V_s$.
For $s=0$ it is $R$, and the presentation has one redundant free
block; cancellation leaves middle term $\mathsf U_1$.

For even $n$, the stable endomorphism ring of $D_a$ is
$k[y]/(y^m)$: the free-factor ideal is the restriction of
$y(x\pm y^{m-1})$, namely $(2y^m)$.  Its socle is the restriction of
$x$, and the pushout middle term is
\[
 (x\mp y^{m-1})R+xR=(x,y^{m-1})\simeq\mathsf V_{m-1}.
\]
Applying $\Omega$ gives the sequences ending in $\mathsf P_s,F_a$.
Their irreducible arrows, together with $\mathsf V_1=\mathfrak m\to R\to \mathsf U_1$,
are all the arrows in the complete classified quiver.  They give the
cuts above, including the identification of the terminal vertex in
odd type.  This calculation fixes the $\mathsf U/\mathsf V$ order even though their
rank vectors coincide.

For even $n$, order the three branches as $(A_0,B_1,B_2)$, where
$B_1$ and $B_2$ have equations $z=y^{m-1}$ and $z=-y^{m-1}$. The rank
vectors of $\mathsf Q_s,\mathsf P_0,\mathsf P_s$ for $s>0$, and $\mathsf U_i,\mathsf V_i$ are, respectively,
\[
 (0,1,1),\quad(1,0,0),\quad(2,1,1),\quad(1,1,1).
\]
Those of $D_1,D_2$ are $(0,1,0),(0,0,1)$; their syzygies have the
complementary ranks in $(1,1,1)$.  Define the $2\times n$ matrix $\eta$
by its columns:
\begin{equation}\label{IIp4:eq:Deven-eta}
 \eta_i=\begin{cases}
 (-1,-1)^t,&i=1,3,\ldots,n-3,\\
 (0,0)^t,&i=2,4,\ldots,n-2,\\
 (-1,0)^t,&i=n-1,\\
 (0,-1)^t,&i=n.
 \end{cases}
\end{equation}
These are exactly rank on $A_0$ minus rank on each of the other two
branches.  Thus
\begin{equation}\label{IIp4:eq:Deven-K}
 K=\{(a^0,a^1):\eta(a^0-a^1)=0\},\qquad \operatorname{rank}K=2n-2.
\end{equation}
Its matrix $C$ is \eqref{IIp4:eq:two-layer-C}, with the $D_n$ cut defining $E$.

For odd $n$, the corresponding ranks on $(A_0,B_0)$ are
$(0,1),(1,0),(2,1),(1,1)$.  With
$\eta=(1,0,1,\ldots,0,1)\in\mathbb Z^{\ell}$ and
$\kappa=(-\eta,\eta,0)$, one obtains
\begin{equation}\label{IIp4:eq:Dodd-K-C}
 K=\ker\kappa,\qquad
 C=\begin{pmatrix}
 E&E^t&-e_\ell\\E^t&E&-e_\ell\\-e_\ell^t&-e_\ell^t&2
 \end{pmatrix},\qquad \operatorname{rank}K=2\ell.
\end{equation}
Here $E=1-\operatorname{Adj}(1\to\cdots\to\ell)$ and $e_\ell$ is the
last standard column vector.  All the lattices $K$ just displayed are
saturated, and their nonnegative cones are precisely the multiplicity
vectors of balanced modules.  The all-ones vector belongs to each
cone and is strictly positive.

\subsection{Descent of the modules and the mesh}

\begin{proposition}\label{IIp4:prop:mesh-model}
Over every allowed finite field, the $T_i$ are absolutely
indecomposable, their residue endomorphism division rings are $k$,
and every stable module is a direct sum of them.  The algebra
$\Gamma$ is the split mesh algebra \eqref{IIp4:eq:mesh-relations} of the
specified cut.  Its indecomposable right projective
$P_i=\underline{\operatorname{Hom}}_R(T,T_i)$ is also the injective
hull of the simple at $i$.
\end{proposition}
\begin{proof}
We first descend the classified geometric modules.  Normalize a
lattice of multirank $\boldsymbol r$ so that its normalization span is
$\widetilde R^{\boldsymbol r}$.  If $\mathfrak c$ is the conductor,
then
\[
 \mathfrak c\widetilde R^{\boldsymbol r}
                       \subset M\subset\widetilde R^{\boldsymbol r}.
\]
Thus it is specified by a subspace in the finite-dimensional space
$\widetilde R^{\boldsymbol r}/\mathfrak c\widetilde R^{\boldsymbol r}$,
stable under the finite algebra $R/\mathfrak c$.  Isomorphisms are
exactly the orbits of
\[
 G=\prod_b\operatorname{GL}_{r_b}
                         (\widetilde R_b/\mathfrak c_b).
\]
An isomorphism of $R$-lattices extends uniquely over the total ring of
fractions and preserves the normalization span, which proves this
assertion.  Every invertible truncated matrix lifts to an invertible
matrix over the corresponding power series ring.

Frobenius fixes each geometric indecomposable class.  For $E_6$, it
fixes the normalization $O$, commutes with $\Omega$, and preserves the
oriented stable quiver.  The vertex $X$ has the unique largest total number of incident
arrows, $K_2$ is its terminal neighbor, and fixing $O$ and $A=\Omega O$
then fixes $I_1,J_1$ by arrow direction.  For $E_7$, the underlying
seven-node tree has three distinct arm lengths, so every $\sigma$-orbit
is fixed.  A phase change at one endpoint of an edge forces the same
phase change at the other, since the cut arrows join equal phases.
The rational branch module at $(6,0)$ fixes the phase everywhere.
For even $D_n$, the three rational branch modules $\mathsf P_0,D_1,D_2$ fix
the three ends of the tree, including the case $D_4$; these determine
all vertices and the layer phase.  For odd $D_n$, the fixed vertex
and the rational module $\mathsf Q_0=B_0$ fix the two chains.  This proves
Frobenius invariance of all classes in every case.

A Frobenius-stable geometric $G$-orbit contains a rational point.
Indeed, if $F(M)=gM$, Lang's theorem \cite{IIp4:Lang56} in the connected group $G$ gives
$h$ with $h^{-1}F(h)=g^{-1}$, and then $hM$ is Frobenius-fixed.
For uniqueness of its form, the stabilizer of a normalized lattice
is $H=\mathcal E^\times$, where $\mathcal E$ is the finite-dimensional
algebra of truncated matrices preserving its subspace.  This is a
nonempty open subset of the vector space $\mathcal E$, hence smooth
and geometrically connected.  Lang's theorem makes every $H$-torsor
over $k$ trivial.  It follows that all geometric direct sums have a
unique rational form.  In particular the descended indecomposables
are absolutely indecomposable.  Their residue division algebras are
$k$, since a finite extension residue field would split into more
than one simple factor after extending to $\bar k$.

We next descend the geometric mesh isomorphism.  Consider
vertex-preserving automorphisms of the split mesh algebra.  Each
arrow space in $\operatorname{rad}\Gamma/
\operatorname{rad}^2\Gamma$ is one-dimensional.  Let $x_a,y_a$ be the
scales on a cut arrow $a:i\to j$ and its reverse.  If $\mu_i$ is the
common scale of the quadratic terms in $r_i$, the equations are
\begin{equation}\label{IIp4:eq:mesh-scaling}
 \mu_j=x_ay_a,\qquad \mu_i=x_{\sigma a}y_a.
\end{equation}
For a connected cut choose a $\sigma$-fixed root.  Choose $\mu$ at
that root and all $x_a$ freely.  Along each tree edge set
$\mu_j/\mu_i=x_a/x_{\sigma a}$ and then $y_a=\mu_j/x_a$.
The absence of cycles makes this unique.  The relation
$\mu_i\mu_{\sigma i}=\mu_{\rm root}^2$ follows along the unique path
from the root, so the equations for $\sigma a$ are satisfied as well.
For two components exchanged by $\sigma$, choose the two root values
freely and the same construction works, with their product in place
of $\mu_{\rm root}^2$.  Thus the group of linear arrow scales is a
split torus.

An automorphism inducing the identity on the arrows has the form
$a\mapsto a+\sum_{d\ge2}f_{a,d}$, with $f_{a,d}$ homogeneous of path
degree $d$.  Conjugation by path-degree scaling changes this to
$a\mapsto a+\sum_{d\ge2}u^{d-1}f_{a,d}$.  Since the algebra is finite
dimensional and graded, this is defined also at $u=0$, where it is
the identity.  The same formula for the inverse shows that every
member remains an automorphism.  This contracts the kernel to the
identity, proving its geometric connectedness.  The full
vertex-preserving automorphism group is therefore connected.
The geometric isomorphisms between the actual algebra and this mesh,
with all vertices fixed, form a torsor under that group.  Lang's
theorem, applied to its reduced group over the perfect field $k$,
gives an isomorphism over $k$.

Let $\tau$ be the Auslander--Reiten translation. The Nakayama
permutation of the stable representables is $\Omega^{-1}\tau$ by
Auslander--Reiten duality. Here $\tau=\Omega$ because the singularities
are one-dimensional and Gorenstein; see
\cite[Theorems~5.12(2) and~5.14]{IIp4:Skowronski06}.  Over the algebraic
closure each $P_i$ is therefore the injective hull with socle the
simple $i$.  Injectivity and this socle description descend under
field extension.  They give the last assertion over $k$.
\end{proof}

\subsection{Integral surjectivity of the defect matrix}

For every type, the column $Ce_j$ is
$e_j+e_{\sigma j}-[E_j]_{\rm st}$, where $E_j$ is the actual
Auslander--Reiten middle term.  Equivalently,
\[
 C=1+\sigma-\operatorname{Adj}(\Gamma),\qquad
 C^t=\sigma C=C\sigma.
\]
Here $\operatorname{Adj}(\Gamma)$ means the adjacency matrix of the
mesh quiver, with arrow source as row and target as column.
The matrix $C$ is intrinsic to the stable quiver. In type $E_6$ it is
\begin{equation}\label{IIp4:eq:E6-C}
 C=\begin{pmatrix}
1&1&0&-1&0&0\\1&1&0&0&-1&0\\0&0&2&0&0&-1\\
0&-1&0&1&1&-1\\-1&0&0&1&1&-1\\0&0&-1&-1&-1&2
\end{pmatrix},\qquad K=\mathbb Z^6.
\end{equation}
The other matrices and lattices are
\eqref{IIp4:eq:two-layer-C}--\eqref{IIp4:eq:Dodd-K-C}.

\begin{proposition}\label{IIp4:prop:balanced-lattice}
For all the specified curves,
\begin{equation}\label{IIp4:eq:C-surjective}
 C\mathbb Z^I=K.
\end{equation}
In the singular cases, deleting respectively the top coordinate $4$
for $E_7$, the two top forks for even $D_n$, and the first top coordinate
for odd $D_n$ gives a unimodular principal submatrix of $C$.
\end{proposition}
\begin{proof}
For $E_6$ the negative inverse is the integral matrix
\[
 \mathsf B=\begin{pmatrix}
-1&-1&-1&-2&-1&-2\\-1&-1&-1&-1&-2&-2\\
-1&-1&-2&-2&-2&-3\\-1&-2&-2&-3&-3&-4\\
-2&-1&-2&-3&-3&-4\\-2&-2&-3&-4&-4&-6
\end{pmatrix}.
\]
Writing its columns as $\mathsf B_1,\ldots,\mathsf B_6$, multiplication by the six
columns of \eqref{IIp4:eq:E6-C} gives, in order,
\[
 \mathsf B_1+\mathsf B_2-\mathsf B_5=-e_1,\quad \mathsf B_1+\mathsf B_2-\mathsf B_4=-e_2,\quad
 2\mathsf B_3-\mathsf B_6=-e_3,
\]
\[
 -\mathsf B_1+\mathsf B_4+\mathsf B_5-\mathsf B_6=-e_4,\quad
 -\mathsf B_2+\mathsf B_4+\mathsf B_5-\mathsf B_6=-e_5,\quad
 -\mathsf B_3-\mathsf B_4-\mathsf B_5+2\mathsf B_6=-e_6.
\]
Thus $\mathsf BC=-1$, proving the assertion.

For a two-layer cut write
$\mathsf A=E+E^t$ and $\mathsf T=E-E^t$.
Given $a=(a^0,a^1)$, introduce
\[
 s=a^0+a^1,\quad u=a^0-a^1,\qquad
 p=v^0+v^1,\quad d=v^0-v^1.
\]
The equation $Cv=a$ becomes
\begin{equation}\label{IIp4:eq:sum-difference}
 \mathsf A p=s,\qquad \mathsf T d=u.
\end{equation}
We solve these equations integrally with a fixed zero-coordinate
condition, and then show that $p\equiv d\pmod2$.

In type $E_7$, $\mathsf T\delta=0$.  Delete its fourth row and column.
The remaining graph is the disjoint union of the path $1-2-3-7$ and
the edge $5-6$.  The determinant of an even skew path is one: expansion
at its end gives the recurrence $D_{2r}=D_{2r-2}$ with $D_0=1$.
Thus this principal minor is unimodular, and the integral and mod-two
kernels of $\mathsf T$ are generated by $\delta$.  The symmetric
matrix $\mathsf A$ is the $E_7$ Cartan matrix.  A path Cartan matrix
of size $r$ has determinant $r+1$, by the recurrence
$D_r=2D_{r-1}-D_{r-2}$, and its end inverse entry is $r/(r+1)$ by
cofactors.  Eliminating the three arms of lengths $2,3,1$ therefore
 gives
\[
 \det\mathsf A=3\cdot4\cdot2
             \left(2-\frac23-\frac34-\frac12\right)=2.
\]
Since $\mathsf A\equiv\mathsf T\pmod2$,
$\mathsf A\mathbb Z^7$ is contained in
$\{s:\delta\cdot s\equiv0\pmod2\}$.  Both have index two, so they
are equal.  Balance gives $\delta\cdot u=0$, hence
$\delta\cdot s\equiv0\pmod2$, and the first equation of
\eqref{IIp4:eq:sum-difference} has an integer solution $p$.
Fix $d_4=-p_4$.  The deleted unimodular minor gives a unique integral
solution for the remaining coordinates of the second equation.
The residual in the omitted row is zero because it is killed by
$\delta^t$ and $\delta_4=1$.  Modulo two,
$\mathsf T(p-d)=0$, and $(p-d)_4=2p_4=0$.  The description of the
mod-two kernel gives $p\equiv d$.  Thus
$v^0=(p+d)/2$, $v^1=(p-d)/2$ are integral and $v^0_4=0$.
The kernels just computed give uniqueness.  They also show that the
left and right kernels of $C$ are generated by $(\delta,-\delta)$,
as used in \eqref{IIp4:eq:E7-K}.

For even $D_n$, put $\ell=n-2$, which is even.  The skew equations are
\[
 -d_2=u_1,\qquad d_{i-1}-d_{i+1}=u_i\ (2\le i<\ell),\qquad
 d_{\ell-1}-d_{n-1}-d_n=u_\ell,
\]
\[
 d_\ell=u_{n-1}=u_n.
\]
For zero right side, all even chain coordinates vanish, all odd ones
are equal to the sum of the two fork coordinates, and the forks are
free.  This proves
$\ker\mathsf T=\operatorname{im}\eta^t$ over both $\mathbb Z$ and
$\mathbb F_2$.  The Cartan determinant is four: eliminating the two
terminal diagonal entries $2$ leaves a path with last diagonal entry
$1$; its determinant is one by the same two-term recurrence, and the
two eliminated entries contribute $4$.
Consequently
\[
 \mathsf A\mathbb Z^n=\{s:\eta s\equiv0\pmod2\}.
\]
The inclusion follows from $\mathsf A\equiv\mathsf T$; the two
independent parity conditions and $\det\mathsf A=4$ give equality.
Balance makes $\eta s$ even, so $p$ in \eqref{IIp4:eq:sum-difference} is
integral.  Fix $d_{n-1}=-p_{n-1}$ and $d_n=-p_n$.
Set $d_\ell=u_{n-1}$ and
$d_{\ell-1}=u_\ell+d_{n-1}+d_n$, and recurse to the left by
$d_{i-1}=u_i+d_{i+1}$.  The two remaining consistency conditions are
$u_{n-1}=u_n$ and $-d_2=u_1$.  Indeed the latter says
$u_1+u_3+\cdots+u_{\ell-1}+u_{n-1}=0$; together they are exactly
$\eta u=0$.  Thus $d$ is integral.  Modulo two $p-d$ is in
$\ker\mathsf T$, and both its fork coordinates vanish.  The two
kernel generators have an invertible fork-coordinate matrix, so
$p\equiv d$.  Again $v^0=(p+d)/2$, $v^1=(p-d)/2$ give the unique
integer solution with the top forks zero.

For odd $D_n$, $\ell=n-2$ is odd.  Write
$a=(a^0,a^1,a_f)$ and use $s,u,p,d$ as above, with $z=v_f$.
Equation \eqref{IIp4:eq:Dodd-K-C} is equivalent to
\begin{equation}\label{IIp4:eq:Dodd-system}
 \mathsf A p-2e_\ell z=s,\qquad \mathsf T d=u,\qquad
                    -p_\ell+2z=a_f.
\end{equation}
Let $\mathsf U=\mathsf A-e_\ell e_\ell^t$.  Elimination gives
\[
 \mathsf U p=s+a_fe_\ell,\qquad
                     (\mathsf U^{-1})_{ij}=\min(i,j).
\]
For the inverse formula, an interior row takes the second difference
of $\min(i,j)$, the first row uses $2\min(1,j)-\min(2,j)$, and the
last row takes $\min(\ell,j)-\min(\ell-1,j)$.  These expressions give
one on the matching diagonal and zero elsewhere.  Thus $p$ is
integral.  Moreover
\[
 p_\ell+a_f=\sum_{j=1}^{\ell}j s_j+(\ell+1)a_f
\]
is even, since $\ell$ is odd and $\eta\cdot s\equiv\eta\cdot u=0$.
Hence $z=(p_\ell+a_f)/2$ is integral.
The skew path equations are
$-d_2=u_1$, $d_{i-1}-d_{i+1}=u_i$, $d_{\ell-1}=u_\ell$.
Their sole consistency condition is $\eta\cdot u=0$; their kernel is
$\mathbb Z\eta$.  Fixing $d_1=-p_1$ gives a unique integral solution.
Modulo two, \eqref{IIp4:eq:Dodd-system} gives $\mathsf Tp\equiv u$.
The kernel modulo two is generated by $\eta$, whose first entry is
one; since $(p-d)_1=2p_1=0$, we have $p\equiv d$.
The formulas for $v^0,v^1,z$ give the unique integral solution with
$v^0_1=0$.

In each singular case, the deleted charge coordinates form a
unimodular matrix: respectively $(1)$, $-1_2$, and $(-1)$.
Projection onto the remaining coordinate set $F$ therefore identifies
$K$ with $\mathbb Z^F$.  The unique solutions just constructed say
that the map $C$ restricted to columns in $F$ is an integral
isomorphism onto $K$.  In these coordinates its matrix is $C[F,F]$,
which proves its unimodularity and \eqref{IIp4:eq:C-surjective}.
\end{proof}

\subsection{The native form and a finite height}

For $a\in K_+=K\cap\mathbb N^I$, write
$X_a=\bigoplus_iT_i^{a_i}$, and $L_a=L_{X_a}$.  The additive form \eqref{IIp4:eq:native-b} extends to $K$,
since every element of $K$ is a difference of nonnegative balanced
vectors: add a sufficiently large multiple of the all-ones vector.

\begin{proposition}\label{IIp4:prop:ar-pairing}
The native form is integral and unimodular on $K$.  For every
$a\in K$ and every ambient vector $v\in\mathbb Z^I$,
\begin{equation}\label{IIp4:eq:ar-pairings}
 b(a,Cv)=-a\cdot v,\qquad b(Cv,a)=-(\sigma v)\cdot a.
\end{equation}
These identities uniquely determine $b$.
\end{proposition}
\begin{proof}
Take the actual Auslander--Reiten sequence
$0\to\Omega T_j\to E_j\to T_j\to0$.  Add the split sequences
$0\to T_j\xrightarrow{1}T_j\to0\to0$ and
$0\to0\to\Omega T_j\xrightarrow{1}\Omega T_j\to0$.
Both ends are now $T_j\oplus\Omega T_j$, which is balanced by a
free presentation of $T_j$.  The middle is balanced as well.
For the probe $X_a$, the Hom connecting image has dimension $a_j$:
the almost-split property kills all indecomposable summands other
than $T_j$, and its cokernel on $T_j$ is
$\operatorname{End}(T_j)/\operatorname{rad}=k$.
Lemma~\ref{IIp4:lem:covolume-defect} gives
$b(a,Ce_j)=-a_j$.  Additivity extends this to the first identity in
\eqref{IIp4:eq:ar-pairings} on $K$.

Write $a=Cw$ using Proposition~\ref{IIp4:prop:balanced-lattice}.  Then
\[
 b(Cv,a)=b(Cv,Cw)=-(Cv)\cdot w
             =-v^tC^tw=-(\sigma v)\cdot a.
\]
The columns of $C$ generate $K$, proving uniqueness.  Nondegeneracy
also follows: if $b(a,Cv)=0$ for every $v$, then $a=0$.
For unimodularity, let $P$ be the integral basis matrix of $K$ whose
remaining-coordinate submatrix $P[F,:]$ is the identity, with $F$
as in the preceding proof.  Put $M=C[F,F]$.  Its columns satisfy
$C[:,F]=PM$. Let $b(P,P)$ be the matrix whose entry $(i,j)$ is the
pairing of the $i$th and $j$th columns of $P$.
Equation~\eqref{IIp4:eq:ar-pairings} gives
$b(P,P)M=-1$.  Thus $b(P,P)=-M^{-1}$ is unimodular.
For $E_6$, take $F=I$ and use the displayed matrix $\mathsf B$.
\end{proof}

Set $\Lambda(a,c)=b(a,c)-b(c,a)$.  This pairing is defined on $K$.
\begin{corollary}\label{IIp4:cor:intrinsic-phases}
For $w\in K$ and $v,z\in\mathbb Z^I$,
\begin{align}
 \Lambda(w,Cv)&=w\cdot(\sigma-1)v,
 &\Lambda(Cv,w)&=v\cdot(1-\sigma)w,\label{IIp4:eq:intrinsic-Lambda}\\
 \Lambda(Cv,Cz)&=v^t(C-C^t)z.\label{IIp4:eq:intrinsic-Lambda-C}
\end{align}
Furthermore, if
\begin{equation}\label{IIp4:eq:dimension-form}
 d(v,w)=(w+\sigma w)\cdot v-v^tCv,
\end{equation}
then
\begin{equation}\label{IIp4:eq:quadratic-phase}
 b(w-Cv,w-Cv)-b(w,w)=d(v,w).
\end{equation}
\end{corollary}
\begin{proof}
Subtract the two identities in \eqref{IIp4:eq:ar-pairings} to get
\eqref{IIp4:eq:intrinsic-Lambda}.  Taking $w=Cz$ and using
$C^t=\sigma C$ gives \eqref{IIp4:eq:intrinsic-Lambda-C}.
Expand the left side of \eqref{IIp4:eq:quadratic-phase}; the two mixed
terms are $w\cdot v$ and $(\sigma v)\cdot w$, and
$b(Cv,Cv)=-(Cv)\cdot v=-v^tCv$.
\end{proof}

\begin{lemma}\label{IIp4:lem:positive-height}
There is a positive integral row $\lambda$ such that
$\lambda C=2\boldsymbol1^t$.  One may take
\begin{equation}\label{IIp4:eq:positive-lambda}
\begin{array}{c|l}
E_6&(16,16,22,30,30,42)\\
E_7&(34,66,96,75,52,27,49)\text{ on each copy}\\
D_n,\ n\text{ even}&\lambda_i=i(2n-1-i)\ (i\le n-2),\quad
                 \lambda_{n-1}=\lambda_n=n(n-1)/2\text{ on each copy}\\
D_n,\ n\text{ odd}&\lambda_{i,\epsilon}=i(2\ell+2-i),\quad
                                     \lambda_f=(\ell+1)^2.
\end{array}
\end{equation}
Define $\operatorname{ht}(a)=\lambda a$. For every real $H$, the set
$\{a\in K_+:\operatorname{ht}(a)\leq H\}$ is finite, and
$\operatorname{ht}(a-Cv)=\operatorname{ht}(a)-2\sum_iv_i$.
\end{lemma}
\begin{proof}
For $E_6$, multiplying the displayed row by the columns of
\eqref{IIp4:eq:E6-C} gives
$(16+16-30,16+16-30,44-42,-16+60-42,-16+60-42,-22-60+84)$,
whose entries are two.  In $E_7$, the seven Cartan row equations are
\[
 68-66=2,\quad132-34-96=2,\quad192-66-75-49=2,
\]
\[
 150-96-52=2,\quad104-75-27=2,\quad54-52=2,\quad98-96=2.
\]
For even $D_n$, the interior chain equations are the second
differences of $i(2n-1-i)$ and equal two.  The first is
$2(2n-2)-(4n-6)=2$; the fork equation is
$n(n-1)-(n-2)(n+1)=2$; and the branching equation is
$2(n-2)(n+1)-(n-3)(n+2)-n(n-1)=2$.
For odd $D_n$, the same second-difference calculation applies.
The last chain equation is
$2\ell(\ell+2)-(\ell-1)(\ell+3)-(\ell+1)^2=2$, and the fixed-vertex
equation is $2(\ell+1)^2-2\ell(\ell+2)=2$.
All displayed entries are positive.  The height formula follows by
multiplication, and the set of nonnegative labels of bounded height
is finite because each coordinate of $\lambda$ is positive.
\end{proof}

\section{Point counts and faithful characters}\label{IIp4:sec:counting}

\subsection{Images of extension maps}

Fix an allowed finite field $k=\mathbb F_q$. Let $\Sigma=\Omega^{-1}$
be the suspension of the stable category. Since $\Omega^2\simeq1$,
we have $\Sigma X_a\simeq X_{\sigma a}$ stably. Write
\[
 P_a=\underline{\operatorname{Hom}}_R(T,X_a),
 \qquad I_a^{\mathrm r}=P_{\sigma a},
 \qquad a\in K_+.
\]
These are right $\Gamma$-modules. By Proposition~\ref{IIp4:prop:mesh-model},
$P_i$ is the injective envelope of the simple module at $i$.
Consequently, $I_a^{\mathrm r}$ has socle multiplicity $\sigma a$.
The additive Yoneda equivalence and the stable-category description of
extensions give
\begin{equation}\label{IIp4:eq:extension-maps}
 \operatorname{Ext}^1_R(X_a,X_b)
 =\underline{\operatorname{Hom}}_R(X_a,\Sigma X_b)
 \simeq\operatorname{Hom}_{\Gamma}(P_a,I_b^{\mathrm r}).
\end{equation}

\begin{lemma}\label{IIp4:lem:image-middle}
Let an extension in \eqref{IIp4:eq:extension-maps} have image $U$, with
$\dim U=v$. Its stable middle term has multiplicity
\begin{equation}\label{IIp4:eq:image-middle}
 c=a+b-Cv.
\end{equation}
\end{lemma}

\begin{proof}
Represent the class by $0\to X_b\to E\to X_a\to0$ and let $X_c$ be
$E$ with its free summand removed. For $x\in K_+$, the connecting map
\[
 \operatorname{Hom}_R(X_x,X_a)\longrightarrow
 \operatorname{Ext}^1_R(X_x,X_b)
\]
is composition with the extension morphism. Maps through a free module
are killed. Under Yoneda its image is
$\operatorname{Hom}_{\Gamma}(P_x,U)$, because $P_x$ is projective.
Its dimension is $x\cdot v$. Lemma~\ref{IIp4:lem:covolume-defect} and
Proposition~\ref{IIp4:prop:ar-pairing} therefore give
\[
 b(x,c-a-b)=x\cdot v=-b(x,Cv).
\]
The cone $K_+$ generates $K$: add a sufficiently large multiple of the
strictly positive vector $\mathbf1\in K_+$ to any element of $K$.
The displayed equality thus holds for every $x\in K$.
Nondegeneracy of $b$ on $K$ proves \eqref{IIp4:eq:image-middle}.
\end{proof}

For a finite-dimensional right module $U$, let $\operatorname{top}U$
denote $U/U\operatorname{rad}\Gamma$. If $\dim U=v$ and
$\dim\operatorname{top}U=r$, projectivity and Nakayama's lemma give
\begin{equation}\label{IIp4:eq:surjection-count}
 \#\operatorname{Surj}_{\Gamma}(P_a,U)
 =q^{a\cdot(v-r)}
   \prod_{i\in I}\prod_{j=0}^{r_i-1}(q^{a_i}-q^j).
\end{equation}
Indeed, $\operatorname{Hom}_{\Gamma}(P_a,U)$ has dimension $a\cdot v$.
Its surjection onto
$\operatorname{Hom}_{\Gamma}(P_a,\operatorname{top}U)$ has kernel of
dimension $a\cdot(v-r)$. At vertex $i$, a map to the top is surjective
precisely when the corresponding $r_i\times a_i$ matrix has full row
rank. Choosing its rows successively gives the product in
\eqref{IIp4:eq:surjection-count}. If $r_i>a_i$, that product contains a zero
factor, as required.

Let $N_{b,v,r}(q)$ be the number of submodules of $I_b^{\mathrm r}$
with dimension $v$ and top dimension $r$, and put
\begin{equation}\label{IIp4:eq:stiefel-polynomial}
 F_{b,v}(\mathbf x;q)
 =\sum_r N_{b,v,r}(q)
   \prod_{i\in I}\prod_{j=0}^{r_i-1}(1-q^j x_i).
\end{equation}
For fixed $b$, this is a finite family of polynomials, since
$0\leq v\leq\dim I_b^{\mathrm r}$. Equations
\eqref{IIp4:eq:image-middle}--\eqref{IIp4:eq:stiefel-polynomial} and
Proposition~\ref{IIp4:prop:native-operators} imply
\begin{equation}\label{IIp4:eq:native-stiefel}
 L_aL_b
 =\sum_v q^{b(a,b-Cv)}F_{b,v}(q^{-a};q)L_{a+b-Cv},
 \qquad q^{-a}=(q^{-a_i})_{i\in I}.
\end{equation}
An index with a negative coordinate contributes zero by
\eqref{IIp4:eq:surjection-count}. Also
\begin{equation}\label{IIp4:eq:stiefel-constant}
 F_{b,v}(\mathbf0;q)=\#\operatorname{Gr}_v(I_b^{\mathrm r}),
\end{equation}
where $\operatorname{Gr}_v$ denotes the variety of submodules of
dimension vector $v$.

\subsection{The fixed-field character}

Let $\mathcal T_q$ be the $\mathbb Q$-vector space with basis
$\{Y^u:u\in K\}$ and multiplication
\[
 Y^uY^z=q^{b(u,z)}Y^{u+z}.
\]
Bilinearity of $b$ proves associativity. Define
\begin{equation}\label{IIp4:eq:fixed-character}
 \Psi_q(L_b)=\sum_v\#\operatorname{Gr}_v(I_b^{\mathrm r})Y^{b-Cv}.
\end{equation}

\begin{proposition}\label{IIp4:prop:fixed-character}
The map $\Psi_q$ is an injective algebra homomorphism.
\end{proposition}

\begin{proof}
Fix $b,c\in K_+$ and compare $(L_aL_b)L_c$ with $L_a(L_bL_c)$,
using \eqref{IIp4:eq:native-stiefel}. Set $a=N\mathbf1$. In the first
product write
\[
 \beta=b-Cv,\qquad \gamma=c-Cw,\qquad \delta=\beta+\gamma.
\]
The possible $v$ and $w$ are bounded by the dimensions of
$I_b^{\mathrm r}$ and $I_c^{\mathrm r}$. Thus the possible shifts
$\beta,\gamma,\delta$ form finite sets independent of $N$.
The product $L_bL_c$ has finitely many middle terms; each of their
characters also has finite support. For sufficiently large $N$, every
index $a$ plus one of these fixed shifts is nonnegative. All of them
belong to $K$.

For a fixed $\delta$, divide the coefficient of $L_{a+\delta}$ by
$q^{b(a,\delta)}$. On the first side a pair $(v,w)$ contributes
\[
 q^{b(\beta,\gamma)}
 F_{b,v}(q^{-a};q)F_{c,w}(q^{-a-\beta};q).
\]
As $N\to\infty$, both arguments tend coordinatewise to zero.
The sums are finite, so their limits may be taken term by term.
By \eqref{IIp4:eq:stiefel-constant}, the resulting identity is exactly
the coefficient of $Y^\delta$ in
$\Psi_q(L_b)\Psi_q(L_c)=\Psi_q(L_bL_c)$.

Let $\operatorname{ht}(u)=\lambda\cdot u$, with $\lambda$ from
Lemma~\ref{IIp4:lem:positive-height}. Since
\[
 \operatorname{ht}(b-Cv)=\operatorname{ht}(b)-2|v|,
 \qquad |v|=\sum_i v_i,
\]
the unique term of greatest height in $\Psi_q(L_b)$ is $Y^b$, with
coefficient one. In a finite nonzero linear combination of the $L_b$,
choose the greatest height of a label having nonzero coefficient.
The corresponding distinct monomials $Y^b$ cannot cancel. This proves
injectivity.
\end{proof}

\subsection{Framed models and uniform point counts}

We now work with left $\Gamma$-modules. Let $I_w$ be the injective
module with socle multiplicity $w\in\mathbb N^I$. Fix vector spaces
$V_i,W_i$ of dimensions $v_i,w_i$. The left framed representation
space has arrows $B_a:V_i\to V_j$ for $a:i\to j$, and maps
\[
 j_i:V_i\longrightarrow W_i,
 \qquad \alpha_i:W_i\longrightarrow V_{\sigma i}.
\]
Its relations are
\begin{equation}\label{IIp4:eq:left-framed-relations}
 r_i^{\mathrm{sgn}}(B)+\alpha_{\sigma i}j_{\sigma i}=0:
 V_{\sigma i}\longrightarrow V_i,
\end{equation}
where $r_i^{\mathrm{sgn}}$ is the incoming mesh sum minus the outgoing
mesh sum. To pass from \eqref{IIp4:eq:mesh-relations} to this presentation,
multiply the reverse of a cut arrow $a:i\to j$ by $(-1)^{h_j}$ and
multiply $\alpha_{\sigma i}$ by $(-1)^{h_i}$. Each all-plus framed
relation becomes $(-1)^{h_i}$ times the displayed signed relation.
We identify the corresponding module varieties by this change of
coordinates. Stability means that
$\ker j=\bigoplus_i\ker j_i$ contains no nonzero $B$-invariant
subspace. The quotient by $\prod_i\operatorname{GL}(V_i)$ is denoted
$\mathfrak M(v,w)$, and its projective morphism to the affine GIT
quotient is denoted by $\pi$; see \cite[\S4.1, Remark~4.2]{IIp4:Mozgovoy2021}. Write
$\mathcal L(v,w)=\pi^{-1}(0)$.

The following statement supplies both the arithmetic polynomial and
its complex cohomological interpretation. All varieties in its
point-count assertion use the split mesh equations.

\begin{theorem}\label{IIp4:thm:counting}
For every $w,v\in\mathbb N^I$ there is a polynomial
$P_{w,v}(Q)\in\mathbb N[Q]$ such that, over every allowed finite field,
\begin{equation}\label{IIp4:eq:count-poincare}
 \#\operatorname{Gr}_v(I_w)(\mathbb F_q)=P_{w,v}(q).
\end{equation}
Over $\mathbb C$, there is an isomorphism of reduced varieties
$\mathcal L(v,w)\simeq\operatorname{Gr}_v(I_w)$, its odd cohomology
vanishes, and
\[
 P_{w,v}(Q)=\sum_{r\geq0}
 \dim H^{2r}(\mathcal L(v,w),\mathbb Q)Q^r.
\]
The same point-count statement holds for right injectives.
\end{theorem}

\begin{proof}
We give the finite-field construction first. Vector-space duality
turns a submodule of an injective into a quotient of a projective,
and replaces the mesh algebra by its opposite. The opposite has the
same type of cut and translation. It is therefore enough to treat
the generated framed model, with arrows $B_a$, maps
\[
 a_i:W_i\longrightarrow V_i,
 \qquad \beta_i:V_{\sigma i}\longrightarrow W_i,
\]
and relations
\begin{equation}\label{IIp4:eq:generated-moment}
 \mu_i=\sum_{a:j\to i}\varepsilon(a)B_aB_{p(a)}+a_i\beta_i=0.
\end{equation}
Here $p(a):\sigma i\to j$ is the paired arrow, and
$\varepsilon(a)=1$ on cut arrows and $-1$ on their partners.
The stability condition is that the images of the $a_i$ generate
$V$ under the arrows. Denote this quotient by $\mathfrak N(v,w)$.
This is the generated form of the translation-quiver construction
of \cite[\S4.3]{IIp4:Mozgovoy2021}.

\smallskip\noindent
\emph{The quotient and its zero fibre.}
An automorphism commuting with all $B_a$ and fixing all $a_i$ fixes
every vector obtained by applying a path to a framing vector.
Generation therefore makes its stabilizer trivial. This argument
works with coefficients in any algebra over the ground field, and
proves triviality of the stabilizer group scheme.
At each vertex, choose a basis from path images of framing vectors.
The nonvanishing of the corresponding determinants defines an open
set on which there is a unique change of basis normalizing these
columns. These open sets give quotient charts and tautological
bundles over the ground field. Path lengths at most $|v|$ suffice:
the successive spans of paths of length at most $r$ either stabilize,
and then generate the whole representation, or increase in total
dimension. Thus finitely many such charts cover the quotient.

The trace dual of the differential of $\mu$ consists of matrices
$\xi_i:V_i\to V_{\sigma i}$. Varying an arrow in
\eqref{IIp4:eq:generated-moment} gives
$\xi_jB_a=B_{\sigma a}\xi_i$; varying $\beta_i$ gives
$\xi_i a_i=0$. Varying $a_i$ gives the additional equation
$\beta_i\xi_i=0$. The first two equations imply that every
$\xi_i$ kills all generating path images, so $\xi=0$.
The trace pairing between rectangular matrix spaces is nondegenerate
over every field. Hence $d\mu$ is surjective, and the stable relation
space and its quotient are smooth over the ground field. Their
dimension is
\begin{equation}\label{IIp4:eq:dimension-framed}
 d(v,w)=(w+\sigma w)\cdot v-v^TCv.
\end{equation}
Indeed, subtract from the dimension of the arrow and framing spaces
the dimensions $\sum_i v_i^2$ of the gauge group and
$\sum_i v_{\sigma i}v_i$ of the relation space. Using
$C=I+\sigma-\operatorname{Adj}$ gives
\eqref{IIp4:eq:dimension-framed}. The same formula holds for the dual
left stable model.

Let $\pi^{\mathrm g}$ denote the generated model's projective GIT
map. If $\pi^{\mathrm g}(B,a,\beta)=0$, the matrix coefficients of
every $\beta B_ua$, for a path $u$, vanish: they are gauge invariants
vanishing at the zero representation. Generation implies $\beta=0$.
Conversely, when $\beta=0$, the arrows give a representation of
$\Gamma$. Its arrow ideal $J$ is nilpotent. Split the filtration
$V\supset JV\supset J^2V\supset\cdots$ over the ground field and give
the quotient $J^rV/J^{r+1}V$ weight $r+1$. The corresponding
one-parameter subgroup sends every nonzero component of $B$ and $a$
to zero as its parameter tends to zero. The affine orbit closure
therefore contains the origin. Thus the zero fibre is the locus
$\beta=0$, as a reduced variety and on points over the ground field.

Dualizing gives $\mathcal L(v,w)=\{\alpha=0\}$ in the left stable
model. For completeness, its identification with the Grassmannian
is functorial. From a left stable pair $(B,j)$, the coinduction map
\[
 V\longrightarrow I_w=\bigoplus_i\operatorname{Hom}_k(e_i\Gamma,W_i)
\]
sends a vector to its images under $j$ after all compatible paths.
Its kernel is the largest submodule contained in $\ker j$, and hence
is zero. Conversely, evaluation at the trivial paths turns a
submodule of $I_w$ into such a pair. These constructions are inverse
and commute with changes of bases and base change.

\smallskip\noindent
\emph{Fixed loci over the ground field.}
Scale every $B_a,a_i,\beta_i$ by $s\in\mathbb G_m$. The relations are
homogeneous of degree two. The affine quotient is positively graded,
with its only fixed point the origin. Properness of $\pi^{\mathrm g}$
implies that every point has a limit as $s\to0$. A limit as
$s\to\infty$ exists exactly for points of the zero fibre: necessity
follows from the positive grading, and sufficiency from its
projectivity.

On a fixed family, the unique compensating change of basis yields
weight decompositions of the tautological bundles. They are defined
over the ground field because $\mathbb G_m$ is split. Normalize the
framing weight to zero. Then $a$ maps weight zero to weight one,
and every $B$ raises the weight by one. Generation implies
\[
 V_i=\bigoplus_{m=1}^{|v|}V_{i,m},\qquad
 \beta_i=0.
\]
Conversely, forgetting these gradings produces a fixed family.
The two constructions commute with base change. The fixed scheme
is consequently the finite disjoint union of the generated moduli
$F_{\widetilde v}$ on the localized quiver, where
$\widetilde v=(\dim V_{i,m})$ and $\sum_m\widetilde v_{i,m}=v_i$.
Its vertices are $(i,m)$, its arrows raise $m$ by one, and its
translation is
\[
 \widehat\sigma(i,m)=(\sigma i,m-2).
\]
This quiver is acyclic. A translation orbit has no internal arrows
in any of the meshes in Proposition~\ref{IIp4:prop:mesh-model}.

\smallskip\noindent
\emph{A finite Grassmannian recursion.}
Choose bases in the framing spaces and encode them by a vertex $*$
of dimension one, with $w_i$ framing arrows at vertex $i$.
The other translates of $*$ have dimension zero. Thus each fixed
moduli space parametrizes representations of a locally finite
acyclic translation quiver generated by the vector at $*$.
Only finite dimension vectors are considered. Let $\mathcal P(u)$
be this generated moduli space with dimension vector $u$, where
$u_*=1$.

Let $O$ be a full translation orbit distinct from the framing orbit.
For $i\in O$, the relation factors as
\begin{equation}\label{IIp4:eq:localized-complex}
 M_{\widehat\sigma i}\xrightarrow{f_{\widehat\sigma i}}
 U_i:=\bigoplus_{a:j\to i}M_j
 \xrightarrow{g_i}M_i,
 \qquad g_i f_{\widehat\sigma i}=0.
\end{equation}
Signs are included in the components of $f$. Generation implies
that $g_i$ is onto. Put $r_i=\dim\ker f_i$. Since $f_i$ collects all
outgoing arrows, the spaces $\ker f_i$ form a subrepresentation
supported on $O$. Quotienting by it gives a generated representation
$M'$ of dimension $u-r$ with every $f'_i$, $i\in O$, injective.
There are no arrows inside $O$, so the spaces $U_i$ are unchanged.

Write $\mathcal Z_O(u-r)$ for the locus of such $M'$. Over this
locus form the vector bundles
\[
 D_i=\operatorname{coker}f'_{\widehat\sigma i},\qquad
 H_i=\ker(D_i\twoheadrightarrow M'_i).
\]
Their ranks are constant, and
\begin{equation}\label{IIp4:eq:gaussian-rank}
 h_i:=\dim H_i
 =\sum_{a:j\to i}u_j-u_{\widehat\sigma i}
   +r_{\widehat\sigma i}-u_i+r_i.
\end{equation}
For each $i\in O$, choose a quotient of $H_i$ of dimension $r_i$,
with kernel $K_i$, and set $M_i=D_i/K_i$. Keep all spaces outside
$O$ unchanged. Incoming arrows are induced by $U_i\to D_i\to M_i$;
outgoing arrows factor through $M_i\to M'_i$. The relations at
$i\in O$ follow from the definition of $D_i$. At other vertices,
each two-arrow composite through $O$ is the original composite in
$M'$, so its relation is preserved. Incoming maps remain onto,
and the representation is generated. Since $f'_i$ is injective,
the new kernel of $f_i$ is precisely $H_i/K_i$.

Conversely, in a representation before taking the quotient,
\[
 K_i=\ker(U_i\to M_i)/\operatorname{im}f'_{\widehat\sigma i}
\]
recovers the chosen subspace of $H_i$. These mutually inverse
constructions use constant-rank kernels and quotients of the
tautological bundles. The stratum with kernel vector $r$ is
therefore the product, over $\mathcal Z_O(u-r)$, of the relative
ordinary Grassmannians of $r_i$-dimensional quotients of $H_i$.

Let $\genfrac{[}{]}{0pt}{}{n}{r}_Q$ denote the usual Gaussian polynomial, the point
polynomial of $\operatorname{Gr}_r(k^n)$ for $0\leq r\leq n$, and
set it to zero for other integer pairs. Counting these strata gives
\begin{equation}\label{IIp4:eq:grass-recursion}
 p_u(Q)=\sum_{0\leq r\leq u|_O}z_{O,u-r}(Q)
 \prod_{i\in O}
 \genfrac{[}{]}{0pt}{}{\displaystyle\sum_{a:j\to i}u_j-u_{\widehat\sigma i}
      +r_{\widehat\sigma i}-u_i+r_i}{r_i}_Q.
\end{equation}
Here $p$ and $z$ initially stand for point counts; the construction
defines them as integer polynomials as follows. If its base is nonempty, the $r=0$ term has
coefficient one and is $z_{O,u}$. If an ambient rank in that term is
negative, its base is empty and $z_{O,u}=0$. Once all $p$ of smaller total
dimension are known, this formula determines all corresponding
$z$ by subtraction. Choose a sink $i\ne *$ of the finite nonzero
support of $u$, and take its translation orbit for $O$. At this
vertex $f_i=0$ and $u_i>0$, so $\mathcal Z_O(u)$ is empty.
Consequently \eqref{IIp4:eq:grass-recursion} determines $p_u$ using only
$r\ne0$, hence smaller total dimensions. A nonzero generated
representation always admits such a sink: every nonframing vertex
is reached by a path from $*$, and a finite acyclic support has a
terminal vertex on such a path. At each total dimension, first use
this sink orbit to compute $p_u$ from the smaller-dimensional $z$.
Then use the $r=0$ term to compute $z_{O,u}$ for every orbit $O$.
The initial value is $p_{e_*}=1$. Illegal dimension vectors and impossible Grassmannians
contribute zero. This proves by induction that all $p_u$ and
$z_{O,u}$ belong to $\mathbb Z[Q]$ and give the point counts over
every ground finite field.

The same relative-Grassmannian identities hold in the Grothendieck
ring of complex varieties, with $Q$ replaced by
$\mathbb L=[\mathbb A^1]$. Thus
\begin{equation}\label{IIp4:eq:fixed-motive}
 [F_{\widetilde v}]=p_{\widetilde v}(\mathbb L).
\end{equation}
This is the orbit-removal method of
\cite[\S6.5]{IIp4:Mozgovoy2021}, with the reconstruction performed in the
kernel $H_i$ of its prescribed quotient. Formula
\eqref{IIp4:eq:gaussian-rank} records that quotient's rank explicitly.

\smallskip\noindent
\emph{Attracting fibres and the counting polynomial.}
Set $v_i(z)=\sum_m\widetilde v_{i,m}z^m$.
After compensating the scaling action by the fixed representation's
weight decomposition, the tangent character is
\begin{align}\label{IIp4:eq:tangent-character}
 \mathcal T_{\widetilde v}(z)
 ={}&\sum_{a:i\to j}zv_i(z)v_j(z^{-1})
 +\sum_iw_i\bigl(zv_i(z^{-1})+zv_{\sigma i}(z)\bigr)\notag\\
 &-\sum_i v_i(z)v_i(z^{-1})
 -z^2\sum_i v_{\sigma i}(z)v_i(z^{-1}).
\end{align}
To see the powers, an arrow from weight $m$ to weight $n$ has
compensated weight $1+m-n$; a change of basis has weight $m-n$;
and a relation has weight $2+m-n$.
The tangent complex has zero cohomology at both ends by freeness
and surjectivity of $d\mu$. Hence \eqref{IIp4:eq:tangent-character} is
the character of the actual tangent space. Let $d_-(\widetilde v)$
be the sum of its negative-weight multiplicities. This nonnegative
integer depends only on $\widetilde v$.

The Bia\l ynicki--Birula attractor theorem over an arbitrary field,
applied to the split group $\mathbb G_m$, gives an affine-space
bundle of rank $d_-(\widetilde v)$ over $F_{\widetilde v}$ for the
limit $s\to\infty$; see \cite[Theorem~1.5 and Lemma~7.2]{IIp4:JS2019}.
Here the local nonnegative weight grading is defined over the
ground field itself. In the proof of that lemma, generators of the
positive-degree conormal bundle lift to graded local coordinates;
smoothness identifies the resulting graded algebra with a
polynomial algebra. Thus the bundle is Zariski locally trivial
over the ground field, and each rational fibre has
$q^{d_-(\widetilde v)}$ points. Since the backward-attracting locus
is the zero fibre, its point polynomial is
\begin{equation}\label{IIp4:eq:bb-count}
 \sum_{\widetilde v\mapsto v}
 Q^{d_-(\widetilde v)}p_{\widetilde v}(Q)\in\mathbb Z[Q].
\end{equation}

\smallskip\noindent
\emph{Complex cohomology.}
The fixed variety $F_{\widetilde v}$ is smooth, since it is a fixed
locus of a torus in the smooth variety $\mathfrak N(v,w)$, and
projective, since it lies in the projective zero fibre. Apply the
Hodge--Deligne polynomial to \eqref{IIp4:eq:fixed-motive}. For a smooth
projective variety, the coefficient of $x^py^q$ is
$(-1)^{p+q}h^{p,q}$, with that Hodge number occurring in degree
$p+q$. The identity
\[
 E(F_{\widetilde v};x,y)=p_{\widetilde v}(xy)
\]
therefore forces $h^{p,q}=0$ for $p\ne q$. It follows that the odd
cohomology vanishes and that $p_{\widetilde v}(Q)$ is its even
Poincare polynomial, with nonnegative coefficients.

The GIT ample line bundle has a linearization for the scaling
action. Its restriction to the projective zero fibre gives an
equivariant projective embedding. Ordering the weight spaces of
the embedding orders the attracting pieces so that successive
unions are closed; within one weight space the fixed components
are open and closed and may be added separately. This gives a
finite closed filtration of the zero fibre by its backward
attracting pieces. For an affine-space bundle of rank $d$ over a
fixed component $F$, compactly supported cohomology is
$H^{j-2d}(F,\mathbb Q)(-d)$. All its odd degrees vanish.
The long exact sequences of the filtration consequently break into
short exact sequences in each even degree. The zero fibre is
projective, so its ordinary cohomology equals its compactly
supported cohomology. Its even Poincare polynomial is exactly
\eqref{IIp4:eq:bb-count}, and this polynomial has nonnegative
coefficients. Duality now proves the theorem for left and right
injectives.
\end{proof}

\subsection{Universal multiplication polynomials}

Let $G_{a,v}(Q)\in\mathbb N[Q]$ be the point polynomial of
$\operatorname{Gr}_v(I_a^{\mathrm r})$ supplied by
Theorem~\ref{IIp4:thm:counting}. In the quantum torus over
$\mathbb Z[Q,Q^{-1}]$, with product
$Y^uY^z=Q^{b(u,z)}Y^{u+z}$, put
\[
 \Phi_a=\sum_vG_{a,v}(Q)Y^{a-Cv},\qquad
 g_a(\delta;Q)=\sum_{Cv=\delta}G_{a,v}(Q).
\]
The second expression collects all terms with the same exponent.
All these sums are finite.

\begin{proposition}\label{IIp4:prop:hall-polynomials}
There are unique polynomials $E_{ab}^{c}(Q)\in\mathbb Z[Q]$ such that
\begin{equation}\label{IIp4:eq:formal-native-product}
 L_aL_b=Q^{b(a,b)}\sum_{c\in K_+}E_{ab}^{c}(Q)L_c
\end{equation}
specializes to the native multiplication over every allowed finite
field. Their support is finite, $E_{ab}^{a+b}=1$, and
\[
 E_{ab}^{c}(Q)\in(Q-1)\mathbb Z[Q]\quad(c\ne a+b).
\]
The free module
\[
 \mathcal A_R=\bigoplus_{a\in K_+}\mathbb Z[Q,Q^{-1}]L_a
\]
is a unital associative algebra under this multiplication, and
$\Psi(L_a)=\Phi_a$ is an injective algebra homomorphism.
\end{proposition}

\begin{proof}
The possible middle labels belong to the finite set
\[
 Z_{a,b}=\{a+b-Cv\in K_+:v\in\mathbb N^I\}.
\]
Indeed, a vector in this set satisfies
$2|v|\leq\operatorname{ht}(a)+\operatorname{ht}(b)$.
Form $F=Q^{-b(a,b)}\Phi_a\Phi_b$ and, in decreasing height order,
define
\begin{equation}\label{IIp4:eq:hall-elimination}
 E_{ab}^{c}(Q)=[Y^c]F-
 \sum_{\substack{z\in Z_{a,b}\\
                 \operatorname{ht}(z)>\operatorname{ht}(c)}}
 E_{ab}^{z}(Q)g_z(z-c;Q).
\end{equation}
The leading term of $\Phi_c$ is $Y^c$, with coefficient one.
Thus labels of the same height do not interfere, and this finite
recursion uses only addition and subtraction. Initially it gives
$E_{ab}^{c}\in\mathbb Z[Q,Q^{-1}]$.
The coefficients of $F$ can also be read from the explicit expansion
\begin{equation}\label{IIp4:eq:hall-expanded}
 F=\sum_{r,s}Q^{a\cdot s+r\cdot\sigma b-r^TC^Ts}
 G_{a,r}(Q)G_{b,s}(Q)Y^{a+b-C(r+s)}.
\end{equation}
The exponent follows by expanding
$b(a-Cr,b-Cs)-b(a,b)$ and using
Proposition~\ref{IIp4:prop:ar-pairing}.

At every allowed $q$, Proposition~\ref{IIp4:prop:fixed-character}
identifies \eqref{IIp4:eq:hall-elimination} with the unique elimination
of the actual native product. Hence $E_{ab}^{c}(q)$ is the number
of extension classes with stable middle term $X_c$.
The residual expression
$F-\sum_cE_{ab}^{c}(Q)\Phi_c$ has finite support, and every one of
its Laurent-polynomial coefficients vanishes at all such $q$.
It is therefore zero. This also proves uniqueness.

To remove negative powers, write one coefficient as
$E(Q)=Q^{-N}A(Q)$, $A\in\mathbb Z[Q]$, $N\geq0$.
Fix one prime $p$ in the allowed characteristic range and take
$q=p^r$ for arbitrarily large $r$. Integrality of $E(q)$ implies
$q^N\mid A(q)$. If $N>0$, reduction modulo $q$ gives
$q\mid A(0)$ for arbitrarily large $q$, so $A(0)=0$.
Divide $A$ by $Q$ and repeat. This proves $E\in\mathbb Z[Q]$.

For the middle label $a+b$, \eqref{IIp4:eq:image-middle} gives $Cv=0$.
Since $\lambda Cv=2|v|$, we have $v=0$, so the extension class is
zero and $E_{ab}^{a+b}=1$. For every other middle label, scalar
multiplication by $\mathbb F_q^\times$ acts freely on the relevant
nonzero extension classes and preserves the isomorphism class of
the middle term. Therefore $q-1$ divides $E_{ab}^{c}(q)$.
Since $E_{ab}^{c}(q)\equiv E_{ab}^{c}(1)\pmod{q-1}$ and $q$ is
unbounded, $E_{ab}^{c}(1)=0$. This proves the stated factor.

Every coefficient in the associativity identity for
\eqref{IIp4:eq:formal-native-product} is a Laurent polynomial: the
support bounds make all products finite. It vanishes at all
allowed $q$, hence vanishes identically. The unit is $L_0$.
The same specialization argument proves multiplicativity of
$\Psi$, and its injectivity follows from the leading-height
argument in Proposition~\ref{IIp4:prop:fixed-character}.
\end{proof}

\subsection{Left modules and Weyl normalization}

The geometric characters use left injectives. We record the
conversion with its vertex labels. Let $h$ be the cut height from
Table~\ref{IIp4:tab:cut-heights} and define involutions
\begin{equation}\label{IIp4:eq:phase-permutations}
 D(i)=\sigma^{h_i}i,
 \qquad \rho(i)=\sigma^{h_i+1}i=D\sigma(i).
\end{equation}
The exponents are read modulo two. The height is
$\sigma$-invariant and satisfies $h_j=h_i-1$ on a cut arrow
$a:i\to j$.

\begin{lemma}\label{IIp4:lem:mesh-anti}
There is an involutive anti-isomorphism $\theta:\Gamma\to\Gamma$
with vertex permutation $\rho$. It changes a right injective
$I_a^{\mathrm r}$ into a left injective of socle multiplicity $Da$,
and changes a submodule dimension $v$ into $\rho v$. Moreover,
\begin{equation}\label{IIp4:eq:phase-identities}
 DC=C\rho,\qquad DCD=C^T,\qquad
 b(Du,Dz)=b(z,u)\quad(u,z\in K).
\end{equation}
\end{lemma}

\begin{proof}
Use the all-plus mesh presentation \eqref{IIp4:eq:mesh-relations}.

Put $\eta_i=h_i+1\pmod2$ and define on generators
\begin{equation}\label{IIp4:eq:theta-formula}
 \theta(e_i)=e_{\rho i},\qquad
 \theta(a)=(\sigma^{\eta_i}a)^*,\qquad
 \theta(a^*)=\sigma^{\eta_i}a
 \quad(a:i\to j\text{ in the cut}).
\end{equation}
Extend this rule by reversing products. The source and target of
$\theta(a)$ are $\rho j$ and $\rho i$, because
$\eta_j=\eta_i+1\pmod2$. The same check applies to $a^*$.
$\sigma$-invariance of the height shows that applying
\eqref{IIp4:eq:theta-formula} twice fixes every generator.
For an incoming cut arrow $a:j\to i$, the term $aa^*$ in the
relation at $i$ becomes
$(\sigma^{\eta_j}a)(\sigma^{\eta_j}a)^*$, an incoming term at
$Di$. For an outgoing cut arrow $a:i\to j$, the term
$a^*\sigma a$ becomes
$(\sigma^{\eta_i+1}a)^*\sigma^{\eta_i}a$, an outgoing term at
$Di$. Thus $\theta(r_i)=r_{Di}$. This proves the anti-isomorphism.

For a right module $U$, define its left action by
$x\cdot u=u\theta(x)$. This is an exact equivalence, preserving
submodule varieties and replacing dimension vectors by $\rho$.
Since $I_a^{\mathrm r}$ has socle $\sigma a$, its new socle is
$\rho\sigma a=Da$.

For each arrow $i\to j$, the parity of $h_i$ is opposite to that
of $h_j$. Applying $\sigma^{h_i}$ gives an arrow $Di\to\rho j$.
It follows that $D\operatorname{Adj}=\operatorname{Adj}\rho$.
Also $D(I+\sigma)=(I+\sigma)\rho$. These identities yield
$DC=C\rho$; then $DCD=C\sigma=C^T$.
In particular, $D$ preserves $K=C\mathbb Z^I$.
For $z=Cv$, Proposition~\ref{IIp4:prop:ar-pairing} gives
\[
 b(Du,Dz)=b(Du,C\rho v)
 =-Du\cdot\rho v=-u\cdot\sigma v=b(z,u).
\]
Surjectivity of $C:\mathbb Z^I\to K$ proves this for every $z$.
\end{proof}

Extend scalars by $Q=t^2$. The map $J_D(Y^u)=Y^{Du}$ is an
anti-isomorphism of quantum tori by
\eqref{IIp4:eq:phase-identities}. Thus
\begin{equation}\label{IIp4:eq:iota-definition}
 \iota=J_D\Psi
\end{equation}
is an injective anti-homomorphism from
$\mathcal A_R\otimes_{\mathbb Z[Q,Q^{-1}]}\mathbb Z[t,t^{-1}]$.
Set
\[
 W^u=t^{b(u,u)}Y^u,
 \qquad \Lambda(u,z)=b(u,z)-b(z,u).
\]
Expanding $b(u+z,u+z)$ gives the Weyl multiplication rule
\begin{equation}\label{IIp4:eq:weyl-product}
 W^uW^z=t^{\Lambda(u,z)}W^{u+z}.
\end{equation}
For $a\in K_+$ define the standard geometric character by
\begin{equation}\label{IIp4:eq:standard-character}
 M_a=t^{b(a,a)}\iota(L_{Da})
 =\sum_{v\in\mathbb N^I}
   P_{a,v}(t^2)t^{-d(v,a)}W^{a-Cv}.
\end{equation}
Indeed, Lemma~\ref{IIp4:lem:mesh-anti} converts
$\operatorname{Gr}_v(I_{Da}^{\mathrm r})$ into
$\operatorname{Gr}_{\rho v}(I_a)$, while $DCv=C\rho v$.
Finally,
\[
 b(a-Cv,a-Cv)-b(a,a)
 =(a+\sigma a)\cdot v-v^TCv=d(v,a),
\]
which gives the exponent in \eqref{IIp4:eq:standard-character}.
All pairings in these formulas are on $K$; a defect vector $v$
may be any element of $\mathbb Z^I$.

\section{Grassmannian families and IC characters}\label{IIp4:geo:section}

In this section the ground field is $\mathbb C$.  We use the left framed
model of the preceding section.  Thus the nonfrozen maps are the maps
$B_a$ of the mesh quiver, the framing maps are
\[
 j_i:V_i\longrightarrow W_i,
 \qquad \alpha_i:W_i\longrightarrow V_{\sigma i},
\]
and the relation from $\sigma i$ to $i$ is the mesh relation with the
additional term $\alpha_{\sigma i}j_{\sigma i}$.  Stability means that
$\ker j$ contains no nonzero $B$-invariant subspace.  Costability means
that the images of the maps $\alpha_i$ generate $V$ under the maps $B_a$.
A representation satisfying both conditions is called bistable.

Let $\mathcal R$ be the path algebra of this framed quiver modulo these
relations, let $e$ be the sum of the frozen idempotents, and put
\[
 \mathcal S=e\mathcal R e,\qquad
 \Gamma=\mathcal R/\mathcal R e\mathcal R.
\]
For fixed vector spaces of dimensions $(v,w)$, let
$\operatorname{Rep}_{v,w}(\mathcal R)$ be the affine variety of the
displayed arrow maps satisfying the framed relations. Put
\[
G_v=\prod_i\operatorname{GL}(V_i),\qquad
\mathfrak M_0(v,w)=
\bigl(\operatorname{Spec}\mathbb C[
\operatorname{Rep}_{v,w}(\mathcal R)]^{G_v}\bigr)_{\mathrm{red}}.
\]
Only the nonfrozen vector spaces are divided by change of basis.
For $v\leq v'$ coordinatewise, adjoining the zero nonfrozen
representation gives the closed embedding
$\mathfrak M_0(v,w)\hookrightarrow\mathfrak M_0(v',w)$ of
\cite[\S3]{IIp4:Scherotzke2019}. Denote their reduced union by
$\mathfrak M_0(w)$. The finite bound below shows that this union
stabilizes, so it is an affine variety. We write
$\mathfrak M(v,w)$ for the stable quotient and
\[
 \pi_v:\mathfrak M(v,w)\longrightarrow\mathfrak M_0(w)
\]
for its projective morphism to this affine GIT base.
The dimension is
\begin{equation}\label{IIp4:geo:dimension}
 d(v,w)=(w+\sigma w)\cdot v-v^TCv.
\end{equation}
We continue to require $w\in K_+$, while $v$ is an arbitrary
nonnegative ambient dimension vector.

The cut and the involution in each of our models give the all-vertex
configuration in the repetition quiver, with orbit functor given by
ordinary translation followed by $\sigma$.  The configuration
condition is satisfied at every vertex because every vertex is
framed; the orbit acts freely on the repetition vertices.  The two disjoint cuts in
the $E_7$ and even $D$ models are treated componentwise before taking
this orbit.  Consequently the smoothness, freeness and properness
statements of \cite[Theorem~3.2, Lemma~3.4 and Theorem~3.5]{IIp4:Scherotzke2019}
apply.  The signed and all-plus presentations agree: if
$\varepsilon_i=(-1)^{h_i}$, then $\varepsilon_{\sigma i}=\varepsilon_i$
and $\varepsilon_i=-\varepsilon_j$ on each cut arrow $i\to j$.
Multiplying its reverse arrow by $\varepsilon_j$, and the corresponding
framing arrow by the same endpoint sign, multiplies every term in a
mesh relation by one common nonzero sign.  This identifies the
presentations over $\mathbb Z$.

\subsection{The regular strata and the injective defect}

Write $S_r=\mathfrak M_0^{\mathrm{reg}}(r,w)$ for the stratum whose
closed orbit has bistable nonfrozen dimension $r$.  The closed-orbit
description in \cite[Lemma~3.8 and Corollary~3.13]{IIp4:Scherotzke2019} says
that every closed affine orbit is a direct sum of a bistable
representation and a semisimple representation supported at the
nonfrozen vertices.  The latter summand is removed by the embeddings
used in $\mathfrak M_0(w)$.  In particular the $S_r$ partition this
affine base.

\begin{lemma}\label{IIp4:geo:regular-fine}
The restriction of $\pi_r$ to the bistable locus is an isomorphism of
reduced varieties onto $S_r$.  There is a tautological
$\mathcal R$-module bundle $\mathcal N$ on $S_r$, with frozen part the
fixed framed bundle $W\otimes\mathcal O_{S_r}$.
\end{lemma}

\begin{proof}
Let $U$ be the bistable locus in the affine representation variety of
dimension $(r,w)$ and let $G_r=\prod_i\operatorname{GL}(V_i)$.
Both stability conditions are open.  A $G_r$-orbit in $U$ is closed
by the closed-orbit description.  Its stabilizer is trivial: if $g$
fixes the representation, then $g-1$ is a module endomorphism which
vanishes on the frozen spaces, so its image is a nonfrozen submodule
of a stable representation and hence is zero.

Every affine quotient fibre contains a unique closed orbit.  A fibre
containing an orbit in $U$ contains no other orbit.  Indeed, the
closure of another orbit in that fibre would contain this closed
orbit of dimension $\dim G_r$.  The other orbit has dimension at most
$\dim G_r$, whereas a proper closed subset of an irreducible orbit
closure has strictly smaller dimension.  The two orbits must therefore
coincide.  Thus $U$ is saturated for the affine quotient, and the
restriction of that good quotient is a geometric quotient $U/G_r$.
The free closed-orbit quotient is an \'etale locally trivial principal
$G_r$-bundle, by the free case of the slice theorem \cite{IIp4:Luna1973}.  The stable
quotient restricted to $U$ is the same geometric quotient; uniqueness
of the quotient proves the asserted isomorphism.  Descent along this
principal bundle gives the vector bundles and arrow maps of
$\mathcal N$.  Since $G_r$ acts trivially on $W$, its framing descends
with its prescribed trivialization.
\end{proof}

Let $\operatorname{res}$ denote restriction to $\mathcal S$.
Its left and right adjoints are denoted by $K_L$ and $K_R$, and
$K_{LR}$ is the image of their canonical comparison morphism.
For an $\mathcal S$-module $F$, put
\[
 CK(F)=K_R(F)/K_{LR}(F).
\]
Write $\operatorname{mod}\Gamma$ for the category of finite-dimensional
left $\Gamma$-modules. For $x\in S_r$ we have
$\mathcal N_x=K_{LR}(\operatorname{res}\mathcal N_x)$.
The statements in
\cite[Lemmas~4.1--4.2 and Proposition~4.6]{IIp4:Scherotzke2019}, in the
left-module convention, give a finite injective $\Gamma$-module
$CK(\operatorname{res}\mathcal N_x)$ and natural isomorphisms
\begin{equation}\label{IIp4:geo:represented-ext}
 \operatorname{Ext}^1_{\mathcal R}(P,\mathcal N_x)
 \simeq
 \operatorname{Hom}_{\Gamma}
       (P,CK(\operatorname{res}\mathcal N_x))
 \quad(P\in\operatorname{mod}\Gamma).
\end{equation}
These isomorphisms also follow from the sequence defining $CK$:
$K_R(F)$ has zero $\operatorname{Hom}$ and
$\operatorname{Ext}^1$ from a module supported off the frozen
vertices, by adjunction and its homological characterization.

\begin{lemma}\label{IIp4:geo:defect-type}
Put $u=w-Cr$.  Then $u\in K_+$ and
\[
 CK(\operatorname{res}\mathcal N_x)\simeq I_u
 \qquad(x\in S_r),
\]
where $I_u$ is the injective left $\Gamma$-module with socle
multiplicities $u$.
\end{lemma}

\begin{proof}
Let $S_i$ be the simple $\Gamma$-module at vertex $i$.
The simple resolution
\cite[Lemma~3.19]{IIp4:Scherotzke2019}, written at this nonfrozen vertex
in our convention, computes
$\operatorname{Ext}^1_{\mathcal R}(S_i,\mathcal N_x)$ as the middle
cohomology of
\begin{equation}\label{IIp4:geo:simple-complex}
 0\longrightarrow (\mathcal N_x)_i
 \longrightarrow
 W_i\oplus\bigoplus_{a:i\to j}(\mathcal N_x)_j
 \longrightarrow(\mathcal N_x)_{\sigma i}
 \longrightarrow0.
\end{equation}
The first map is injective.  A vector in its kernel gives a simple
nonfrozen submodule killed by the framing, contradicting stability.
The last map is surjective.  Its cokernel is the nonfrozen simple
top at $\sigma i$ obtained by quotienting by the incoming arrows and
the framing image, and costability makes this quotient zero.
Taking the Euler characteristic of \eqref{IIp4:geo:simple-complex} gives
\[
 \dim\operatorname{Ext}^1_{\mathcal R}(S_i,\mathcal N_x)
 =w_i+\sum_{a:i\to j}r_j-r_i-r_{\sigma i}
 =(w-Cr)_i.
\]
By \eqref{IIp4:geo:represented-ext} these numbers are the socle
multiplicities of the finite injective $CK$.  They are nonnegative,
and an injective module is determined by its socle multiplicities.
Finally $Cr\in K$, so $u=w-Cr\in K$.
\end{proof}

The index set is finite.  In fact
$2\sum_i r_i=\operatorname{ht}(w)-\operatorname{ht}(u)$, so only
finitely many $r$ can occur.  A stable object above $S_r$ will lie
between $\mathcal N_x$ and its extension by $I_u$; hence its dimension
is bounded by $r+\dim I_u$.  This also bounds all nonempty
$\mathfrak M(v,w)$ for fixed $w$.
Choose a vector $v^*$ dominating every nonempty bistable dimension
$r$. For $v\geq v^*$, the closed-orbit description shows that every
closed point of $\mathfrak M_0(v,w)$ is the image of its bistable
part from $\mathfrak M_0(v^*,w)$. The closed embedding
$\mathfrak M_0(v^*,w)\hookrightarrow\mathfrak M_0(v,w)$ is therefore
surjective on closed points. Its target is reduced and of finite type
over $\mathbb C$, so the defining ideal is zero. Hence it is an
isomorphism, which proves the stated stabilization of
$\mathfrak M_0(w)$.

\subsection{The algebraic family of injectives}

The pointwise identification in Lemma~\ref{IIp4:geo:defect-type} has the
following family version.

\begin{proposition}\label{IIp4:geo:ext-bundle}
There is an algebraic $\Gamma$-module bundle $\mathcal E$ on $S_r$
whose fibre at $x$ represents the functor
$\operatorname{Ext}^1_{\mathcal R}(-,\mathcal N_x)$ on
$\operatorname{mod}\Gamma$.  Its fibres are isomorphic to $I_u$.
The scheme
\[
 \mathcal T=\operatorname{Isom}_{\Gamma}(I_u,\mathcal E)
 \longrightarrow S_r
\]
is a principal $\operatorname{Aut}_{\Gamma}(I_u)$-bundle in the
\'etale topology.
\end{proposition}

\begin{proof}
Fix a finite-dimensional projective $\Gamma$-module $P$.  Regard it
as an $\mathcal R$-module with zero frozen spaces.  A finite
quiver-and-relation presentation of $\mathcal R$ gives vector bundles.
Write $P(i)$ and $\mathcal N(i)$ for the components at a vertex $i$:
\begin{align*}
 \mathcal C^0(P,\mathcal N)
  &=\bigoplus_i\operatorname{Hom}(P(i),\mathcal N(i)),\\
 \mathcal C^1(P,\mathcal N)
  &=\bigoplus_{a:i\to j}\operatorname{Hom}(P(i),\mathcal N(j)),\\
 \mathcal C^2(P,\mathcal N)
  &=\bigoplus_{\varrho:i\to j}\operatorname{Hom}(P(i),\mathcal N(j)).
\end{align*}
The last sum is over the displayed mesh relations. For an arrow
$a:i\to j$, write $P(a)$ and $\mathcal N(a)$ for its maps.
If $f=(f_i)$, then
$(\delta_0f)_a=\mathcal N(a)f_i-f_jP(a)$.
The second differential is the derivative of each relation: in a
path $a_m\cdots a_1$ it replaces one arrow in turn by the extension
entry, with the $\mathcal N$-maps to its left and the $P$-maps to its
right.  Upper triangular block matrices show directly that
\[
 \ker\delta_1/\operatorname{im}\delta_0
 =\operatorname{Ext}^1_{\mathcal R}(P,\mathcal N)
\]
fibrewise: the relation equations are precisely the cocycle equations,
and change of the vector-space splitting is precisely a coboundary.

For every $\Gamma$-module $P$,
$\operatorname{Hom}_{\mathcal R}(P,\mathcal N_x)=0$, since its image
would be a nonfrozen submodule of the stable module $\mathcal N_x$.
Consequently $\delta_0$ has full column rank.  By
\eqref{IIp4:geo:represented-ext} and Lemma~\ref{IIp4:geo:defect-type}, the
dimension of the middle cohomology is the constant
$\dim\operatorname{Hom}_{\Gamma}(P,I_u)$.  Thus $\ker\delta_1$ and
$\delta_1$ have constant rank as well.  A matrix of constant rank
admits locally an invertible maximal minor; row and column operations
then split off its image.  Its kernel, image and cokernel of the
appropriate constant rank are vector bundles.  Applying this to the
two differentials shows that their cohomology is a vector bundle and
commutes with arbitrary base change.

Apply the construction to the left projectives $P_i^\ell=\Gamma e_i$.
Precomposition by maps between the $P_i^\ell$ defines the arrow maps on the resulting bundles,
and the relations hold because precomposition respects composition.
This gives $\mathcal E$.  Equation~\eqref{IIp4:geo:represented-ext}
identifies each fibre with $I_u$ as a $\Gamma$-module.

On a frame chart, $\mathcal E$ gives a morphism to the finite
representation variety of $\Gamma$.  Every closed point of its image
lies in the locally closed orbit of $I_u$.  The chart is reduced, so
the equations of this orbit pull back to zero: each pullback vanishes
at every closed point.  After restricting to the open set in which
the orbit is closed, the morphism therefore factors through the
orbit as a morphism of reduced varieties.  Pulling back
\[
 \prod_i\operatorname{GL}((I_u)_i)\longrightarrow
 \operatorname{Orb}(I_u)
\]
gives the asserted isomorphism torsor.  Its stabilizer is the smooth
algebraic group
$\operatorname{Aut}_{\Gamma}(I_u)
 =\operatorname{End}_{\Gamma}(I_u)^\times$.
\end{proof}

\subsection{The relative Grassmannian}

\begin{theorem}\label{IIp4:geo:associated-family}
For $u=w-Cr$ and every $v$, there is an isomorphism of reduced complex
varieties over $S_r$
\begin{equation}\label{IIp4:geo:associated-formula}
 \pi_v^{-1}(S_r)\simeq
 \mathcal T\times^{\operatorname{Aut}_{\Gamma}(I_u)}
             \operatorname{Gr}_{v-r}(I_u).
\end{equation}
The right side is empty if $v-r$ has a negative coordinate.
For every integer $j$, the sheaf
$R^j\pi_{v*}\mathbb Q$ restricts to a constant local system on each
connected component of $S_r$.
\end{theorem}

\begin{proof}
We first construct a universal extension after pulling back to
$\mathcal T$, where the tautological isomorphism identifies
$\mathcal E$ with the constant module bundle $I_u$.
The finite-dimensional algebra $\Gamma$ is selfinjective, so its
finite injective module $I_u$ is projective. Apply the preceding
cocycle construction with $P=I_u$. Additivity from the
indecomposable left projectives gives the bundle isomorphism
\[
\operatorname{Ext}^1_{\mathcal R}(I_u,\mathcal N)
\simeq\operatorname{Hom}_{\Gamma}(I_u,\mathcal E),
\]
compatible with arbitrary base change.

The identity section of $\operatorname{End}_{\Gamma}(I_u)$ thus gives
a relative extension class.  On a sufficiently small algebraic open
set, lift it to a cocycle in the finite complex above.  Put this
cocycle into the upper right blocks of the arrow matrices on
$\mathcal N\oplus I_u$.  The cocycle equations give an
$\mathcal R$-module bundle and a sequence
\begin{equation}\label{IIp4:geo:universal-extension}
 0\longrightarrow\mathcal N\longrightarrow\mathcal F
   \longrightarrow I_u\otimes\mathcal O_{\mathcal T}
   \longrightarrow0.
\end{equation}
On an overlap, two lifts differ by a coboundary, so the extensions
are isomorphic by a map which is the identity on both ends.  Such a
map is unique because its ambiguity belongs to
$\operatorname{Hom}_{\mathcal R}(I_u,\mathcal N)=0$.
The transition maps therefore satisfy the cocycle condition and glue
$\mathcal F$.  Changing a point of the isomorphism torsor by an
automorphism of $I_u$ pulls back the extension class by that
automorphism.  The same uniqueness produces compatible
isomorphisms of the extensions.  Thus the construction is
$\operatorname{Aut}_{\Gamma}(I_u)$-equivariant.

For a point $x$, the sequence
$0\to\mathcal N_x\to K_R(\operatorname{res}\mathcal N_x)
\to CK(\operatorname{res}\mathcal N_x)\to0$ represents the identity
under \eqref{IIp4:geo:represented-ext}.  Hence the fibre of
\eqref{IIp4:geo:universal-extension} is this sequence.

On $\mathcal T\times\operatorname{Gr}_{v-r}(I_u)$ take the inverse
image in $\mathcal F$ of the tautological submodule of $I_u$.
It is a vector subbundle $\mathcal L$ with dimension $(v,w)$.
Its fibres lie between $\mathcal N_x$ and
$K_R(\operatorname{res}\mathcal N_x)$, so they are stable, and their
restrictions to $\mathcal S$ equal
$\operatorname{res}\mathcal N_x$.  This gives an equivariant
morphism to $\pi_v^{-1}(S_r)$.

Conversely, pull the tautological stable module $\mathcal L$ on
$\pi_v^{-1}(S_r)$ back to the torsor.  Restriction to $\mathcal S$
is the same framed module as that of $\mathcal N$: the restriction
map is an algebraic map from the actual affine quotient and is
constant on a quotient fibre.  The adjunction maps give, pointwise,
\[
 \mathcal N_x\lhook\joinrel\longrightarrow\mathcal L_x
 \lhook\joinrel\longrightarrow\mathcal F_x.
\]
Their frozen components are the identity.  Their uniqueness follows
from stability of the target, since the difference of two such maps
has a nonfrozen image.  These maps vary algebraically.  To see this,
write their unknown matrix entries as a finite affine linear system
with the module-map equations and the prescribed frozen entries.
The associated homogeneous system has zero kernel.  A fixed
nonzero maximal minor on an open chart gives regular solutions by
matrix inversion.  Pointwise solvability makes the remaining
equations hold on that reduced chart.  These local solutions agree
by uniqueness.  The maps have constant ranks, so their images are
subbundles.  Their quotient gives a submodule bundle
$\mathcal L/\mathcal N\subset I_u$ of dimension $v-r$.

The two operations are inverse, since taking the quotient by
$\mathcal N$ and taking its inverse image in $\mathcal F$ are inverse
operations.  Descent along the torsor proves
\eqref{IIp4:geo:associated-formula}.

Finally, the unit group of a finite-dimensional complex algebra is
a nonempty Zariski open subset of its underlying vector space.  It
is irreducible and analytically path-connected.  Thus every element
of $\operatorname{Aut}_{\Gamma}(I_u)$ acts on
$\operatorname{Gr}_{v-r}(I_u)$ by a map homotopic to the identity,
and acts trivially on all its rational cohomology groups.  The
associated bundle is locally trivial in the analytic topology.
Its cohomology local systems have precisely this trivial action as
their monodromy, proving the last assertion.
\end{proof}

\subsection{The complete stalk matrix}

Let $\Xi(w)$ be the finite set of pairs $\xi=(r,\alpha)$, where
$\alpha$ is a connected component of $S_r$.  Such a component is
smooth and irreducible.  Write $S_\xi$ for it and
\[
 \operatorname{IC}_{\xi}
 =\operatorname{IC}(\overline{S_\xi},\mathbb Q)
\]
for the perverse normalization, extended by zero to
$\mathfrak M_0(w)$.  Define
\[
 \mathcal K_{v,w}=R\pi_{v*}\mathbb Q_{\mathfrak M(v,w)}[d(v,w)].
\]
We use $t^j$ to record a shift $[-j]$.

\begin{lemma}\label{IIp4:geo:ic-decomposition}
There are finite Laurent polynomials
$A_{v,\xi}(t)\in\mathbb N[t,t^{-1}]$ such that
\begin{equation}\label{IIp4:geo:decomposition}
 \mathcal K_{v,w}\simeq
 \bigoplus_{\xi\in\Xi(w)}\ \bigoplus_j
 \operatorname{IC}_{\xi}[-j]^{\oplus A_{v,\xi,j}},
 \qquad A_{v,\xi}(t)=\sum_j A_{v,\xi,j}t^j.
\end{equation}
They satisfy $A_{v,\xi}(t)=A_{v,\xi}(t^{-1})$.
Every $\operatorname{IC}_{(r,\alpha)}$ occurs in $\mathcal K_{r,w}$
with generic multiplicity one and shift zero.
\end{lemma}

\begin{proof}
The source is smooth and $\pi_v$ is projective.  The decomposition
theorem \cite[Theorem~6.2.5]{IIp4:BBD1982} expresses its shifted direct
image as a finite direct sum of shifted simple intersection
complexes.  By Theorem~\ref{IIp4:geo:associated-family}, each cohomology
sheaf of $\mathcal K_{v,w}$ is a constant local system on every
$S_\xi$.  The same holds for a direct summand.  The support of a
simple summand is therefore the closure of one of these components,
and its generic local system is a direct summand of a constant
local system.  It is the constant rank-one local system.  This gives
\eqref{IIp4:geo:decomposition}.

Both $\mathcal K_{v,w}$ and $\operatorname{IC}_\xi$ are Verdier
self-dual.  Uniqueness of the multiplicities of simple perverse
constituents gives $A_{v,\xi,j}=A_{v,\xi,-j}$.
Over $S_{(r,\alpha)}$, Lemma~\ref{IIp4:geo:regular-fine} identifies
$\pi_r$ with an isomorphism.  Restriction of its direct image there
is $\mathbb Q[d(r,w)]$, yielding the stated multiplicity and shift.
\end{proof}

Set
\begin{equation}\label{IIp4:geo:ic-character}
 \chi_\xi=\sum_v A_{v,\xi}(t)W^{w-Cv}.
\end{equation}
This is a finite sum in the Weyl torus on $K$.  Its coefficients are
nonnegative Laurent polynomials and it is fixed by the bar
antiautomorphism $\overline t=t^{-1}$, $\overline{W^a}=W^a$.
For $x\in S_\xi$, with $\xi=(r,\alpha)$, define
\begin{equation}\label{IIp4:geo:stalk-matrix}
 Z_{\xi,\eta}(t)
 =t^{d(r,w)}\sum_j
       \dim H^j((\operatorname{IC}_\eta)_x)t^j.
\end{equation}
Theorem~\ref{IIp4:geo:associated-family} and the direct-summand argument
show that this polynomial is independent of $x$ in $S_\xi$.

\begin{lemma}\label{IIp4:geo:stalk-triangle}
The diagonal entries of $Z$ are one.  If
$\eta=(s,\beta)\ne\xi$ and $Z_{\xi,\eta}\ne0$, then $s\ge r$
coordinatewise, $s\ne r$, and
\[
 Z_{\xi,\eta}(t)\in t^{-1}\mathbb N[t^{-1}].
\]
Moreover, with $u=w-Cr$,
\begin{equation}\label{IIp4:geo:full-stalk}
 M_u=\sum_{\eta\in\Xi(w)}Z_{\xi,\eta}(t)\chi_\eta.
\end{equation}
\end{lemma}

\begin{proof}
On its own open component $S_\xi$, the intersection complex equals
$\mathbb Q[d(r,w)]$, so $Z_{\xi,\xi}=1$.
If the stalk of $\operatorname{IC}_\eta$ at $x$ is nonzero, then
$x\in\overline{S_\eta}$.  Properness of $\pi_s$ gives
$\overline{S_\eta}\subseteq\pi_s(\mathfrak M(s,w))$.
By Theorem~\ref{IIp4:geo:associated-family}, any point above $x$ has
nonfrozen dimension at least $r$.  Thus $s\ge r$.
If $s=r$, take the closure in $\mathfrak M(r,w)$ of the lifted
bistable component $S_\eta$. Its proper image contains
$\overline{S_\eta}$, so the unique preimage of $x$, namely
$\mathcal N_x$, belongs to this closure. This preimage lies in the
bistable open locus. In that smooth locus the connected components
are closed and disjoint, so it belongs to $S_\eta$ itself.
Its component is $S_\xi$, proving $\eta=\xi$.

For a boundary component of dimension $d(r,w)$, the strict support
condition for the perverse intermediate extension gives
$H^j((\operatorname{IC}_\eta)_x)=0$ for
$j\ge-d(r,w)$.  One can apply this condition on a compatible smooth
stratification and then extend over $S_\xi$ by the established local
constancy.  This proves the strict negative-power assertion.

Take the complete stalk of \eqref{IIp4:geo:decomposition} at $x$.
Theorem~\ref{IIp4:geo:associated-family} identifies the fibre with
$\operatorname{Gr}_{v-r}(I_u)$.  Its cohomology is even and its
Poincar\'e polynomial is $P_{u,v-r}(t^2)$, by
Theorem~\ref{IIp4:thm:counting}.  Consequently
\[
 t^{d(r,w)-d(v,w)}P_{u,v-r}(t^2)
 =\sum_{\eta}A_{v,\eta}(t)Z_{\xi,\eta}(t).
\]
The matrix identity $C^T=\sigma C=C\sigma$ gives
\begin{align*}
 d(v,w)-d(r,w)
 &=(w+\sigma w)\cdot(v-r)
       -(v-r)^TC(v-r)\\
 &\hspace{10mm}-r^TC(v-r)-(v-r)^TCr\\
 &=d(v-r,w-Cr).
\end{align*}
Multiply the stalk equality by $W^{w-Cv}$ and sum over every $v$.
The left side is exactly the standard character $M_u$; the right
side is the right side of \eqref{IIp4:geo:full-stalk}.  This proves the
identity as an equality of complete Laurent characters.
\end{proof}

\begin{theorem}\label{IIp4:geo:canonical-character}
For each $a\in K_+$ there is a unique bar-invariant element $C_a$
in the span of the standard characters such that
\begin{equation}\label{IIp4:geo:canonical-triangle}
 C_a-M_a\in
 \sum_{\substack{c\in K_+\\\operatorname{ht}(c)<\operatorname{ht}(a)}}
       t^{-1}\mathbb Z[t^{-1}]M_c.
\end{equation}
For $\xi=(r,\alpha)\in\Xi(w)$ it satisfies
$\chi_\xi=C_{w-Cr}$.  Every Weyl coefficient of $C_a$ belongs to
$\mathbb N[t,t^{-1}]$.
\end{theorem}

\begin{proof}
Order the finite set $\Xi(w)$ so that $s>r$ precedes $r$.
Lemma~\ref{IIp4:geo:stalk-triangle} makes $Z$ unitriangular.  Its inverse
is the finite sum
$(1+N)^{-1}=1-N+N^2-\cdots$, where $N=Z-1$ is nilpotent.
Every off-diagonal entry of this inverse lies in
$t^{-1}\mathbb Z[t^{-1}]$.  Inverting
\eqref{IIp4:geo:full-stalk} therefore expresses $\chi_{(r,\alpha)}$ as
$M_{w-Cr}$ plus such coefficients times standards of smaller height,
because
\[
 \operatorname{ht}(w-Cs)
 =\operatorname{ht}(w-Cr)-2\sum_i(s_i-r_i)
 <\operatorname{ht}(w-Cr)
 \quad(s>r).
\]
Every $a\in K_+$ occurs by taking $w=a$ and the zero nonfrozen
representation $r=0$; this representation is bistable.  Thus the
construction supplies a candidate for every label.

For uniqueness, subtract two candidates for one label and express
their difference as a finite sum $\sum_c f_c(t)M_c$, with
$f_c\in t^{-1}\mathbb Z[t^{-1}]$.  Choose a label $c$ of maximal
height with $f_c\ne0$.  The leading Weyl term of $M_c$ is $W^c$
with coefficient one, and all its other terms have smaller height.
At this height distinct standards have distinct leading monomials.
Thus the coefficient of $W^c$ in the difference is $f_c$.
Bar-invariance forces $f_c(t)=f_c(t^{-1})$, which is impossible for
a nonzero polynomial containing only strictly negative powers.
This contradiction proves uniqueness.

If different component labels give the same charge, the same
uniqueness identifies their characters.  No comparable distinct
indices can have the same charge: if $s\ge r$ and $Cs=Cr$, then
$2\sum_i(s_i-r_i)=\lambda C(s-r)=0$, whence $s=r$.
The finite triangular inversion consequently remains valid with
all component labels retained.  Finally the coefficients in
\eqref{IIp4:geo:ic-character} are nonnegative, which proves the last
assertion.
\end{proof}

\section{Positive multiplication and the native integral form}
\label{IIp4:sec:positivity}\label{IIp4:pos:section}

\subsection{The framing action and its fixed base}

Fix $w_1,w_2\in K_+$ and a decomposition $W=W_1\oplus W_2$.
Let $T_0=\mathbb C^\times$ act with weight one on $W_1$ and weight
zero on $W_2$.  Changing the framing induces actions on
$\mathfrak M(v,w)$ and $\mathfrak M_0(w)$, where $w=w_1+w_2$.

\begin{lemma}\label{IIp4:pos:fixed-source}
There is an isomorphism
\[
 \mathfrak M(v,w)^{T_0}
 \simeq
 \coprod_{v_1+v_2=v}
       \mathfrak M(v_1,w_1)\times\mathfrak M(v_2,w_2).
\]
Each displayed product is an open-and-closed subvariety of the fixed
locus.
\end{lemma}

\begin{proof}
The gauge stabilizer of a stable representation is trivial.  Thus a
fixed stable point has a unique lift of the framing action to $V$.
This lift is algebraic.  In local frames its matrices are the unique
solutions of the finite module-isomorphism equations; on a chart
with an invertible maximal minor the solutions are regular.  Their
uniqueness gives the group law.

Every nonfrozen arrow preserves the weight, while $j$ maps a vector
of a given weight to the same weight in $W$.  If $V$ had a weight
different from zero and one, the sum of its spaces of that weight
would be a nonzero $B$-submodule killed by $j$, contrary to stability.
Hence $V=V_1\oplus V_2$ has just the two indicated weights.  All
relations and both framing maps split accordingly, and stability
holds separately on the two summands.  Conversely a pair of stable
representations gives such a fixed point by direct sum.

This is also an isomorphism in families.  The unique algebraic lift
on a fixed family gives regular weight projectors: evaluation at any
fixed $z\in\mathbb C^\times\setminus\{1\}$ gives the projector
$(g(z)-1)/(z-1)$ onto weight one, and its complement onto weight zero.
Their images are vector subbundles, with locally constant ranks.
Taking these subbundles and taking direct sums are inverse algebraic
operations.  The rank conditions are open and closed in the fixed
locus.
\end{proof}

Let
\[
 f:\mathfrak M_0(w_1)\times\mathfrak M_0(w_2)
       \longrightarrow\mathfrak M_0(w)^{T_0}
\]
be the direct-sum morphism, with all varieties reduced.

\begin{lemma}\label{IIp4:pos:fixed-base}
The morphism $f$ is finite and bijective on complex points.  Its
analytification is a homeomorphism.
\end{lemma}

\begin{proof}
Use the unique bistable part of the closed affine orbit.  At a fixed
point it has a unique lift of the framing action, by the same
trivial-stabilizer argument as above.  Stability permits only weights
zero and one.  Splitting the bistable module by these weights gives
a unique point in the product of the two affine bases.  The
nonfrozen semisimple part disappears under the embeddings defining
$\mathfrak M_0(w)$.  This proves the asserted bijection on points.

We prove properness separately.  For $i=1,2$ let
\[
 X_i=\coprod_{v_i}\mathfrak M(v_i,w_i),\qquad
 p_i:X_i\longrightarrow\mathfrak M_0(w_i).
\]
Only finitely many summands are nonempty, and $p_i$ is proper and
surjective.  Surjectivity follows by using the bistable representative
of each point.  Put $p=p_1\times p_2$.
For each pair $(v_1,v_2)$, Lemma~\ref{IIp4:pos:fixed-source} realizes the
corresponding product as a closed subvariety of
$\mathfrak M(v_1+v_2,w)$.  Its composite with the proper morphism
$\pi_{v_1+v_2}$ is proper.  The finite union of these morphisms is
$g=f\circ p$, so $g$ is proper.

Universal closedness descends as follows.  After any base change
$Y\to\mathfrak M_0(w)^{T_0}$,
let $Z$ be a closed subset of the base-changed source of $f$.
Then $p_Y^{-1}(Z)$ is closed and
\[
 f_Y(Z)=g_Y(p_Y^{-1}(Z)),
\]
because $p_Y$ is surjective.  The right side is closed by properness
of $g$.  Thus $f$ is universally closed.  It is of finite type and
separated, hence proper.  Each closed fibre has one point, so it is
quasi-finite; a proper quasi-finite morphism is finite.  Finally a
proper continuous bijection between the associated complex analytic
spaces is a homeomorphism.
\end{proof}

We use this homeomorphism for constructible sheaves.  In calculations
with mixed Hodge modules we retain the finite direct image $f_*$;
proper direct image then preserves the required purity statements.

\subsection{The restriction of the standard complexes}

Let $X=\mathfrak M_0(w)$, let $X^+$ be its attracting variety for
$z\to0$, and write
\[
 q:X^+\longrightarrow X^{T_0},\qquad
 j:X^+\longrightarrow X
\]
for the limit map and inclusion.  On weakly equivariant complexes,
hyperbolic restriction is $q_!j^*$, equivalently the repelling
description of Braden \cite[Theorem~1]{IIp4:Braden2003}.
After the identification of Lemma~\ref{IIp4:pos:fixed-base}, denote this
functor by $\mathcal H_{w_1,w_2}$.

\begin{lemma}\label{IIp4:pos:tangent-weights}
At the fixed product indexed by $(v_1,v_2)$, the ranks of the
positive and negative tangent bundles are, respectively,
\begin{align}
 d_{21}&=\sum_{a:i\to j}(v_2)_i(v_1)_j
       +v_2\cdot w_1+v_1\cdot\sigma w_2
       -v_1\cdot v_2-v_1\cdot\sigma v_2\notag\\
       &=v_1\cdot\sigma(w_2-Cv_2)+v_2\cdot w_1,
       \label{IIp4:pos:positive-rank}\\
 d_{12}&=v_2\cdot\sigma(w_1-Cv_1)+v_1\cdot w_2.
       \label{IIp4:pos:negative-rank}
\end{align}
They satisfy
\begin{equation}\label{IIp4:pos:dimension-sum}
 d(v_1+v_2,w_1+w_2)-d(v_1,w_1)-d(v_2,w_2)
 =d_{21}+d_{12}.
\end{equation}
\end{lemma}

\begin{proof}
The stable deformation complex is the gauge space, followed by the
arrow and framing space, followed by the relation space:
\begin{multline*}
 \bigoplus_i\operatorname{End}(V_i)
 \longrightarrow
 \left(\bigoplus_{a:i\to j}\operatorname{Hom}(V_i,V_j)\right)
 \oplus\left(\bigoplus_i\operatorname{Hom}(V_i,W_i)
              \oplus\operatorname{Hom}(W_i,V_{\sigma i})\right)\\
 \longrightarrow
 \bigoplus_i\operatorname{Hom}(V_{\sigma i},V_i).
\end{multline*}
Its first map is injective by the trivial stabilizer.  Its last map
is surjective, as in the stable smoothness proof: the trace-dual
kernel consists of compatible maps between the $V_i$ and
$V_{\sigma i}$ whose image is a nonfrozen submodule killed by $j$;
stability makes this image zero.  Its middle cohomology is the
tangent space.

A positive-weight homomorphism has source in weight zero and target
in weight one.  The five contributions to its dimension are
therefore the arrow term, the two framing terms, the gauge term
and the relation term displayed in
\eqref{IIp4:pos:positive-rank}.  Using
$\operatorname{Adj}^T=\sigma\operatorname{Adj}$, which follows from
$C^T=\sigma C$, combines them into its second expression.
Interchanging the two weights gives \eqref{IIp4:pos:negative-rank}.
The zero-weight complex is the direct sum of the two deformation
complexes.  Adding the positive and negative weight dimensions
proves \eqref{IIp4:pos:dimension-sum}; it also follows by expanding
\eqref{IIp4:geo:dimension}.
\end{proof}

\begin{proposition}\label{IIp4:pos:standard-restriction}
There is a noncanonical isomorphism of constructible complexes
\begin{equation}\label{IIp4:pos:restriction-formula}
 \mathcal H_{w_1,w_2}(\mathcal K_{v,w})
 \simeq
 \bigoplus_{v_1+v_2=v}
 (\mathcal K_{v_1,w_1}\boxtimes\mathcal K_{v_2,w_2})
               [d_{12}-d_{21}].
\end{equation}
In mixed Hodge modules the summand has the additional Tate twist
$(-d_{21})$, and the formula on the fixed affine base includes
the finite direct image $f_*$.
\end{proposition}

\begin{proof}
The smooth attracting piece over each fixed source product is an
affine bundle of rank $d_{21}$.  This is the
Bia\l ynicki-Birula decomposition for a smooth quasi-projective
variety; see \cite[Theorem~6.1]{IIp4:Mozgovoy2021}.  The action has a
linearized relatively ample line bundle for $\pi_v$, inherited from
the GIT construction.  A power embeds the source equivariantly in
a product of the affine base with a projective representation of
$T_0$.  Ordering the weights of its homogeneous coordinates gives
a finite filtration of its attracting locus: the condition that
coordinates below a given weight vanish is closed.  Its successive
locally closed pieces are the stated attracting bundles, with
open-and-closed fixed factors separated if necessary.

If the image of a point under $\pi_v$ has a limit as $z\to0$, then
that point also has a limit.  This follows by applying properness
to its orbit over the punctured affine line, or equivalently by the
valuative criterion at zero. Put $\Delta=d(v,w)$,
$Y=\pi_v^{-1}(X^+)$, and let $r:Y\to X^{T_0}$ be the limit of the
image under $\pi_v$. The preceding argument identifies $Y$ with the
attracting locus of the stable source. Proper base change gives
\[
q_!j^*\mathcal K_{v,w}=Rr_!\mathbb Q_Y[\Delta].
\]
The projective-coordinate weight filtration is a finite filtration
of $Y$ by relatively closed subsets. Each successive piece maps
first by its affine bundle to a fixed source product and then
properly to the fixed base. It therefore induces the claimed
filtration of the hyperbolic restriction.
Compactly supported cohomology of an affine space of dimension
$d_{21}$ is $\mathbb Q[-2d_{21}](-d_{21})$.
Writing
\[
 \Delta_0=d(v_1,w_1)+d(v_2,w_2),
\]
the corresponding successive piece is consequently
\begin{equation}\label{IIp4:pos:bb-piece}
 f_*\bigl(
 \mathcal K_{v_1,w_1}\boxtimes\mathcal K_{v_2,w_2}
 \bigr)[\Delta-\Delta_0-2d_{21}](-d_{21})
 =f_*\bigl(
 \mathcal K_{v_1,w_1}\boxtimes\mathcal K_{v_2,w_2}
 \bigr)[d_{12}-d_{21}](-d_{21}).
\end{equation}

We now pass from this filtration to its multiplicities as actual
complexes.  Use mixed Hodge modules, with the convention that
$\mathbb Q$ on a smooth variety has weight zero before shifting.
The proper direct image $\mathcal K_{v,w}$ is pure of weight $\Delta$.
It is weakly $T_0$-equivariant.  Braden's purity theorem
\cite[Theorem~8]{IIp4:Braden2003} applies to hyperbolic restriction.
The actual affine base can be embedded
$T_0$-equivariantly as a closed reduced subvariety of a finite
dimensional representation: choose finitely many weight-vector
generators of its coordinate algebra.  This ambient variety is
normal.  Apply Braden's theorem there to the closed direct image,
and use its compatibility with invariant closed direct images
\cite[Lemma~4]{IIp4:Braden2003}.  Purity then gives the same conclusion
on the actual fixed base.

Each piece in \eqref{IIp4:pos:bb-piece} is pure of the same weight $\Delta$,
since its weight is
\begin{equation}\label{IIp4:pos:weight-check}
 \Delta_0+(d_{12}-d_{21})+2d_{21}=\Delta.
\end{equation}
Both weight inequalities are preserved under extensions, so each
partial filtration complex is pure of weight $\Delta$.
In its perverse cohomology long exact sequence, a boundary map has
source pure of weight $\Delta+j$ and target pure of weight $\Delta+j+1$;
strictness for weights makes it zero.  The remaining short exact
sequences of pure polarizable perverse Hodge modules split by
semisimplicity \cite{IIp4:Saito1990}.  The underlying pure constructible
complexes are sums of their shifted semisimple perverse cohomology
objects \cite[\S5, Theorem~8]{IIp4:Braden2003}.
Thus the multiplicities are the direct sum of those of the pieces.
Forgetting Tate twists and identifying the constructible categories
through the finite homeomorphism $f$ proves
\eqref{IIp4:pos:restriction-formula}.
\end{proof}

\subsection{Multiplication of IC characters}

Write $\Xi(w_i)$ and $\Xi(w)$ for the component index sets used in
Section~\ref{IIp4:geo:section}.  Every $\operatorname{IC}_\xi$ is a direct
summand of some standard complex.  Proposition~\ref{IIp4:pos:standard-restriction}
therefore shows that its hyperbolic restriction is semisimple and
has only product intersection complexes as constituents.  In the
shift convention $t^j=[-j]$, write
\begin{equation}\label{IIp4:pos:ic-restriction}
 [\mathcal H_{w_1,w_2}(\operatorname{IC}_\xi)]
 =\sum_{\eta\in\Xi(w_1),\,\zeta\in\Xi(w_2)}
    c_\xi^{\eta,\zeta}(t)
    [\operatorname{IC}_\eta\boxtimes\operatorname{IC}_\zeta],
 \quad c_\xi^{\eta,\zeta}(t)\in\mathbb N[t,t^{-1}].
\end{equation}
The brackets here record the multiplicities of shifted semisimple
constituents.

\begin{lemma}\label{IIp4:pos:phase}
For arbitrary ambient $v_1,v_2$ and $w_1,w_2\in K$, set
$u_i=w_i-Cv_i$.  Then
\begin{equation}\label{IIp4:pos:phase-equation}
 d_{21}-d_{12}
 =\Lambda(u_1,u_2)-\Lambda(w_1,w_2).
\end{equation}
\end{lemma}

\begin{proof}
The two native pairing identities give
\[
 \Lambda(x,Cv)=(\sigma x-x)\cdot v,
 \qquad
 \Lambda(Cv,Cz)=v^T(C-C^T)z
 \quad(x\in K).
\]
Expand the right side of \eqref{IIp4:pos:phase-equation} to obtain
\begin{align*}
 &-\Lambda(w_1,Cv_2)-\Lambda(Cv_1,w_2)
                         +\Lambda(Cv_1,Cv_2)\\
 &=v_2\cdot(w_1-\sigma w_1)
   +v_1\cdot(\sigma w_2-w_2)
   +v_1^T(C-C^T)v_2.
\end{align*}
Subtracting \eqref{IIp4:pos:negative-rank} from
\eqref{IIp4:pos:positive-rank} gives this expression, using
$C^T=\sigma C$.  All arguments of $\Lambda$ in this calculation
belong to $K$, since $C\mathbb Z^I=K$.
\end{proof}

\begin{theorem}\label{IIp4:pos:geometric-positivity}
The elements $C_a$, $a\in K_+$, form a basis of the algebra spanned
by the standard characters, and
\[
 C_aC_b=\sum_{c\in K_+}m_{ab}^c(t)C_c,
 \qquad m_{ab}^c(t)\in\mathbb N[t,t^{-1}].
\]
Each sum is finite.
\end{theorem}

\begin{proof}
The unitriangular change of basis in
Theorem~\ref{IIp4:geo:canonical-character}, together with finiteness of
the set of labels below a given height, proves the basis assertion.
We check its multiplication explicitly.
Compare the multiplicity of
$\operatorname{IC}_\eta\boxtimes\operatorname{IC}_\zeta$ in the
two expansions of the restriction of $\mathcal K_{v,w}$.  Equations
\eqref{IIp4:geo:decomposition}, \eqref{IIp4:pos:restriction-formula} and
\eqref{IIp4:pos:ic-restriction} give
\begin{equation}\label{IIp4:pos:multiplicity-identity}
 \sum_{\xi\in\Xi(w)}A_{v,\xi}(t)c_\xi^{\eta,\zeta}(t)
 =\sum_{v_1+v_2=v}
 t^{d_{21}-d_{12}}
 A_{v_1,\eta}(t)A_{v_2,\zeta}(t).
\end{equation}
Multiply by $t^{\Lambda(w_1,w_2)}W^{w-Cv}$ and sum over $v$.
By Lemma~\ref{IIp4:pos:phase} the right side is the Weyl product
$\chi_\eta\chi_\zeta$.  The left side is
\begin{equation}\label{IIp4:pos:character-product}
 \chi_\eta\chi_\zeta
 =\sum_{\xi\in\Xi(w)}
 t^{\Lambda(w_1,w_2)}c_\xi^{\eta,\zeta}(t)\chi_\xi.
\end{equation}
Every coefficient on this right side is nonnegative.

Take $w_1=a,w_2=b$ and the zero-dimensional regular labels in
$\Xi(a)$ and $\Xi(b)$.  Their characters are $C_a$ and $C_b$.
For $\xi=(r,\alpha)$ on the right side,
Theorem~\ref{IIp4:geo:canonical-character} gives
$\chi_\xi=C_{a+b-Cr}$.  Combining terms with the same charge adds
nonnegative coefficients.  This is the required product formula.
There are finitely many $r$ and components, so its support is finite.
\end{proof}

\subsection{Descent to the original parameter}

Recall that $\iota$ is the faithful antihomomorphism from the native
algebra to the character algebra, and that
\[
 M_a=t^{b(a,a)}\iota(L_{Da}).
\]
After adjoining $t$ with $Q=t^2$, define
\begin{equation}\label{IIp4:pos:native-basis}
 B_a=t^{-b(a,a)}\iota^{-1}(C_{Da}),\qquad a\in K_+.
\end{equation}

\begin{theorem}\label{IIp4:pos:native-integrality}
The elements $B_a$ lie in the native algebra over
$\mathbb Z[Q,Q^{-1}]$ and form a basis there.  Their leading native
terms are $L_a$, and all their multiplication coefficients belong to
$\mathbb N[Q,Q^{-1}]$.
\end{theorem}

\begin{proof}
Define a semilinear map on the Weyl torus by
\[
 \mathsf p(t)=-t,\qquad
 \mathsf p(W^x)=(-1)^{b(x,x)}W^x.
\]
It is an algebra automorphism.  Indeed, the difference between the
two sign exponents in the image of $W^xW^y$ is
\[
 \Lambda(x,y)+b(x+y,x+y)-b(x,x)-b(y,y)
 =(b(x,y)-b(y,x))+(b(x,y)+b(y,x))
 =2b(x,y),
\]
which is even.  The map $\mathsf p$ commutes with bar.

The quadratic identity
\begin{equation}\label{IIp4:pos:quadratic-parity}
 b(a-Cv,a-Cv)-b(a,a)=d(v,a)
\end{equation}
follows by expanding its left side and using
$b(a,Cv)=-a\cdot v$ and
$b(Cv,a)=-(\sigma v)\cdot a$.
Since the point polynomials contain $t$ only through $t^2$, each
term in the standard character therefore has the same sign under
$\mathsf p$, giving
\[
 \mathsf p(M_a)=(-1)^{b(a,a)}M_a.
\]
The element $(-1)^{b(a,a)}\mathsf p(C_a)$ is bar-invariant and has
the same strict negative-power triangular expansion as $C_a$.
Uniqueness in Theorem~\ref{IIp4:geo:canonical-character} implies
\begin{equation}\label{IIp4:pos:ic-parity}
 \mathsf p(C_a)=(-1)^{b(a,a)}C_a.
\end{equation}

The native character map is fixed by this involution on each native
standard.  To verify this directly, the unnormalized torus monomial
is $Y^x=t^{-b(x,x)}W^x$, and
$\mathsf p(Y^x)=Y^x$.  Its coefficients are polynomials in $Q=t^2$;
the permutation $D$ preserves $b(x,x)$.  Thus $\mathsf p$ corresponds
under $\iota$ to replacing $t$ by $-t$ in the native coefficients.
Since $b(Da,Da)=b(a,a)$, equations
\eqref{IIp4:pos:native-basis} and \eqref{IIp4:pos:ic-parity} show that $B_a$
is fixed by this coefficient involution.  A Laurent polynomial in
$t$ with integer coefficients is fixed by $t\mapsto-t$ exactly
when all its odd-degree coefficients vanish.  Hence $B_a$ belongs
to the original coefficient ring $\mathbb Z[Q,Q^{-1}]$.

The leading term is $L_a$, because
$M_{Da}=t^{b(a,a)}\iota(L_a)$.  The remaining terms have smaller
height: $D$ preserves the height row, and the geometric transition
is strictly triangular in that height.  The finite unitriangular
transition and its finite inverse prove the basis assertion over
$\mathbb Z[Q,Q^{-1}]$.

Finally, the antihomomorphism reverses the two factors once.  If
$m_{Db,Da}^{Dc}(t)$ is the coefficient from
Theorem~\ref{IIp4:pos:geometric-positivity}, then
\begin{equation}\label{IIp4:pos:native-product-coefficient}
 B_aB_b
 =\sum_c
 t^{b(c,c)-b(a,a)-b(b,b)}
 m_{Db,Da}^{Dc}(t)B_c.
\end{equation}
Each displayed coefficient is a nonnegative Laurent polynomial in
$t$.  Since the $B_c$ form a basis over the original coefficient
ring, each coefficient is fixed by $t\mapsto-t$ and has only even
exponents.  Replacing $t^2$ by $Q$ places it in
$\mathbb N[Q,Q^{-1}]$, as asserted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{IIp4:thm:main}]
Proposition~\ref{IIp4:prop:hall-polynomials} gives part~\textup{(i)}.
Theorem~\ref{IIp4:geo:canonical-character} constructs the IC characters,
and Theorem~\ref{IIp4:pos:native-integrality} proves their native
unitriangularity, integrality and positive multiplication. These
are parts~\textup{(ii)} and~\textup{(iii)}.
\end{proof}

\section{The center in types \texorpdfstring{$E_7$ and even $D_n$}{E7 and even Dn}}
\label{IIp4:sec:center}

We now assume that the curve has type $E_7$ or $D_n$ with $n$ even. Let $N=7$ or $N=n$, respectively, and use the two-layer labeling of Section~\ref{IIp4:sec:models}. Thus $\sigma$ interchanges the layers,
\[
C=\begin{pmatrix}E&E^{\mathsf T}\\E^{\mathsf T}&E\end{pmatrix},
\qquad E=1-\operatorname{Adj}(Q_0),
\]
where $Q_0$ is the chosen orientation of the Dynkin tree. Define
\[
Z_{\rm lat}=\bigoplus_{i=1}^N\mathbb Zg_i,
\qquad g_i=e_{i,0}+e_{i,1}.
\]
Every $g_i$ is balanced. Write $Z_{\rm lat,+}=Z_{\rm lat}\cap K_+$.

\subsection{The cyclic character specialization}

Let $h_i$ be the cut height, so $h_j=h_i-1$ on a cut arrow $i\to j$. The actual cyclic quiver has the following spectral labeling at $\epsilon=i$:
\begin{equation}\label{IIp4:eq:center-spectral}
W_{i,k}\longleftrightarrow\epsilon^{h_i+2k},\qquad
V_{i,k}\longleftrightarrow\epsilon^{h_i+1+2k},\qquad k\in\mathbb Z/2.
\end{equation}
The root monomial at $V_{i,k}$ uses the two framing positions over $i$ and the adjacent framing positions with exponent $h_i+1+2k$. If $j\to i$ is a cut arrow, then $h_j=h_i+1$, so the adjacent layer is $k$. If $i\to j$, then $h_j=h_i-1$, so that layer is $k+1$. Consequently these root columns are exactly the columns of $C$ above. The relations and the stability condition are also preserved: every arrow decreases the spectral exponent by one, and every mesh relation decreases it by two, modulo four. This identifies the framed varieties with the cyclic varieties in \cite[\S2.2]{IIp4:Qin2016} for period four.

For $a\in K_+$, define the tuple of Drinfeld polynomials
\begin{equation}\label{IIp4:eq:center-drinfeld}
P_i^a(u)=\prod_{k=0}^1(1-\epsilon^{h_i+2k}u)^{a_{i,k}}.
\end{equation}
Nakajima's IC character theorem for cyclic quiver varieties
\cite[Theorem~8.1, Lemma~8.4 and Theorem~8.6]{IIp4:Nakajima2004}
identifies $C_a|_{t=1}$ with the $\epsilon$-character of the simple
type~1 module $L(a)$ for the divided-power specialization
$U^{\rm res}_\epsilon(L\mathfrak g)$ having polynomials
\eqref{IIp4:eq:center-drinfeld}. Here $\mathfrak g$ has type $E_7$ or $D_n$.
The complete-character construction retains all components before
identifying equal characters, as in Section~\ref{IIp4:geo:section}.

We record the Frobenius input with its parameter convention.
Put $o_i=(-1)^{h_i}$. Since adjacent heights have opposite parity,
the signs $o_i$ form the bipartite signs of the Dynkin graph. The order
of $\epsilon^2$ is $l=2$, and $\epsilon^{l^2}=1$. For a pair of opposite
spectral positions,
\begin{equation}\label{IIp4:eq:center-pair-polynomial}
(1-\epsilon^{h_i}u)(1+\epsilon^{h_i}u)=1-o_i u^2.
\end{equation}
The even-$l$ convention in the quantum Frobenius theorem is
$P_i(u)=\overline P_i(o_i u^2)$
\cite[Theorem~5.4 and \S5.3]{IIp4:FM2002}.
Thus \eqref{IIp4:eq:center-pair-polynomial} corresponds to the classical
polynomial $\overline P_i(z)=1-z$ at every vertex. All the classical
factors occur at the same evaluation point $1$.

For the pair-min decomposition $a=s+\gamma$ of
\eqref{IIp4:eq:intro-pair-min}, write $\gamma=\sum_i c_i g_i$ and
$\mu=\sum_i c_i\omega_i$, where $\omega_i$ are the fundamental weights
of $\mathfrak g$. The tuple $P^s$ is $l$-acyclic: at each vertex at
least one of its two opposite spectral roots has multiplicity zero.
The Frobenius decomposition gives
\begin{equation}\label{IIp4:eq:center-FM}
L(a)\simeq L(s)\otimes\operatorname{Fr}^*V_\mu(1).
\end{equation}
Here $V_\mu(1)$ is the simple classical loop module obtained by
evaluation at $1$ from the simple $\mathfrak g$-module of highest weight
$\mu$. This is the specialization of
\cite[Theorem~5.4, Corollary~5.5 and Theorem~5.7]{IIp4:FM2002}.
In the present simply laced types the lacing number is one, so the
root-of-unity restriction in that theorem is satisfied.
Combining its character substitution with the ordinary character
formula for evaluation modules \cite[Lemma~5.8]{IIp4:FM2002} sends the
classical weight variable at vertex $i$ and evaluation point $1$
to $W^{g_i}$. In particular,
\begin{equation}\label{IIp4:eq:center-specialized}
C_\gamma(1)\in\mathbb Z[Z_{\rm lat}],\qquad
C_s(1)C_\gamma(1)=C_{s+\gamma}(1).
\end{equation}

\subsection{Lifting the factorization}

Let $\mathcal B$ be the $\mathbb Z[t,t^{-1}]$-algebra spanned by the
characters $C_a$ in $\mathbb T$. This is the image of the native
algebra after adjoining $t$ and applying $\iota$.

\begin{lemma}\label{IIp4:lem:center-radical}
The radical of $\Lambda$ on $K$ is $Z_{\rm lat}$.
\end{lemma}
\begin{proof}
For $x\in K$ and $v\in\mathbb Z^I$, the intrinsic pairing identities give
\[
\Lambda(x,Cv)=(\sigma x-x)\cdot v.
\]
Since $C\mathbb Z^I=K$, the left side vanishes for all second arguments
in $K$ if and only if the right side vanishes for every integral $v$.
This is equivalent to $\sigma x=x$. The fixed integral vectors under
the layer exchange are exactly $\sum_i c_i g_i$, with $c_i\in\mathbb Z$;
all such vectors are balanced.
\end{proof}

\begin{proposition}\label{IIp4:prop:center-factor}
For $\gamma\in Z_{\rm lat,+}$, the character $C_\gamma$ is central in
$\mathcal B$. For every restricted $s\in K_+$,
\begin{equation}\label{IIp4:eq:center-character-factor}
C_sC_\gamma=C_\gamma C_s=C_{s+\gamma}.
\end{equation}
\end{proposition}
\begin{proof}
The IC character construction gives a finite expansion
\[
C_\gamma=\sum_{u\in K}f_u(t)W^u,
\qquad f_u(t)\in\mathbb N[t,t^{-1}].
\]
For $u\notin Z_{\rm lat}$, \eqref{IIp4:eq:center-specialized} implies
$f_u(1)=0$. The value at $1$ of a nonnegative Laurent polynomial is
the sum of its coefficients, so $f_u(t)=0$. Each surviving monomial
is central by Lemma~\ref{IIp4:lem:center-radical}. This proves centrality
for every $t$.

Write the positive basis product as
\[
C_sC_\gamma=\sum_{a\in K_+}h_a(t)C_a,
\qquad h_a(t)\in\mathbb N[t,t^{-1}].
\]
The characters $C_a(1)$ are linearly independent: each has unit leading
monomial $W^a$, and all its other exponents have strictly smaller
height. Therefore \eqref{IIp4:eq:center-specialized} gives
$h_a(1)=0$ for $a\ne s+\gamma$ and $h_{s+\gamma}(1)=1$.
Nonnegativity implies that all the former polynomials vanish and the
latter is a single power of $t$. Its exponent is determined by the
leading term. The coefficient of $W^{s+\gamma}$ in the product of the
two unit leading terms is $t^{\Lambda(s,\gamma)}=1$. Every other
product of terms has smaller height. The remaining coefficient is
therefore $1$, proving \eqref{IIp4:eq:center-character-factor}.
\end{proof}

\subsection{The full formal center}

\begin{proposition}\label{IIp4:prop:center-polynomial}
With $A_t=\mathbb Z[t,t^{-1}]$, one has
\[
Z(\mathcal B)=A_t[C_{g_1},\ldots,C_{g_N}],
\qquad
\mathcal B=\bigoplus_{s\text{ restricted}}Z(\mathcal B)C_s.
\]
The first ring is a polynomial ring over $A_t$.
\end{proposition}
\begin{proof}
Take $z\in Z(\mathcal B)$ and expand it in the $C$ basis. Let $H$ be
the largest height of a label with nonzero coefficient. For a label
$a$ of height $H$, write that coefficient as $z_a\in A_t$. Commute
$z$ with the standard character $M_h$, where $h\in K_+$. The coefficient
of the highest monomial $W^{a+h}$ is
\[
z_a\bigl(t^{\Lambda(a,h)}-t^{-\Lambda(a,h)}\bigr).
\]
Terms of smaller height contribute only to smaller heights, and
different labels of height $H$ yield different exponents $a+h$.
Thus the displayed coefficient is zero. The ring $A_t$ is an integral
domain and $z_a\ne0$, so $\Lambda(a,h)=0$.

The cone $K_+$ generates $K$ as a group. Indeed, the all-ones vector
$\mathbf1$ is balanced, and for $x\in K$ a sufficiently large integer
$m$ has $x+m\mathbf1\in K_+$. Applying the preceding conclusion to
all $h\in K_+$ gives $a\in Z_{\rm lat}$. Since $a$ is nonnegative,
$a\in Z_{\rm lat,+}$, and $C_a$ is central by
Proposition~\ref{IIp4:prop:center-factor}. Subtract $z_aC_a$ and repeat.
There are finitely many labels under any height bound, so this proves
that the $C_\gamma$, $\gamma\in Z_{\rm lat,+}$, form an $A_t$-basis
of the center.

For $\gamma=\sum_i c_i g_i$, the element
\[
\prod_i C_{g_i}^{c_i}
\]
has unit leading term $W^\gamma$, because all $g_i$ belong to the
radical of $\Lambda$. Its other terms have smaller height. It is
central, so its $C$-basis expansion is $C_\gamma$ plus central basis
elements of smaller height. Induction on height expresses every
$C_\gamma$ as a polynomial in the $C_{g_i}$. To prove algebraic
independence, take a nonzero finite polynomial relation and examine
the largest height among its exponent vectors $\sum_i c_i g_i$.
The vectors at that height are distinct, and their unit leading
monomials cannot cancel. This contradicts the relation.

By \eqref{IIp4:eq:center-character-factor}, every $C_a$ is a product
$C_sC_\gamma$, so the restricted characters generate $\mathcal B$
over its center. Suppose that $\sum_s z_sC_s=0$, with finitely many
$z_s\in Z(\mathcal B)$. Expand
$z_s=\sum_\gamma a_{s,\gamma}C_\gamma$. The exact product formula gives
\[
\sum_{s,\gamma}a_{s,\gamma}C_{s+\gamma}=0.
\]
The pair-min decomposition is unique, so all labels $s+\gamma$ in
this sum are distinct. The $C$-basis independence forces every
$a_{s,\gamma}=0$, proving freeness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{IIp4:thm:center-intro}]
The vertex involution $D$ fixes every $g_i$ and preserves the
restricted-label condition. It is an anti-isometry for $b$, so
$b(Da,Da)=b(a,a)$. Applying the anti-homomorphism $\iota^{-1}$ to
\eqref{IIp4:eq:center-character-factor}, in the order
$C_{D\gamma}C_{Ds}$, gives
\begin{align*}
B_sB_\gamma
&=t^{-b(s,s)-b(\gamma,\gamma)}
  \iota^{-1}(C_{D\gamma}C_{Ds})\\
&=t^{b(s+\gamma,s+\gamma)-b(s,s)-b(\gamma,\gamma)}B_{s+\gamma}\\
&=Q^{b(s,\gamma)}B_{s+\gamma}.
\end{align*}
The last equality uses $b(s,\gamma)=b(\gamma,s)$, which follows from
Lemma~\ref{IIp4:lem:center-radical}. Centrality gives the opposite order
as well.

The center argument can now be carried out over
$A_Q=\mathbb Z[Q,Q^{-1}]$ with the $B$ basis. Alternatively, extend
scalars to $A_t$ and apply Proposition~\ref{IIp4:prop:center-polynomial}.
Every central element over $A_Q$ has a finite $B$-basis expansion;
the highest-term argument forces its labels into $Z_{\rm lat,+}$,
and subtracting these central basis elements terminates. Thus its
center has $A_Q$-basis $\{B_\gamma\}$. The product of fundamental
central elements has the form
\[
\prod_i B_{g_i}^{c_i}=Q^mB_\gamma+
\sum_{\height(\gamma')<\height(\gamma)}a_{\gamma'}(Q)B_{\gamma'},
\qquad m\in\mathbb Z.
\]
The leading coefficient $Q^m$ is a unit of $A_Q$. The same finite
induction proves polynomial generation, and distinct highest labels
prove algebraic independence. Finally the factor
$Q^{b(s,\gamma)}$ in the exact product is a unit, so the generation
and independence proof for the restricted basis works over $A_Q$.
\end{proof}

\section{Generation and cluster questions}
\label{IIp4:sec:problems}

For a fixed finite field and a finite-length $R$-module $T$, let
$\rho_T$ be the normalized stable quotient operator of
Section~\ref{IIp4:sec:native}. For $d\geq0$, define the uncolored operator
\[
H_d=\sum_{\substack{[T]\\\ell_R(T)=d}}\rho_T.
\]
There are finitely many isomorphism classes in this sum: every such
$T$ is a module over the finite ring $R/\mathfrak m^d$. Let
$\mathcal H_R(q)$ be the $\mathbb Q$-subalgebra of
$\mathcal A_R\otimes_{Q\mapsto q}\mathbb Q$ generated by all $H_d$.

\begin{problem}\label{IIp4:prob:uncolored}
For the split $E_7$ curve, determine whether
\[
\mathcal H_R(q)=\mathcal A_R\otimes_{Q\mapsto q}\mathbb Q
\]
for every finite field in \eqref{IIp4:eq:intro-rings}. Determine a finite
set of lengths generating $\mathcal H_R(q)$ and describe its center.
\end{problem}

The cone $(K\otimes\mathbb R)\cap\mathbb R_{\geq0}^I$ is rational
polyhedral, so Gordan's lemma makes $K_+$ finitely generated.
Let $\mathcal G\subset K_+$ be its Hilbert basis, namely the set of
nonzero labels that cannot be written as a sum of two nonzero labels
in $K_+$.

\begin{problem}\label{IIp4:prob:pieri}
Find uniform formulas for the coefficients $p_{ab}^c(Q)$ in
\eqref{IIp4:eq:intro-positive} when $a\in\mathcal G$ and $b\in K_+$.
Determine the multiplication relations among the corresponding
fundamental elements $B_a$.
\end{problem}

\begin{problem}\label{IIp4:prob:cluster}
Construct quantum seeds in the skew field of the intrinsic quantum
torus of $(K,\Lambda)$ that are compatible with the image of
$\mathcal A_R\otimes_{Q=t^2}\mathbb Q(t)$. Specify the coefficient
variables and their localization, and determine whether the resulting
quantum cluster algebra, or its upper quantum cluster algebra, equals
that localization of the native algebra. Determine the relation of
the IC basis to the cluster monomials.
\end{problem}

\endgroup

\clearpage
\part{Directed \texorpdfstring{$M$}{M}-matrix positive geometries}
\begingroup
\let\theorem\ClusterFivetheorem
\let\endtheorem\endClusterFivetheorem
\let\proposition\ClusterFiveproposition
\let\endproposition\endClusterFiveproposition
\let\lemma\ClusterFivelemma
\let\endlemma\endClusterFivelemma
\let\corollary\ClusterFivecorollary
\let\endcorollary\endClusterFivecorollary
\let\definition\ClusterFivedefinition
\let\enddefinition\endClusterFivedefinition
\let\example\ClusterFiveexample
\let\endexample\endClusterFiveexample
\let\remark\ClusterFiveremark
\let\endremark\endClusterFiveremark
\let\R\ClusterFiveR
\let\C\ClusterFiveC
\let\Pj\ClusterFivePj
\let\cB\ClusterFivecB
\let\cN\ClusterFivecN
\let\dd\ClusterFivedd
\let\diag\ClusterFivediag
\let\Res\ClusterFiveRes
\let\sgn\ClusterFivesgn
\let\crk\ClusterFivecrk
\let\adj\ClusterFiveadj
\ClusterPartContents{cpart5}

\section{Introduction}

Let $C=(c_{ij})$ be an entrywise nonnegative real $n\times n$ matrix. We study the domain
\begin{equation}\label{IIp5:eq:domain-intro}
 U_C=\{d\in\R^n:\diag(d_1,\ldots,d_n)-C
                 \text{ is a nonsingular $M$-matrix}\}
\end{equation}
and its closure in ordinary real projective space. We prove that this closure is a positive geometry and describe every boundary occurring in its recursive definition. The canonical form in the affine chart is
\begin{equation}\label{IIp5:eq:form-intro}
 \Omega_C=\frac{\dd d_1\wedge\cdots\wedge\dd d_n}
                  {\det(\diag(d)-C)}.
\end{equation}
The finite boundary is controlled by the strongly connected components of the directed support of $C$. After any collection of finite boundaries has been imposed, the remaining boundary at infinity is a union of explicitly specified coordinate simplices.

The matrix theory underlying \eqref{IIp5:eq:domain-intro} is classical. For matrices with nonpositive off-diagonal entries, Fiedler and Pt\'ak \cite{IIp5:FP} studied equivalent conditions involving positive principal minors and a nonnegative inverse. Plemmons \cite{IIp5:Plemmons} organized the nonsingular $M$-matrix criteria into principal-minor, inverse, stability, and diagonal-dominance conditions. These criteria identify the finite positive region. Perron--Frobenius theory describes its irreducible singular boundary through a positive kernel vector. We give the matrix arguments needed below, including the behavior of reducible matrices.

Arkani-Hamed, Bai, and Lam \cite{IIp5:ABL} introduced the recursive definition of a positive geometry: a real region carries a rational top form whose boundary residues are the canonical forms of its oriented boundaries. Their examples include a Cayley cubic with a plane boundary and its higher-dimensional analogues. These examples occur in the present family. If $C$ has every off-diagonal entry equal to one and zero diagonal, a projective linear change of coordinates turns $\det(\diag(d)-tC)$ into the generalized Cayley polynomial; see Section~\ref{IIp5:sec:examples}. The directed family also contains cubic surfaces with three ordinary double points, whereas the Cayley cubic has four. We prove this distinction by computing all singular points.

Several established constructions explain why \eqref{IIp5:eq:form-intro} is a natural candidate. In the symmetric case, the positive parameterization
\begin{equation}\label{IIp5:eq:stz-intro}
 d_i=\frac{a_i+(Cx)_i}{x_i},\qquad a_i>0,\quad x_i>0,
\end{equation}
and its Jacobian appear in the work of Letac and Weso\l{}owski on multivariate reciprocal inverse Gaussian distributions and the Sabot--Tarr\`es--Zeng integral \cite[Lemma~2.4 and Corollary~2.5]{IIp5:LW}. The same calculation works for directed matrices. Positive Schur complements give another rational parameterization, with triangular Jacobian and determinant equal to the product of its coordinates. This is an explicit instance of the rational cylindrical approach to canonical forms discussed by Dian, Heslop, and Stewart \cite[Section~3.6]{IIp5:DHS}. These parameterizations determine a logarithmic volume on the open domain. The projective boundary theorem identifies the actual boundary carriers and verifies their residues, including intersections and singular points at infinity.

The relation with Laurent phenomenon algebras comes from their established seed structure. Following the cluster-algebra framework of Fomin and Zelevinsky \cite{IIp5:FZ}, Lam and Pylyavskyy introduced Laurent phenomenon algebras \cite{IIp5:LP} and classified the seeds of their linear graph family \cite{IIp5:LLP}. Their preprints appeared in 2012 and the papers were published in 2016. For a directed graph, the internal variables of a seed are principal determinants indexed by a maximal nested collection of strongly connected vertex sets. Dantas e Moura, Telekicherla Kandalam, and Woodruff subsequently proved that graph-LP cluster monomials form a basis over the coefficient ring \cite{IIp5:DKW}. Recent preprints of Glew \cite{IIp5:Glew} and Glew--Pylyavskyy \cite{IIp5:GP} treat Laurent positivity and nonnegative expansions in cluster monomials, respectively. Here we use the known seed classification to construct the inverse of every positive seed chart. The inverse proceeds through the strongly connected children of each nested set and a scalar Schur complement. It also proves algebraic independence after positive coefficient specialization.

Two algebraic-geometric results enter the comparison with existing theory. Brion's theorem on multiplicity-free subvarieties of flag varieties \cite{IIp5:Brion} proves normality of the multiaffine affine determinant hypersurfaces used here. We separately prove normality of their intersections in ordinary projective space. Brown and Dupont \cite{IIp5:BD} developed canonical forms through mixed Hodge theory. Their linear-fibration propositions imply, by successive elimination of the diagonal variables, that the boundary pair of \eqref{IIp5:eq:form-intro} has genus zero and combinatorial rank one. Section~\ref{IIp5:sec:hodge} records this consequence with its precise hypotheses. Recent work of Sturmfels and Telen \cite{IIp5:ST} studies cubic surfaces in the genus-zero arrangement framework and includes the Cayley example among its singular cases.

The main result is the complete recursive structure in the specified projective compactification. For every set $J$ of strongly connected components, the corresponding finite-boundary carrier $X_J$ is an integral normal complete intersection. Its finite boundary components are obtained by adjoining one component to $J$. Its infinity components are obtained by choosing one zero coordinate in each member of $J$. We prove that all their nonnegative real points are attained as limits, identify the relative interior, and calculate every iterated residue with its induced orientation. The proofs occupy Sections~\ref{IIp5:sec:matrix}--\ref{IIp5:sec:canonical}; the graph-LP charts and examples follow in Sections~\ref{IIp5:sec:atlas} and~\ref{IIp5:sec:examples}.

\section{The domain and the boundary theorem}\label{IIp5:sec:matrix}

\subsection{Conventions and statement}

Write $[n]=\{1,\ldots,n\}$, where $n\geq1$. An inequality between real matrices or vectors is entrywise. The vector $\mathbf1$ has all entries equal to one, and $E_{jj}$ is the matrix unit on the current index set with its sole nonzero entry, equal to one, in position $(j,j)$. A real matrix is a \emph{$Z$-matrix} if its off-diagonal entries are nonpositive. An \emph{$M$-matrix} is a matrix $sI-N$ with $N\geq0$ and $s\geq\rho(N)$, where $\rho$ denotes spectral radius. It is nonsingular precisely when $s>\rho(N)$. A singular $M$-matrix is allowed in statements about boundary points.

Fix $C\geq0$. Its directed support has an edge $i\to j$ when $i\ne j$ and $c_{ij}>0$. Let $\cB$ be its set of strongly connected components, including singletons. For an index set $R\subseteq[n]$, a subscript $R$ on a vector denotes restriction to those coordinates, and a subscript $R$ on a matrix denotes its principal submatrix; two subscripts denote the corresponding rectangular submatrix. Empty determinants equal one. We write $V$ for the complex zero locus of the specified polynomials, in the indicated affine or projective space. In homogeneous coordinates $[t:d_1:\cdots:d_n]$, put
\begin{equation}\label{IIp5:eq:homogeneous}
 M(t,d)=\diag(d)-tC,\qquad
 F_B(t,d_B)=\det M(t,d)_B\quad(B\in\cB).
\end{equation}
The abbreviation $M(d)$ means $M(1,d)$. Ordering the components topologically makes $C$ block triangular, so
\begin{equation}\label{IIp5:eq:factorization}
 F(t,d):=\det M(t,d)=\prod_{B\in\cB}F_B(t,d_B).
\end{equation}

For $J\subseteq\cB$, define
\begin{equation}\label{IIp5:eq:XJ}
 X_J=V(F_B:B\in J)\subseteq\Pj^n_{\C}.
\end{equation}
Let $S_J\subset X_J(\R)$ be the locus in $t=1$ on which $M(d)_B$ is singular $M$ for $B\in J$ and nonsingular $M$ for $B\notin J$. Let $P_J$ be its closure in $X_J(\R)$. In particular, $X_\varnothing=\Pj^n$ and $P_\varnothing$ is the projective closure of $U_C$.

We use the normal-variety recursive definition of a positive geometry in \cite[Section~2 and Appendix~A]{IIp5:ABL}. For a normal projective variety $X$ defined over $\R$, its positive part $P$ is a compact semialgebraic set that is the closure of an oriented smooth real interior. The boundary carriers are the codimension-one components of the Zariski closure of $\partial P=P\setminus\operatorname{int}_{X(\R)}P$. Each such carrier $Y$ has positive part
\[
 \overline{\operatorname{int}_{Y(\R)}\bigl(Y(\R)\cap\partial P\bigr)}.
\]
In positive dimension, the canonical form has simple poles exactly on these carriers, no other divisorial poles, and residues equal to their canonical forms. An oriented point has canonical form $+1$ or $-1$.

Our residue convention is
\begin{equation}\label{IIp5:eq:res-convention}
 \omega=\eta\wedge\frac{\dd u}{u}+\text{terms regular along }u=0,
 \qquad \Res_{u=0}\omega=\eta|_{u=0}.
\end{equation}
The normal factor occurs last. In real dimension $m$, a local orientation represented by
$\dd y_1\wedge\cdots\wedge\dd y_{m-1}\wedge\dd u$, with the positive region on $u\geq0$, induces the displayed $y$-orientation on the boundary. For an ordered tuple $\mathbf B=(B_1,\ldots,B_k)$ of distinct components, $\Res_{\mathbf B}$ means successive residues first along $F_{B_1}=0$, then along $F_{B_2}=0$, and so on. Thus a local expression adapted to this operation has the normal factors in the order
$\dd F_{B_k}/F_{B_k},\ldots,\dd F_{B_1}/F_{B_1}$ at the right.

Set $z_0=t$, $z_i=d_i$ for $i\geq1$, and write
\begin{equation}\label{IIp5:eq:mu}
 \mu=\sum_{r=0}^n(-1)^r z_r\,
 \dd z_0\wedge\cdots\wedge\widehat{\dd z_r}\wedge\cdots\wedge\dd z_n,
 \qquad \Omega=\frac{\mu}{tF(t,d)}.
\end{equation}
The numerator and denominator both have homogeneous weight $n+1$, and contraction of $\mu$ with the Euler vector field $\sum_r z_r\partial_{z_r}$ is zero. Thus $\Omega$ descends to a rational top form on $\Pj^n$. On $t=1$ it is \eqref{IIp5:eq:form-intro}. Orient $U_C$ by $\dd d_1\wedge\cdots\wedge\dd d_n$.

\Needspace{6\baselineskip}
\begin{theorem}\label{IIp5:thm:main}
For every entrywise nonnegative real matrix $C$ and every $J\subseteq\cB$, let $k=|J|$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $X_J$ is an integral normal complete intersection of dimension $n-k$. The set $S_J$ is its smooth connected positive interior: it equals the relative topological interior of $P_J$ in $X_J(\R)$.
\item The finite boundary components of $(X_J,P_J)$ are
\[
 (X_{J\cup\{B\}},P_{J\cup\{B\}}),\qquad B\in\cB\setminus J.
\]
\item If $n-k>0$, its infinity boundary components are the linear spaces
\begin{equation}\label{IIp5:eq:infty-components}
 Z_\iota=\{t=0,\ d_{i_B}=0\text{ for }B\in J\},
 \qquad \iota=(i_B)_{B\in J},\quad i_B\in B,
\end{equation}
with positive parts $\Delta_\iota=Z_\iota(\R)\cap\{[0:d]:d\geq0\}$. Each $\Delta_\iota$ is a coordinate simplex. For $J=\varnothing$ this is the full nonnegative simplex in $t=0$.
\item For each ordering $\mathbf B$ of $J$, the pair $(X_J,P_J)$, with its induced orientation, is a positive geometry with canonical form
\begin{equation}\label{IIp5:eq:iterated-form}
 \Omega_{\mathbf B}=\Res_{\mathbf B}\Omega.
\end{equation}
Every complete recursive boundary flag ends with residue $+1$ or $-1$. After an infinity component is reached, the remaining boundaries are its ordinary simplex faces.
\end{enumerate}
\end{theorem}

\subsection{Matrix facts and positive cells}

We record the matrix facts used in the proof. The standard characterizations may also be found in \cite{IIp5:FP,IIp5:Plemmons}.

\begin{lemma}\label{IIp5:lem:M}
Let $A$ be a real $Z$-matrix.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $A$ is a nonsingular $M$-matrix if and only if there is a vector $v>0$ with $Av>0$. In this case $A^{-1}\geq0$, its diagonal entries are positive, and every principal submatrix is a nonsingular $M$-matrix with positive determinant.
\item The $M$-matrices with fixed off-diagonal entries form a closed set. Each singular one is a limit of nonsingular ones obtained by adding $\varepsilon I$.
\item If $A$ is irreducible and singular $M$, then it has corank one, positive left and right kernel vectors, and positive proper principal minors. Its adjugate has strictly positive entries.
\end{enumerate}
\end{lemma}

\begin{proof}
First, the spectral criterion is independent of the nonnegative representation chosen. If $A=s_0I-N_0$ is $M$, every eigenvalue of $A$ has nonnegative real part, strictly positive in the nonsingular case. For any $s$ with $N=sI-A\geq0$, Perron--Frobenius theory makes $s-\rho(N)$ a real eigenvalue of $A$. Hence it is nonnegative, and strictly positive when $A$ is nonsingular $M$.

For $A=sI-N$ with $N\geq0$ and $s>\rho(N)$, the convergent Neumann expansion
\[
 A^{-1}=\frac1s\sum_{r\geq0}\left(\frac Ns\right)^r
\]
is nonnegative and has positive diagonal. Taking $v=A^{-1}\mathbf1$ gives $v>0$ and $Av=\mathbf1$. Conversely, if $v>0$ and $Av>0$, conjugation by $Q=\diag(v)$ gives a $Z$-matrix $Q^{-1}AQ$ with strictly positive row sums. Its diagonal entries are positive and strictly exceed the sums of the absolute values of the off-diagonal entries in their rows. Choose $s$ at least their maximum. Then $N'=sI-Q^{-1}AQ\geq0$ has every row sum strictly less than $s$, so $\rho(N')<s$. This proves the converse.

For a principal index set $R$, the original positive witness satisfies
$A_Rv_R\geq(Av)_R>0$. Thus $A_R$ is again nonsingular $M$. To see that its determinant is positive, use $A_R=sI-N_R$ and continuously replace $N_R$ by $\lambda N_R$, $0\leq\lambda\leq1$. The determinant never vanishes and starts at $s^{|R|}>0$.

For a convergent sequence with the fixed off-diagonal entries, choose one sufficiently large $s$ so that all its terms and its limit have nonnegative $sI-A$. Continuity of the spectral radius preserves $\rho(sI-A)\leq s$. Conversely, if $A=sI-N$ is singular $M$, then $A+\varepsilon I=(s+\varepsilon)I-N$ is nonsingular $M$. This proves (ii).

For (iii), take $s>0$ with $A=sI-N$ and $N\geq0$ irreducible. Perron--Frobenius theory gives a simple eigenvalue $s=\rho(N)$ and positive left and right eigenvectors. Every proper principal submatrix $N_R$ has $\rho(N_R)<s$, so the determinant argument above gives $\det A_R>0$. Since $A$ has rank one less than its size, its adjugate is a nonzero scalar multiple of the outer product of its right and left kernel vectors. Its diagonal cofactors are positive proper principal minors, so that scalar is positive. For size one, the same conclusions hold with the empty minor equal to one.
\end{proof}

\begin{lemma}\label{IIp5:lem:product}
The matrix $M(d)$ is an $M$-matrix, respectively a nonsingular $M$-matrix, if and only if each $M(d)_B$, $B\in\cB$, has the same property. In particular,
\[
 U_C=\prod_{B\in\cB}U_{C_B}.
\]
\end{lemma}

\begin{proof}
Choose $s$ so that $N=sI-M(d)\geq0$. A simultaneous row and column permutation makes $N$ block triangular with diagonal blocks $N_B$. Its spectrum is the union of their spectra, whence $\rho(N)=\max_B\rho(N_B)$. Both assertions follow from comparison with $s$.
\end{proof}

\begin{proposition}\label{IIp5:prop:positive-chart}
Fix $a\in\R_{>0}^n$. The maps
\begin{equation}\label{IIp5:eq:initial-chart}
 d_i=\frac{a_i+(Cx)_i}{x_i},\qquad
 x=M(d)^{-1}a
\end{equation}
are mutually inverse rational diffeomorphisms between $\R_{>0}^n$ and $U_C$. Along the fixed-$a$ domain,
\begin{equation}\label{IIp5:eq:jacobian}
 \frac{\partial d}{\partial x}=-\diag(x)^{-1}M(d),\qquad
 \Omega_C=(-1)^n\bigwedge_{i=1}^n\frac{\dd x_i}{x_i}.
\end{equation}
\end{proposition}

\begin{proof}
The first formula gives $M(d)x=a>0$, so Lemma~\ref{IIp5:lem:M} implies $d\in U_C$. Conversely, the nonnegative inverse of a nonsingular $M$-matrix has positive diagonal, so $M(d)^{-1}a>0$. The equation $M(d)x=a$ recovers every formula for $d_i$ and proves that the maps are inverse. Their displayed denominators are nonzero on their respective domains, which proves the rational and smooth assertions.

For $i\ne j$, $\partial d_i/\partial x_j=c_{ij}/x_i$; for $i=j$, it is $-(d_i-c_{ii})/x_i$. These are exactly the entries of the matrix in \eqref{IIp5:eq:jacobian}. Taking its determinant gives the differential-form identity, including its sign.
\end{proof}

\begin{remark}\label{IIp5:rem:pivots}
There is also a positive chart from successive Schur complements. Let $M_k=M(d)_{[k]}$ and define
\[
 s_1=d_1-c_{11},\qquad
 s_k=d_k-c_{kk}-C_{k,[k-1]}M_{k-1}^{-1}C_{[k-1],k}\quad(k\geq2).
\]
Given $s_1,\ldots,s_n>0$, these equations determine $d_1,\ldots,d_n$ successively. At each step the Schur block inverse, as in \eqref{IIp5:eq:Schur-inverse}, is nonnegative. Hence $v=M_k^{-1}\mathbf1>0$ and $M_kv=\mathbf1$, so Lemma~\ref{IIp5:lem:M} gives a nonsingular $M$-matrix. Conversely, for $d\in U_C$, the principal matrices $M_k$ are nonsingular $M$ and $s_k=\det M_k/\det M_{k-1}>0$, with $\det M_0=1$. Thus this is a rational diffeomorphism. Since $s_k$ depends only on $d_1,\ldots,d_k$ and $\partial s_k/\partial d_k=1$, its Jacobian determinant is one. The determinant identities telescope to
\[
 \det M(d)=\prod_{k=1}^ns_k,\qquad
 \Omega_C=\bigwedge_{k=1}^n\frac{\dd s_k}{s_k}.
\]
\end{remark}

\begin{lemma}\label{IIp5:lem:singular-cell}
For a strongly connected block $B$, the locus of $d_B$ for which $M(d)_B$ is singular $M$ is a smooth connected cell of dimension $|B|-1$. It is parameterized by
\begin{equation}\label{IIp5:eq:kernel-chart}
 d_i=\frac{(C_Bv)_i}{v_i}\quad(i\in B),
 \qquad v\in\R_{>0}^B/\R_{>0}.
\end{equation}
Every proper principal minor is positive at each point of this cell.
\end{lemma}

\begin{proof}
For $v>0$, the formula gives $M(d)_Bv=0$. Conjugation by $\diag(v)$ gives a $Z$-matrix with zero row sums. If $s$ is sufficiently large, its complementary nonnegative matrix has constant row sum $s$, hence spectral radius $s$. Thus it is singular $M$. Lemma~\ref{IIp5:lem:M}(iii) proves the reverse parameterization and uniqueness of the kernel ray. A column of $\adj(M(d)_B)$ is strictly positive and recovers that ray. Normalizing any one coordinate of $v$ to one gives a rational smooth inverse. The positive projective orthant is a cell of dimension $|B|-1$. A diagonal cofactor is a positive proper principal minor, so the determinant has nonzero gradient there; the cell is a smooth part of its hypersurface. For a singleton it is the point $d_i=c_{ii}$.
\end{proof}

\section{Projective boundary varieties}\label{IIp5:sec:varieties}

\subsection{Irreducibility and normality}

\begin{lemma}\label{IIp5:lem:irreducible}
For every $B\in\cB$, the affine polynomial
$f_B(d_B)=F_B(1,d_B)$ is irreducible over $\C$, and its affine hypersurface is normal.
\end{lemma}

\begin{proof}
For a singleton this is the linear equation $d_i-c_{ii}$. In general, $f_B$ has degree one in each variable and contains $\prod_{i\in B}d_i$ with coefficient one. If $f_B=gh$ were a nontrivial factorization over $\C$, additivity of the degree in each variable would imply that the variables occurring in $g$ and $h$ are disjoint. Choose $d_i$ occurring in $g$ and $d_j$ occurring in $h$, and write $\partial_i=\partial/\partial d_i$. The resulting polynomial identity would be
\begin{equation}\label{IIp5:eq:mixed-zero}
 f_B\partial_i\partial_jf_B-(\partial_i f_B)(\partial_jf_B)=0.
\end{equation}
For the variable matrix $M(d)_B$, Jacobi differentiation and differentiation of its inverse give
\[
 \partial_i f_B=f_B\bigl(M(d)_B^{-1}\bigr)_{ii},\qquad
 \partial_j\bigl(M(d)_B^{-1}\bigr)
 =-M(d)_B^{-1}E_{jj}M(d)_B^{-1}.
\]
Consequently, wherever this matrix is invertible,
\[
 \frac{f_B\partial_i\partial_jf_B-(\partial_if_B)(\partial_jf_B)}{f_B^2}
 =-\bigl(M(d)_B^{-1}\bigr)_{ij}\bigl(M(d)_B^{-1}\bigr)_{ji}.
\]
Now set every $d_i=s>\rho(C_B)$. The Neumann expansion of $(sI-C_B)^{-1}$ has a positive contribution to every entry because the support is strongly connected. The last displayed expression is therefore strictly negative, contradicting \eqref{IIp5:eq:mixed-zero}. This proves irreducibility over $\C$.

Multihomogenize $f_B$ in $(\Pj^1)^{|B|}$. The resulting hypersurface is the closure of its irreducible affine part. Indeed, an additional divisorial component would have to be a coordinate infinity divisor, whereas the monomial $\prod_{i\in B}d_i$ prevents divisibility by any of the homogenizing coordinates. Its divisor class is $\sum_{i\in B}H_i$, where $H_i$ is the point-divisor class in the $i$th factor. The product $(\Pj^1)^{|B|}$ is a flag variety for a product of copies of $\mathrm{SL}_2$, and these are distinct Schubert divisor classes. Brion's multiplicity-free theorem \cite[Theorem~1]{IIp5:Brion} makes this irreducible hypersurface normal. Its affine open subset $V(f_B)$ is therefore normal.
\end{proof}

\begin{proposition}\label{IIp5:prop:normal-CI}
For $J\subseteq\cB$, $X_J$ is an integral normal complete intersection of dimension $n-|J|$. If this dimension is positive, the divisor $t=0$ on $X_J$ is reduced and has precisely the components \eqref{IIp5:eq:infty-components}.
\end{proposition}

\begin{proof}
Write $k=|J|$ and
\[
 R_J=\C[t,d_1,\ldots,d_n]/(F_B:B\in J).
\]
Order all $d$-variables before $t$ in lexicographic order. The leading monomial of $F_B$ is $m_B=\prod_{i\in B}d_i$. For distinct components these monomials are relatively prime. The coprime-leading-monomial criterion for Gr\"obner bases applies, so the $F_B$ form a monic Gr\"obner basis. The same division algorithm works over the coefficient ring $\C[t]$, since all leading coefficients are one. Consequently the $d$-monomials not divisible by any $m_B$ are a free $\C[t]$-basis of $R_J$. In particular, multiplication by $t$ is injective.

After inverting $t$, put $u_i=d_i/t$. Then
\begin{equation}\label{IIp5:eq:localized-ring}
 R_J[t^{-1}]=
 \C[t,t^{-1}]\otimes_{\C}
 \bigotimes_{B\in J}\C[u_B]/(f_B)
 \otimes_{\C}\C[u_i:i\notin\textstyle\bigcup_{B\in J}B].
\end{equation}
Each hypersurface factor is geometrically integral over $\C$ by Lemma~\ref{IIp5:lem:irreducible}; their product is integral. Thus \eqref{IIp5:eq:localized-ring} is a domain. The injection $R_J\hookrightarrow R_J[t^{-1}]$ proves that $R_J$ is a domain. The dimension of the localization is $n+1-k$. Equivalently, the disjoint leading monomials have height $k$. Hence the homogeneous ideal has height $k$ and its $k$ generators form a regular sequence in the polynomial ring. This proves the integral complete-intersection assertion and the projective dimension.

The affine chart $t\ne0$ is a product of the normal affine hypersurfaces in Lemma~\ref{IIp5:lem:irreducible} and an affine space, hence is normal. At infinity, the equations become $m_B=0$, $B\in J$. They have the exact ideal decomposition
\begin{equation}\label{IIp5:eq:monomial-primes}
 (m_B:B\in J)=\bigcap_{\iota}(d_{i_B}:B\in J)
 \quad\text{in }\C[d_1,\ldots,d_n].
\end{equation}
For completeness, a monomial not divisible by any $m_B$ omits some variable $d_{i_B}$ from every selected block; it then lies outside the corresponding ideal on the right. This proves one containment monomial by monomial, and the other is immediate. Thus the ideal is radical and its minimal primes are exactly the displayed coordinate ideals. Since $t$ is a nonzerodivisor, this proves the reduced Cartier-divisor assertion after passing to projective space.

At a point of $t=0$ with exactly one zero coordinate in every selected block, differentiate the equations with respect to those chosen coordinates. The resulting $k\times k$ Jacobian minor is diagonal, with entries
\[
 \left.\frac{\partial F_B}{\partial d_{i_B}}\right|_{t=0}
 =\prod_{i\in B\setminus\{i_B\}}d_i\ne0.
\]
Every possible singular point at infinity therefore has at least one extra zero in a selected block. These coordinate loci have dimension at most $n-k-2$, so no divisor of $X_J$ consists of singular points. The complete intersection satisfies Serre's condition $S_2$, and the preceding calculation gives $R_1$. Serre's criterion proves normality. If $n-k=0$, all components are selected singletons and $X_J=[1:c_{11}:\cdots:c_{nn}]$; it is a normal point with no infinity part.
\end{proof}

\subsection{The real closure and its facets}

\begin{proposition}\label{IIp5:prop:real-boundary}
The relative interior and all boundary components of $P_J$ are those stated in Theorem~\ref{IIp5:thm:main}(i)--(iii).
\end{proposition}

\begin{proof}
The rational parameterizations in Proposition~\ref{IIp5:prop:positive-chart} and Lemma~\ref{IIp5:lem:singular-cell} express $S_J$ as a rational image of a product of positive orthants. The Tarski--Seidenberg theorem therefore makes $S_J$ semialgebraic; its closure $P_J$ is semialgebraic as well. It is compact because real projective space is compact.

First consider $t=1$. Lemma~\ref{IIp5:lem:M}(ii) shows that the finite part of $P_J$ consists exactly of singular $M$-blocks for $B\in J$ and arbitrary $M$-blocks for $B\notin J$. The reverse inclusion follows by adding $\varepsilon I$ in the unselected singular blocks. A finite limit in a selected block remains irreducible and singular $M$, since its fixed off-diagonal support is unchanged. Its proper principal minors stay strictly positive by Lemma~\ref{IIp5:lem:M}(iii).

Near a point of $S_J$, all proper principal minors of the selected blocks are positive and each selected determinant vanishes. For any nonsingleton selected block, eliminate the diagonal entry at a vertex $i$ using its positive cofactor. The remaining principal submatrix $K$ stays nonsingular $M$: its positive witness remains a witness under sufficiently small diagonal perturbations. With $c=C_{B\setminus\{i\},i}$, the zero Schur complement gives the kernel vector $(1,K^{-1}c)$. Every entry of $K^{-1}c$ is positive, because every vertex has a directed path to $i$ with its intermediate vertices in $B\setminus\{i\}$; such a path contributes a positive term in the Neumann expansion of $K^{-1}c$. Conjugating by this positive kernel vector proves that the full block is singular $M$, as in Lemma~\ref{IIp5:lem:singular-cell}. A singleton is the equation $d_i=c_{ii}$. Thus the selected positive locus is locally open in its real determinant hypersurface. The unselected nonsingular conditions are open. Lemmas~\ref{IIp5:lem:singular-cell} and~\ref{IIp5:lem:product}, together with Proposition~\ref{IIp5:prop:positive-chart}, show that $S_J$ is smooth and connected of dimension $n-|J|$.

If a finite point of $P_J$ has an unselected singular block $B$, decrease one of that block's diagonal entries. Its determinant becomes negative, because its relevant cofactor is strictly positive and the determinant is affine in that entry. These nearby points still satisfy all equations defining $X_J$, but are outside $P_J$. Thus they are boundary points. Making just that block singular gives a smooth codimension-one boundary on a nonempty real open subset of $X_{J\cup\{B\}}$. Its positive part has closure $P_{J\cup\{B\}}$. This accounts for every finite boundary component.

All finite points under discussion have nonnegative diagonal coordinates. A point at infinity in their closure therefore has a representative $[0:r]$ with $r\geq0$ and $r\ne0$. The equations $F_B(0,r_B)=\prod_{i\in B}r_i=0$ require a zero coordinate in each selected block. We next prove that every such point occurs.

Fix $r$ with these properties and let $\varepsilon>0$. For a selected block $B$ of size at least two, let
\begin{equation}\label{IIp5:eq:metzler}
 \delta_B(\varepsilon)
 =s\bigl(\varepsilon C_B-\diag(r_B)\bigr),
\end{equation}
where $s(A)$ denotes the largest real part of an eigenvalue of $A$. The matrix in \eqref{IIp5:eq:metzler} is irreducible Metzler, meaning that its off-diagonal entries are nonnegative and its support is strongly connected. By adding a sufficiently large scalar matrix and applying Perron--Frobenius theory, its spectral bound is a simple real eigenvalue with a positive eigenvector. That bound strictly exceeds every diagonal entry: for the shifted irreducible nonnegative matrix, the Perron eigenvector equation at a vertex with an outgoing edge is a strict inequality. Since some $r_i=0$, one diagonal entry is $\varepsilon c_{ii}\geq0$, and therefore $\delta_B(\varepsilon)>0$. Continuity of the spectral bound gives $\delta_B(\varepsilon)\to0$ as $\varepsilon\to0$, because $\min_{i\in B}r_i=0$.

It follows that
\[
 \diag\bigl(r_B+\delta_B(\varepsilon)\mathbf1\bigr)-\varepsilon C_B
\]
is singular $M$: it is the spectral-bound shift of the preceding Metzler matrix. For a selected singleton $B=\{i\}$, take $d_i=\varepsilon c_{ii}$. For an unselected block take $d_B=r_B+\varepsilon K_B\mathbf1$, where $K_B$ is larger than every row sum of $C_B$. Its matrix is a strictly row-diagonally-dominant $Z$-matrix with positive diagonal, so it is nonsingular $M$. The resulting points $[\varepsilon:d]$ belong to $S_J$ after rescaling to $t=1$ and converge to $[0:r]$. This proves the asserted infinity positive set, even when a whole selected block vanishes in $r$.

We also identify its local sides. At a relative interior point of $\Delta_\iota$, choose an index $j$ outside $\{i_B:B\in J\}$ and use $d_j=1$. All other coordinates not forced to zero are positive. For each selected block put $R=B\setminus\{i_B\}$. Schur complementation solves its equation exactly as
\begin{equation}\label{IIp5:eq:infinity-schur}
 d_{i_B}=t c_{i_Bi_B}
 +t^2 C_{i_B,R}\bigl(\diag(d_R)-tC_R\bigr)^{-1}C_{R,i_B}.
\end{equation}
For an empty $R$, the second term is zero. For small positive $t$, the minor in parentheses is nonsingular $M$: each positive diagonal entry strictly exceeds the sum of the absolute values of the off-diagonal entries in its row. The zero Schur complement in \eqref{IIp5:eq:infinity-schur} makes the full block singular $M$. To verify the positive kernel directly when $|B|>1$, set its $i_B$ coordinate to one and its remaining coordinates to $t(\diag(d_R)-tC_R)^{-1}C_{R,i_B}$. Every entry of the latter vector is positive: every vertex of $R$ has a path to $i_B$ whose intermediate vertices lie in $R$, and the Neumann expansion contributes that path. Unselected blocks are nonsingular $M$ for small positive $t$ as well.

The same implicit-function chart exists for small negative $t$ and gives real points of $X_J$. In the chart $d_j=1$ these are outside the nonnegative projective orthant containing $P_J$. Thus $P_J$ has the local side $t\geq0$ and every relative interior point of $\Delta_\iota$ is a boundary point. For a deeper infinity point, choose one of its zero coordinates in every selected block and approximate it within that $\Delta_\iota$ by relative interior points. The negative-$t$ points just constructed can be chosen arbitrarily close to them. Hence exterior points also approach the original point. No infinity point is in the relative interior of $P_J$.

We have proved that the relative interior is exactly $S_J$. Its complement lies in the stated finite carriers and infinity linear spaces. Each listed carrier contains a smooth real open subset of the boundary, which is Zariski dense in that irreducible carrier. Proposition~\ref{IIp5:prop:normal-CI} lists all infinity components. Therefore there are no further algebraic boundary components, and their positive parts are exactly the asserted closures.
\end{proof}

\section{Canonical forms and all residues}\label{IIp5:sec:canonical}

\subsection{Poles and uniqueness}

\begin{lemma}\label{IIp5:lem:poles}
Let $\mathbf B$ be an ordering of $J$. In positive dimension, $\Omega_{\mathbf B}$ has simple poles exactly on the finite and infinity divisors in Theorem~\ref{IIp5:thm:main}, and no other divisorial poles over $\C$. A rational top form on $X_J$ with at most simple poles on those boundary divisors, no other divisorial poles, and the prescribed residues is unique.
\end{lemma}

\begin{proof}
Write $H=V(t)$ and $D_B=V(F_B)$. The total degree of $H+\sum_{B\in\cB}D_B$ is $1+\sum_B|B|=n+1$. The form $\Omega$ is a nowhere-zero section of
\[
 \omega_{\Pj^n}\left(H+\sum_{B\in\cB}D_B\right)\simeq\mathcal O_{\Pj^n}.
\]
Complete-intersection adjunction and successive residue give a nowhere-zero section of
\begin{equation}\label{IIp5:eq:log-adjunction}
 \omega_{X_J}\left(H|_{X_J}
       +\sum_{B\notin J}D_B|_{X_J}\right)\simeq\mathcal O_{X_J}.
\end{equation}
Here $\omega_{X_J}$ is the invertible dualizing sheaf of the complete intersection. On its smooth locus, this is the usual Poincar\'e residue: in implicit coordinates, the ambient local volume divided by the selected defining equations becomes a local generator of the top differential forms. Changing a nonzero Jacobian minor changes this generator by a regular unit. Thus a cofactor denominator in one elimination chart creates no additional pole. Normality places every prime divisor's generic point in the smooth locus and extends this description across subsets of codimension at least two.

For $B\notin J$, the effective Cartier divisor $D_B|_{X_J}$ is the integral variety $X_{J\cup\{B\}}$ with multiplicity one. This follows also scheme-theoretically from the prime ideal in Proposition~\ref{IIp5:prop:normal-CI}; at its finite positive points, the relevant cofactor is nonzero. The divisor $H|_{X_J}$ is reduced by \eqref{IIp5:eq:monomial-primes}. Its components differ from the finite divisors because each latter divisor has finite positive points. Hence \eqref{IIp5:eq:log-adjunction} gives a pole of order exactly one on each listed divisor, and no other divisorial pole.

Adjunction without the boundary terms gives
\begin{equation}\label{IIp5:eq:negative-adjunction}
 \omega_{X_J}\simeq
 \mathcal O_{X_J}\left(\sum_{B\in J}|B|-n-1\right).
\end{equation}
Its exponent is at most $-1$. A negative power of an ample line bundle on a positive-dimensional integral projective variety has no nonzero global section. One can see this by intersecting with sufficiently many general hyperplanes: a nonzero effective divisor would have nonnegative degree, whereas this line bundle has negative degree on the resulting curve. A rational top form without divisorial poles on a normal Gorenstein variety extends to its dualizing sheaf. Thus two forms with the stated simple residues have difference in $H^0(X_J,\omega_{X_J})=0$, proving uniqueness.
\end{proof}

\subsection{Infinity residues and normalization}

\begin{proposition}\label{IIp5:prop:residues}
For any ordered $\mathbf B=(B_1,\ldots,B_k)$ and $B\notin J$, the finite boundary residue of $\Omega_{\mathbf B}$ along $X_{J\cup\{B\}}$ is $\Omega_{(B_1,\ldots,B_k,B)}$. Its residue on each $Z_\iota$ is the standard coordinate-simplex form with the induced orientation.
\end{proposition}

\begin{proof}
The finite assertion is successive Poincar\'e residue for the regular sequence of selected equations. On a finite positive open subset the independent diagonal cofactors show that these are ordinary transverse boundary parameters. The definition \eqref{IIp5:eq:res-convention} and the appended ordering therefore give precisely the asserted form.

For infinity, put $m=n-k>0$. Choose $d_j=1$ on a relative interior point of $\Delta_\iota$ with $j\notin I:=\{i_B:B\in J\}$. Let $q$ be the ordered coordinate list $(t,d_1,\ldots,d_n)$ with $d_j$ omitted, and $q'$ the list obtained by also omitting the $d_{i_B}$. Let $\sigma$ be the permutation taking $q$ to
\[
 (q',d_{i_{B_k}},\ldots,d_{i_{B_1}}).
\]
The chart restriction of $\mu$ is $(-1)^j\bigwedge\dd q$. The equations depend on disjoint $d$-blocks, and $\dd t$ is among the remaining differentials. Hence their common $t$-dependence makes no off-diagonal contribution to the relevant wedge Jacobian. Eliminating the selected coordinates gives the exact expression
\begin{equation}\label{IIp5:eq:infinity-form}
 \Omega_{\mathbf B}=(-1)^j\sgn(\sigma)
 \frac{\displaystyle\dd t\wedge
       \bigwedge_{\ell\notin I\cup\{j\}}\dd d_\ell}
 {\displaystyle t\prod_{B\notin J}F_B
       \prod_{B\in J}\partial_{d_{i_B}}F_B},
\end{equation}
where the remaining $d$-variables are ordered increasingly and all functions are restricted to $X_J$. At $t=0$,
\[
 F_B=\prod_{i\in B}d_i\quad(B\notin J),\qquad
 \partial_{d_{i_B}}F_B=\prod_{i\in B\setminus\{i_B\}}d_i\quad(B\in J).
\]
As $d_j=1$, their product is exactly $\prod_{\ell\notin I\cup\{j\}}d_\ell$. Moving $\dd t/t$ to the right in \eqref{IIp5:eq:infinity-form} yields
\begin{equation}\label{IIp5:eq:infinity-residue}
 \Res_{Z_\iota}\Omega_{\mathbf B}
 =(-1)^{j+m-1}\sgn(\sigma)
   \bigwedge_{\ell\notin I\cup\{j\}}\frac{\dd d_\ell}{d_\ell}.
\end{equation}
This is the projective coordinate-simplex form, normalized with coefficient of absolute value one. All cofactors in the coordinate change are positive on the relevant positive open subset; Proposition~\ref{IIp5:prop:real-boundary} identifies the positive normal side as $t\geq0$. Thus its sign is exactly the induced boundary orientation. The local transverse parameter is $t$, regardless of the order of vanishing of the eliminated coordinate in \eqref{IIp5:eq:infinity-schur}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{IIp5:thm:main}]
Propositions~\ref{IIp5:prop:normal-CI} and~\ref{IIp5:prop:real-boundary} prove (i)--(iii). We verify (iv) by induction on dimension, together with the usual coordinate simplices. Define $\mu_{\Pj^r}$ by \eqref{IIp5:eq:mu} with $n$ replaced by $r$. A coordinate simplex in $\Pj^r$ has form $\mu_{\Pj^r}/\prod_{i=0}^r z_i$; in $z_j=1$ it is $(-1)^j\bigwedge_{i\ne j}\dd z_i/z_i$. Taking any coordinate-face residue by \eqref{IIp5:eq:res-convention} gives the corresponding form in dimension one less, with its induced sign. This proves their recursive property and unit point residues by induction; uniqueness follows from $H^0(\Pj^r,\omega_{\Pj^r})=0$ for $r>0$.

If $X_J$ has dimension zero, then $|J|=n$, so every component is a selected singleton. The point is $[1:c_{11}:\cdots:c_{nn}]$. In the affine chart the form before residues is
\[
 \frac{\dd d_1\wedge\cdots\wedge\dd d_n}{\prod_i(d_i-c_{ii})}.
\]
Its ordered successive residues have coefficient $\pm1$ by moving each normal differential to the last position. For the order $1,\ldots,n$, the sign is $(-1)^{n(n-1)/2}$; any other order multiplies this by its permutation sign. This is the oriented-point base case.

For positive-dimensional $X_J$, every finite boundary has lower dimension and is of the same form. Its residue is its canonical form by the induction hypothesis and Proposition~\ref{IIp5:prop:residues}. Every infinity boundary is a coordinate simplex with the canonical form computed in \eqref{IIp5:eq:infinity-residue}. Lemma~\ref{IIp5:lem:poles} gives precisely the required poles and uniqueness. This proves the recursive axioms. Each recursive flag adds finite components until it either reaches the finite point case or enters an infinity simplex, after which only its ordinary faces remain. The two base calculations give terminal residues of absolute value one along every such flag.
\end{proof}

\section{Positive graph-LP charts}\label{IIp5:sec:atlas}

Throughout this section, $C$ is the adjacency matrix of a finite directed simple graph $\Gamma$ without self-loops. Directed cycles are allowed, and $\Gamma[R]$ denotes the induced graph on $R$. We fix the universal graph Laurent phenomenon pattern of Lam--Pylyavskyy over $\mathbb Z[A_1,\ldots,A_n]$, with initial variables $X_1,\ldots,X_n$ and exchange polynomials
\begin{equation}\label{IIp5:eq:LP-initial}
 \mathcal F_i=A_i+\sum_{i\to j}X_j.
\end{equation}
We then specialize its rational functions and exchange identities at $A_i=a_i>0$ and evaluate $X_i=(M(d)^{-1}a)_i$ on $U_C$. This specifies the pattern, its normalization, and its positive realization used below.

\subsection{Nested collections and the known seed coordinates}

A \emph{tube} is a nonempty vertex set inducing a strongly connected subgraph. A collection $\cN$ of tubes is \emph{nested} if any two are disjoint or one contains the other, and if every pairwise disjoint subcollection consists of the strongly connected components of the graph induced on its union. Its support is $S=\bigcup_{I\in\cN}I$. Maximality on $S$ refers to inclusion among nested collections with this support.

The seed classification in \cite[Theorems~1.1 and~5.1, Lemma~3.2, Proposition~4.5]{IIp5:LLP} gives the following facts. A maximal nested collection on $S$ has $|S|$ members, which are uniquely indexed as $\{T_i:i\in S\}$ so that $T_i$ is the smallest member containing $i$. Its seed coordinates are
\begin{equation}\label{IIp5:eq:seed-coordinates}
 X_j\quad(j\notin S),\qquad Y_{T_i}\quad(i\in S).
\end{equation}
After the substitution \eqref{IIp5:eq:initial-chart}, the determinant identity for its internal variables reads
\begin{equation}\label{IIp5:eq:internal-minors}
 Y_{T_i}=\det M(d)_{T_i}.
\end{equation}
Every seed of the universal graph pattern has this form.

We spell out the root property used in the inverse construction. The maximal proper members of $\cN$ contained in $T_i$ are pairwise disjoint. They cover $T_i\setminus\{i\}$: a vertex $v\ne i$ in $T_i$ has smallest tube $T_v\subsetneq T_i$, since the smallest-tube indexing is a bijection. The root $i$ belongs to none of these proper members. The nested condition consequently says that these children are exactly the strongly connected components of $\Gamma[T_i\setminus\{i\}]$. The same condition applied to the maximal members of $\cN$ identifies them with all strongly connected components of $\Gamma[S]$.

\begin{theorem}\label{IIp5:thm:atlas}
For every seed of the positively specialized universal graph-LP pattern, the functions in \eqref{IIp5:eq:seed-coordinates} define a rational diffeomorphism
\[
 U_C\longrightarrow\R_{>0}^n.
\]
They are algebraically independent over $\R$ and generate $\R(d_1,\ldots,d_n)$. In any ordered seed coordinates $q_1,\ldots,q_n$, the canonical form is
\begin{equation}\label{IIp5:eq:seed-volume}
 \Omega_C=\varepsilon
 \frac{\dd q_1}{q_1}\wedge\cdots\wedge\frac{\dd q_n}{q_n},
 \qquad \varepsilon\in\{1,-1\}.
\end{equation}
Keeping the coordinate slots fixed, a mutation changes $\varepsilon$ by a factor of $-1$.
\end{theorem}

\begin{proof}
On $U_C$, every internal principal determinant is positive by Lemma~\ref{IIp5:lem:M}; every external $X_j=(M(d)^{-1}a)_j$ is positive by Proposition~\ref{IIp5:prop:positive-chart}. We construct a unique inverse for arbitrary positive seed values. Write $T=[n]\setminus S$, prescribe $x_j>0$ for $j\in T$, and prescribe $z_i>0$ for the value of $Y_{T_i}$, $i\in S$.

Process the tubes from children to parents. For a root $i$, let $R=T_i\setminus\{i\}$ and $K_i=M(d)_R$, whose diagonal entries have already been constructed. Each child block is nonsingular $M$ by induction. Their strongly connected decomposition makes $K_i$ block triangular. More explicitly, in topological order write $K_i=D-N$, with $D$ block diagonal with these child matrices and $N\geq0$ strictly block upper triangular. If there are $r$ child blocks, then
\begin{equation}\label{IIp5:eq:block-triangular-inverse}
 K_i^{-1}=\left(\sum_{h=0}^{r-1}(D^{-1}N)^h\right)D^{-1}\geq0,
 \qquad \det K_i>0.
\end{equation}
The finite sum follows from nilpotence of the strictly block triangular matrix. Hence $K_i$ is nonsingular $M$.

Define its previously undetermined diagonal coordinate by
\begin{equation}\label{IIp5:eq:nested-inverse}
 d_i=\frac{z_i}{\det K_i}+C_{i,R}K_i^{-1}C_{R,i}.
\end{equation}
With the root first, the matrix on $T_i$ is
\[
 \begin{pmatrix}d_i&-C_{i,R}\\-C_{R,i}&K_i\end{pmatrix}.
\]
Its Schur complement is $s_i=z_i/\det K_i>0$. The block inverse is
\begin{equation}\label{IIp5:eq:Schur-inverse}
 \begin{pmatrix}
 s_i^{-1}&s_i^{-1}C_{i,R}K_i^{-1}\\
 K_i^{-1}C_{R,i}s_i^{-1}&
 K_i^{-1}+K_i^{-1}C_{R,i}s_i^{-1}C_{i,R}K_i^{-1}
 \end{pmatrix}.
\end{equation}
Every entry is nonnegative. Multiplying this inverse by $\mathbf1$ gives a positive vector, because an invertible nonnegative matrix has a nonzero entry in every row. Lemma~\ref{IIp5:lem:M}(i) therefore makes the constructed $Z$-matrix nonsingular $M$. Its determinant is $s_i\det K_i=z_i$. Equation~\eqref{IIp5:eq:nested-inverse} is forced, since the determinant is affine in the sole undetermined $d_i$ with slope $\det K_i>0$. For $R=\varnothing$ the empty determinant is one and the second term is zero.

At the end, the maximal tubes are the strongly connected components of $\Gamma[S]$, so the same block argument proves that $M(d)_S$ is a nonsingular $M$-matrix. Set
\begin{equation}\label{IIp5:eq:mixed-inverse}
 x_S=M(d)_S^{-1}(a_S+C_{S,T}x_T),\qquad
 d_j=\frac{a_j+(Cx)_j}{x_j}\quad(j\in T).
\end{equation}
The vector in parentheses is strictly positive, and $M(d)_S^{-1}$ is nonnegative with positive diagonal, so $x_S>0$. All rows now satisfy $M(d)x=a>0$, proving $d\in U_C$. Its internal determinants are the prescribed $z_i$, and its inverse-vector coordinates on $T$ are the prescribed $x_j$.

Every step was forced: the child-to-parent determinants determine $d_S$, the linear equation determines $x_S$, and the external equations determine $d_T$. This proves uniqueness. The formulas are rational and all their denominators are positive: they divide only by the constructed $\det K_i$, by $\det M(d)_S$, and by prescribed external $x_j$. Thus the inverse is smooth everywhere on the positive orthant. The empty-support and full-support cases use the same empty-matrix conventions.

If a polynomial relation among the specialized seed functions held, it would vanish on the entire image $\R_{>0}^n$. A real polynomial vanishing on a nonempty Euclidean open set is zero. This proves algebraic independence after specialization; the mutually inverse rational maps also prove the function-field equality.

Finally, a universal LP mutation has the form
\[
 q_kq_k'=\widehat{\mathcal F}_k(q_1,\ldots,\widehat q_k,\ldots,q_n;A),
\]
where the exchange Laurent polynomial is independent of $q_k$ and its denominators are monomials in the other seed coordinates \cite[Section~2]{IIp5:LP}. The identity specializes on the entire positive chart: these monomial denominators never vanish, and both adjoining seed coordinates have just been proved positive. At fixed $a$,
\[
 \dd\log q_k'=\dd\log\widehat{\mathcal F}_k-\dd\log q_k.
\]
The first term is a linear combination of the other $n-1$ coordinate differentials, so it contributes zero to their full wedge. Mutation therefore negates the ordered logarithmic volume. The initial volume is \eqref{IIp5:eq:jacobian}, and every seed is reached by mutations. This proves \eqref{IIp5:eq:seed-volume} and its sign rule.
\end{proof}

\begin{remark}\label{IIp5:rem:weighted-atlas}
The inverse construction also gives nested-principal-minor charts for any nonnegative weighted $C$ with the same directed support. Formula~\eqref{IIp5:eq:nested-inverse} then has the additional term $c_{ii}$ on its right. The block inverses and the final positive-witness argument are unchanged. The seed identification in Theorem~\ref{IIp5:thm:atlas} uses the universal graph pattern specified in \eqref{IIp5:eq:LP-initial}.
\end{remark}

\section{Examples}\label{IIp5:sec:examples}

\subsection{Cycles and intersections of finite boundaries}

If the support has no directed cycle of length at least two, every strongly connected component is a singleton. Then $U_C$ is given by $d_i>c_{ii}$, and its projective closure is a simplex after the linear translation $d_i\mapsto d_i-tc_{ii}$. Cross-component arrows do not change this geometry, by Lemma~\ref{IIp5:lem:product}.

For a directed cycle of length $n\geq2$, with positive edge-weight product $w$ and zero diagonal,
\[
 F(t,d)=\prod_{i=1}^n d_i-wt^n.
\]
Indeed, the determinant expansion contains only the identity permutation and the full directed cycle; the latter contributes $-wt^n$. The finite boundary carrier $V(F)$ is normal by Proposition~\ref{IIp5:prop:normal-CI}. Its own infinity boundary components are the $n$ coordinate simplices $t=d_i=0$. The exponent $n$ in this equation contributes no factor to their residues, as the normal coordinate in \eqref{IIp5:eq:infinity-residue} is $t$.

Two disjoint two-cycles with weight products $a,b>0$ give
\[
 F=(d_1d_2-at^2)(d_3d_4-bt^2).
\]
The intersection of the two finite boundary carriers in $\Pj^4$ has equations
\[
 d_1d_2=at^2,\qquad d_3d_4=bt^2.
\]
Its four infinity components are the lines obtained by choosing one zero coordinate in each pair. For example, on $d_1=0$, $d_3=0$, $t=0$, choose $d_4=1$. Nearby on the complete intersection, $d_1=at^2/d_2$ and $d_3=bt^2$. Taking the finite residues first for $\{1,2\}$ and then for $\{3,4\}$, formula~\eqref{IIp5:eq:infinity-form} gives $\dd t/t\wedge\dd d_2/d_2$. Its infinity residue is $-\dd d_2/d_2$, the interval form with the induced orientation.

For the unweighted three-cycle $1\to2\to3\to1$, take the full nested collection
\[
 \cN=\{\{1\},\{2\},\{1,2,3\}\}.
\]
Its internal coordinates and inverse are
\[
 z_1=d_1,\qquad z_2=d_2,\qquad z_3=d_1d_2d_3-1,
 \qquad d_3=\frac{z_3+1}{z_1z_2}.
\]
For the mixed seed with support $\{1,2\}$ and external coordinate $u=x_3$, the inverse is
\[
 x_2=\frac{a_2+u}{z_2},\qquad
 x_1=\frac{a_1+x_2}{z_1},\qquad
 d_3=\frac{a_3+x_1}{u}.
\]
Consequently
\[
 \det M(d)=\frac{a_3z_1z_2+a_1z_2+a_2}{u}>0,
 \qquad \Omega_C=-\frac{\dd z_1}{z_1}\wedge
                       \frac{\dd z_2}{z_2}\wedge\frac{\dd u}{u}.
\]
The determinant follows by substituting the displayed $x_1,x_2$ into $z_1z_2d_3-1$; the coefficient of $\dd u$ in $\dd d_3$ is $-(a_3z_1z_2+a_1z_2+a_2)/(z_1z_2u^2)$, giving the form identity.

\subsection{Cayley hypersurfaces and a different cubic}

Take $C=\mathbf1\mathbf1^{\mathsf T}-I$. Put $X_0=-t$ and $X_i=d_i+t$ for $1\leq i\leq n$. The matrix determinant lemma, first on the open set where all $X_i$ are nonzero and then as a polynomial identity, gives
\begin{equation}\label{IIp5:eq:Cayley}
 F=\prod_{i=1}^nX_i-t\sum_{i=1}^n\prod_{\substack{j=1\\j\ne i}}^nX_j
   =\sum_{i=0}^n\prod_{\substack{j=0\\j\ne i}}^nX_j.
\end{equation}
This is the generalized Cayley hypersurface of \cite[Section~5.4]{IIp5:ABL}; the infinity hyperplane is $X_0=0$.

\begin{proposition}\label{IIp5:prop:three-nodes}
Let $a,b,c,r>0$. The cubic surface
\begin{equation}\label{IIp5:eq:general-cubic}
 \Phi(t,x,y,z):=xyz-t^2(ax+by+cz)-rt^3=0\quad\text{in }\Pj^3_\C
\end{equation}
has exactly three singular points on $t=0$, each an ordinary double point. It has a finite singular point if and only if $r^2=4abc$. In that case this point is unique, is an ordinary double point, and equals
\[
 \left[1:-\frac r{2a}:-\frac r{2b}:-\frac r{2c}\right].
\]
\end{proposition}

\begin{proof}
The homogeneous partial derivatives are
\[
 \Phi_x=yz-at^2,\quad \Phi_y=xz-bt^2,\quad \Phi_z=xy-ct^2,
 \quad \Phi_t=-2t(ax+by+cz)-3rt^2.
\]
On $t=0$, all four vanish precisely at
$[0:1:0:0]$, $[0:0:1:0]$, and $[0:0:0:1]$. At the first, use $x=1$ and local coordinates $t,y,z$. The quadratic part is $yz-at^2$, whose symmetric matrix has determinant $a/4\ne0$. At the other points the quadratic parts are $xz-bt^2$ and $xy-ct^2$, with determinants $b/4$ and $c/4$. Thus all three quadratic parts are nondegenerate, which is the ordinary-double-point condition for a surface hypersurface.

In $t=1$, a singular point satisfies $yz=a$, $xz=b$, and $xy=c$. All coordinates are nonzero. With $s=xyz$, these equations give $ax=by=cz=s$ and $s^2=abc$. The surface equation becomes $-2s-r=0$, so $s=-r/2$ and $r^2=4abc$. The coordinates are then forced to be those in the statement. Conversely those coordinates satisfy all equations when $r^2=4abc$, including $\Phi_t=-6s-3r=0$. At this point the affine Hessian is
\[
 \begin{pmatrix}0&z&y\\z&0&x\\y&x&0\end{pmatrix},
 \qquad\det\operatorname{Hess}(\Phi|_{t=1})=2xyz=-r\ne0.
\]
It is therefore an ordinary double point. The loci $t=0$ and $t\ne0$ exhaust all projective points, proving completeness of the list.
\end{proof}

For a zero-diagonal $3\times3$ matrix with strictly positive off-diagonal entries, determinant expansion gives \eqref{IIp5:eq:general-cubic} with
\[
 a=c_{23}c_{32},\quad b=c_{13}c_{31},\quad c=c_{12}c_{21},\qquad
 r=u+v,
\]
where $u=c_{12}c_{23}c_{31}$ and $v=c_{13}c_{21}c_{32}$. Since $abc=uv$,
\begin{equation}\label{IIp5:eq:triangle-products}
 r^2-4abc=(u-v)^2.
\end{equation}
In particular,
\[
 C=\begin{pmatrix}0&1&1\\1&0&1\\2&1&0\end{pmatrix}
 \quad\text{gives}\quad F=xyz-t^2(x+2y+z)-3t^3.
\]
Here $r^2=9$ and $4abc=8$, so there are exactly three ordinary double points, even over $\C$. For the complete equal-weight graph, $a=b=c=1$ and $r=2$, and the fourth point is $[1:-1:-1:-1]$. Equation~\eqref{IIp5:eq:Cayley} identifies this latter surface with the Cayley cubic. A projective isomorphism preserves the singular locus, so the three-node surface is not projectively isomorphic to it. Both determinant cubics are irreducible by Lemma~\ref{IIp5:lem:irreducible}; consequently their cubic-plus-infinity-plane pairs cannot be projectively isomorphic either, since the degree-three component would have to be preserved.

\section{A mixed Hodge consequence}\label{IIp5:sec:hodge}

We record the consequence of Brown--Dupont's linear-fibration results that applies to this determinant family. For a complex pair $(X,Y)$ with $\dim X=m$, write
\[
 g(X,Y)=\sum_{p>0}h^{p,0}\bigl(H^m(X,Y;\mathbb Q)\bigr),\qquad
 \crk(X,Y)=h^{0,0}\bigl(H^m(X,Y;\mathbb Q)\bigr).
\]
Here $h^{p,q}$ are the mixed Hodge numbers. These are the genus and combinatorial rank of \cite{IIp5:BD}. A logarithmic top form means a form with at most logarithmic poles on a smooth compactification with a simple normal crossing boundary.

\begin{proposition}[Brown--Dupont elimination for diagonal determinants]\label{IIp5:prop:Hodge}
For any constant complex $n\times n$ matrix $C$, let
\[
 p_C(t,d)=t\det(\diag(d)-tC),\qquad Y_C=V(p_C)\subset\Pj^n_\C.
\]
Then $g(\Pj^n,Y_C)=0$ and $\crk(\Pj^n,Y_C)=1$. The logarithmic top forms on $\Pj^n\setminus Y_C$ form the one-dimensional space generated by $\mu/p_C$.
\end{proposition}

\begin{proof}
For $R\subseteq[n]$, put $p_R=t\det(\diag(d_R)-tC_R)$ and $p_\varnothing=t$. Determinant differentiation gives
\[
 \frac{\partial p_R}{\partial d_i}=p_{R\setminus\{i\}}\ne0\qquad(i\in R),
\]
the nonzero term $t\prod_{j\in R\setminus\{i\}}d_j$ having coefficient one. At every elimination step, $p_R$ has degree $|R|+1\geq2$, is linear in $d_i$, and has nonzero coefficient $p_{R\setminus\{i\}}$. Applying the linear-fibration equalities of Brown--Dupont \cite[Propositions~3.27 and~4.19]{IIp5:BD} gives
\[
 g(\Pj^{|R|},V(p_R))=g(\Pj^{|R|-1},V(p_{R\setminus\{i\}})),
\]
and the same equality for $\crk$. Eliminate $d_1,\ldots,d_n$ successively and stop at $(\Pj^0,V(t))=(\Pj^0,\varnothing)$. Its only cohomology here is $\mathbb Q$ of Hodge type $(0,0)$, proving the two numerical assertions.

The cohomological calculation for each step can be made explicit. Write $m=|R|$, $p_R=d_i p_{R\setminus\{i\}}+q$, and set $Y=V(p_R)$ and $Z=V(p_R,p_{R\setminus\{i\}})$ in $\Pj^m$. Superscripts $(p,0)$ below denote mixed Hodge graded pieces. The polynomial $q$ is independent of $d_i$. Both $p_R$ and its coefficient vanish at the projection vertex $o$, where only $d_i$ is nonzero, because their degrees are at least two and one, respectively. Thus $Z$ is the projective cone, with vertex $o$, over $V(q,p_{R\setminus\{i\}})$ in $\Pj^{m-1}$. If the base is empty, then $Z=\{o\}$. Removing the vertex gives an $\mathbb A^1$-bundle over that base. Compactly supported cohomology of this bundle is the compactly supported cohomology of the base, shifted by two and Tate-twisted by $(-1)$, which raises both Hodge indices by one. Its Hodge components of type $(p,0)$ vanish. The exact sequence for $\{o\}\subseteq Z$ therefore gives the same $(p,0)$ components as a point. Since $Z$ is nonempty and connected, $H^0(\Pj^m)\to H^0(Z)$ is an isomorphism. The pair sequence yields
\[
 H^h(\Pj^m,Z)^{p,0}=0\qquad\text{for every }h\text{ and }p\geq0.
\]
Projection from $o$ identifies $Y\setminus Z$ with $\Pj^{m-1}\setminus V(p_{R\setminus\{i\}})$, by solving the linear equation for $d_i$. The relative cohomology sequence for $Z\subseteq Y\subseteq\Pj^m$, together with this isomorphism and compactly supported excision, gives
\[
 H^m(\Pj^m,Y)^{p,0}\simeq
 H^{m-1}(\Pj^{m-1},V(p_{R\setminus\{i\}}))^{p,0}.
\]
Exactness of these graded pieces follows from strictness of morphisms of mixed Hodge structures. This proves the elimination equality for every step used above, including $C=0$.

The polynomial $\det(\diag(d)-tC)$ is squarefree. Indeed, a repeated irreducible factor could involve no $d_i$, since the determinant has degree one in each $d_i$. Such a homogeneous factor would be a power of $t$, excluded by the term $\prod_i d_i$. The determinant is also relatively prime to $t$. Thus $Y_C$ is a reduced divisor of degree $n+1$, and
\[
 H^0\bigl(\Pj^n,\omega_{\Pj^n}(Y_C)\bigr)=\C\,\frac{\mu}{p_C}.
\]
The logarithmic top-form space embeds in this simple-pole space by \cite[Proposition~1.13 and Remark~1.14]{IIp5:BD}. Since the pair has genus zero, this space has dimension $\crk=1$ by \cite[equation~(50)]{IIp5:BD}. The inclusion is therefore equality. This proves the final assertion. For nonnegative real $C$, Theorem~\ref{IIp5:thm:main} fixes the normalization for the specified real positive region.
\end{proof}

\endgroup

\clearpage
\part{Integral closures of deep ideals in type \texorpdfstring{\(ADE\)}{ADE}}
\begingroup
\let\theorem\ClusterSixtheorem
\let\endtheorem\endClusterSixtheorem
\let\proposition\ClusterSixproposition
\let\endproposition\endClusterSixproposition
\let\lemma\ClusterSixlemma
\let\endlemma\endClusterSixlemma
\let\corollary\ClusterSixcorollary
\let\endcorollary\endClusterSixcorollary
\let\definition\ClusterSixdefinition
\let\enddefinition\endClusterSixdefinition
\let\example\ClusterSixexample
\let\endexample\endClusterSixexample
\let\problem\ClusterSixproblem
\let\endproblem\endClusterSixproblem
\let\remark\ClusterSixremark
\let\endremark\endClusterSixremark
\let\Z\ClusterSixZ
\let\Q\ClusterSixQ
\let\C\ClusterSixC
\let\Gm\ClusterSixGm
\let\A\ClusterSixA
\let\D\ClusterSixD
\let\q\ClusterSixq
\let\Spec\ClusterSixSpec
\let\Proj\ClusterSixProj
\let\Bl\ClusterSixBl
\let\gr\ClusterSixgr
\let\ord\ClusterSixord
\let\rk\ClusterSixrk
\let\im\ClusterSixim
\let\coker\ClusterSixcoker
\let\supp\ClusterSixsupp
\let\Frac\ClusterSixFrac
\let\Mat\ClusterSixMat
\let\GL\ClusterSixGL
\let\SL\ClusterSixSL
\ClusterPartContents{cpart6}

\section{Introduction}\label{IIp6:sec:intro}

Cluster algebras were introduced by Fomin and Zelevinsky in 2001 as an algebraic framework for dual canonical bases and total positivity \cite{IIp6:FZ1}. Their generators occur in clusters related by binomial exchange relations. With invertible frozen variables, the Laurent phenomenon identifies localization at the product of a cluster with a Laurent polynomial ring. The resulting cluster tori form a distinguished open subset of the affine cluster variety.

The finite-type classification identifies the connected finite cluster types with the Dynkin diagrams \cite{IIp6:FZ2}. In the simply laced cases, an initial seed can be chosen with mutable quiver an orientation of \(A_n,D_n,E_6,E_7\), or \(E_8\). Berenstein, Fomin, and Zelevinsky proved that an acyclic cluster algebra is generated by the initial variables and their first mutations, with the initial exchange relations as defining equations \cite[Corollary 1.21]{IIp6:BFZ3}. This presentation supplies an integral affine model in which vanishing, regular embeddings, and powers of ideals can be studied directly.

Muller studied the complement of the cluster tori under the name \emph{deep variety} in his 2011 work on the Weil--Petersson form \cite[Section 3.2]{IIp6:MullerWP}. For an acyclic cluster variety, he proved that this form extends from the union of the cluster tori to a regular K\"ahler two-form on the whole variety \cite[Theorem 5.2.1]{IIp6:MullerWP}. This gives an early instance in which geometry across the deep locus enters a global result.

Matherne and Muller introduced the \emph{deep ideal} in their 2013 work on presentations of upper cluster algebras, published in 2015 \cite[Section 3.2]{IIp6:MatherneMuller}. It is generated by the products of the mutable variables in all clusters:
\begin{equation}\label{IIp6:eq:introdeep}
 \D=\left(\prod_{x\in\mathbf x}x:
               \mathbf x\text{ is a cluster}\right).
\end{equation}
Its zero set is the complement of the union of the cluster tori. Their lower deep ideal, defined using an initial cluster and its first mutations, also serves the presentation algorithm \cite[Section 3.3]{IIp6:MatherneMuller}. Formula~\eqref{IIp6:eq:introdeep} uses the products from every cluster and records their orders of vanishing along the deep locus.

Beyer and Muller developed a systematic study of deep points in type \(A\), rank two, the Markov examples, and cluster algebras of unpunctured marked surfaces \cite{IIp6:BeyerMuller}. Their polygon calculations describe the deep locus by vanishing patterns of diagonals. Castronovo, Gorsky, Simental, and Speyer studied deep loci through stabilizers, braid varieties, and mirror symmetry \cite{IIp6:CGSS}. For connected, really full-rank varieties of simply laced finite type, their Corollary 6.10 gives the following classification over \(\C\): the deep locus is empty in types \(A_{2k},E_6,E_8\), smooth and irreducible in types \(A_{2k-1},D_{2m+1},E_7\), and reducible in type \(D_{2m}\). The three components in the last case follow from their Theorem 6.8 and the coefficient comparisons in Corollaries 3.7 and 3.8.

Neville and Simental proved the stabilizer characterization for mutable quivers that are simple trees and exhibited acyclic counterexamples beyond that class \cite{IIp6:NevilleSimental}. Their induction gives a useful approach to the support of the deep ideal. Tyler subsequently established the absence of mysterious points for locally acyclic surface-type cluster algebras and all finite-type cluster algebras \cite[Theorems 1.1 and 1.2]{IIp6:Tyler}. Here a mysterious point is a deep point with trivial stabilizer. Beyer's subsequent work treats punctured marked surfaces with boundary \cite{IIp6:BeyerII}; in a once-punctured disk, it classifies the deep points by the vanishing of radii and tagged radii. These results provide the geometric and combinatorial setting for the ideal-theoretic question considered here.

Benito, Faber, Mourtada, and Schober classified finite-type cluster
singularities and constructed explicit resolutions in the case of trivial
coefficients \cite{IIp6:BFMS1}. Their subsequent work treats the singularities
of coefficient fibers \cite{IIp6:BFMS2}. The principal-coefficient total space
used here has the smooth coordinate charts of
Lemma~\ref{IIp6:lem:coordinatecharts}; our ideal records the orders of
all cluster products along its deep components.

For an ideal \(I\) in a ring \(R\), an element \(f\in R\) is
integral over \(I\) if it satisfies
\(f^d+a_1f^{d-1}+\cdots+a_d=0\) with \(a_j\in I^j\).
The integral closure \(\overline I\) consists of these elements.
We determine the filtration
\[
             \{\overline{\D^{\,r}}:r\geq 1\}
\]
for the principal-coefficient families of type \(ADE\). The main step identifies the order of the original cluster-product ideal for every discrete valuation centered on the deep locus. In type \(A\), noncrossing trees control the lowest-degree cluster products on the normal bundle. A core restriction gives the one-component cases of type \(D\) and \(E_7\). In even type \(D\), a determinant model gives simultaneous coordinates for the three components, and tagged triangulations realize the required valuation minima, including their boundary cases.

\subsection{The integral family and the main theorem}

Let \(T\) be a connected simply laced Dynkin diagram with vertex set \(V(T)\), and choose a bipartite orientation. Write \(j\sim i\) when two vertices are adjacent. The normalized principal-coefficient presentation is
\begin{equation}\label{IIp6:eq:introfamily}
 \A_T=
 \frac{\Z[y_i^{\pm1},x_i,z_i:i\in V(T)]}
      {(x_i z_i-1-y_i\prod_{j\sim i}x_j:i\in V(T))},
       \qquad X_T=\Spec\A_T .
\end{equation}
Here \(z_i\) is a first mutation multiplied by a frozen unit. Section~\ref{IIp6:sec:setup} explains the normalization. We use \(\D_T\) for the ideal \eqref{IIp6:eq:introdeep}. For \(S\subseteq V(T)\), set
\[
 \q_S=(x_i,z_i:i\in S),\qquad L_S=V(\q_S).
\]
Every statement below holds over \(\Z\) and, separately, in \(\A_T\otimes_{\Z}K\) for every field \(K\); the \(y_i\) remain invertible parameters.

For \(A_{2k-1}\), number the path vertices consecutively and put
\(C=\{1,3,\ldots,2k-1\}\). For \(D_n\), let \(a,b\) be the two short leaves and \(c\) their common neighbor. In odd type \(D\), put \(C=\{a,b\}\). For \(E_7\), use the path
\(0-1-2-3-4-5\) with vertex \(6\) attached to vertex \(2\), and put
\(C=\{3,5,6\}\). For \(D_{2m}\), let \(O\) consist of the \(m-1\) long-arm vertices at odd distance from \(c\), and put
\begin{equation}\label{IIp6:eq:introcircuits}
 C_0=\{a,b\},\qquad C_1=\{a\}\cup O,\qquad
 C_2=\{b\}\cup O,\qquad U=\{a,b\}\cup O .
\end{equation}

\begin{theorem}\label{IIp6:thm:main}
For every integer \(r\geq1\), the integral closure of the \(r\)-th power of the deep ideal is
\[
\begin{array}{c|c}
T&\overline{\D_T^{\,r}}\\ \hline
A_{2k},\,E_6,\,E_8&\A_T\\[2pt]
A_{2k-1}&\q_C^{\,kr}\\[2pt]
D_{2m+1}&\q_C^{\,2r}\\[2pt]
E_7&\q_C^{\,3r}\\[2pt]
D_{2m}&\q_{C_0}^{\,2r}\cap\q_{C_1}^{\,mr}\cap\q_{C_2}^{\,mr}.
\end{array}
\]
Here \(k\geq1\), and \(m\geq2\) in the two \(D\)-families. If
\(J_T=\overline{\D_T}\), then
\[
                    \overline{\D_T^{\,r}}=J_T^r
                    \quad\text{for all }r\geq1.
\]
\end{theorem}

\begin{theorem}\label{IIp6:thm:introprincipal}
In types \(A_{2k-1},D_{2m+1},E_7\), let \(d=k,2,3\), respectively. If
\(\pi:Y=\Bl_{L_C}X_T\longrightarrow X_T\) and \(E\) is its exceptional divisor, then \(Y\) is smooth over the base and
\[
                        \D_T\mathcal O_Y=\mathcal O_Y(-dE).
\]
For every type in Theorem~\ref{IIp6:thm:main} and an indeterminate \(t\), the graded algebra
\[
           \bigoplus_{r\geq0}J_T^r t^r
           =\bigoplus_{r\geq0}\overline{\D_T^{\,r}}t^r
\]
is normal. Its Proj is the normalized blowup of \(\D_T\), and the pullback of \(\D_T\) to this space is invertible.
\end{theorem}

At the common center in even type \(D\), after a split torus extension, the component ideals take the form
\begin{equation}\label{IIp6:eq:introblocks}
 \q_{C_0}=\mathfrak a+\mathfrak b,\qquad
 \q_{C_1}=\mathfrak a+\mathfrak h,\qquad
 \q_{C_2}=\mathfrak b+\mathfrak h ,
\end{equation}
where the coordinate blocks \(\mathfrak a,\mathfrak b,\mathfrak h\) have sizes \(2,2,2m-2\). For a map to a discrete valuation ring (DVR) with valuation \(v\), centered there, write
\(\alpha=v(\mathfrak a)\), \(\beta=v(\mathfrak b)\), and
\(\gamma=v(\mathfrak h)\). For an ideal, \(v\) denotes the minimum valuation of its generators, with \(v(0)=\infty\). The central calculation is
\begin{equation}\label{IIp6:eq:introvaluation}
 v(\D_T)=\min\{\alpha+\beta+(m-1)\gamma,\,
                    2\alpha+m\gamma,\,
                    2\beta+m\gamma,\,
                    m(\alpha+\beta)\}.
\end{equation}
Each minimum is attained by an actual cluster product. This formula supplies the sufficiency of the three component conditions in Theorem~\ref{IIp6:thm:main}.

The passage from an explicitly identified monomial ideal to its integral powers and Rees algebra belongs to the established theory of integral closure \cite{IIp6:HunekeSwanson}. Products of ideals generated by linear forms also have intersection-of-powers descriptions \cite[Lemma 3.2]{IIp6:ConcaHerzog}. More generally, Herzog, Hibi, and Trung proved finite generation and normality of weighted vertex cover algebras \cite[Theorem 4.2]{IIp6:HHT}. After the coordinate identification \eqref{IIp6:eq:introblocks}, the three-component filtration has this weighted-cover form. In the present problem, the geometric calculation is the identification of the integral-closure filtration of the full deep ideal in Theorem~\ref{IIp6:thm:main}. The equality of this filtration with the powers of its degree-one ideal is proved by a direct capacity decomposition in Section~\ref{IIp6:sec:closure}. The original ideal can be strictly smaller than its integral closure: Example~\ref{IIp6:ex:A3-nonclosed} computes this difference already in type \(A_3\).

Section~\ref{IIp6:sec:setup} establishes the integral coordinate charts and the tree criterion for deep points. Section~\ref{IIp6:sec:odd} proves the one-component cases. Sections~\ref{IIp6:sec:evenmodel} and \ref{IIp6:sec:evenvaluation} establish \eqref{IIp6:eq:introblocks} and \eqref{IIp6:eq:introvaluation}. Section~\ref{IIp6:sec:closure} proves the power formulas and the assertion about the normalized blowup.

\section{The integral family and its deep components}\label{IIp6:sec:setup}

\subsection{Acyclic presentations and coordinate neighborhoods}

Let \(T\) be a finite forest with vertex set \(V\), and put \(n=|V|\).
For \(S\subseteq V\), let \(T[S]\) be the induced subforest and let
\(N_T(S)=\{v\in V\setminus S:v\sim s\text{ for some }s\in S\}\).
Choose a bipartite orientation of \(T\). We use the normalization
\begin{equation}\label{IIp6:eq:principal}
 \A_T=
 \Z[y_i^{\pm1},x_i,z_i:i\in V]\Big/
 \left(x_i z_i-1-y_i\prod_{j\sim i}x_j:i\in V\right),
 \qquad X_T=\Spec\A_T .
\end{equation}
An empty product in \eqref{IIp6:eq:principal} is \(1\).
Here \(z_i\) is the first mutation of \(x_i\), multiplied by an invertible
frozen monomial when necessary.  More explicitly, if a principal-coefficient
exchange is
\[
 x_i x_i'=c_i+\prod_{j\sim i}x_j,
\]
we put \(z_i=c_i^{-1}x_i'\) and \(y_i=c_i^{-1}\); if it is
\(x_i x_i'=1+c_i\prod_{j\sim i}x_j\), we put \(z_i=x_i'\) and \(y_i=c_i\).
These substitutions are invertible over the frozen Laurent ring.
The acyclic presentation theorem
\cite[Corollaries 1.17 and 1.21]{IIp6:BFZ3} identifies \eqref{IIp6:eq:principal}
with the corresponding cluster algebra over \(\Z\).
In particular, its generators are the initial variables and their first
mutations, and its defining relations are exactly those displayed above.

For a field \(K\), write \(X_{T,K}=X_T\times_{\Spec\Z}\Spec K\).
Every cluster variable is a regular element of \(\A_T\) and hence has a
well-defined image on \(X_{T,K}\).
For a cluster \(\mathbf x\), let \(p_{\mathbf x}\) denote the product of
its mutable variables, and set
\begin{equation}\label{IIp6:eq:deepideal}
 \D_T=(p_{\mathbf x}:\mathbf x\text{ is a cluster}).
\end{equation}
Replacing a cluster variable by a frozen unit multiple does not change
this ideal.  A field-valued point is \emph{deep} if every cluster has a
vanishing mutable variable.  Thus the deep points are precisely the
field-valued points of \(V(\D_T)\).

For \(S\subseteq V\), put
\[
 \q_S=(x_i,z_i:i\in S),\qquad L_S=V(\q_S).
\]
A subset of \(V\) is \emph{independent} if it contains no adjacent
vertices.

\begin{lemma}\label{IIp6:lem:coordinatecharts}
The scheme \(X_T\) is smooth over \(\Z\), of relative dimension \(2n\),
and every field fiber is geometrically integral.
If \(I\subseteq V\) is independent, the open subset
\[
 U_I=\left\{\prod_{j\notin I}x_j\ne0\right\}\subseteq X_T
\]
has coordinate ring
\begin{equation}\label{IIp6:eq:coordinatechart}
 \Z\left[
 x_i,z_i\ (i\in I),\
 x_j^{\pm1},y_j^{\pm1}\ (j\notin I),\
 (x_i z_i-1)^{-1}\ (i\in I)
 \right].
\end{equation}
These opens cover \(X_T\).
\end{lemma}

\begin{proof}
At a field-valued point of \(X_T\), two adjacent initial variables
cannot both vanish: the equation for either endpoint would give
\(0=1\).  Consequently the set of vanishing initial variables is
independent, which proves that the opens \(U_I\) cover the underlying
scheme, by applying this observation to residue fields.

On \(U_I\), every neighbor of a vertex in \(I\) is invertible.  The
equations for \(i\in I\) eliminate \(y_i\) by
\[
 y_i=(x_i z_i-1)\prod_{j\sim i}x_j^{-1}.
\]
The condition \(y_i\in\mathcal O^\times\) is exactly the inversion of
\(x_i z_i-1\).  For \(j\notin I\), the remaining equations eliminate
\(z_j\) by
\[
 z_j=x_j^{-1}\left(1+y_j\prod_{\ell\sim j}x_\ell\right).
\]
Both substitutions have inverse maps obtained by retaining the
displayed generators.  This proves \eqref{IIp6:eq:coordinatechart}.

Each chart is an open subscheme of an affine space times a torus over
\(\Z\), of relative dimension \(2n\).  It is smooth and integral, and
has geometrically integral fibers.  The initial cluster torus
\[
 U_\varnothing=\Spec\Z[x_i^{\pm1},y_i^{\pm1}:i\in V]
\]
is a nonempty open subset of every \(U_I\), and remains so after any
field extension.  It is therefore dense in every chart and in every
field fiber.  The covering gives the asserted smoothness and
geometric integrality.
\end{proof}

\subsection{Gradings and the full cluster-product ideal}

We use the convention \(b_{ij}>0\) for an arrow \(i\to j\).
The frozen variables have degree zero in the gradings below.

\begin{lemma}\label{IIp6:lem:weights}
Let \(B\) be a skew-symmetric mutable exchange matrix, and let
\(g=(g_i)\in\Z^n\) satisfy \(B^t g=0\).
There is an integral grading with \(\deg x_i=g_i\), and every cluster
variable is homogeneous.  At mutation in direction \(k\), the degree
vector changes by
\begin{equation}\label{IIp6:eq:degreeupdate}
 g_k'=-g_k+\sum_i[b_{ik}]_+g_i,\qquad
 g_i'=g_i\quad(i\ne k),
 \qquad [a]_+=\max(a,0).
\end{equation}
Suppose, in the bipartite presentation \eqref{IIp6:eq:principal}, that
\(\supp(g)=C\).  Then every homogeneous element of nonzero degree
belongs to \(\q_C\).  In particular, if every cluster has at least
\(d\) variables of nonzero degree, then
\[
 \D_T\subseteq\q_C^d.
\]
\end{lemma}

\begin{proof}
The equation \(B^t g=0\) says that the two exchange monomials at
each vertex have the same degree.  Dividing the exchange relation
by \(x_k\) gives \eqref{IIp6:eq:degreeupdate}.  To verify its propagation,
let \(E\) be the identity matrix with its \(k\)-th column replaced
by \(E_{kk}=-1\), \(E_{ik}=[b_{ik}]_+\) for \(i\ne k\).
The matrix mutation rule gives \(B'=EBE^t\), while
\(E^2=1\) and \(g'=E^t g\).
Hence \((B')^t g'=E B^t g=0\), so the argument iterates.
Equivalently, the grading defines a
\(\Gm\)-action on the integral algebra; its coaction sends a
homogeneous \(f\) of degree \(a\) to \(f t^a\).

In the bipartite seed, \(\deg z_i=-g_i\), since the exchange
polynomial in \eqref{IIp6:eq:principal} has degree zero.  The quotient
\(\A_T/\q_C\) is generated by the degree-zero generators.
If \(f\) is homogeneous of degree \(a\ne0\), its image \(\bar f\)
therefore satisfies
\[
 \bar f\,t^a=\bar f
 \quad\text{in }(\A_T/\q_C)[t,t^{-1}].
\]
The Laurent monomials \(1,t^a\) are distinct, so \(\bar f=0\).
Each of the specified \(d\) factors of a cluster product is in
\(\q_C\), proving the last assertion.  The coaction argument is
valid over \(\Z\) and after every field extension.
\end{proof}

The same argument applies componentwise to a grading by \(\Z^s\).
For a single grading supported on \(C\), it also proves that
\(\q_C\) is the ideal of the fixed subscheme: its generators have
nonzero degrees, and its quotient has only degree zero.

\subsection{A matching criterion over arbitrary fields}

We give the field-independent form of the tree argument used below.
Over \(\C\), the identification with the nonfree locus of the
dilation action is the tree theorem of Neville and Simental
\cite[Theorem 3.1 and Section 3.3]{IIp6:NevilleSimental}.
The proof here uses the same mutation induction, with the stabilizer
computed as a group scheme.

Consider a geometric-type seed whose mutable graph is a forest
without multiple edges.  Its frozen variables are inverted.
Denote its integral cluster algebra over the frozen Laurent ring
by \(\A\); points over \(K\) mean points of its scalar extension
from \(\Z\).
In this subsection, \(z_i\) denotes the first mutation in the
chosen seed; multiplying it by a frozen unit has no effect on the
sets
\[
 I(P)=\{i:x_i(P)=0\},\qquad
 J(P)=\{i:x_i(P)=z_i(P)=0\}.
\]
For an independent set \(J\), let \(H_J\) be the bipartite graph
whose left vertices are \(J\), whose right vertices are \(V\setminus J\),
and whose edges are the edges of the forest incident to \(J\).
Let \(\nu(J)\) be its maximum matching size.

\begin{theorem}\label{IIp6:thm:tree}
For every field \(K\) and every \(K\)-point \(P\), the following are
equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item some cluster has all mutable variables nonzero at \(P\);
 \item \(H_{J(P)}\) has a matching saturating \(J(P)\);
 \item the scheme-theoretic stabilizer of \(P\) under the integral
 seed dilation action is trivial.
\end{enumerate}
The stabilizer is a split torus of dimension
\(|J(P)|-\nu(J(P))\).
\end{theorem}

\begin{proof}
We first describe the action and its stabilizer.
If the seed has \(N\) total variables and extended exchange matrix
\(\widetilde B\), its dilation group is the diagonalizable group
\begin{equation}\label{IIp6:eq:dilationgroup}
 G=\left\{(t_1,\ldots,t_N)\in(\Gm)^N:
              \prod_{a=1}^N t_a^{b_{ai}}=1
              \text{ for every mutable }i\right\}.
\end{equation}
The equations say that the two exchange monomials have equal
weights.  They give an action on the acyclic presentation and hence
on the cluster algebra.  Under mutation, the new dilation coordinate
is the common weight of the exchange monomials divided by \(t_k\).
This is an invertible monomial change of torus coordinates, and
identifies the actions in the two seeds.

The initial zero set \(I(P)\) is independent, also for an arbitrary
orientation.  If its induced subgraph had an edge, choose a source
of a nontrivial connected component of that subgraph.  The
incoming exchange monomial at that vertex has no zero factor,
whereas the outgoing monomial has a zero factor.  The exchange
relation would then equate zero with a nonzero field element.

A stabilizer element has every frozen \(t_a=1\), since the frozen
values are units.  It has \(t_i=1\) whenever \(x_i(P)\ne0\).
If \(x_i(P)=0\) but \(z_i(P)\ne0\), all mutable neighbors of \(i\)
are nonzero.  The common exchange weight is therefore \(1\), so
the nonzero value of \(z_i\), of weight \(t_i^{-1}\), forces
\(t_i=1\).  These assertions hold as equations on the stabilizer
group scheme.  The only remaining coordinates are those in \(J(P)\),
and \eqref{IIp6:eq:dilationgroup} identifies the stabilizer with
\[
 \ker\left((\Gm)^{J(P)}\longrightarrow(\Gm)^{V\setminus J(P)}\right),
\]
where the exponent matrix is the signed adjacency matrix of
\(H_{J(P)}\).

Every nonzero square minor of this matrix is \(1\) or \(-1\).
Indeed, a nonzero determinant term is a perfect matching on the
selected row and column vertices.  Two different such terms would
give an alternating cycle in the forest.  Conversely a matching
of size \(s\) selects an \(s\times s\) minor whose determinant is
its unique nonzero matching term.  The rank is thus \(\nu(J(P))\),
and all nonzero Smith factors are \(1\).  The kernel is the claimed
split torus.  This proves \textup{(ii)}\(\Leftrightarrow\)\textup{(iii)}.
A point in a cluster torus has trivial stabilizer, since all its
seed coordinates are nonzero.  Thus \textup{(i)} implies
\textup{(iii)}.

It remains to construct a cluster from a point with trivial
stabilizer.  We record the three reductions needed for induction.

\smallskip
\emph{Full rank and freezing.}
One can append an identity block of new frozen rows to
\(\widetilde B\) and specialize the new frozen variables to \(1\).
The acyclic presentations give a homomorphism to the original
integral algebra.  In the characteristic-zero ambient fraction
fields, mutation shows that every cluster coordinate maps to the
corresponding original coordinate.  These are identities between
regular integral elements, and hence remain valid on every field
fiber.  Thus \(P\) lifts to the enlarged family with the same
cluster-coordinate vanishings.  In its stabilizer the additional
frozen coordinates are \(1\), so the stabilizer is unchanged.
We may consequently assume full column rank.

If \(x_v(P)\ne0\) and freezing \(v\) leaves an acyclic mutable
quiver, freezing is an exact localization.  For the frozen seed,
write \(\A^{\mathrm{fr}}\) and \(\mathcal U^{\mathrm{fr}}\) for its
cluster and upper cluster algebras.  The Laurent phenomenon gives
\[
 \A^{\mathrm{fr}}\subseteq\A[x_v^{-1}]
                   \subseteq\mathcal U^{\mathrm{fr}}.
\]
The remaining columns of the extended matrix are independent.
By \cite[Proposition 1.8 and Theorem 1.18]{IIp6:BFZ3}, the frozen seed
is coprime and acyclic, so
\(\mathcal U^{\mathrm{fr}}=\A^{\mathrm{fr}}\).
This proves equality of the three rings over \(\Z\); localization
and the equality then pass to each field.
If every mutable neighbor of \(v\) is also nonzero at \(P\),
the relation at \(v\) in \eqref{IIp6:eq:dilationgroup} is already
satisfied in the stabilizer of the frozen seed.  Freezing such a
vertex therefore preserves triviality of the stabilizer.

\smallskip
\emph{Bipartite orientation.}
Any orientation of a tree can be made bipartite by source mutations.
Choose integers \(a_v\) with
\(a_v-a_u=1\) on every oriented edge \(u\to v\).
Let \(b_v\) be \(0\) and \(1\) on the two color classes.
An additive shift makes \(a_v\equiv b_v\pmod2\) and
\(a_v\le b_v\) for all \(v\).
If \(a\ne b\), start at a deficient vertex, and descend along
a neighbor of smaller height as long as one exists.
Each encountered vertex is deficient: adjacent \(b\)-values
differ by \(1\), and adjacent \(a\)-values differ by \(1\), so a
deficit of at least \(2\) persists in a downward step.
The terminal vertex is a deficient local minimum, hence a source.
Raising its height by \(2\) reverses its incident arrows and
decreases the nonnegative integer
\(\sum_v(b_v-a_v)/2\).
After finitely many such operations the height function is \(b\).
This argument applies to every component of a forest.
Source mutations keep the mutable graph a forest and preserve
the stabilizer.

\smallskip
\emph{Two successive mutations.}
Suppose that \(j\) is a mutable source and its neighbor \(i\) is
a mutable sink in a bipartite seed.  Write the exchanges as
\[
 x_i z_i=U_i x_j M+V_i,\qquad
 x_j z_j=U_j+V_j x_i N,
\]
where \(M,N\) are products of the remaining mutable neighbors
of \(i,j\), respectively, and \(U_i,V_i,U_j,V_j\) are frozen
monomials.  These four coefficient monomials are units at \(P\).
For a frozen variable with exponents \(a=b_{fi}\) and \(b=b_{fj}\),
mutation at \(j\) changes its exponent in column \(i\) to
\(a+[b]_+\).
Let \(\Gamma=\gcd(U_iU_j,V_i)\), computed in the frozen polynomial
monomials before inversion by taking the minimum exponent of each
frozen variable. The next exchange is
\[
 x_i x_i''=(U_iU_j/\Gamma)M+(V_i/\Gamma)z_j.
\]
Substituting the exchange at \(j\) and then the exchange at \(i\)
gives, in the integral algebra localized at \(x_j\),
\begin{equation}\label{IIp6:eq:twomutation}
 x_i''=\frac{U_jz_i+V_iV_jN}{\Gamma x_j}.
\end{equation}
For the reverse bipartite orientation the same computation
interchanges the incoming and outgoing coefficient monomials.
If \(x_i(P)=z_i(P)=0\) and \(x_j(P)N(P)\ne0\), formula
\eqref{IIp6:eq:twomutation} proves \(x_i''(P)\ne0\).

We now induct on the number of mutable vertices.  The empty case
is immediate.  For one vertex, a trivial stabilizer means that
either its variable or its first mutation is nonzero.
For a disconnected forest, the stabilizer factors into the
stabilizers of its mutable components, with all frozen factors
equal to \(1\); applying the construction separately to the
components gives a cluster.  We may therefore work with a
connected tree, made bipartite as above, and write \(I=I(P)\).

If \(I\) is not maximal independent, there is a vertex \(v\notin I\)
whose neighbors all lie outside \(I\).  Freeze \(v\) and apply
induction.  The frozen coordinate is nonzero and adjoins to the
resulting cluster.

Suppose \(I\) is maximal independent.  If some \(i\in I\) has
\(z_i(P)\ne0\), mutate at \(i\).  The vertex \(i\) was a source
or sink, so the mutable graph is still a tree.
Its new coordinate and all its neighbors are nonzero.
Freeze \(i\) and apply induction.

We are left with \(x_i(P)=z_i(P)=0\) for every \(i\in I\).
If a leaf \(j\) lies outside \(I\), its unique neighbor \(i\)
belongs to \(I\).
Mutate first at \(j\) and then at \(i\).
The first new coordinate is a nonzero frozen unit divided by
\(x_j(P)\); the second is nonzero by \eqref{IIp6:eq:twomutation},
with \(N=1\).
All the neighbors of \(i\) are now nonzero.
After freezing \(i\), the remaining graph is a tree: each old
edge from \(i\) to a neighbor other than \(j\) is replaced by an
edge from that neighbor to \(j\), and all other edges are unchanged.
Induction applies.

Finally suppose all leaves belong to \(I\).
If \(I\) is one bipartition class, every vertex outside \(I\)
has degree at least \(2\).  Counting edges gives
\[
 |V|-1=\sum_{v\notin I}\deg(v)\ge2|V\setminus I|,
 \qquad |I|>|V\setminus I|.
\]
This contradicts the matching criterion already proved for a
trivial stabilizer.

Otherwise an edge has both endpoints outside \(I\).
Root the tree, and choose such an edge \(j_1j_0\), with \(j_0\)
farther from the root, so that the depth of \(j_0\) is maximal.
Every child of \(j_0\) lies in \(I\).
There is at least one child, since \(j_0\notin I\) and all leaves
are in \(I\).  There cannot be two children in \(I\).
To prove this, suppose two exist and take the union of their
descendant subtrees.  Below \(j_0\) there is no edge with both
ends outside \(I\), by maximal depth.  Each vertex outside \(I\)
in these subtrees has at least one child in \(I\), because it
is not an original leaf.
Choosing one such child gives an injection from these vertices
outside \(I\) to the vertices in \(I\), missing the two subtree
roots.  If \(C\) is the set of vertices in \(I\) in this union,
then
\[
 |C|\ge
 |\{\text{vertices outside }I\text{ in the two subtrees}\}|+2,
 \qquad |N_T(C)|\le |C|-1.
\]
All neighbors of \(C\) are among those vertices and \(j_0\).
Hall's condition therefore fails, contradicting triviality of
the stabilizer.

Thus \(j_0\) has exactly one child \(i_0\in I\), and its only
other neighbor is \(j_1\notin I\).
Mutate \(j_0\), then \(i_0\).  Formula \eqref{IIp6:eq:twomutation},
with \(N=x_{j_1}\), gives a nonzero new coordinate at \(i_0\).
Its neighbors are nonzero.  Freezing \(i_0\) replaces its incident
edges other than \(i_0j_0\) by edges to \(j_0\); together with
the edge \(j_0j_1\), the remaining graph is a tree.
Induction finishes the construction.  Every step is an identity
over the frozen Laurent ring, so the argument works over every
field.
\end{proof}

\subsection{Smooth centers and the Dynkin list}

Let \(B_T\) be the signed adjacency matrix of the chosen bipartite
orientation.  A \emph{circuit} is an inclusion-minimal support
of a nonzero vector in \(\ker(B_T)\) over \(\Q\).
Denote the set of circuits by \(\mathcal C(T)\).
Ordering the two bipartition classes puts \(B_T\) in off-diagonal
block form.  The kernel splits according to these two classes;
thus each circuit lies in one color class and is independent.

\begin{proposition}\label{IIp6:prop:centers}
For every independent \(S\subseteq V\), the closed subscheme \(L_S\)
is smooth over \(\Z\), geometrically integral, and has codimension
\(2|S|\) in \(X_T\).
If
\[
 N=N_T(S),\qquad R=V\setminus(S\cup N),
\]
then there is an isomorphism
\begin{equation}\label{IIp6:eq:centerproduct}
 L_S\simeq X_{T[R]}\times(\Gm)^{2|N|}.
\end{equation}
The ideal \(\q_S\) is locally a coordinate ideal.
Moreover,
\begin{equation}\label{IIp6:eq:radicaldeep}
 \sqrt{\D_T}=\bigcap_{C\in\mathcal C(T)}\q_C .
\end{equation}
The same statements hold after scalar extension to any field.
\end{proposition}

\begin{proof}
On \(L_S\), the equation at \(i\in S\) forces all its neighbors
to be units and determines
\[
 y_i=-\prod_{j\sim i}x_j^{-1}.
\]
For \(j\in N\), the product in its exchange equation has a zero
factor, so \(z_j=x_j^{-1}\), while \(x_j,y_j\) are free units.
For \(r\in R\), replace its coefficient by
\[
 Y_r=y_r\prod_{\substack{j\in N\\j\sim r}}x_j.
\]
The remaining equations are
\(x_r z_r=1+Y_r\prod_{s\in R,\ s\sim r}x_s\).
The coefficient substitution has an inverse obtained by dividing
by the same product of units.  This proves
\eqref{IIp6:eq:centerproduct}, and Lemma~\ref{IIp6:lem:coordinatecharts}
gives smoothness and geometric integrality.

For a point of \(L_S\), choose its initial zero set \(I\).
Then \(S\subseteq I\), and on the chart \(U_I\) from
\eqref{IIp6:eq:coordinatechart}, the ideal \(\q_S\) is generated by the
\(2|S|\) coordinates \(x_i,z_i\), \(i\in S\).
This proves the regular embedding and the codimension.

By Theorem~\ref{IIp6:thm:tree}, a point is deep exactly when the columns
indexed by its double-zero set are dependent, or equivalently
when that set contains a circuit.
This proves the equality of closed sets in \eqref{IIp6:eq:radicaldeep}
at every residue field.
Each \(\q_C\) is prime by \eqref{IIp6:eq:centerproduct}, giving the ideal
identity.
The initial torus of \(X_{T[R]}\) in \eqref{IIp6:eq:centerproduct}
also gives points of \(L_C\) whose double-zero set is exactly \(C\).
Since distinct circuits do not contain one another, the \(L_C\)
are precisely the irreducible components.
For any \(S_1,S_2\), adding their defining ideals gives
\(L_{S_1}\cap L_{S_2}=L_{S_1\cup S_2}\) scheme-theoretically.
A union that is not independent gives an empty intersection, by
the exchange equations.  Every argument can be repeated over an
arbitrary field.
\end{proof}

\begin{lemma}\label{IIp6:lem:coordinate-powers}
For every independent \(S\subseteq V\) and every \(r\ge1\), the
ordinary power \(\q_S^r\) is integrally closed.  This also holds
on \(X_{T,K}\) for every field \(K\).
\end{lemma}

\begin{proof}
On a chart \(U_I\) meeting \(L_S\), with \(S\subseteq I\), the
associated graded ring for \(\q_S\) is a polynomial ring in the
\(2|S|\) coordinates \(x_i,z_i\), \(i\in S\), over the domain
\(\mathcal O(U_I)/\q_S\).  Every nonzero element has finite
\(\q_S\)-adic order in the explicit ring
\eqref{IIp6:eq:coordinatechart}, and these orders are multiplicative.
If \(f\) is integral over \(\q_S^r\) and has order \(d<r\), an
integral-dependence equation
\[
 f^e+a_1f^{e-1}+\cdots+a_e=0,\qquad a_j\in\q_S^{rj},
\]
has a nonzero initial term of degree \(ed\) from \(f^e\), whereas
all other terms have degree at least \(rj+(e-j)d>ed\).
This is impossible.  Hence \(f\in\q_S^r\).
Away from \(L_S\) the ideal is the unit ideal, so these local
statements give the assertion.  The same coordinate proof works
over every field.
\end{proof}

For completeness, circuits have an elementary description on a
tree.  A nonempty subset \(C\) of one bipartition class is a circuit if and only if the
graph on \(C\cup N_T(C)\) is connected and every vertex of
\(N_T(C)\) has exactly two neighbors in \(C\).
Indeed, a kernel vector with minimal support has no zero entry
on \(C\).  A neighbor of just one vertex of \(C\) would force that
entry to vanish, and disconnectedness would split the support.
Writing \(s=|C|\), \(t=|N_T(C)|\), forest edge counting gives
\(s+t-1\ge2t\), whereas minimal dependence gives
\(s-1=\rk(B_T|_C)\le t\).
Thus \(s=t+1\) and every neighbor has degree two.
Conversely, contraction of those degree-two vertices gives a tree
on \(C\).  Its equations determine all kernel entries from one
entry, with factors \(1\) or \(-1\); a nonzero solution has full
support \(C\), and any solution supported on a proper subset is
zero.

We use the following labels for the Dynkin diagrams.
In type \(A_n\), the vertices are \(1,\ldots,n\) along the path.
In type \(D_n\), the two short leaves \(a,b\) meet the branch
vertex \(c\); write \(v_1,\ldots,v_{n-3}\) for the long arm in
increasing distance from \(c\).
For \(E_\ell\), \(\ell\in\{6,7,8\}\), take the path
\(0-1-\cdots-(\ell-2)\) and attach the last vertex \(\ell-1\)
to vertex \(2\).
The circuits are
\begin{equation}\label{IIp6:eq:Dynkincircuits}
\begin{array}{c|l}
 T & \mathcal C(T)\\ \hline
 A_{2k} & \varnothing\\
 A_{2k-1} & \bigl\{\{1,3,\ldots,2k-1\}\bigr\}\\
 D_{2m+1} & \bigl\{\{a,b\}\bigr\}\\
 D_{2m} &
 \bigl\{\{a,b\},\,\{a\}\cup O,\,\{b\}\cup O\bigr\},
 \quad O=\{v_1,v_3,\ldots,v_{2m-3}\}\\
 E_6,\ E_8 & \varnothing\\
 E_7 & \bigl\{\{3,5,6\}\bigr\}.
\end{array}
\end{equation}
Here \(k\ge1\) in the odd \(A\) row, and \(m\ge2\) in both \(D\)
rows.

To verify the table, for a bipartite orientation one may multiply
rows of \(B_T\) by signs and use the ordinary adjacency equations.
On a path, successive endpoint equations set the entries in one
parity to zero and alternate the entries in the other parity.
Even paths have no nonzero solution; odd paths have exactly the
listed support.
In type \(D_n\), the short-leaf equations set the branch entry
to zero.  The even-distance long-arm entries are zero and the
odd-distance entries alternate a parameter \(t\).
If \(n\) is odd, the long-arm endpoint equation forces \(t=0\),
and the branch equation is \(g_a+g_b=0\).
If \(n\) is even, the endpoint equation imposes no further
condition, and the branch equation is \(g_a+g_b+t=0\).
Its three minimal nonzero supports are those in the table.
For \(E_7\), the endpoint equations give
\[
 g_0=g_1=g_2=g_4=0,\qquad
 g_5=g_6=-g_3,
\]
so the kernel has the stated single circuit.
Finally, \(E_6\) has the perfect matching
\(\{01,25,34\}\), and \(E_8\) has
\(\{01,27,34,56\}\).
A forest has at most one perfect matching, since the symmetric
difference of two would contain an alternating cycle.
The corresponding adjacency determinant is therefore a unit,
so these kernels are zero.
Together with \eqref{IIp6:eq:radicaldeep}, this proves the complete
list of deep components used in the sequel.

\section{One-component deep loci}\label{IIp6:sec:odd}

We first treat the types whose deep locus has one component. The polygon model gives a principalization in odd type \(A\); an induced odd path then supplies the same construction in odd type \(D\) and in type \(E_7\).

\subsection{A coefficient comparison}

We shall use the following elementary compatibility of coefficient rescaling. A frozen unit means a Laurent monomial in the invertible frozen variables, with coefficient \(1\) or \(-1\).

\begin{lemma}\label{IIp6:lem:rescaling}
Consider two geometric seed patterns with the same mutable exchange matrices, and a comparison of their coefficient rings. Suppose that corresponding initial mutable variables differ by frozen units and that the ratios of the two exchange monomials agree. Then corresponding mutable variables in every seed differ by frozen units. Whenever the comparison extends to a homomorphism of the cluster algebras, the ideal generated by the images of all cluster products is the corresponding cluster-product ideal.
\end{lemma}

\begin{proof}
Write an exchange relation in direction \(j\) as
\[
 x_jx_j'=p_j^+\prod_i x_i^{[b_{ij}]_+}
              +p_j^-\prod_i x_i^{[-b_{ij}]_+},
 \qquad [a]_+=\max(a,0),
\]
and put
\[
 \widehat y_j=\frac{p_j^+}{p_j^-}\prod_i x_i^{b_{ij}}.
\]
These ratios mutate by
\begin{equation}\label{IIp6:eq:ratio-mutation}
 \widehat y_k'=\widehat y_k^{-1},\qquad
 \widehat y_j'=\widehat y_j\widehat y_k^{[b_{kj}]_+}
                    (1+\widehat y_k)^{-b_{kj}}\quad(j\ne k).
\end{equation}
For the second formula, denote the two exchange monomials at \(k\) by \(M_+\) and \(M_-\), so that \(x_kx_k'=M_++M_-\) and \(\widehat y_k=M_+/M_-\). Including the frozen variables in the monomial products, matrix mutation gives
\[
 \widehat y_j'
 =\widehat y_j(x_kx_k')^{-b_{kj}}M_+^{b_{kj}}
                  \widehat y_k^{[-b_{kj}]_+}
 =\widehat y_j\widehat y_k^{[b_{kj}]_+}
                  (1+\widehat y_k)^{-b_{kj}}.
\]
The first formula follows by reversing all signs in column \(k\). Thus equality of the ratios persists along every mutation word.

Suppose at a given seed that the compared variables are \(\widetilde x_i=c_i x_i\), with frozen units \(c_i\). After this substitution, the corresponding positive exchange monomials differ by a frozen unit, as do the negative monomials. Equality of their ratios says that these two units coincide; denote the common unit by \(u\). Hence
\[
 \widetilde x_k'=\frac{u}{c_k}x_k'.
\]
This proves the assertion by induction on the length of a mutation word. The product of the variables of a cluster is consequently changed by a unit. Applying the same argument to each word proves the assertion about the generated ideals.
\end{proof}

Let \(\mathcal P_n\) be the spectrum of the integral Pl\"ucker ring of \(\operatorname{Gr}(2,n+3)\), with all boundary Pl\"ucker coordinates inverted. Write \(p_{uv}\) for the Pl\"ucker coordinate indexed by \(u,v\). Here the vertices of the \((n+3)\)-gon are in cyclic order, a boundary coordinate is the minor of two consecutive vertices, and a cluster consists of the diagonals of a triangulation. The integer Pl\"ucker realization and the flip description are \cite[Section~12.2, Propositions~12.5 and~12.7]{IIp6:FZ2}.

\begin{lemma}\label{IIp6:lem:oddAbridge}
There is an isomorphism
\begin{equation}\label{IIp6:eq:A-torus-bridge}
 \mathcal P_n\simeq X_{A_n}\times\Gm^3
\end{equation}
over \(\Z\). Under this isomorphism the ideal generated by the products of the internal diagonals in all triangulations is the extension of \(\D_{A_n}\).
\end{lemma}

\begin{proof}
For \(n\ge2\), take a zigzag triangulation whose mutable quiver is a bipartite path. Its \(n+1\) triangles have a path as dual graph. Label the successive internal diagonals \(x_1,\ldots,x_n\), the boundary edge of the \(i\)-th middle triangle \(b_i\), and the boundary edges at the two ends \((a,b_0)\) and \((b_n,c)\). The turns in the zigzag alternate, so the mutable neighbors of an internal diagonal are opposite sides of its quadrilateral. The Ptolemy relations are therefore
\begin{align}
 x_1x_1'&=b_0b_1+a x_2,\notag\\
 x_ix_i'&=b_{i-1}b_i+x_{i-1}x_{i+1}
                  &&(2\le i\le n-1),\label{IIp6:eq:A-snake}\\
 x_nx_n'&=b_{n-1}b_n+c x_{n-1}.\notag
\end{align}
Set
\[
 z_i=\frac{x_i'}{b_{i-1}b_i},\qquad
 Y_1=\frac{a}{b_0b_1},\qquad
 Y_i=\frac{1}{b_{i-1}b_i}\ (2\le i\le n-1),\qquad
 Y_n=\frac{c}{b_{n-1}b_n}.
\]
Then \eqref{IIp6:eq:A-snake} becomes
\[
 x_i z_i=1+Y_i\prod_{j\sim i}x_j.
\]
The coefficient substitution has an inverse over \(\Z\). Namely, take \(b_0,b_1,b_n\) as independent units, and successively define
\begin{equation}\label{IIp6:eq:A-coefficient-inverse}
 b_i=(Y_i b_{i-1})^{-1}\quad(2\le i\le n-1),\qquad
 a=Y_1b_0b_1,\qquad c=Y_n b_{n-1}b_n.
\end{equation}
Consequently
\[
 \Z[a^{\pm1},c^{\pm1},b_0^{\pm1},\ldots,b_n^{\pm1}]
 \simeq
 \Z[Y_1^{\pm1},\ldots,Y_n^{\pm1}]
       [b_0^{\pm1},b_1^{\pm1},b_n^{\pm1}].
\]
Both seeds are acyclic. Their initial variables and first mutations, subject to their initial exchange relations, present their entire algebras by \cite[Corollaries~1.17 and~1.21]{IIp6:BFZ3}. The displayed Laurent substitutions thus induce \eqref{IIp6:eq:A-torus-bridge}.

The two exchange terms in \eqref{IIp6:eq:A-snake}, after dividing by \(b_{i-1}b_i\), have exactly the ratios of the normalized principal seed. Lemma~\ref{IIp6:lem:rescaling} identifies every subsequent cluster variable with its corresponding diagonal up to a frozen unit. This proves the assertion about all cluster products.

For \(n=1\), label the four boundary units \(b_1,b_2,b_3,b_4\). The exchange is
\[
 xx'=b_1b_2+b_3b_4.
\]
Put \(z=x'/(b_1b_2)\) and \(Y=b_3b_4/(b_1b_2)\). The inverse substitution is
\(b_4=Yb_1b_2/b_3\), with \(b_1,b_2,b_3\) free. This gives the same three-dimensional torus factor and proves the rank-one case.
\end{proof}

\subsection{The odd-\texorpdfstring{\(A\)}{A} center and its normal coordinates}

Fix \(n=2k-1\), where \(k\ge1\), and put
\[
 C=\{1,3,\ldots,2k-1\},\qquad I=\q_C,\qquad L=L_C.
\]
By Proposition~\ref{IIp6:prop:centers}, \(L\) is the deep locus and is a smooth coordinate center of relative codimension \(2k\).

\begin{theorem}\label{IIp6:thm:oddA}
Let \(\pi:Y=\Bl_L(X_{A_{2k-1}})\longrightarrow X_{A_{2k-1}}\), and let \(E\) be its exceptional divisor. Then \(Y\) is smooth over \(\Z\), and
\begin{equation}\label{IIp6:eq:oddA-principalization}
 \D_{A_{2k-1}}\mathcal O_Y=\mathcal O_Y(-kE),\qquad
 \overline{\D_{A_{2k-1}}^{\,r}}=I^{kr}\quad(r\ge1).
\end{equation}
The same statements hold on the scalar extension to every field.
\end{theorem}

We prove the theorem through the polygon comparison. Give the initial variables the degrees
\begin{equation}\label{IIp6:eq:A-grading}
 \deg x_i=
 \begin{cases}
 (-1)^{(i-1)/2},&i\text{ odd},\\
 0,&i\text{ even},
 \end{cases}
 \qquad \deg z_i=-\deg x_i,\qquad \deg y_i=0.
\end{equation}
The two neighbors of an even vertex have opposite degrees; every neighbor of an odd vertex has degree zero. Hence each relation defining \(\A_{A_{2k-1}}\) is homogeneous of degree zero. Lemma~\ref{IIp6:lem:weights} shows that every homogeneous element of nonzero degree belongs to \(I\).

Color the \(2k+2\) vertices of the polygon alternately \(O\) and \(E\), and let \(\epsilon_v=1\) on \(O\) and \(-1\) on \(E\). The degree
\begin{equation}\label{IIp6:eq:polygon-degree}
 \deg p_{uv}=\frac{\epsilon_u+\epsilon_v}{2}
\end{equation}
is integral and makes every Pl\"ucker relation homogeneous. Boundary coordinates have degree zero. On the bipartite snake, this degree vector is the primitive kernel vector \eqref{IIp6:eq:A-grading}, up to its overall sign. Indeed, the kernel of an odd path is generated by the vector in \eqref{IIp6:eq:A-grading}; the polygon degrees lie in \(\{-1,0,1\}\) and are not all zero, since a triangle cannot have all three edges bichromatic.

For a triangulation let \(\mu\) be the number of monochromatic internal diagonals and let \(\tau\) be the number of monochromatic triangles. There are \(2k\) triangles. A mixed triangle has one monochromatic edge, a monochromatic triangle has three, and every internal diagonal belongs to two triangles. As the boundary edges are bichromatic, this yields
\begin{equation}\label{IIp6:eq:A-charged-count}
 2\mu=(2k-\tau)+3\tau,\qquad \mu=k+\tau\ge k.
\end{equation}
Every monochromatic diagonal has nonzero degree and belongs to \(I\). Lemma~\ref{IIp6:lem:oddAbridge} therefore gives
\begin{equation}\label{IIp6:eq:A-lower-inclusion}
 \D_{A_{2k-1}}\subseteq I^k.
\end{equation}

We next describe a neighborhood of the whole center in the polygon model. Write its cyclic vertices as
\[
 O_0,E_0,O_1,E_1,\ldots,O_k,E_k,
\]
and use the chart on which the boundary minor \(\delta=p_{O_0E_0}\) is invertible. A matrix representative can then be chosen as
\[
 v_{O_0}=(1,0),\qquad v_{E_0}=(0,\delta).
\]
Explicitly, each remaining column is
\(v_j=(p_{jE_0}/\delta,p_{O_0j})\), with antisymmetric notation for the minors. The Pl\"ucker relation expresses every \(p_{ij}\) as \(\det(v_i,v_j)\). This gives an exact coordinate chart over \(\Z\).
The ideal of the center is generated by the same-color minors. To see the equality of ideals, the same-color minors have nonzero degree, so all belong to the fixed-subscheme ideal \(I\). Conversely, the generators \(x_i,z_i\), \(i\in C\), are same-color minors multiplied by frozen units; they generate \(I\).

Modulo this ideal, every odd column has the form \((\lambda_i,0)\), and every even column has the form \((0,\mu_j)\). The adjacent boundary minors are units, so every \(\lambda_i\) and every \(\mu_j\) is a unit in the quotient. Thus every opposite-color minor is a unit on the center. Let \(W\) be the open subset where all these minors are invertible. It contains the entire center.

On \(W\) there are exact coordinates
\begin{equation}\label{IIp6:eq:A-slope-coordinates}
 v_{O_i}=\lambda_i(1,\rho_i),\qquad
 v_{E_j}=\mu_j(\sigma_j,1),\qquad
 \rho_0=\sigma_0=0,\quad \lambda_0=1,\quad \mu_0=\delta.
\end{equation}
All \(\lambda_i,\mu_j\), and all \(1-\rho_i\sigma_j\), are units. Up to the sign determined by the order of the columns,
\begin{align}
 p_{O_iO_j}&=\lambda_i\lambda_j(\rho_j-\rho_i),\notag\\
 p_{E_iE_j}&=\mu_i\mu_j(\sigma_i-\sigma_j),\label{IIp6:eq:A-exact-minors}\\
 p_{O_iE_j}&=\lambda_i\mu_j(1-\rho_i\sigma_j).\notag
\end{align}
In these coordinates the center ideal is
\begin{equation}\label{IIp6:eq:A-center-coordinates}
 I\mathcal O_W=(\rho_1,\ldots,\rho_k,\sigma_1,\ldots,\sigma_k).
\end{equation}

\subsection{Noncrossing trees and the blowup}

\begin{lemma}\label{IIp6:lem:good-tree}
Let \(u_0,\ldots,u_k\) be labels in a field, assigned to cyclically ordered vertices, and suppose that they are not all equal. There is a noncrossing spanning tree every one of whose edges joins distinct labels.
\end{lemma}

\begin{proof}
Induct on the number of vertices. For two vertices the unique edge works. For at least three vertices, first suppose that some label occurs more than once. Choose an endpoint of a cyclic run of this label adjacent to a different label, and delete that endpoint. The remaining vertices still carry both the repeated label and another label. If all labels are distinct, delete any vertex. In either case choose an adjacent vertex with a different label, apply the induction hypothesis to the polygon of the remaining vertices, and reattach the deleted vertex by the original boundary edge to that neighbor. This added edge crosses none of the edges of the inductive tree.
\end{proof}

\begin{lemma}\label{IIp6:lem:A-tree-completion}
A noncrossing spanning tree on one color class of an alternating \(2k+2\)-gon extends to a triangulation whose monochromatic internal diagonals are exactly the \(k\) edges of the tree.
\end{lemma}

\begin{proof}
The tree edges divide the polygon into \(k+1\) regions. Each region meets the original boundary: a region disjoint from that boundary would be enclosed by a cycle of tree edges. The number of original boundary edges in a region is positive and even, since tree edges preserve color and original boundary edges change color. There are \(2k+2\) such boundary edges in total. Hence each of the \(k+1\) regions has exactly two.

Every vertex of the other color in a region is incident to its two original boundary edges, because no tree edge ends at that vertex. Thus each region has exactly one vertex of the other color. Triangulating the region by the fan from this vertex adds only bichromatic diagonals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{IIp6:thm:oddA}]
Work first on the polygon extension \eqref{IIp6:eq:A-torus-bridge}. By \eqref{IIp6:eq:A-lower-inclusion}, after blowing up the center we can write
\[
 \D\mathcal O_Y=\mathcal O_Y(-kE)\mathcal J
\]
for an ideal sheaf \(\mathcal J\). Let a geometric point of the exceptional divisor over \(W\) be represented by a nonzero normal vector
\[
 (\overline\rho_1,\ldots,\overline\rho_k,
   \overline\sigma_1,\ldots,\overline\sigma_k),
 \qquad \overline\rho_0=\overline\sigma_0=0.
\]
If the \(\overline\rho\)-part is nonzero, its \(k+1\) labels are not all equal. Lemma~\ref{IIp6:lem:good-tree} gives a noncrossing tree on the \(O\)-vertices for which every \(\overline\rho_j-\overline\rho_i\) is nonzero. Complete it by Lemma~\ref{IIp6:lem:A-tree-completion}. The resulting cluster has exactly these \(k\) monochromatic diagonals. Formula~\eqref{IIp6:eq:A-exact-minors} shows that its product, after division by a local equation of \(E\) to the power \(k\), is nonzero at the chosen exceptional point. The column scales and the bichromatic minors contribute units.

If the \(\overline\rho\)-part is zero, the \(\overline\sigma\)-part is nonzero, and the same construction on the \(E\)-vertices applies. Hence \(\mathcal J\) is the unit ideal at every geometric point of the exceptional divisor. Outside that divisor the blowup is an isomorphism and the zero locus of \(\D\) is the center, so \(\mathcal J\) is the unit ideal there as well. This proves the first identity in \eqref{IIp6:eq:oddA-principalization} on the polygon extension.

Blowup commutes with the faithfully flat Laurent extension in \eqref{IIp6:eq:A-torus-bridge}. Equality of the two ideal sheaves descends along that extension, giving the asserted identity on \(X_{A_{2k-1}}\). The center is a relative smooth coordinate center, so its blowup is smooth over \(\Z\).

For completeness, let \(r\ge1\). The valuative description of integral closure on a normal proper birational principalizing model gives
\[
 \overline{\D^{\,r}}
   =\pi_*\mathcal O_Y(-krE).
\]
The pushforward on the right is \(I^{kr}\). Here is the coordinate calculation. On a coordinate chart of the center, with coordinate ring \(B\), write \(I=(t_1,\ldots,t_{2k})\). Then
\[
 \gr_I B=(B/I)[T_1,\ldots,T_{2k}].
\]
If \(f\in I^s\setminus I^{s+1}\), its initial form is a nonzero homogeneous polynomial of degree \(s\). Since \(B/I\) is a domain, this initial form is nonzero at the generic point of the exceptional divisor \(\Proj\gr_I B\) over the chart. The exceptional order of \(f\) on that component is therefore \(s\). It follows that exceptional order at least \(kr\) is equivalent to membership in \(I^{kr}\). Since \(X_{A_{2k-1}}\) is normal, \(\pi_*\mathcal O_Y=\mathcal O_{X_{A_{2k-1}}}\), so the pushforward contains only regular functions on \(X_{A_{2k-1}}\). This proves the asserted equality. The valuative criterion used here is the usual ideal-integral-closure criterion; see \cite[Proposition 6.8.2 and Theorem 6.8.3]{IIp6:HunekeSwanson}.

Every coefficient substitution, normal-coordinate formula, and noncrossing-tree construction used above is defined over \(\Z\) and works over each residue field. Applying the same proof to \(X_{A_{2k-1}}\times_{\Spec\Z}\Spec K\) gives both identities for every field \(K\).
\end{proof}

\subsection{Transfer along an induced odd path}

The preceding result can be used after freezing a residual cluster that is nonzero at a prescribed point. The coefficient map in this argument may impose relations among the core coefficients.

\begin{lemma}\label{IIp6:lem:core}
Let \(T\) be a bipartite tree and \(C\) an independent set of \(k\) vertices. Put
\[
 N=N_T(C),\qquad S=C\cup N,\qquad R=V(T)\setminus S,
\]
and suppose that \(T[S]\) is the path \(A_{2k-1}\), with \(C\) as its odd vertices. Suppose also that each component of \(T[R]\) meets \(S\) at at most one attachment vertex, which belongs to \(N\).

Let \(W\subseteq X_T\) be an open subset, put \(I=\q_C\mathcal O_W\) and \(L=V_W(I)\), and assume:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item \(L\) is a relative smooth coordinate center and \(V_W(\D_T)=L\);
 \item \(\D_T\mathcal O_W\subseteq I^k\);
 \item at every geometric point of \(L\), the residual seed on \(R\), with the \(N\)-coordinates frozen and inverted, has a cluster all of whose coordinates are nonzero.
\end{enumerate}
Then, for the blowup \(\pi:\Bl_L(W)\to W\) with exceptional divisor \(E\),
\begin{equation}\label{IIp6:eq:core-conclusion}
 \D_T\mathcal O_{\Bl_L(W)}=\mathcal O(-kE),\qquad
 \overline{(\D_T\mathcal O_W)^{\,r}}=I^{kr}\quad(r\ge1).
\end{equation}
\end{lemma}

\begin{proof}
Fix a geometric point \(P\in L\). For \(i\in C\), the equation
\[
 0=1+y_i\prod_{j\sim i}x_j
\]
at \(P\) implies that every \(x_j\), \(j\in N\), is nonzero. By hypothesis, a mutation word supported on \(R\) makes all residual coordinates nonzero at \(P\).

We use this word in the full seed. Initially there is no edge from \(C\) to \(R\), and all neighbors in \(S\) of a fixed residual component are contained in its single attachment vertex. These properties persist under a mutation at a residual vertex: every new edge is produced by a two-step path through that vertex. Such a path has no endpoint in \(C\), and cannot have two distinct endpoints in \(S\). Different residual components also have no edge between them and cannot acquire one through a mutation internal to either component. Thus the induced seed on \(S\) remains the original bipartite path. The variables in \(C\) and their first mutations are unchanged.

Let \(V\subseteq W\) be the principal open on which the selected residual cluster and all \(x_j\), \(j\in N\), are invertible. Freeze the residual cluster. Every mutation word supported on \(S\) is then an actual word in the original full pattern; its core cluster is completed to a full cluster by adjoining the fixed residual variables.

The core exchange polynomials have invertible coefficient monomials. Since the mutable core is bipartite, division by the coefficient of the term without mutable factors puts each core exchange in the form
\[
 \xi_i\zeta_i=1+Y_i\prod_{\substack{j\sim i\\j\in S}}\xi_j,
 \qquad Y_i\in\mathcal O(V)^\times.
\]
The acyclic presentation defines a homomorphism
\[
 \A_{A_{2k-1}}\longrightarrow\mathcal O(V)
\]
sending its initial variables and normalized first mutations to \(\xi_i,\zeta_i\). Lemma~\ref{IIp6:lem:rescaling} shows that every universal core cluster maps to the corresponding actual core cluster up to units. If \(\D_{\rm core}\) denotes the ideal generated by the images of its cluster products, then the residual product is a unit and hence
\begin{equation}\label{IIp6:eq:core-sandwich}
 \D_{\rm core}\subseteq\D_T\mathcal O_V\subseteq I^k\mathcal O_V.
\end{equation}
The universal odd-\(A\) center ideal maps onto \(I\mathcal O_V\): its generators are the initial and first-mutation variables at the vertices \(C\), and those variables have only been rescaled by units.

Theorem~\ref{IIp6:thm:oddA} says that the \(k\)-th power of the universal center ideal is integral over its cluster-product ideal. Applying the homomorphism to an integral-dependence equation for an element of the universal center ideal power gives
\[
 f^d+a_1 f^{d-1}+\cdots+a_d=0,\qquad
 a_j\in\D_{\rm core}^{\,j},
\]
for its image in the target ring. The corresponding integral extension of Rees algebras remains integral after scalar extension and passage to its image. Therefore \(I^k\mathcal O_V\) is integral over \(\D_T\mathcal O_V\).

On a chart of \(\Bl_I(V)\), write \(I\mathcal O=(t)\) and
\(\D_T\mathcal O=t^k\mathcal J\), using the second inclusion in \eqref{IIp6:eq:core-sandwich}. An equation expressing the integrality of \(t^k\) over \(t^k\mathcal J\), divided by its leading power of \(t^k\), has the form
\[
 1+c_1+\cdots+c_d=0,\qquad c_j\in\mathcal J^j.
\]
It follows that \(1\in\mathcal J\), and therefore
\(\D_T\mathcal O=(t^k)\). The opens \(V\) obtained from the geometric points cover \(L\). Outside \(L\), the ideal \(\D_T\) is the unit ideal by hypothesis~\textup{(i)}. This proves the principalization throughout \(\Bl_L(W)\). The smooth-center pushforward calculation in the proof of Theorem~\ref{IIp6:thm:oddA} gives the second identity in \eqref{IIp6:eq:core-conclusion}.
\end{proof}

\subsection{Odd \texorpdfstring{\(D\)}{D} and \texorpdfstring{\(E_7\)}{E7}}

The grading mutation rule \eqref{IIp6:eq:degreeupdate} is an integral linear transformation of determinant \(-1\), so it preserves primitivity. Lemma~\ref{IIp6:lem:weights} proves that it also preserves \(B^Tg=0\). The frozen variables have degree zero throughout.

\begin{theorem}\label{IIp6:thm:oddDE}
For \(T=D_{2m+1}\), \(m\ge2\), let \(a,b\) be its short leaves and put \(C=\{a,b\}\). For \(T=E_7\), label the diagram by the path
\(0-1-2-3-4-5\) with vertex \(6\) attached to \(2\), and put \(C=\{3,5,6\}\).
Set \(k=|C|\), so that \(k=2\) and \(3\), respectively. Then
\[
 \D_T\mathcal O_{\Bl_{L_C}(X_T)}
   =\mathcal O(-kE),\qquad
 \overline{\D_T^{\,r}}=\q_C^{kr}\quad(r\ge1).
\]
Here \(E\) is the exceptional divisor of the displayed blowup.
These identities hold over \(\Z\) and on the scalar extension to every field.
\end{theorem}

\begin{proof}
In odd type \(D\), the core \(C\cup N_T(C)\) is the path
\(a-c-b\) of type \(A_3\), where \(c\) is the branch vertex. The residual path is \(A_{2m-2}\), attached only at \(c\). Give \(x_a,x_b\) degrees \(1,-1\) and give the other initial variables degree zero. This is a primitive kernel grading. The mutable graph remains connected after every mutation: if a mutated graph were disconnected, its inverse mutation could not create an edge between its components. A kernel vector supported at a single vertex would force that vertex to have a zero row and column in the exchange matrix, contradicting connectedness. Thus every cluster contains at least two variables of nonzero degree.

The quotient by \(\q_C\) is concentrated in degree zero. Every nonzero-degree variable therefore belongs to \(\q_C\), and
\[
 \D_T\subseteq\q_C^2.
\]
The skew adjacency matrix of an even path is unimodular. For example, expansion at an end vertex reduces its determinant to that of the path with two fewer vertices, with determinant \(1\) in rank two. Every column subset is therefore independent, and the forest matching criterion of Theorem~\ref{IIp6:thm:tree} gives a nonzero residual cluster at every residual point, for every choice of its invertible coefficients. Proposition~\ref{IIp6:prop:centers} identifies \(\q_C\) as the unique smooth deep component. All hypotheses of Lemma~\ref{IIp6:lem:core} hold.

For \(E_7\), the core and residual sets are
\[
 C=\{3,5,6\},\quad N=\{2,4\},\quad
 S=\{2,3,4,5,6\},\quad R=\{0,1\}.
\]
The core is the path \(6-2-3-4-5\) of type \(A_5\), and the residual \(A_2\) attaches only at vertex \(2\). The even-path argument supplies its nonzero residual cluster. It remains to prove that every full \(E_7\) cluster has at least three variables of nonzero degree.

Start with the primitive degree vector
\[
 g_3=1,\qquad g_5=g_6=-1,\qquad g_i=0\ (i\notin C).
\]
Let \(A_0\) be the symmetric \(E_7\) Cartan matrix. For a symmetric integral matrix \(A\) with even diagonal define
\[
 q_A(v)=\frac12 v^TAv\pmod2,\qquad v\in\Z^7.
\]
This depends only on \(v\bmod2\): replacing \(v\) by \(v+2w\) changes the integer \(\frac12v^TAv\) by \(2v^TAw+2w^TAw\). Since the three support vertices of \(g\) are pairwise nonadjacent,
\begin{equation}\label{IIp6:eq:E7-initial-quadratic}
 q_{A_0}(g)=3\equiv1\pmod2.
\end{equation}

Every matrix in this mutation class satisfies the finite-type criterion of \cite[Theorem~1.2]{IIp6:BGZ}, including cyclic orientation of its chordless cycles. Consequently \cite[Proposition~3.2 and Corollary~3.3]{IIp6:BGZ} transport \(A_0\) to a positive symmetric quasi-Cartan companion \(A\) of each mutated matrix \(B\). Thus \(a_{ii}=2\) and
\(|a_{ij}|=|b_{ij}|\) for \(i\ne j\). At mutation in direction \(k\), let \(\Delta_k\) be diagonal with entry \(-1\) at \(k\) and \(1\) elsewhere, and define
\[
 F_{ij}=0\quad(i\ne k),\qquad
 F_{kj}=
 \begin{cases}
 a_{kj},&b_{kj}<0,\\
 0,&b_{kj}\ge0.
 \end{cases}
 \qquad R_k=\Delta_k-F.
\]
The cited companion formula gives
\begin{equation}\label{IIp6:eq:E7-companion-congruence}
 A'=R_k^T A R_k.
\end{equation}
Here \(F_{kk}=0\), \(F^2=0\), \(\Delta_kF=-F\), and \(F\Delta_k=F\); hence \(R_k^2=1\).

In finite simply laced type, all nonzero entries of \(B\) are \(1\) or \(-1\): the finite-type criterion \cite[Theorem~1.1]{IIp6:BGZ} gives \(|b_{ij}b_{ji}|\le3\), and skew-symmetry gives \(|b_{ij}b_{ji}|=b_{ij}^2\). The grading update \eqref{IIp6:eq:degreeupdate} consequently satisfies
\begin{equation}\label{IIp6:eq:E7-grading-congruence}
 g'\equiv R_kg\pmod2.
\end{equation}
Indeed, only coordinate \(k\) changes, and
\(b_{jk}>0\) is equivalent to \(b_{kj}<0\); for these indices,
\(-a_{kj}\equiv b_{jk}=1\pmod2\). Combining
\eqref{IIp6:eq:E7-companion-congruence}, \eqref{IIp6:eq:E7-grading-congruence}, and \(R_k^2=1\), we obtain
\[
 q_{A'}(g')=q_{R_k^TAR_k}(R_kg)
          =q_A(g)\pmod2.
\]
Thus \(q_A(g)=1\) throughout the mutation class.

A one-point support is excluded by connectedness as before. Suppose that the primitive kernel vector at some seed is supported on \(\{i,j\}\). The \(i\)-th equation of \(B^Tg=0\) gives \(b_{ji}g_j=0\), so \(b_{ij}=0\). Choose a neighbor \(h\) of \(i\). The \(h\)-th equation is
\[
 b_{ih}g_i+b_{jh}g_j=0.
\]
Since \(b_{ih}=\pm1\) and \(g_i\ne0\), this forces \(b_{jh}=\pm1\) and \(g_i=\pm g_j\). Primitivity gives \(|g_i|=|g_j|=1\). As \(a_{ij}=0\), we get
\[
 q_A(g)=g_i^2+g_j^2=0\pmod2,
\]
contrary to \eqref{IIp6:eq:E7-initial-quadratic}. Every cluster therefore has at least three nonzero-degree variables, so
\(\D_{E_7}\subseteq\q_C^3\).

Proposition~\ref{IIp6:prop:centers} supplies the remaining center hypotheses in type \(E_7\). Lemma~\ref{IIp6:lem:core} proves both conclusions. The residual matching argument and the coefficient maps in that lemma hold over each field, giving the asserted scalar-extension statements.
\end{proof}

\subsection{The ordinary ideal in type \texorpdfstring{\(A_3\)}{A3}}

\begin{example}\label{IIp6:ex:A3-nonclosed}
Use the six cyclic vertices \(O_0,E_0,O_1,E_1,O_2,E_2\) and the exact slope chart \eqref{IIp6:eq:A-slope-coordinates}. Put
\(I=(\rho_1,\rho_2,\sigma_1,\sigma_2)\).
The extension of \(\D_{A_3}\) to this chart is
\begin{equation}\label{IIp6:eq:A3-ordinary-ideal}
 \begin{split}
 K={}&(\rho_1,\rho_2)^2+(\sigma_1,\sigma_2)^2\\
    &+\bigl(\rho_1(\sigma_2-\sigma_1),\
            \rho_2\sigma_1,\
            (\rho_2-\rho_1)\sigma_2\bigr).
 \end{split}
\end{equation}

To verify the equality, the monochromatic diagonals on the \(O\)-vertices have factors
\(\rho_1,\rho_2,\rho_2-\rho_1\). Every pair forms a noncrossing tree and occurs in a triangulation with exactly two monochromatic diagonals. Their pairwise products generate
\((\rho_1,\rho_2)^2\), since they include \(\rho_1\rho_2\) and
\[
 \rho_1^2=\rho_1\rho_2-\rho_1(\rho_2-\rho_1),\qquad
 \rho_2^2=\rho_1\rho_2+\rho_2(\rho_2-\rho_1).
\]
The \(E\)-vertices give the other square ideal.

Of the nine pairs with one diagonal of each color, precisely the following three are noncrossing:
\[
 \{O_0O_1,E_1E_2\},\qquad
 \{O_0O_2,E_0E_1\},\qquad
 \{O_1O_2,E_0E_2\}.
\]
Each pair completes to a triangulation by one bichromatic diagonal and gives one of the three mixed generators in \eqref{IIp6:eq:A3-ordinary-ideal}. Every remaining triangulation has three monochromatic diagonals, forming the triangle on one color class; its product is divisible by the product of two sides of that triangle. Bichromatic minors and the column scales are units on the chart, so these observations give both inclusions in \eqref{IIp6:eq:A3-ordinary-ideal}.

Over the coordinate ring of the center, the six pure quadrics in \eqref{IIp6:eq:A3-ordinary-ideal} span the pure part of \(I^2/I^3\). Its mixed part has basis
\(\rho_1\sigma_1,\rho_1\sigma_2,\rho_2\sigma_1,\rho_2\sigma_2\).
The three displayed mixed generators are independent, over \(\Z\) and after every field extension, and their quotient imposes
\[
 \rho_1\sigma_1=\rho_1\sigma_2=\rho_2\sigma_2,\qquad
 \rho_2\sigma_1=0.
\]
The common class in the first equality is free and nonzero. Thus the image of \(K\) in \(I^2/I^3\) has rank \(9\), whereas \(I^2/I^3\) has rank \(10\). In particular
\[
 \D_{A_3}\subsetneq I^2=\overline{\D_{A_3}}
\]
in a neighborhood of the deep center.
\end{example}

\section{A determinant model in even type \texorpdfstring{$D$}{D}}
\label{IIp6:sec:evenmodel}

Fix \(n=2m\), where \(m\geq2\), and put \(\ell=n-2\).
Label the long path in \(D_n\) by \(1,\ldots,\ell\), in that order,
and attach the short leaves \(a,b\) to \(c=\ell\).
Thus
\[
 \begin{gathered}
 O=\{1,3,\ldots,\ell-1\},\qquad U=\{a,b\}\cup O,\\
 C_0=\{a,b\},\qquad C_1=\{a\}\cup O,\qquad
 C_2=\{b\}\cup O.
 \end{gathered}
\]
Throughout this section, ideals on \(X_{D_n}\) are also denoted by the
same letters after the explicitly constructed Laurent extension.

\subsection{The integral determinant identities}

Let \(\mathcal P\) be the integral Pl\"ucker ring for
\(\operatorname{Gr}(2,n+2)\), with column labels
\[
 v_1,\ldots,v_n,u,w.
\]
It is the subring generated by the \(2\times2\) minors of a generic
\(2\times(n+2)\) matrix. Write
\[
 P_{ij}=\det(v_i,v_j),\quad
 r_i=\det(v_i,u),\quad s_i=\det(v_i,w),\quad
 \delta=\det(u,w),\quad \mu=1-\delta,
\]
and, for \(i<j\), put
\[
 Q_{ij}=r_i s_j-P_{ij}.
\]
Define
\begin{equation}\label{IIp6:eq:D-model-ring}
 Z_n=\Spec\mathcal P
 [\mu^{-1},P_{12}^{-1},P_{23}^{-1},\ldots,
 P_{n-1,n}^{-1},Q_{1n}^{-1}].
\end{equation}
The notation by columns can be interpreted literally on this scheme.
Indeed, on the chart \(P_{12}\ne0\), the Pl\"ucker relations give the
unique representative
\[
 v_1=(1,0),\qquad v_2=(0,P_{12}).
\]
For every remaining column \(v\), its coordinates in this representative
are \(-\det(v_2,v)/P_{12}\) and \(\det(v_1,v)\).
These formulas identify \(\mathcal P[P_{12}^{-1}]\) with a Laurent
polynomial ring in \(P_{12}\) and the entries of the other \(n\) columns.
Consequently \(Z_n\) is smooth and integral over \(\Z\), of relative
dimension \(2n+1\).

Write \(u=(u_1,u_2)^t\) and \(w=(w_1,w_2)^t\). In this representative set
\[
 N=I_2+w(u_2,-u_1).
\]
The determinant lemma for a rank-one matrix, or direct expansion of the
two-by-two determinant, gives
\begin{equation}\label{IIp6:eq:N-identities}
 \det N=\mu,\qquad Nu=u,\qquad Nw=\mu w.
\end{equation}
For \(i<j\), bilinearity of the determinant gives
\begin{equation}\label{IIp6:eq:D-basic-identities}
 \begin{aligned}
 \det(v_j,Nv_i)&=Q_{ij},&
 \det(v_i,Nv_i)&=r_i s_i,\\
 r_i s_j&=P_{ij}+Q_{ij},&
 s_i r_j&=\mu P_{ij}+Q_{ij}.
 \end{aligned}
\end{equation}
For the last identity, the Pl\"ucker relation is
\(r_i s_j-s_i r_j=\delta P_{ij}\), and \(1-\delta=\mu\).

We use the tagged-arc model of a once-punctured \(n\)-gon.
Each radius has a plain and a notched tag at the puncture.
Distinct underlying arcs are compatible when their interiors are disjoint,
with the additional requirement that distinct radii have the same tag.
The two tags of the same radius are compatible with one another.
A tagged triangulation is a maximal compatible collection; a loop
enclosing only the puncture is represented by its radius with both tags.
A boundary segment has function \(P_{i,i+1}\), except for the segment
crossing the chosen cut, whose function is \(Q_{1n}\).
Plain and notched radii have functions \(r_i\) and \(s_i\).
The two homotopy classes of a nonradius arc have functions \(P_{ij}\)
and \(Q_{ij}\), with the determinant order fixed as above.
A loop based at \(i\) has function \(r_i s_i\); in a tagged
triangulation it is represented by the pair \(r_i,s_i\).

Here the arc formulas are the specialization of
\cite[Section~5.4, Definition~5.4.9 and Proposition~5.4.10]{IIp6:FWZ}.
To check the specialization, use their eigenvectors and eigenvalues
\[
 a=u,\qquad \overline a=w,\qquad
 \lambda=1,\qquad\overline\lambda=\mu .
\]
On \(\delta\ne0\), their operator is
\[
 Av=\frac{\det(v,w)u-\mu\det(v,u)w}{\delta}
     =v+w\det(v,u)=Nv,
\]
and the normalization of their tagged eigenvector multiplies \(w\)
by \((1-\mu)/\delta=1\).
Their exchange relations therefore become polynomial determinant
identities in \(\mathcal P\).
An identity established after inverting \(\delta\) already holds in
\(\mathcal P\), since \(\mathcal P\) is a domain and \(\delta\ne0\).
Thus these exchanges hold over \(\Z\), including the divisor
\(\delta=0\).
The extended matrix mutation identity in
\cite[Proposition~5.4.12]{IIp6:FWZ} is preserved by deleting the row for
the frozen variable \(\lambda\), which has been set equal to \(1\).
Together with connectivity of tagged triangulations
\cite[Proposition~7.10 and Theorem~7.11]{IIp6:FST}, this gives the exchange formulas at every
tagged triangulation. The affine identification below establishes
algebraic independence for this specialization.

\subsection{A split coefficient map}

Cut along the loop at vertex \(1\). The resulting polygon has its
vertices in the cyclic order
\begin{equation}\label{IIp6:eq:cut-polygon-order}
 v_1,v_2,\ldots,v_n,Nv_1.
\end{equation}
Its loop side has function \(r_1s_1\).
More generally, cutting at a boundary vertex \(i\) gives the ordered columns
\[
 v_i,v_{i+1},\ldots,v_n,Nv_1,\ldots,Nv_i.
\]
For columns in the translated segment,
\(\det(Nv_j,Nv_k)=\mu P_{jk}\); for columns in the two
segments, \(\det(v_j,Nv_k)=Q_{kj}\) when \(k<j\).
The determinant between the two copies of vertex \(i\) is
\(r_i s_i\). Thus each internal chord in any of these cut polygons
has its tagged-arc function equal to its determinant, up to a sign
and a power of the unit \(\mu\).

The following ear-removal procedure specifies a triangulation.
First remove the ear at \(v_1\), leaving the diagonal
\[
 x_\ell=Q_{12}.
\]
Next remove the ear at \(Nv_1\), leaving
\(x_{\ell-1}=P_{2n}\).
Thereafter remove the two ends of the remaining interval of labels
alternately. Explicitly, all the ordinary diagonals are
\[
 \begin{aligned}
 x_{\ell-1-2j}&=P_{j+2,n-j} &&(0\leq j\leq m-2),\\
 x_{\ell-2-2j}&=P_{j+3,n-j} &&(0\leq j\leq m-3).
 \end{aligned}
\]
The second range is empty for \(m=2\), and the last diagonal
is \(x_1=P_{m,m+2}\).
The last triangle has vertices \(v_m,v_{m+1},v_{m+2}\).
Set
\[
 \eta=P_{m+1,m+2},\qquad b_0=P_{m,m+1},\qquad
 b_\ell=P_{12}.
\]
For \(1\leq i<\ell\), let \(b_i\) be the unique original boundary
side of the triangle between \(x_i\) and \(x_{i+1}\).
In particular \(b_{\ell-1}=Q_{1n}\).
This labels all \(n\) original boundary functions by
\(\eta,b_0,\ldots,b_\ell\).

\begin{figure}[htbp]
 \centering
 \begin{tikzpicture}[scale=0.85]
  \foreach \i/\name in {0/v1,1/v2,2/v3,3/v4,4/v5,5/v6,6/vh}
    \coordinate (\name) at ({90-360*\i/7}:2.8);
  \draw (v1)--(v2)--(v3)--(v4)--(v5)--(v6)--(vh)--cycle;
  \draw (v2)--node[above,sloped,font=\small] {\(x_4=Q_{12}\)} (vh);
  \draw (v2)--node[above,sloped,font=\small] {\(x_3=P_{26}\)} (v6);
  \draw (v3)--node[above,sloped,font=\small] {\(x_2=P_{36}\)} (v6);
  \draw (v3)--node[above,sloped,font=\small] {\(x_1=P_{35}\)} (v5);
  \foreach \name/\lab/\angle in
    {v1/v_1/90,v2/v_2/39,v3/v_3/-13,v4/v_4/-64,
     v5/v_5/-116,v6/v_6/-167,vh/Nv_1/141}
    \node at (\name) [label=\angle:{\(\lab\)}] {};
 \end{tikzpicture}
 \caption{The cut polygon and the specified zigzag for \(D_6\).
 The side from \(Nv_1\) to \(v_1\) is the loop.}
 \label{IIp6:fig:D-zigzag}
\end{figure}

For each interior diagonal, its quadrilateral has the two neighboring
diagonals on opposite sides. The four-column Pl\"ucker identity,
applied to these quadrilaterals, gives
\begin{equation}\label{IIp6:eq:D-zigzag-exchanges}
 \begin{aligned}
 x_1x'_1&=b_0b_1+\eta x_2,\\
 x_i x'_i&=b_{i-1}b_i+x_{i-1}x_{i+1}
                   &&(2\leq i<\ell),\\
 x_\ell x'_\ell&=b_{\ell-1}b_\ell+r_1s_1x_{\ell-1},\\
 r_1s_2&=b_\ell+x_\ell,&
 s_1r_2&=\mu b_\ell+x_\ell .
 \end{aligned}
\end{equation}
The last two identities are \eqref{IIp6:eq:D-basic-identities}.
For example, the quadrilateral for \(x_\ell\) has columns
\(v_1,v_2,v_n,Nv_1\); its two products are
\(P_{12}Q_{1n}\) and \(r_1s_1P_{2n}\).
All the other quadrilaterals are obtained by the stated alternating
ear removals, which gives the second line of
\eqref{IIp6:eq:D-zigzag-exchanges} successively.
At the last quadrilateral, the two sides in the last triangle are
\(b_0,\eta\), giving the first line.
Adjoining the two tags \(r_1,s_1\) gives a seed with mutable graph
the bipartite \(D_n\) tree.

Normalize its first mutations by
\[
 z_i=\frac{x'_i}{b_{i-1}b_i}\ (1\leq i\leq\ell),\qquad
 x_a=r_1,\quad z_a=\frac{s_2}{b_\ell},\qquad
 x_b=s_1,\quad z_b=\frac{r_2}{\mu b_\ell}.
\]
The normalized coefficients are
\begin{equation}\label{IIp6:eq:D-coefficient-map}
 Y_1=\frac{\eta}{b_0b_1},\qquad
 Y_i=\frac{1}{b_{i-1}b_i}\ (2\leq i\leq\ell),\qquad
 Y_a=\frac1{b_\ell},\qquad Y_b=\frac1{\mu b_\ell}.
\end{equation}
With \(b_0\) an independent unit, the inverse substitutions are
\begin{equation}\label{IIp6:eq:D-coefficient-inverse}
 b_\ell=Y_a^{-1},\qquad
 \mu=Y_aY_b^{-1},\qquad
 b_{i-1}=(Y_i b_i)^{-1}\ (i=\ell,\ldots,2),\qquad
 \eta=Y_1b_0b_1.
\end{equation}
They are inverse Laurent monomial maps over \(\Z\). In particular,
the coefficient ring in this seed is
\[
 \Z[\eta^{\pm1},b_0^{\pm1},\ldots,b_\ell^{\pm1},\mu^{\pm1}]
 =
 \Z[Y_1^{\pm1},\ldots,Y_\ell^{\pm1},Y_a^{\pm1},Y_b^{\pm1}]
 [b_0^{\pm1}].
\]

\begin{proposition}\label{IIp6:prop:Dmodel}
There is an isomorphism over \(\Z\)
\[
 Z_n\simeq X_{D_n}\times\Gm.
\]
Under this isomorphism every mutable variable of every cluster
corresponds, up to a frozen unit, to its tagged-arc determinant function.
The extension of \(\D_{D_n}\) is consequently generated by the
products attached to all tagged triangulations.
\end{proposition}

\begin{proof}
Equations \eqref{IIp6:eq:D-zigzag-exchanges} and
\eqref{IIp6:eq:D-coefficient-map} give a homomorphism
\[
 \A_{D_n}[b_0^{\pm1}]\longrightarrow\mathcal O(Z_n).
\]
Here the domain has exactly the normalized acyclic presentation:
\cite[Corollaries~1.17 and~1.21]{IIp6:BFZ3} identify its generators and
relations with those of the principal cluster algebra.
The Laurent coefficient inverse
\eqref{IIp6:eq:D-coefficient-inverse} identifies the coefficient rings.

The determinant exchanges and Lemma~\ref{IIp6:lem:rescaling} show along
each mutation word that the image of the resulting mutable variable
is the corresponding determinant function times a frozen unit.
The comparison takes place first in the fraction field of the target.
Every determinant arc function is nonzero there; induction therefore
permits division by the current mutable function.
The acyclic presentation makes the images regular elements of the
target ring throughout.

Every Pl\"ucker generator is one of \(P_{ij},r_i,s_i,\delta\).
Each \(P_{ij}\) is a boundary function or an arc function, the \(r_i,s_i\)
are the two kinds of radii, and \(\delta=1-\mu\).
The target ring is therefore generated by the image and the indicated
frozen inverses. The homomorphism is surjective.

After tensoring with \(\Q\), both rings are finite-type domains of
dimension \(2n+1\). A nonzero prime kernel would lower this dimension,
so the map over \(\Q\) is injective.
The source over \(\Z\) is torsion free, by its standard monomial basis
\cite[Corollary~1.21]{IIp6:BFZ3}. An element of its kernel maps to zero
after tensoring with \(\Q\), and hence is zero.
This proves the isomorphism.
Multiplying a cluster product by its frozen rescaling factor multiplies
it by a unit, giving the asserted equality of ideals.
\end{proof}

\subsection{Coordinates for all three components}

Write the boundary vertices in alternating colors as
\[
 O_0,E_0,O_1,E_1,\ldots,O_{m-1},E_{m-1},
 \qquad v_1=v_{O_0},\quad v_2=v_{E_0}.
\]
The Pl\"ucker ring has the following integral \(\Z^2\)-grading:
\begin{center}
\begin{tabular}{ll}
\toprule
Generator & Degree\\
\midrule
\(P_{O_iO_j},\,Q_{O_iO_j}\) & \((1,1)\)\\
\(P_{E_iE_j},\,Q_{E_iE_j}\) & \((-1,-1)\)\\
Opposite-color \(P,Q\), and \(\delta,\mu\) & \((0,0)\)\\
\(r_{O_i},\,r_{E_j}\) & \((1,0),\ (0,-1)\)\\
\(s_{O_i},\,s_{E_j}\) & \((0,1),\ (-1,0)\)\\
\bottomrule
\end{tabular}
\end{center}
For each Pl\"ucker relation, the three terms use the same four
column labels; their degrees in this table agree.
The definition of \(Q\) is homogeneous by
\eqref{IIp6:eq:D-basic-identities}.
Every inverted boundary function has degree zero, so this grading
is defined on \(\mathcal O(Z_n)\).

The first coordinate of the grading has initial mutable support \(C_1\);
the second has support \(C_2\).
Their difference has support \(C_0\).
For the long arm this follows directly from the normalized equations:
\(x_\ell\) has degree zero, the degree of \(x_{\ell-1}\) is the negative
of the sum of the leaf degrees, and the degrees then alternate with
zero toward \(x_1\). First mutations have the negative initial degrees.
Thus the respective fixed-subscheme ideals are
\(\q_{C_1},\q_{C_2},\q_{C_0}\).
Indeed, the algebra is generated by its homogeneous initial variables,
first mutations, and degree-zero units. The quotient by the
nonzero-weight generators has trivial coaction, whereas
\(f\mapsto f t^d\) with \(d\ne0\) forces \(f\) into the fixed ideal.
This proves the ideal identities over \(\Z\).

All radii and same-color ordinary minors vanish on \(L_U\).
Over any residue field of \(L_U\), the columns of each color lie on
one line. The invertible adjacent boundary minors imply that neither
line is zero, every column scale is nonzero, and the two lines are
independent. Hence every opposite-color \(P\) is invertible on \(L_U\).
For an opposite-color pair,
\(Q_{ij}\equiv-P_{ij}\pmod{\q_U}\), so every such \(Q\) is invertible
there as well.
Let \(W\) be the open subset of \(Z_n\) obtained by inverting all these
opposite-color functions. It contains the whole of \(L_U\).

On \(W\), the \(P_{O_0E_0}\)-chart has coordinates
\begin{equation}\label{IIp6:eq:D-slope-coordinates}
 v_{O_i}=t_{O_i}(1,\rho_i),\qquad
 v_{E_j}=t_{E_j}(\sigma_j,1),\qquad
 \rho_0=\sigma_0=0,\quad t_{O_0}=1,
\end{equation}
where all \(t_{O_i},t_{E_j}\) are units and \(u,w\) are free column vectors.
For example \(t_{O_i}=P_{O_iE_0}/P_{O_0E_0}\) and
\(t_{E_j}=P_{O_0E_j}\).
The remaining inversions impose open conditions on this polynomial
coordinate chart. The coordinates \(t_{O_i},t_{E_j}\) have degree zero, while
\[
 \begin{aligned}
 \deg(u_2)&=(1,0), & \deg(w_1)&=(-1,0),\\
 \deg(u_1)&=(0,-1),& \deg(w_2)&=(0,1),\\
 \deg(\rho_i)&=(1,1),&\deg(\sigma_j)&=(-1,-1).
 \end{aligned}
\]
Set
\begin{equation}\label{IIp6:eq:D-block-ideals}
 \mathfrak a=(u_2,w_1),\qquad
 \mathfrak b=(u_1,w_2),\qquad
 \mathfrak h=(\rho_1,\ldots,\rho_{m-1},
                  \sigma_1,\ldots,\sigma_{m-1}).
\end{equation}

\begin{proposition}\label{IIp6:prop:blocks}
On \(W\), the three component ideals have the simultaneous descriptions
\begin{equation}\label{IIp6:eq:D-three-blocks}
 \q_{C_0}=\mathfrak a+\mathfrak b,\qquad
 \q_{C_1}=\mathfrak a+\mathfrak h,\qquad
 \q_{C_2}=\mathfrak b+\mathfrak h.
\end{equation}
Their common intersection as closed subschemes has ideal
\(\q_U=\mathfrak a+\mathfrak b+\mathfrak h\).
The three blocks contain \(2,2,2m-2\) independent coordinates.
\end{proposition}

\begin{proof}
Compute the nonzero-weight generators in the coordinate chart for
each of the three one-parameter actions.
The difference of the two grading coordinates is nonzero precisely on
\(u_1,u_2,w_1,w_2\); the first grading coordinate is nonzero precisely
on \(u_2,w_1,\rho_i,\sigma_j\); the second is nonzero precisely on
\(u_1,w_2,\rho_i,\sigma_j\).
Their fixed ideals, already identified with the respective
\(\q_{C_i}\), are therefore exactly the three displayed coordinate
ideals. Adding any two gives \(\q_U\).
\end{proof}

Dividing by the unit column scales in \eqref{IIp6:eq:D-slope-coordinates}
gives the exact radius formulas
\begin{equation}\label{IIp6:eq:D-radius-slopes}
 \begin{aligned}
 r_{O_i}/t_{O_i}&=u_2-\rho_i u_1,&
 r_{E_j}/t_{E_j}&=\sigma_j u_2-u_1,\\
 s_{O_i}/t_{O_i}&=w_2-\rho_i w_1,&
 s_{E_j}/t_{E_j}&=\sigma_j w_2-w_1.
 \end{aligned}
\end{equation}
The normalized same-color ordinary minors are
\(\rho_j-\rho_i\) and \(\sigma_i-\sigma_j\).
The normalized opposite-color minor is \(1-\rho_i\sigma_j\).
These formulas, together with \(Q_{ij}=r_i s_j-P_{ij}\), will determine
the valuations of the actual cluster variables.

\subsection{Lower bounds for every cluster product}

Put
\[
 J=\q_{C_0}^{\,2}\cap\q_{C_1}^{\,m}\cap\q_{C_2}^{\,m}.
\]

\begin{lemma}\label{IIp6:lem:lowerD}
The original ideal satisfies \(\D_{D_n}\subseteq J\), over \(\Z\)
and after extension to every field.
\end{lemma}

\begin{proof}
For the difference grading, every radius has nonzero degree and every
nonradius arc has degree zero.
A tagged triangulation has at least two tagged radii.
If an ideal triangulation has only one radius, its self-folded loop
is represented by the opposite tag of that radius.
Thus every cluster product contains at least two factors in
\(\q_{C_0}\).

Call an arc charged when its variable has nonzero degree for the grading under consideration.
For either coordinate grading, color the boundary vertices alternately
and give the puncture one of the two colors.
For a triangulation whose radii all have the same tag, choose the puncture color
so that a charged radius has endpoints of the same color.
The charged nonradius arcs are also exactly the same-color arcs.
There are \(2m\) triangles. If \(\nu\) is the number of charged
internal arcs and \(\tau\) is the number of monochromatic triangles,
counting monochromatic sides gives
\[
 2\nu=(2m-\tau)+3\tau,\qquad \nu=m+\tau\geq m.
\]
Every internal side occurs in two triangles, and every original
boundary side is bichromatic, which accounts for the factor \(2\).

If the tagged triangulation contains both tags of one radius,
cut along the corresponding loop.
The outside is a \((2m+1)\)-gon whose unique monochromatic boundary
side joins the two copies of its base vertex.
It has \(2m-1\) triangles.
Writing \(\nu_{\rm nr}\) for the number of charged nonradius arcs
and \(\tau\) for its monochromatic triangles, the same count gives
\[
 2\nu_{\rm nr}+1=(2m-1-\tau)+3\tau,\qquad
 \nu_{\rm nr}=m-1+\tau.
\]
Exactly one of the two tags has nonzero degree for either coordinate
grading. Hence the total charged count is at least \(m\) in this
case as well.

By Lemma~\ref{IIp6:lem:weights}, each homogeneous variable with nonzero
degree belongs to the fixed ideal of the corresponding action.
The three counts prove membership in
\(\q_{C_0}^2,\q_{C_1}^m,\q_{C_2}^m\) for every cluster product.
All coactions and ideal containments used here are defined over \(\Z\),
so the same containments hold after each field base change.
\end{proof}

\section{Valuations of cluster products in even type \texorpdfstring{$D$}{D}}
\label{IIp6:sec:evenvaluation}

We retain the notation of Section~\ref{IIp6:sec:evenmodel}.
The constructions in this section use leading coefficients over the
residue field of a discrete valuation ring. We first give the
triangulation facts used to select an actual cluster.

\subsection{Noncrossing trees and tagged completions}

A chord joining two labeled vertices will be called \emph{good} if
their labels differ. This definition concerns equality of field
elements, so the field may be finite.

\begin{lemma}\label{IIp6:lem:goodtree}
Let \(d\geq2\) cyclically ordered vertices carry labels in a field,
with at least two distinct labels. There is a noncrossing spanning
tree all of whose edges are good. If a prescribed boundary edge is
good, the tree can be chosen to contain that edge.
\end{lemma}

\begin{proof}
The first assertion is Lemma~\ref{IIp6:lem:good-tree}.
For the prescribed-edge assertion, let \(p\) be one endpoint of the
edge and join \(p\) to every vertex whose label differs from its own.
This star includes the prescribed edge. In each sector of the star,
all remaining vertices have the label of \(p\). The sector has a
noncentral endpoint whose label differs from that of \(p\);
join every remaining vertex in the sector to that endpoint.
These added edges lie in that sector and form a fan.
Each such vertex is attached once as a leaf of the original star.
The result is therefore a noncrossing spanning tree, and every edge
is good.
\end{proof}

\begin{lemma}\label{IIp6:lem:completion}
Color the boundary vertices of a once-punctured \(2m\)-gon
alternately \(O,E\), and let \(T\) be a noncrossing spanning tree on
the \(m\) vertices of one color.
The following tagged triangulations exist.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item One may prescribe a boundary vertex and take the two tags
 of its radius. The \(m-1\) edges of \(T\) are exactly the same-color
 nonradius arcs, and every additional nonradius arc is bichromatic.
 \item One may prescribe an original boundary edge and take the
 two radii of either one tag to its endpoints. Again the \(m-1\)
 edges of \(T\) are exactly the same-color nonradius arcs.
 \item One may duplicate any edge of \(T\) in its other homotopy
 class and take two radii of either one tag to its endpoints.
 There are exactly \(m\) same-color nonradius arcs and exactly
 two radii; every other arc is bichromatic.
\end{enumerate}
In \textup{(i)} and \textup{(ii)}, the tree is drawn with the puncture
in a region incident to the prescribed vertex or edge.

There is also the following unpunctured version.
In a \((2m+1)\)-gon, suppose the two color classes have sizes
\(m+1,m\), with a unique monochromatic boundary edge in the larger
class. A noncrossing spanning tree on the larger class containing
that edge completes to a triangulation by adding only bichromatic
diagonals.
\end{lemma}

\begin{proof}
Draw \(T\) in the unpunctured alternating polygon.
Its \(m-1\) chords cut the polygon into \(m\) regions.
Each region meets the original boundary: a region that did not
would be enclosed by a cycle in \(T\).
Moreover, each region contains a positive even number of original
boundary edges. Its portions on the original boundary start and
end at vertices of the tree color, and the colors alternate along
each such portion.
There are \(2m\) original boundary edges altogether.
Thus every one of the \(m\) regions has exactly two such edges and
a unique vertex of the opposite color. The fan from that vertex
triangulates the region using only bichromatic additional diagonals.

For the punctured assertions, place an auxiliary puncture in the
chosen region and carry it to the given puncture by an
orientation-preserving homeomorphism of the disk that fixes the
boundary. This carries the tree to actual arc classes in the
punctured polygon. An edge can acquire either of its two homotopy
classes during this operation.

For \textup{(i)}, insert a loop based at the prescribed vertex,
together with its radius, and cut along the loop.
If the base vertex has the tree color, the cut region still has a
unique opposite-color vertex; its fan uses only bichromatic
diagonals. If the base vertex has the opposite color, it is
duplicated, and a fan from one copy to the tree-color vertices again
has this property. Replace the loop and its enclosed radius by
the two tags of that radius. The other regions use their preceding
fans.

For \textup{(ii)}, add the nonboundary homotopy class between the
endpoints of the prescribed boundary edge, with the puncture between
this arc and the boundary edge. The resulting punctured digon
is triangulated by its two radii of the chosen tag.
The remaining part of the selected region is triangulated by a fan
from its unique opposite-color vertex. All its added diagonals
are bichromatic. Every original boundary edge belongs to one of
the regions, so the requested choice of region is available.
A prescribed boundary vertex likewise belongs to a region incident
to one of its original boundary edges.

For \textup{(iii)}, draw a second copy of the selected tree edge
and place the auxiliary puncture in the digon between the two
copies. The copies then represent the two distinct homotopy classes.
The two same-tag radii triangulate this punctured digon.
The regions outside it retain their unique opposite-color vertices
and hence admit the stated fans. Duplicating the edge adds exactly
one same-color nonradius arc to the \(m-1\) tree edges.

For the last assertion, the full tree has \(m\) edges, of which one
is the specified boundary edge. The \(m-1\) internal edges give
\(m\) regions. A region without an original bichromatic boundary
edge would be bounded by a cycle in the full tree, including its
retained boundary edge. Each region has a positive even number
of the \(2m\) original bichromatic edges, by the same endpoint
parity count. Thus it has exactly two and a unique vertex of the
smaller color class. The fan from that vertex completes it with
bichromatic diagonals.
\end{proof}

\subsection{The four valuation regions}

For a ring homomorphism to a discrete valuation ring \(V\), write
\(v(f)\) for the valuation of the image of \(f\), with \(v(0)=\infty\).
For a finitely generated ideal \(I\), put
\[
 v(I)=\min\{v(f):f\in I\}.
\]
Products and sums of ideals have valuations
\(v(IJ)=v(I)+v(J)\) and
\(v(I+J)=\min\{v(I),v(J)\}\).
For the zero ideal these formulas use the usual extended nonnegative
integers.

\begin{theorem}\label{IIp6:thm:valuation}
Let \(\Spec V\longrightarrow Z_{2m}\) have its closed point on
\(L_U\), where \(V\) is any discrete valuation ring.
In the coordinates of Proposition~\ref{IIp6:prop:blocks}, set
\[
 \alpha=v(\mathfrak a),\qquad
 \beta=v(\mathfrak b),\qquad
 \gamma=v(\mathfrak h).
\]
Then
\begin{equation}\label{IIp6:eq:D-valuation}
 v(\D_{D_{2m}})=v(J)
 =\min\bigl\{
 \alpha+\beta+(m-1)\gamma,\;
 2\alpha+m\gamma,\;
 2\beta+m\gamma,\;
 m(\alpha+\beta)
 \bigr\}.
\end{equation}
The statement holds for the integral model and for its scalar
extension to every field.
\end{theorem}

\begin{proof}
Since \(W\) contains \(L_U\), the morphism factors through \(W\):
every inverted function has unit image at the closed point of
\(\Spec V\). Every finite value among \(\alpha,\beta,\gamma\)
is a positive integer.

We first compute \(v(J)\). Before localization, a monomial with
total degrees \(a,b,h\) in the three coordinate blocks belongs to
\(J\) precisely when
\begin{equation}\label{IIp6:eq:D-capacity-one}
 a+b\geq2,\qquad a+h\geq m,\qquad b+h\geq m.
\end{equation}
Indeed, these are the membership conditions in the three powers
of coordinate ideals in \eqref{IIp6:eq:D-three-blocks}.
Membership is determined monomial by monomial in the polynomial
ring, and localization preserves the finite intersection.
It follows that on \(W\)
\begin{equation}\label{IIp6:eq:D-J-generators}
 J=\mathfrak a^2\mathfrak h^m+
   \mathfrak b^2\mathfrak h^m+
   \sum_{t=1}^{m}\mathfrak a^t\mathfrak b^t
                         \mathfrak h^{m-t}.
\end{equation}
To verify the reverse inclusion in this expression, take a monomial
satisfying \eqref{IIp6:eq:D-capacity-one}.
If \(a=0\), then \(b\geq2\) and \(h\geq m\); the monomial belongs
to \(\mathfrak b^2\mathfrak h^m\).
The case \(b=0\) gives \(\mathfrak a^2\mathfrak h^m\).
Otherwise take \(t=\min\{a,b,m\}\).
If \(t<m\), one of \(a,b\) equals \(t\), so
\eqref{IIp6:eq:D-capacity-one} implies \(h\geq m-t\).
If \(t=m\), no \(\mathfrak h\)-factor is required.
In either case the monomial belongs to the corresponding summand.

The valuations of the summands with index \(t\) are
\[
 t(\alpha+\beta)+(m-t)\gamma.
\]
When the three values are finite this is affine in \(t\), so its
minimum is attained at \(t=1\) or \(t=m\).
If an infinite value occurs, the same conclusion follows directly
from the summands: a positive exponent of a zero block gives the
zero ideal, while its zeroth power is the unit ideal.
This proves the asserted formula for \(v(J)\).
Lemma~\ref{IIp6:lem:lowerD} gives \(v(\D_{D_{2m}})\geq v(J)\).

We prove the reverse inequality by constructing cluster products.
Fix a uniformizer \(\pi\), and write \(\kappa=V/(\pi)\).
For \(f\) of valuation at least \(d<\infty\), its coefficient at
order \(d\) means the residue of \(\pi^{-d}f\) in \(\kappa\);
it may be zero. Dividing a column by its unit scale does not change
the valuations of radii or arcs. We use the normalized radius
formulas \eqref{IIp6:eq:D-radius-slopes} throughout.
All bichromatic nonradius arcs have valuation zero, by the definition
of \(W\).

\smallskip
\noindent\emph{The strict triangle region.}
Suppose
\[
 \alpha<\beta+\gamma,\qquad
 \beta<\alpha+\gamma,\qquad
 \gamma<\alpha+\beta.
\]
In this region all three values are finite.
Write \(r_O,r_E,s_O,s_E\) for the normalized radius families of the
indicated colors; an inequality for a family holds for each member.
Their coefficients at the following reference orders are constant
on each color and may be zero:
\[
\begin{array}{c|cccc}
\text{family}&r_O&r_E&s_O&s_E\\ \hline
\text{reference order}&\alpha&\beta&\beta&\alpha\\
\text{coefficient}&[u_2]_\alpha&-[u_1]_\beta&
                   [w_2]_\beta&-[w_1]_\alpha .
\end{array}
\]
Here \([f]_d\) denotes the coefficient just defined.
For example, the term \(\rho_i u_1\) in \(r_{O_i}\)
has valuation at least \(\gamma+\beta>\alpha\); the other
three formulas have the same strict separation.

Choose one coordinate attaining \(\alpha\) in \(\mathfrak a\)
and one attaining \(\beta\) in \(\mathfrak b\).
The choices give the following compatible radius pairs:
\[
\begin{array}{c|c|c}
\mathfrak a\text{-coordinate}&\mathfrak b\text{-coordinate}
 &\text{radii}\\ \hline
u_2&u_1&\text{two plain radii of opposite colors}\\
w_1&w_2&\text{two notched radii of opposite colors}\\
u_2&w_2&\text{the two tags at an \(O\)-vertex}\\
w_1&u_1&\text{the two tags at an \(E\)-vertex}.
\end{array}
\]
Their product has valuation \(\alpha+\beta\).
In the first two rows their endpoints may be any original boundary
edge.

At order \(\gamma\), at least one slope list
\[
 (\rho_0,\ldots,\rho_{m-1}),\qquad
 (\sigma_0,\ldots,\sigma_{m-1})
\]
has nonconstant coefficient labels: its zeroth label is zero
and some coordinate attains \(\gamma\).
Choose a good tree on that color by Lemma~\ref{IIp6:lem:goodtree}
and the appropriate completion in Lemma~\ref{IIp6:lem:completion}.
Each tree edge has ordinary-minor valuation exactly \(\gamma\).
For an edge in its other homotopy class, the correction
\(r_i s_j\) in \(Q_{ij}=r_i s_j-P_{ij}\) has valuation at least
\(\alpha+\beta>\gamma\).
Thus either homotopy class has valuation \(\gamma\).
The constructed cluster product has valuation
\(\alpha+\beta+(m-1)\gamma\), which is the minimum in
\eqref{IIp6:eq:D-valuation} under the strict triangle inequalities.

\smallskip
\noindent\emph{The region \(\beta\geq\alpha+\gamma\).}
Assume \(\alpha,\gamma<\infty\); the value \(\beta=\infty\)
is allowed. First suppose \(v(u_2)=\alpha\), and let
\[
 U=[u_2]_\alpha\ne0,\qquad
 U_1=[u_1]_{\alpha+\gamma},\qquad
 \bar\sigma_j=[\sigma_j]_\gamma.
\]
Every plain \(O\)-radius has valuation exactly \(\alpha\).
The coefficient of a plain \(E_j\)-radius at order
\(\alpha+\gamma\) is
\begin{equation}\label{IIp6:eq:D-affine-radius}
 p_j=U\bar\sigma_j-U_1.
\end{equation}
If some \(p_j\ne0\), choose that \(E_j\) and an incident original
boundary edge. Choose a good tree on either slope list that is
nonconstant at order \(\gamma\).
Lemma~\ref{IIp6:lem:completion}\textup{(ii)} gives a cluster with the two
plain radii on that edge. Their product has valuation
\(2\alpha+\gamma\), and its \(m-1\) same-color tree arcs
will have valuation \(\gamma\).

If all \(p_j=0\), the identity \(\sigma_0=0\) first gives
\(U_1=0\). Since \(U\ne0\), it then gives
\(\bar\sigma_j=0\) for every \(j\).
The \(O\)-slope list must therefore be nonconstant at order
\(\gamma\). Choose a good tree on its vertices, duplicate one edge,
and use two plain radii at the endpoints, as in
Lemma~\ref{IIp6:lem:completion}\textup{(iii)}.
The radii have total valuation \(2\alpha\), and there are
\(m\) same-color nonradius arcs.

The valuations of those arcs, in both constructions, follow
from the four inequalities
\[
 v(r_O)\geq\alpha,\qquad
 v(s_O)\geq\alpha+\gamma,\qquad
 v(r_E)\geq\alpha+\gamma,\qquad
 v(s_E)\geq\alpha.
\]
For instance,
\(s_{O_i}=w_2-\rho_iw_1\) after dividing by a unit,
and both terms have valuation at least \(\alpha+\gamma\);
the other inequalities follow by the same two-term bounds in
\eqref{IIp6:eq:D-radius-slopes}.
Every same-color correction \(r_i s_j\) therefore has valuation
at least \(2\alpha+\gamma>\gamma\).
Each selected good ordinary minor and its other homotopy class
have valuation exactly \(\gamma\), including both copies of a
duplicated edge. The first construction has total valuation
\(2\alpha+\gamma+(m-1)\gamma\), and the second has total
valuation \(2\alpha+m\gamma\).

If \(v(u_2)>\alpha\), then \(v(w_1)=\alpha\).
Put \(W_1=[w_1]_\alpha\ne0\) and
\(W_2=[w_2]_{\alpha+\gamma}\).
All notched \(E\)-radii have valuation \(\alpha\), while the
notched \(O_i\)-radius has coefficient
\[
 W_2-[\rho_i]_\gamma W_1
\]
at order \(\alpha+\gamma\).
If one coefficient is nonzero, use its vertex, an incident boundary
edge, and Lemma~\ref{IIp6:lem:completion}\textup{(ii)} with two notched
radii. If every coefficient is zero, the equation \(\rho_0=0\)
gives \(W_2=0\), and \(W_1\ne0\) forces all
\([\rho_i]_\gamma=0\).
The \(E\)-slope list is nonconstant, so duplicate one edge of its
good tree and use two notched \(E\)-radii.
The displayed four inequalities also apply to these constructions.
Their respective totals are again \(2\alpha+m\gamma\).
This is the minimum in \eqref{IIp6:eq:D-valuation} throughout the
present region, including its equality wall.

\smallskip
\noindent\emph{The region \(\alpha\geq\beta+\gamma\).}
Assume \(\beta,\gamma<\infty\), allowing \(\alpha=\infty\).
The radius bounds are now
\[
 v(r_O)\geq\beta+\gamma,\qquad
 v(s_O)\geq\beta,\qquad
 v(r_E)\geq\beta,\qquad
 v(s_E)\geq\beta+\gamma.
\]
Thus each same-color correction has valuation at least
\(2\beta+\gamma>\gamma\).

If \(v(u_1)=\beta\), all plain \(E\)-radii have valuation
\(\beta\). The coefficients of the plain \(O_i\)-radii at
order \(\beta+\gamma\) are
\[
 [u_2]_{\beta+\gamma}-[\rho_i]_\gamma[u_1]_\beta.
\]
A nonzero coefficient supplies a boundary edge with two plain
radii of total valuation \(2\beta+\gamma\).
A good tree on a nonconstant slope list and
Lemma~\ref{IIp6:lem:completion}\textup{(ii)} then give total
\(2\beta+m\gamma\).
If every coefficient vanishes, \(\rho_0=0\) gives
\([u_2]_{\beta+\gamma}=0\), and
\([u_1]_\beta\ne0\) gives \([\rho_i]_\gamma=0\) for every \(i\).
The \(E\)-slope list is nonconstant. Duplicate an edge of its
good tree and use two plain \(E\)-radii; the total is
\(2\beta+m\gamma\).

If \(v(u_1)>\beta\), then \(v(w_2)=\beta\).
The notched \(O\)-radii have valuation \(\beta\), and the
coefficients of the notched \(E_j\)-radii at order
\(\beta+\gamma\) are
\[
 [\sigma_j]_\gamma[w_2]_\beta-[w_1]_{\beta+\gamma}.
\]
If one is nonzero, the boundary-edge completion with notched
radii gives \(2\beta+m\gamma\).
If all vanish, \(\sigma_0=0\) gives
\([w_1]_{\beta+\gamma}=0\), and the nonzero coefficient
\([w_2]_\beta\) gives \([\sigma_j]_\gamma=0\) for every \(j\).
Duplicate an edge of a good \(O\)-tree and use two notched
\(O\)-radii. The same total follows.
The preceding correction bound ensures valuation \(\gamma\)
for every selected same-color arc in all these constructions.
The resulting total is the minimum in
\eqref{IIp6:eq:D-valuation} on this region.

\smallskip
\noindent\emph{The region \(\gamma\geq\alpha+\beta\).}
Assume \(\alpha,\beta<\infty\); the value \(\gamma=\infty\)
is allowed. Put \(d=\alpha+\beta\).
The coefficients at the four reference orders in the preceding table
are again constant on each color.
If the block minima can be chosen in the same tag, the
triangulation consisting of all \(2m\) radii of that tag has
\(m\) of each color, and its product has valuation \(md\).

Otherwise the two minimum coordinates give opposite tags of
one color. Suppose first that this is color \(O\), so
\(v(u_2)=\alpha\) and \(v(w_2)=\beta\).
Take the two tags at an \(O\)-vertex and cut along its loop.
The resulting polygon has \(2m+1\) vertices and two copies
of that vertex in its larger, \(O\)-colored class.

The two copies have distinct slope coefficients at order \(d\).
Indeed, for a normalized \(O\)-column \(v=(1,\rho)\), put
\[
 r=u_2-\rho u_1,\qquad s=w_2-\rho w_1.
\]
The formula for \(N\) gives the exact identities
\begin{equation}\label{IIp6:eq:D-holonomy-slope}
 Nv=(1+w_1r,\rho+w_2r),\qquad
 \rho(Nv)-\rho(v)=\frac{rs}{1+w_1r}.
\end{equation}
Here \(\rho(Nv)\) is the slope after dividing \(Nv\) by
its first coordinate. The denominator is a unit:
\(v(w_1r)\geq2\alpha>0\).
Also \(v(r)=\alpha\), \(v(s)=\beta\), and hence
\(v(rs)=d\). The coefficient of the slope difference at order
\(d\) is consequently nonzero.

For clarity, all the other \(O\)-columns in the cut polygon
also have slope of valuation at least \(d\).
Changing the cut can replace a column by its \(N\)-translate
or \(N^{-1}\)-translate, with determinants multiplied by powers
of the unit \(\mu\).
For an \(O\)-column, the numerator
\(\rho+w_2r\) in \eqref{IIp6:eq:D-holonomy-slope} has valuation at
least \(d\), and its denominator is a unit.
Moreover
\[
 N^{-1}=I_2-\mu^{-1}w(u_2,-u_1).
\]
Its analogous numerator is \(\rho-\mu^{-1}w_2r\), again
of valuation at least \(d\), and its denominator
\(1-\mu^{-1}w_1r\) is a unit.
Thus all these normalized columns have defined coefficient
labels at order \(d\). Since every coordinate of \(u,w\)
has positive valuation, \(\mu=1-\det(u,w)\) has residue \(1\).

Apply Lemma~\ref{IIp6:lem:goodtree} to the \(m+1\) labels in the
larger color class, requiring the boundary edge between the
two copies. It is good by \eqref{IIp6:eq:D-holonomy-slope}.
The unpunctured part of Lemma~\ref{IIp6:lem:completion} completes
this tree by bichromatic diagonals.
Each of the \(m-1\) internal tree edges has determinant
valuation exactly \(d\): its determinant is a product of
unit column scales and a nonzero slope difference at that order.
In the original punctured polygon these determinants are
the corresponding \(P\)- or \(Q\)-functions, up to powers
of \(\mu\) and signs, by the column transport construction
of Section~\ref{IIp6:sec:evenmodel}.
The retained boundary edge represents the product of the
two chosen radii, also of valuation \(d\).
All remaining factors are bichromatic units.
The cluster product therefore has valuation \(md\).

If the minimum coordinates instead give the two tags at an
\(E\)-vertex, use \(v=(\sigma,1)\) and
\(r=\sigma u_2-u_1\), \(s=\sigma w_2-w_1\).
Normalization by the second coordinate gives
\begin{equation}\label{IIp6:eq:D-holonomy-slope-even}
 \sigma(Nv)-\sigma(v)=\frac{-rs}{1+w_2r}.
\end{equation}
Now \(v(r)=\beta\), \(v(s)=\alpha\), the denominator is a
unit because \(v(w_2r)\geq2\beta>0\), and the difference
again has valuation \(d\).
The translated numerator \(\sigma+w_1r\) has valuation at
least \(d\); the formula for \(N^{-1}\) gives the same bound
for an inverse translate. The prescribed-edge tree and its
completion therefore give \(md\) also in this case.
This is the minimum in \eqref{IIp6:eq:D-valuation} on the present
region. The argument uses the actual transported slope
differences, including on the equality wall \(\gamma=d\).

The strict triangle region and the three closed dominant
regions exhaust all triples of positive finite values.
At most one dominance equality can hold, since the third
value is positive. The preceding arguments also cover
exactly one infinite block value: it is the dominant block
in its corresponding region.
If at least two block values are infinite, one of the three
ideals in \eqref{IIp6:eq:D-three-blocks} has zero image in \(V\).
Lemma~\ref{IIp6:lem:lowerD} then implies that every cluster product
has zero image. Both sides of \eqref{IIp6:eq:D-valuation} are
infinite. This proves the theorem.

Every step used identities over \(\Z\), equality tests in
\(\kappa\), and division by units. In particular the proof
applies with the same formulas over every residue field and
after any field extension of the original model.
\end{proof}

\section{Integral powers and the normalized blowup}\label{IIp6:sec:closure}

We now pass from the valuation calculations to the ideals in
Theorem~\ref{IIp6:thm:main}. All intersections below are intersections of ordinary
ideal powers.

\subsection{The three-block ideal}

In the coordinate neighborhood of Proposition~\ref{IIp6:prop:blocks}, write
\[
 J=(\mathfrak a+\mathfrak b)^2
       \cap(\mathfrak a+\mathfrak h)^m
       \cap(\mathfrak b+\mathfrak h)^m .
\]
Formula~\eqref{IIp6:eq:D-J-generators} describes its monomial generators.
The following power computation is valid over any coefficient ring and
after the localizations used in that proposition.

\begin{proposition}\label{IIp6:prop:normalJ}
Suppose that \(\mathfrak a,\mathfrak b,\mathfrak h\) are generated by three
disjoint sets of variables and \(m\geq2\). Then, for every \(r\geq1\),
\begin{equation}\label{IIp6:eq:Jpowers}
 J^r=(\mathfrak a+\mathfrak b)^{2r}
       \cap(\mathfrak a+\mathfrak h)^{mr}
       \cap(\mathfrak b+\mathfrak h)^{mr}.
\end{equation}
For the component ideals on \(X_{D_{2m}}\), the corresponding global
ideal \(J=\q_{C_0}^2\cap\q_{C_1}^m\cap\q_{C_2}^m\) has the same
power formula, and every \(J^r\) is integrally closed.
\end{proposition}

\begin{proof}
For a monomial, let \(a,b,h\) be its total degrees in the three sets of
variables. Membership in the right side of \eqref{IIp6:eq:Jpowers} is equivalent
to
\begin{equation}\label{IIp6:eq:capacity}
 a+b\geq2r,\qquad a+h\geq mr,\qquad b+h\geq mr.
\end{equation}
Every generator in \eqref{IIp6:eq:D-J-generators} satisfies these inequalities
with \(r=1\). Products of \(r\) such generators satisfy
\eqref{IIp6:eq:capacity}.

Conversely, first suppose that \(\min(a,b)\geq r\). The inequalities give
a nonempty interval of integers
\[
 \max(r,mr-h)\ \leq\ T\ \leq\ \min(a,b,mr).
\]
Choose an integer \(T\) in this interval. Starting with \(r\) entries equal
to \(1\), distribute \(T-r\) additional units among them, with capacity
\(m-1\) in each entry. This is possible because \(r\leq T\leq mr\).
We obtain integers \(1\leq t_1,\ldots,t_r\leq m\) with
\(\sum t_i=T\). The product of factors of block degrees
\[
                 (t_i,t_i,m-t_i),\qquad 1\leq i\leq r,
\]
has block degrees \((T,T,mr-T)\), bounded above by \((a,b,h)\).

If \(b<r\), take \(b\) factors of block degrees \((1,1,m-1)\) and
\(r-b\) factors of block degrees \((2,0,m)\). Their total block degrees
are
\[
                        (2r-b,b,mr-b),
\]
which fit the capacities because \(a+b\geq2r\) and \(b+h\geq mr\).
The case \(a<r\) is symmetric. Both \(a<r\) and \(b<r\) cannot hold
by the first inequality in \eqref{IIp6:eq:capacity}.

In each case, distribute the exponents of the given monomial within a
block among the selected factors until their required block degrees
are filled. The preceding capacity bounds guarantee that this procedure
succeeds. Hence a product of the displayed generators divides the
given monomial. This proves \eqref{IIp6:eq:Jpowers}.

On \(X_{D_{2m}}\), any two distinct components meet precisely in
\(L_U\), by Proposition~\ref{IIp6:prop:centers}. Away from \(L_U\), the
ideal \(J\) is either the unit ideal or one of
\(\q_{C_0}^2,\q_{C_1}^m,\q_{C_2}^m\). Near \(L_U\), the split
Laurent extension in Proposition~\ref{IIp6:prop:Dmodel} gives the coordinates
of Proposition~\ref{IIp6:prop:blocks}. Finite intersections and ordinary
powers commute with a flat Laurent extension. Equality
\eqref{IIp6:eq:Jpowers} therefore descends by faithful flatness and holds
globally.

Each power of a component ideal is integrally closed by
Lemma~\ref{IIp6:lem:coordinate-powers}. An element integral over an
intersection of ideals is integral over each ideal: the same equation
of integral dependence has its \(j\)-th coefficient in the \(j\)-th
power of each ideal. Consequently an intersection of integrally closed
ideals is integrally closed. Apply this to the right side of
\eqref{IIp6:eq:Jpowers}.
\end{proof}

\subsection{The original ideal along the individual components}

\begin{lemma}\label{IIp6:lem:offcommon}
For \(T=D_{2m}\), at every point of the deep locus outside \(L_U\), one
has
\[
                  \overline{\D_T}=J.
\]
Every map from the local ring at such a point to a DVR satisfies
\(v(\D_T)=v(J)\).
\end{lemma}

\begin{proof}
Consider first a point of \(L_{C_0}\setminus L_U\). The core on
\(C_0\cup N_T(C_0)\) is the path \(a-c-b\) of type \(A_3\). The remaining
mutable graph is a path of type \(A_{2m-3}\) attached only at \(c\).
Its deep center is the locus where the pairs indexed by \(O\) vanish.
At the chosen point that condition fails, since the point is outside
\(L_U\). Theorem~\ref{IIp6:thm:tree} therefore provides a residual cluster
whose variables are units. Lemma~\ref{IIp6:lem:core}, applied on the open
set where these variables are invertible, shows that
\(\q_{C_0}^2\) is integral over \(\D_T\). The global lower inclusion
of Lemma~\ref{IIp6:lem:lowerD} gives
\(\D_T\subseteq\q_{C_0}^2\). On this open the other two component
ideals are units, so \(J=\q_{C_0}^2\).

For a point of \(L_{C_1}\setminus L_U\), the core is the path consisting
of every vertex except \(b\), and has type \(A_{2m-1}\). The residual
vertex \(b\) has either its initial variable or its first mutation
nonzero at the point. Choose that variable, and freeze it on its
principal open. The core-transfer lemma, now with \(m\) charged
vertices, gives integral dependence of \(\q_{C_1}^m\) over \(\D_T\).
Again the lower inclusion holds, and the other component ideals are
units. The same argument applies to \(C_2\).

An integral-dependence equation remains an integral-dependence equation
after applying a ring homomorphism. Ideals in a DVR are integrally
closed and are determined by their order. The two inclusions just
proved therefore give equality of the orders after every such map.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{IIp6:thm:main}]
The tree criterion shows that the deep locus is empty in
types \(A_{2k},E_6,E_8\). If \(\D_T\) were proper, a prime ideal
containing it would give a deep point over its residue field. Thus
\(\D_T=\A_T\) in these types.

The one-component formulas, including all powers, are
Theorems~\ref{IIp6:thm:oddA} and \ref{IIp6:thm:oddDE}. Their right sides are
the corresponding powers of \(J_T\).

It remains to treat \(D_{2m}\). Lemma~\ref{IIp6:lem:lowerD} gives
\(\D_T\subseteq J\). For a DVR centered on \(L_U\), extend its map to
the split Laurent extension by assigning the additional torus
coordinate the value \(1\). Proposition~\ref{IIp6:prop:Dmodel} identifies
the extended ideals with the ideals of the determinant model.
Theorem~\ref{IIp6:thm:valuation} gives \(v(\D_T)=v(J)\) there. For a center on exactly one deep component,
Lemma~\ref{IIp6:lem:offcommon} gives the same equality. Outside the deep
locus both ideals are units. We have therefore proved equality of
orders for every DVR map needed in the valuative criterion for
integral dependence \cite[Proposition 6.8.2 and Theorem 6.8.3]{IIp6:HunekeSwanson}. The rings under consideration are Noetherian domains, so this
criterion requires only rank-one discrete valuations.
It follows that
\[
             \overline{\D_T^{\,r}}=\overline{J^r}
             \qquad(r\geq1),
\]
since the order of an \(r\)-th power is \(r\) times the order of the
ideal. Proposition~\ref{IIp6:prop:normalJ} identifies \(\overline{J^r}\)
with \(J^r\) and gives its intersection formula.

All coordinate identities, combinatorial constructions, and
capacity decompositions used in this argument are defined over
\(\Z\). The residue-field arguments in
Theorem~\ref{IIp6:thm:valuation} apply to every field. Applying the same
proof to each \(\A_T\otimes_{\Z}K\) proves the asserted statements
over \(K\).
\end{proof}

\subsection{A normal principalization}

For a nonzero ideal \(I\) in a domain \(R\), write
\(\mathcal R_R(I)=\bigoplus_{r\geq0}I^rt^r\) for its Rees algebra.
The blowup is \(\Bl_I(\Spec R)=\Proj\mathcal R_R(I)\).

\begin{theorem}\label{IIp6:thm:normalizedblowup}
Let \(R=\A_T\), or \(R=\A_T\otimes_{\Z}K\), and let
\(J=\overline{\D_T}\). Then
\[
 \mathcal R_R(J)
    =\bigoplus_{r\geq0}\overline{\D_T^{\,r}}t^r
\]
is the normalization of \(\mathcal R_R(\D_T)\). If
\(\pi:Y=\Proj\mathcal R_R(J)\longrightarrow\Spec R\), then \(Y\)
is normal and
\[
                        \D_T\mathcal O_Y=J\mathcal O_Y,
\]
an invertible ideal.
\end{theorem}

\begin{proof}
The ring \(R\) is regular and hence normal. For a component ideal
\(\q_C\), its associated graded ring is the symmetric algebra of its
conormal bundle over the integral ring \(R/\q_C\). This symmetric
algebra embeds in the polynomial ring over \(\Frac(R/\q_C)\)
obtained from its generic fiber, and is therefore a domain. Thus its order
function is multiplicative and extends to a discrete valuation
\(v_C\) on \(\Frac R\). The coordinate-center argument of
Lemma~\ref{IIp6:lem:coordinate-powers} also gives
\[
                 \q_C^s=\{f\in R:v_C(f)\geq s\}.
\]
In each nonempty case, Theorem~\ref{IIp6:thm:main} expresses \(J^r\)
by finitely many inequalities
\(v_{C_i}(f)\geq e_i r\), with
\(e_i=k,2,3\), or \(2,m,m\), as appropriate.

Extend \(v_{C_i}\) to a Gauss valuation \(w_i\) of
\(\Frac(R)(t)\) by
\[
 w_i\!\left(\sum_r a_rt^r\right)
       =\min_r\{v_{C_i}(a_r)-e_i r\}.
\]
The residue polynomial of a product is the product of the residue
polynomials of its lowest-valued parts, so this rule is multiplicative;
it extends to quotients. If \(V_i\) is its valuation ring, the power
formula gives
\[
              \mathcal R_R(J)=R[t]\cap\bigcap_i V_i
                 \quad\text{inside }\Frac(R)(t).
\]
Both \(R[t]\) and the \(V_i\) are integrally closed. Their intersection
is integrally closed, which proves normality. When \(J=R\), the Rees
algebra is simply \(R[t]\).

Since \(J=\overline{\D_T}\), each \(a\in J\) satisfies
\[
 a^d+c_1a^{d-1}+\cdots+c_d=0,\qquad c_j\in\D_T^j.
\]
Multiplying by \(t^d\) shows that \(at\) is integral over
\(\mathcal R_R(\D_T)\). A finite generating set for \(J\) therefore
makes \(\mathcal R_R(J)\) a finite integral extension of
\(\mathcal R_R(\D_T)\). The two rings have fraction field
\(\Frac(R)(t)\): for \(0\ne f\in\D_T\), the quotient
\((ft)/f\) is \(t\). The normality already proved identifies this
extension with the normalization.

On a standard blowup chart, \(J\mathcal O_Y=(a)\), where \(a\) is a
nonzero chosen generator of \(J\). Write
\(\D_T\mathcal O_Y=a\mathcal K\). Pull the displayed equation of
integral dependence to this chart and divide by \(a^d\).
The result has the form
\[
                   1+k_1+\cdots+k_d=0,
                   \qquad k_j\in\mathcal K^j.
\]
All terms \(k_j\) belong to \(\mathcal K\), so \(1\in\mathcal K\).
Consequently \(\D_T\mathcal O_Y=(a)=J\mathcal O_Y\).
These chart equalities glue. The tautological ideal
\(J\mathcal O_Y\) is invertible by the construction of the blowup.
\end{proof}

The first assertion of Theorem~\ref{IIp6:thm:introprincipal} is supplied by
the one-component principalizations in Section~\ref{IIp6:sec:odd}. Its
remaining assertions follow from Theorem~\ref{IIp6:thm:normalizedblowup}.

\section{Further questions}\label{IIp6:sec:problems}

The integral-closure filtration determines the normalized blowup. The
ordinary powers of the deep ideal retain additional information, as the
type \(A_3\) calculation in Example~\ref{IIp6:ex:A3-nonclosed} shows.

\begin{problem}
Determine defining equations for \(\mathcal R_{\A_T}(\D_T)\) and the
reduction number of \(J_T=\overline{\D_T}\) with respect to \(\D_T\),
namely
\[
 \min\{s\geq0:J_T^{s+1}=\D_TJ_T^s\}.
\]
\end{problem}

For a field \(K\), let
\(S_{k,K}=K[R_1,\ldots,R_k,S_1,\ldots,S_k]\), with every variable
of degree one, and put \(R_0=S_0=0\).
In an alternating \((2k+2)\)-gon, attach the linear forms
\(R_j-R_i\) and \(S_i-S_j\) to diagonals \(O_iO_j\) and
\(E_iE_j\), respectively.
Let \(H_{k,K}\subseteq S_{k,K}\) be generated by the products of
these forms over the monochromatic diagonals of every triangulation
having exactly \(k\) such diagonals.
At any \(K\)-valued point of the polygon deep center, these are the
degree-\(k\) initial forms of the minimum-order cluster products
in its normal space, up to nonzero scalar factors.

\begin{problem}
Determine the Hilbert series of the standard graded quotient
\(S_{k,K}/H_{k,K}\) for every \(k\geq1\) and every field \(K\).
\end{problem}

For a field \(K\) and \(\eta=(\eta_i)\in(K^\times)^{V(T)}\), let
\[
 R_{T,\eta}=\A_T\otimes_{\Z[y_i^{\pm1}]}K,\qquad
 \D_{T,\eta}=\D_T R_{T,\eta},
\]
where the coefficient map sends \(y_i\) to \(\eta_i\).

\begin{problem}
Determine \(\overline{\D_{T,\eta}^{\,r}}\) for \(r\geq1\), including
the singular coefficient fibers, and characterize the coefficient
values for which the formulas of Theorem~\ref{IIp6:thm:main} specialize
to these integral closures.
\end{problem}

\endgroup

\clearpage
\part{Heat-kernel realization of totally positive matrices}
\begingroup
\let\theorem\ClusterSeventheorem
\let\endtheorem\endClusterSeventheorem
\let\lemma\ClusterSevenlemma
\let\endlemma\endClusterSevenlemma
\let\proposition\ClusterSevenproposition
\let\endproposition\endClusterSevenproposition
\let\corollary\ClusterSevencorollary
\let\endcorollary\endClusterSevencorollary
\let\definition\ClusterSevendefinition
\let\enddefinition\endClusterSevendefinition
\let\problem\ClusterSevenproblem
\let\endproblem\endClusterSevenproblem
\let\remark\ClusterSevenremark
\let\endremark\endClusterSevenremark
\let\R\ClusterSevenR
\let\E\ClusterSevenE
\let\Pprob\ClusterSevenPprob
\let\TP\ClusterSevenTP
\let\Qc\ClusterSevenQc
\let\F\ClusterSevenF
\let\Ccost\ClusterSevenCcost
\let\supp\ClusterSevensupp
\let\diag\ClusterSevendiag
\let\interior\ClusterSeveninterior
\let\norm\ClusterSevennorm
\setlist{itemsep=3pt,topsep=5pt}
\ClusterPartContents{cpart7}

\section{Introduction}

Total positivity connects one-dimensional evolution, determinants and positive coordinate systems. For a real rectangular matrix, strict total positivity means that every square minor is positive. The order of the rows and columns is part of this definition. Karlin and McGregor \cite{IIp7:KM} related determinants of one-dimensional transition kernels to noncollision probabilities. The determinant cancels the contributions of intersecting paths and retains the density of ordered particles. This gives a probabilistic source of total positivity for diffusion kernels. In the presence of a common time-dependent scalar potential, the same mechanism acts on the sum of the potentials of the particles. O'Connell and Warren \cite[Proposition 3.2]{IIp7:OW} formulate the resulting identity for bounded continuous potentials in their construction of multilayer heat kernels.

The converse direction has a different history. Loewner's factorization theorem \cite{IIp7:Loewner} describes invertible totally nonnegative matrices by elementary nonnegative Jacobi factors. Fomin and Zelevinsky \cite{IIp7:FZ} give positive planar networks, initial-minor coordinates and Jacobi factorizations for strictly totally positive matrices. These descriptions use finitely many independent positive weights. Schwarz \cite{IIp7:Schwarz} characterizes total positivity for linear differential systems through their tridiagonal generators. Frydman and Singer \cite{IIp7:FS} characterize the transition matrices of finite-state time-inhomogeneous birth--death processes through total positivity. In these realizations the finite-state transition rates can be chosen. Belton, Guillot, Khare and Putinar \cite{IIp7:BGKP} develop Gaussian smoothing and Whitney-type approximation for totally positive kernels. Their results place finite positive matrices and continuous positive kernels in a common approximation theory.

For a scalar parabolic equation, a multiplication control changes the zeroth-order coefficient while the diffusion operator remains fixed. Fern\'andez and Khapalov \cite{IIp7:FK} study approximate controllability of the one-dimensional heat equation using multiplicative controls or nonnegative additive controls with localized support. Ouzahra, Tsouli and Boutoulout \cite{IIp7:OTB} obtain exact controllability between suitable individual states by bilinear controls. Duca, Pozzoli and Urbani \cite{IIp7:DPU} obtain small-time approximate controllability and exact controllability to trajectories for a nonlinear heat equation on a torus. The observation in the present paper is a finite matrix of fundamental-solution values. Its entries describe several point sources and several observations simultaneously.

We fix the operator $\frac12\partial_z^2$, the observation time and the endpoints. A single nonnegative smooth multiplication control then prescribes the entire matrix, up to a sufficiently small positive scalar. The construction starts with a positive Jacobi factorization. Short Gaussian transitions, conjugated by positive diagonal gates, approximate its elementary factors. Narrow spatial windows and smooth time pulses convert the finite circuit into a common scalar potential. All approximations hold in the first derivative of the finite-dimensional parameters and have a parameter-independent normalization. A uniform inverse argument gives an exact realization. This last step also supplies sections over compact families of matrices.

The second construction starts at an arbitrary prescribed admissible potential. Spatially truncated time-dependent constants approximate exact scalar damping. A finite-dimensional correction makes the damping exact while preserving nonnegativity. Brownian bridge tail estimates control this correction uniformly for arbitrarily large damping. They also yield the support radius and cost estimates. The proof of local full rank uses two-sided Gaussian comparison and separation of the exponential slopes of the kernel sensitivities.

Positive Grassmannians provide a geometric setting for the resulting matrices. Scott \cite{IIp7:Scott} identifies the Grassmannian coordinate rings with their cluster algebras. For three source points, a signed matrix chart identifies all heat-kernel minors with positive Pl\"ucker coordinates. Thus a single potential realizes all cluster variables evaluated at a sufficiently small target matrix. The algebraic coordinate structure in this application is the established Grassmannian structure; the control theorem supplies its realization by one scalar parabolic equation.

\subsection{Objects and main results}

Throughout, fix integers $k,m\ge1$, a time $T>0$, a constant $c\ge0$, and two strictly increasing lists
\[
 x_1<\cdots<x_k,\qquad y_1<\cdots<y_m.
\]
The two lists may intersect. Set
\begin{equation}\label{IIp7:eq:controlclass}
 \Qc=\{c+v:v\in C_c^\infty((0,T)\times\R),\ v\ge0\}.
\end{equation}
For a bounded continuous real potential $q$, write $K_q(t,s;x,y)$ for the kernel from $x$ at time $s$ to $y$ at time $t$ of
\[
 \partial_t u=\tfrac12\partial_y^2u-q(t,y)u.
\]
Define the observation map and the killing cost by
\begin{equation}\label{IIp7:eq:observation-cost}
 \F(q)=(K_q(T,0;x_i,y_j))_{i,j},\qquad
 \Ccost(q)=\int_0^T\sup_{z\in\R}(q(t,z)-c)\,dt
 \quad(q\in\Qc).
\end{equation}
Let $\TP_{k,m}$ be the open set of strictly totally positive $k\times m$ matrices, and let
\[
 \Omega_c=\F(\Qc)\subset\TP_{k,m}.
\]
We use the maximum norm on finite-dimensional parameter and observation spaces, with the induced operator norm for derivatives. A smooth family in $\Qc$ means smooth dependence in every physical $C^r$ norm, with a common compact spacetime support on each compact parameter set. The $C^r$ norm is the maximum of the supremum norms of all derivatives $\partial_t^i\partial_z^j$ with $i+j\le r$.

\begin{theorem}[Compact-family realization]\label{IIp7:thm:compact-main}
For every compact set $\mathcal K\subset\TP_{k,m}$ there are an open neighborhood $U\subset\TP_{k,m}$ of $\mathcal K$, a number $\lambda_0>0$, and a smooth map
\[
 \sigma:(0,\lambda_0]\times U\longrightarrow\Qc,
 \qquad \F(\sigma(\lambda,A))=\lambda A.
\]
For fixed $\lambda$, this map is real analytic in $A$ in every physical $C^r$ norm. There are $\tau\in(0,T/2)$, a constant $C$, and, for every nonnegative integer $r$, a constant $C_r$, such that, with $a=\log(\lambda_0/\lambda)$,
\begin{align}
 \supp(\sigma(\lambda,A)-c)&\subset[\tau,T-\tau]\times[-C\sqrt{1+a},C\sqrt{1+a}],\label{IIp7:eq:compact-support}\\
 \norm{\sigma(\lambda,A)-c}_{C^r}&\le C_r(1+a),\qquad
 \Ccost(\sigma(\lambda,A))\le C+a\label{IIp7:eq:compact-cost}
\end{align}
for $A\in U$ and $0<\lambda\le\lambda_0$.
\end{theorem}

In particular, every strict total-positivity direction contains an initial interval of attainable matrices. The construction in Section~\ref{IIp7:sec:uniform} proves the theorem with one set of parameters for the whole compact family. Section~\ref{IIp7:sec:topology} proves that $\Omega_c$ and $\interior\Omega_c$ are contractible.

For each $q_0\in\Qc$, Section~\ref{IIp7:hc:sec:anchored} constructs a smooth family starting exactly at $q_0$ and satisfying
\[
 \F(q_a)=e^{-a}\F(q_0)\qquad(a\ge0).
\]
Its cost has asymptotic slope $1$, which is optimal, and its support radius has order $\sqrt a$ when the support times remain in a common interior interval. These statements concern the full matrix and the same actual potential for all its entries.


\section{Kernels and local control}\label{IIp7:hc:kernel-section}

Put $d=km$. We identify a $k\times m$ matrix with a vector in
$\R^d$ by lexicographic order on its entries, and use the maximum
norm on this space. The same notation $\|\cdot\|_\infty$ denotes
the induced operator norm when the argument is a linear map.
The free Brownian transition density is
\begin{equation}\label{IIp7:hc:free-kernel}
 p_t(x,y)=\frac{1}{\sqrt{2\pi t}}
          \exp\left(-\frac{(y-x)^2}{2t}\right),\qquad t>0.
\end{equation}

\subsection{The evolution kernel and its derivative}

For a bounded continuous real function $q$ on $[0,T]\times\R$,
write $K_q(t,s;x,y)$ for the transition density from $x$ at time
$s$ to $y$ at time $t$, where $0\le s<t\le T$. Thus its forward
equation, in the last spatial variable, is
\begin{equation}\label{IIp7:hc:forward-equation}
 \partial_t K_q(t,s;x,y)
 =\tfrac12\partial_y^2K_q(t,s;x,y)-q(t,y)K_q(t,s;x,y).
\end{equation}
For continuous $q$ this equation is understood in its integral
form; it is classical when $q$ is smooth.
Let $\mathbb E^{s,t}_{x,y}$ denote expectation for a Brownian bridge
from $x$ to $y$ on $[s,t]$. Feynman--Kac gives
\begin{equation}\label{IIp7:hc:FK}
 K_q(t,s;x,y)
 =p_{t-s}(x,y)\,
 \mathbb E^{s,t}_{x,y}
 \exp\left(-\int_s^t q(u,B_u)\,du\right).
\end{equation}
In particular, if $M=\|q\|_\infty$, then
\begin{equation}\label{IIp7:hc:Gaussian-comparison}
 e^{-M(t-s)}p_{t-s}(x,y)
 \le K_q(t,s;x,y)
 \le e^{M(t-s)}p_{t-s}(x,y).
\end{equation}
For $s<r<t$, bridge conditioning at $r$ gives the evolution identity
\begin{equation}\label{IIp7:hc:evolution-identity}
 K_q(t,s;x,y)
 =\int_{\R}K_q(r,s;x,z)K_q(t,r;z,y)\,dz.
\end{equation}

The kernel is continuous in $(t,s,x,y)$ on $s<t$.
Indeed, a bridge on $[s,t]$ can be written, at time
$s+(t-s)u$, as
\[
 (1-u)x+uy+\sqrt{t-s}\,\beta_u,\qquad 0\le u\le1,
\]
where $\beta$ is one fixed standard centered bridge. For each
continuous sample path, the integral in \eqref{IIp7:hc:FK} is continuous
in its parameters. Its exponential is uniformly bounded on compact
parameter sets, so dominated convergence applies. The same argument
applies to bounded continuous potentials depending continuously on
finitely many parameters in the supremum norm.

\begin{lemma}[Parameter differentiation]\label{IIp7:hc:derivative}
Let $q,h_1,\ldots,h_N$ be bounded continuous real functions on
$[0,T]\times\R$. The map
\[
 \theta\longmapsto
 \mathcal F\left(q+\sum_{\alpha=1}^N\theta_\alpha h_\alpha\right)
\]
is real analytic on $\R^N$. Its derivative in a bounded continuous
direction $h$ is
\begin{equation}\label{IIp7:hc:derivative-formula}
 D\mathcal F_q[h]_{ij}
 =-\int_0^T\!\int_{\R}
 K_q(s,0;x_i,z)K_q(T,s;z,y_j)h(s,z)\,dz\,ds.
\end{equation}
The corresponding formulas remain valid for smooth finite parameter
families whose potentials and parameter derivatives are uniformly
bounded on compact parameter sets.
\end{lemma}

\begin{proof}
For a bridge $B$, put $I_h(B)=\int_0^T h(s,B_s)\,ds$.
Every derivative of the exponential weight is a product of such
integrals times the same exponential. If $q\ge-M$ and
$|\theta_\alpha|\le R$, then, for a multi-index $\nu$,
\[
 \left|\partial_\theta^\nu
 e^{-\int_0^T(q+\sum_\alpha\theta_\alpha h_\alpha)(s,B_s)\,ds}
 \right|
 \le
 e^{MT+RT\sum_\alpha\|h_\alpha\|_\infty}
 \prod_\alpha(T\|h_\alpha\|_\infty)^{\nu_\alpha}.
\]
The bound is independent of the bridge. It justifies differentiation
under expectation. It also applies to complex parameters on compact
sets and proves holomorphy there by the exponential power series;
the real restriction is real analytic.

For the first derivative, Feynman--Kac gives
\[
 D\mathcal F_q[h]_{ij}
 =-p_T(x_i,y_j)\int_0^T
 \mathbb E^{0,T}_{x_i,y_j}
 \left[h(s,B_s)e^{-\int_0^Tq(u,B_u)\,du}\right]ds.
\]
The unweighted bridge density at $s$ is
$p_s(x_i,z)p_{T-s}(z,y_j)/p_T(x_i,y_j)$.
Conditional on $B_s=z$, the two bridge pieces are independent.
Applying \eqref{IIp7:hc:FK} to them cancels the three free-kernel factors
and gives \eqref{IIp7:hc:derivative-formula}. All integrals are absolutely
convergent by \eqref{IIp7:hc:Gaussian-comparison} and the free convolution
identity. For a smooth parameter family, repeated differentiation
produces finitely many products of integrals of parameter derivatives
of $q$. Their assumed bounds give the same dominated-convergence
argument.
\end{proof}

\subsection{Strict total positivity}

We record the classical noncollision identity in the convention
used here. This identity originates in Karlin and McGregor
\cite{IIp7:KM}; the bounded time-dependent potential
version appears in \cite[Proposition 3.2]{IIp7:OW}.

\begin{proposition}\label{IIp7:hc:strict-TP}
For every bounded continuous real $q$, the matrix
$\mathcal F(q)$ is strictly totally positive: every square minor
whose row and column indices are increasing is positive.
\end{proposition}

\begin{proof}
Fix $n\ge1$ and ordered vectors
$\xi=(\xi_1,\ldots,\xi_n)$ and
$\eta=(\eta_1,\ldots,\eta_n)$ in the chamber
\[
 W_n=\{z\in\R^n:z_1<\cdots<z_n\}.
\]
Let $p^{W_n}_q(t,s;\xi,\eta)$ be the density for $n$ independent
Brownian motions, killed on leaving $W_n$ and weighted by
\[
 \exp\left(-\int_s^t\sum_{j=1}^nq(u,B^j_u)\,du\right).
\]
We first justify
\begin{equation}\label{IIp7:hc:noncollision-identity}
 \det\bigl(K_q(t,s;\xi_i,\eta_j)\bigr)_{i,j=1}^n
 =p^{W_n}_q(t,s;\xi,\eta).
\end{equation}
Every term in the determinant satisfies the forward equation
\[
 \partial_t u=\tfrac12\Delta_\eta u
              -\left(\sum_{j=1}^nq(t,\eta_j)\right)u
\]
in the chamber. The determinant vanishes on its boundary, because
two columns coincide when two adjacent terminal coordinates coincide.
Its initial distribution in $W_n$ is the point mass at $\xi$:
in the determinant expansion, only the identity permutation can
match two increasing vectors in this chamber.

For completeness, this characterization can be made without a
point-mass uniqueness assertion. Integrate the determinant against
an initial function $\varphi\in C_c^\infty(W_n)$. The resulting
function is bounded, has zero boundary values and initial value
$\varphi$, and solves the displayed equation in its integral form.
The same properties hold for the killed Brownian expression.
If $S_{W_n}(t)$ is the absorbing Brownian heat semigroup, the difference
$w$ of two such solutions satisfies
\[
 w(t)=-\int_s^t S_{W_n}(t-u)
       \left[\left(\sum_{j=1}^nq(u,\cdot_j)\right)w(u)\right]du.
\]
Since $S_{W_n}$ is a contraction in the supremum norm,
\[
 \|w(t)\|_\infty
 \le n\|q\|_\infty\int_s^t\|w(u)\|_\infty\,du,
\]
and Gronwall's inequality gives $w=0$. To obtain the integral equation, extend initial functions antisymmetrically to $\R^n$. The free heat semigroup preserves antisymmetry, and its restriction to the chamber is $S_{W_n}$. Multiplication by $\sum_jq(t,z_j)$ also preserves antisymmetry. Bounded-potential Duhamel iteration therefore restricts to the chamber semigroup, and its $r$th term is bounded
by $(n\|q\|_\infty(t-s))^r/r!$ times the initial supremum norm.
Thus it also applies for continuous $q$. Equality for all such
$\varphi$, followed by continuity of the kernels in the interior,
proves \eqref{IIp7:hc:noncollision-identity}.

The killed density is strictly positive. To see this directly,
write each independent bridge as its linear interpolation plus a
centered bridge. The adjacent gaps of the interpolations are at least
\[
 \delta=\min_{1\le j<n}
       \{\xi_{j+1}-\xi_j,\eta_{j+1}-\eta_j\}>0
\]
when $n>1$. On the event that all centered bridges remain within
$\delta/4$ of zero, the paths remain strictly ordered. This event
has positive probability. One elementary verification of the
required small-ball fact is the interval Dirichlet expansion:
for a centered bridge of duration $b>0$,
\[
 \mathbb P\left(\sup_{0\le u\le b}|\beta_u|<r\right)
 =\frac{\sqrt{2\pi b}}{r}
   \sum_{\ell=0}^{\infty}
   \exp\left(-\frac{(2\ell+1)^2\pi^2 b}{8r^2}\right)>0.
\]
Indeed, the eigenfunctions of $\tfrac12\partial_z^2$ on $(-r,r)$
with zero boundary values are
$r^{-1/2}\sin(j\pi(z+r)/(2r))$; at $z=0$ only odd $j$ contribute.
Dividing their heat-kernel sum at $(0,0)$ by $p_b(0,0)$ gives the
formula. On the noncollision event the potential weight is at least
$e^{-n\|q\|_\infty(t-s)}$. For $n=1$, positivity follows directly
from \eqref{IIp7:hc:FK}. Consequently \eqref{IIp7:hc:noncollision-identity}
is positive for every $n$. Applying it to each pair of increasing
subsequences of the prescribed source and target lists proves the
proposition.
\end{proof}

\subsection{Full rank at every potential}

\begin{theorem}[Finite local control]\label{IIp7:hc:full-rank}
Let $q$ be any bounded continuous real potential. For every nonempty
open interval $I_0\subset(0,T)$ there are nonnegative functions
\[
 h_1,\ldots,h_d\in C_c^\infty(I_0\times\R)
\]
such that the linear map
\begin{equation}\label{IIp7:hc:rank-map}
 \R^d\longrightarrow\R^{k\times m},\qquad
 \theta\longmapsto
 D\mathcal F_q\left[\sum_{\alpha=1}^d\theta_\alpha h_\alpha\right]
\end{equation}
is invertible. Hence the observations admit a real analytic local
inverse on a finite-dimensional affine slice through $q$.
\end{theorem}

\begin{proof}
For $0<s<T$, define the positive sensitivity functions
\[
 G_{ij}(s,z)=K_q(s,0;x_i,z)K_q(T,s;z,y_j).
\]
If $M=\|q\|_\infty$, \eqref{IIp7:hc:Gaussian-comparison} implies
\begin{equation}\label{IIp7:hc:sensitivity-comparison}
 e^{-MT}p_s(x_i,z)p_{T-s}(z,y_j)
 \le G_{ij}(s,z)
 \le e^{MT}p_s(x_i,z)p_{T-s}(z,y_j).
\end{equation}
The free product has the form
\begin{equation}\label{IIp7:hc:sensitivity-slopes}
 p_s(x_i,z)p_{T-s}(z,y_j)
 =C_{ij}(s)\exp\left[
 -\frac{Tz^2}{2s(T-s)}
 +\left(\frac{x_i}{s}+\frac{y_j}{T-s}\right)z\right],
\end{equation}
where
\[
 C_{ij}(s)=\frac{1}{2\pi\sqrt{s(T-s)}}
          \exp\left(-\frac{x_i^2}{2s}
                    -\frac{y_j^2}{2(T-s)}\right)>0.
\]
For distinct pairs $(i,j)$ and $(p,\ell)$, equality of the two linear
slopes in \eqref{IIp7:hc:sensitivity-slopes} is equivalent to
\[
 (T-s)(x_i-x_p)+s(y_j-y_\ell)=0.
\]
This affine function of $s$ is not identically zero: an identity
would imply $x_i=x_p$ and $y_j=y_\ell$, hence $(i,j)=(p,\ell)$.
Each pair therefore excludes at most one value of $s$. Choose
$s_*\in I_0$ avoiding the finitely many excluded values.

The functions $z\mapsto G_{ij}(s_*,z)$ are linearly independent.
Suppose a nonzero linear relation existed and choose, among its
nonzero coefficients, the pair $(i_0,j_0)$ with largest slope.
After division by $G_{i_0j_0}(s_*,z)$, each other term tends to zero
as $z\to+\infty$ by \eqref{IIp7:hc:sensitivity-comparison} and
\eqref{IIp7:hc:sensitivity-slopes}. The coefficient of $(i_0,j_0)$ must
then be zero, a contradiction.

It follows that the vectors
$(G_{ij}(s_*,z))_{i,j}$ span $\R^d$ as $z$ varies. Otherwise a
nonzero linear functional annihilating their span would give a
linear relation between the functions just considered. Choose
$z_1,\ldots,z_d$ for which these vectors form a basis.
For each $\alpha$, take a nonnegative smooth function of integral
one supported in a small space-time neighborhood of
$(s_*,z_\alpha)$ contained in $I_0\times\R$. As the neighborhoods
shrink, continuity of $G$ shows that the $\alpha$th column in
\eqref{IIp7:hc:derivative-formula} converges to
$-(G_{ij}(s_*,z_\alpha))_{i,j}$. Determinants are continuous, so one
fixed collection of sufficiently small neighborhoods gives
invertibility. Lemma~\ref{IIp7:hc:derivative} and the finite-dimensional
analytic inverse function theorem give the last assertion.
\end{proof}

\begin{lemma}[Bridge exit bound]\label{IIp7:hc:bridge-tail}
Let $B$ be a Brownian bridge of duration $T$ from $x$ to $y$, and
let $M\ge\max(|x|,|y|)$. For every $R>M$,
\begin{equation}\label{IIp7:hc:bridge-tail-equation}
 \mathbb P^{0,T}_{x,y}
 \left(\sup_{0\le t\le T}|B_t|>R\right)
 \le2\exp\left(-\frac{2(R-M)^2}{T}\right).
\end{equation}
\end{lemma}

\begin{proof}
Subtract the linear interpolation of the endpoints. The remaining
process is a centered bridge $\beta$, and the interpolation has
absolute value at most $M$. Reflection at the first hitting time
of $r>0$ identifies Brownian paths from $0$ to $0$ which hit $r$
with paths from $0$ to $2r$. Dividing their terminal densities gives
\[
 \mathbb P\left(\sup_{0\le t\le T}\beta_t\ge r\right)
 =\frac{p_T(0,2r)}{p_T(0,0)}=e^{-2r^2/T}.
\]
The same formula holds for $-\beta$. The union bound, with
$r=R-M$, proves \eqref{IIp7:hc:bridge-tail-equation}.
\end{proof}

\section{Anchored radial lifts}\label{IIp7:hc:anchored-section}\label{IIp7:hc:sec:anchored}

We use the class $\Qc$ and cost $\Ccost$ of \eqref{IIp7:eq:controlclass}--\eqref{IIp7:eq:observation-cost}.

\begin{theorem}[Anchored radial realization]\label{IIp7:hc:anchored-lift}
Let $q_0\in\mathcal Q_c^+$ and put $A_0=\mathcal F(q_0)$.
For every $\varepsilon>0$, there is a smooth family
$a\mapsto q_a\in\mathcal Q_c^+$, $a\ge0$, such that
\begin{equation}\label{IIp7:hc:anchored-identities}
 q_{a=0}=q_0,\qquad
 \mathcal F(q_a)=e^{-a}A_0\quad(a\ge0).
\end{equation}
One can choose a fixed compact interval $I\subset(0,T)$,
constants $R_{\min},L>0$, and
\begin{equation}\label{IIp7:hc:radius-function}
 R(a)=R_{\min}+\sqrt{\frac{T}{2}(a+L)}
\end{equation}
so that
\begin{equation}\label{IIp7:hc:anchored-support}
 \operatorname{supp}(q_a-c)
 \subset I\times[-2R(a),2R(a)].
\end{equation}
For every nonnegative integer $r$, the same family satisfies
\begin{equation}\label{IIp7:hc:anchored-Cr}
 \|q_a-q_0\|_{C^r}\le C_r a,
\end{equation}
and its killing intensity satisfies
\begin{equation}\label{IIp7:hc:anchored-cost}
 \Ccost(q_a)
 \le\Ccost(q_0)+a+\varepsilon\min(a,1).
\end{equation}
On each bounded interval of $a$ the family has a common compact
support and is smooth with values in its $C^\infty$ space.
\end{theorem}

\begin{proof}
We construct one finite-dimensional correction space and use it
for every $a\ge0$.

\emph{The correction space.}
By Theorem~\ref{IIp7:hc:full-rank}, choose nonnegative controls
$h_1,\ldots,h_d\in C_c^\infty((0,T)\times\R)$ so that
\[
 q_\theta=q_0+\sum_{\alpha=1}^d\theta_\alpha h_\alpha,
 \qquad
 F_0(\theta)=\mathcal F(q_\theta),
 \qquad J=DF_0(0)
\]
has invertible $J$. Here and below the matrix-valued maps are
viewed in the fixed copy of $\R^d$. Let
\[
 H=\sum_{\alpha=1}^d\|h_\alpha\|_\infty,
 \qquad \Gamma=\|J^{-1}\|_\infty.
\]
By continuity of $DF_0$, choose $\rho>0$ such that on the closed
box $B=\{\theta:\|\theta\|_\infty\le\rho\}$,
\begin{equation}\label{IIp7:hc:inverse-slice-bound}
 \|I-J^{-1}DF_0(\theta)\|_\infty\le\tfrac14.
\end{equation}
The map is defined on an open neighborhood of this box.
The intermediate potentials satisfy the common bound
\begin{equation}\label{IIp7:hc:signed-slice-lower}
 q_\theta\ge-\rho H\qquad(\theta\in B).
\end{equation}

Let $S=\bigcup_\alpha\operatorname{supp}h_\alpha$.
Choose $f\in C_c^\infty(0,T)$ such that
\begin{equation}\label{IIp7:hc:time-profile}
 f\ge0,\qquad\int_0^T f(t)\,dt=1,
 \qquad f(t)\ge\mu>0\quad\text{for }(t,z)\in S.
\end{equation}
Such a function is obtained by taking a positive smooth function
on the compact time projection of $S$, with support in $(0,T)$,
and then normalizing its integral.
Fix $\chi\in C_c^\infty(\R)$ with
$0\le\chi\le1$, $\chi=1$ on $[-1,1]$, and
$\chi=0$ outside $[-2,2]$.
Let
\[
 M=\max\{|x_i|,|y_j|:1\le i\le k,\ 1\le j\le m\}.
\]
Choose $R_{\min}\ge\max(1,M)$ large enough that the spatial
projections of $S$ and $\operatorname{supp}(q_0-c)$ lie in
$[-R_{\min},R_{\min}]$.

\emph{The normalized truncation error.}
For $a\ge0$ and $R\ge R_{\min}$, put
\[
 q_{a,R,\theta}=q_\theta+af(t)\chi(z/R),
 \qquad F_{a,R}(\theta)=e^a\mathcal F(q_{a,R,\theta}).
\]
The spatially constant intermediate term $af(t)$ has time integral
$a$, hence
\begin{equation}\label{IIp7:hc:ideal-scaling}
 \mathcal F(q_\theta+af)=e^{-a}F_0(\theta).
\end{equation}
For a bridge $B$ on $[0,T]$, define
\[
 Z_R(B)=\int_0^T f(t)\chi(B_t/R)\,dt,\qquad
 E_R=\left\{\sup_{0\le t\le T}|B_t|>R\right\}.
\]
Then $0\le Z_R\le1$, and $Z_R=1$ off $E_R$.
For $a\ge0$ and $0\le Z\le1$,
\begin{equation}\label{IIp7:hc:vanishing-scalar-error}
 0\le e^{-aZ}-e^{-a}
 =\int_Z^1 ae^{-av}\,dv\le\min(a,1).
\end{equation}
The integral bounds the difference by $a$, and the difference of
the two exponentials is at most $1$.

Let $p_* =\max_{i,j}p_T(x_i,y_j)$ and set
\[
 C=p_* e^{T\rho H}\max(1,TH).
\]
For a map on $B$, let its $C^1(B)$ norm be the larger of the
supremum of its value norm and the supremum of its derivative
operator norm. Equations \eqref{IIp7:hc:FK},
\eqref{IIp7:hc:signed-slice-lower}, and
\eqref{IIp7:hc:vanishing-scalar-error} give
\begin{equation}\label{IIp7:hc:tail-C1-before-radius}
 \|F_{a,R}-F_0\|_{C^1(B)}
 \le C e^a\min(a,1)
       \max_{i,j}\mathbb P^{0,T}_{x_i,y_j}(E_R).
\end{equation}
Indeed, the value difference is the expectation of
\[
 p_T(x_i,y_j)e^a
 e^{-\int_0^Tq_\theta(t,B_t)\,dt}
 (e^{-aZ_R}-e^{-a}).
\]
The last factor vanishes off $E_R$.
For a derivative in $\theta_\alpha$, the same expression acquires
only the factor $-\int_0^T h_\alpha(t,B_t)\,dt$.
Summing absolute values of these factors over $\alpha$ bounds
the derivative row sum by $TH$. This proves
\eqref{IIp7:hc:tail-C1-before-radius} in the specified norms.

Take $R(a)$ as in \eqref{IIp7:hc:radius-function}. Since
$R_{\min}\ge M$, Lemma~\ref{IIp7:hc:bridge-tail} gives
\[
 e^a\max_{i,j}\mathbb P^{0,T}_{x_i,y_j}(E_{R(a)})
 \le2e^a
 \exp\left(-\frac{2(R(a)-M)^2}{T}\right)
 \le2e^{-L}.
\]
Writing
\[
 \widehat F_a=F_{a,R(a)},\qquad \delta=2Ce^{-L},
\]
we obtain the uniform estimate
\begin{equation}\label{IIp7:hc:tail-C1-final}
 \|\widehat F_a-F_0\|_{C^1(B)}
 \le\delta\min(a,1)\qquad(a\ge0).
\end{equation}

\emph{One contraction for the whole ray.}
Define
\[
 \mathcal T_a(\theta)
 =\theta-J^{-1}(\widehat F_a(\theta)-A_0).
\]
Choose $L$ so large that
\begin{equation}\label{IIp7:hc:contraction-choices}
 \Gamma\delta\le\tfrac14,
 \qquad \Gamma\delta\le\rho/4.
\end{equation}
By \eqref{IIp7:hc:inverse-slice-bound} and
\eqref{IIp7:hc:tail-C1-final},
\[
 \|D\mathcal T_a(\theta)\|_\infty
 \le\tfrac14+\Gamma\delta\le\tfrac12
 \qquad(\theta\in B, a\ge0).
\]
Since $F_0(0)=A_0$, the same estimate gives
\[
 \|\mathcal T_a(0)\|_\infty
 \le\Gamma\delta\min(a,1)\le\rho/4.
\]
Thus $\|\mathcal T_a(\theta)\|_\infty\le3\rho/4$ for $\theta\in B$.
The map is a contraction from the same closed box to itself for
every $a\ge0$. Its unique fixed point $\theta(a)$ satisfies
\begin{equation}\label{IIp7:hc:fixed-point-equation}
 \widehat F_a(\theta(a))=A_0,
 \qquad
 \|\theta(a)\|_\infty\le2\Gamma\delta\min(a,1).
\end{equation}
The second inequality follows by subtracting $\mathcal T_a(0)$
from the fixed-point equation and absorbing
$\tfrac12\|\theta(a)\|_\infty$.
At $a=0$, \eqref{IIp7:hc:tail-C1-final} gives
$\widehat F_0=F_0$, so uniqueness gives $\theta(0)=0$.

Define
\begin{equation}\label{IIp7:hc:constructed-potential}
 q_a=q_0+\sum_{\alpha=1}^d\theta_\alpha(a)h_\alpha
              +af(t)\chi(z/R(a)).
\end{equation}
Equation \eqref{IIp7:hc:fixed-point-equation} is precisely
$\mathcal F(q_a)=e^{-a}A_0$, and $q_{a=0}=q_0$.
For each bounded interval of $a$, the potentials in this formula
and all their parameter derivatives have common compact support
and finite supremum bounds. Lemma~\ref{IIp7:hc:derivative} therefore
gives smoothness of $\widehat F_a(\theta)$ in $(a,\theta)$.
Moreover,
\[
 D_\theta\widehat F_a
 =J(I-D\mathcal T_a)
\]
is invertible. The parameter implicit function theorem gives a
smooth solution near every $a$, and uniqueness in $B$ makes the
local solutions agree. At $a=0$ the formulas extend to a small
negative interval because $L>0$; the same implicit function theorem
gives smoothness up to the endpoint.

\emph{Admissibility and estimates.}
Outside $S$, the signed correction in
\eqref{IIp7:hc:constructed-potential} is zero. On $S$ the cutoff is one
and $f\ge\mu$. Consequently
\[
 q_a-q_0
 \ge a\mu-H\|\theta(a)\|_\infty
 \ge a\mu-2H\Gamma\delta\min(a,1)
 \quad\text{on }S.
\]
Increase $L$ further so that $2H\Gamma\delta\le\mu/2$.
Since $\min(a,1)\le a$, this gives $q_a-q_0\ge a\mu/2$ on $S$.
Outside $S$, $q_a-q_0=af\chi\ge0$.
Hence $q_a\in\mathcal Q_c^+$ for all $a\ge0$, including when
$c=0$ or $q_0=c$.

Choose a compact interval $I\subset(0,T)$ containing the time
projections of $\operatorname{supp}(q_0-c)$, $S$, and
$\operatorname{supp}f$. The choices of $R_{\min}$ and $\chi$
give \eqref{IIp7:hc:anchored-support}. For each $r$, put
$H_r=\sum_\alpha\|h_\alpha\|_{C^r}$.
Since $R(a)\ge R_{\min}>0$, differentiating only in $(t,z)$ gives
\[
 \|af(t)\chi(z/R(a))\|_{C^r}\le D_r a
\]
with a constant independent of $a$. Equation
\eqref{IIp7:hc:fixed-point-equation} then yields
\[
 \|q_a-q_0\|_{C^r}
 \le(2\Gamma\delta H_r+D_r)a,
\]
which proves \eqref{IIp7:hc:anchored-Cr} for every $r$ with the same
constructed family.

Finally, set
\[
 H_{\mathrm{int}}
 =\int_0^T\sum_\alpha\sup_{z\in\R}|h_\alpha(t,z)|\,dt.
\]
Using $0\le\chi\le1$ and $\int f=1$ in
\eqref{IIp7:hc:constructed-potential}, we obtain
\[
 \Ccost(q_a)
 \le\Ccost(q_0)+a
       +H_{\mathrm{int}}\|\theta(a)\|_\infty
 \le\Ccost(q_0)+a
       +2H_{\mathrm{int}}\Gamma\delta\min(a,1).
\]
The further choice
$2H_{\mathrm{int}}\Gamma\delta\le\varepsilon$ proves
\eqref{IIp7:hc:anchored-cost}. All restrictions on $\delta=2Ce^{-L}$
are finitely many fixed upper bounds. They can therefore be met by
one choice of $L$, completing the construction.
\end{proof}

\subsection{Optimal intensity and support orders}

\begin{proposition}[Asymptotic killing intensity]\label{IIp7:hc:cost-optimal}
For the data of Theorem~\ref{IIp7:hc:anchored-lift}, let
\[
 (P_c)_{ij}=e^{-cT}p_T(x_i,y_j),\qquad
 b_0=\max_{i,j}\log\frac{(P_c)_{ij}}{(A_0)_{ij}},
\]
and define
\[
 C_*(a)=\inf\{\Ccost(q):q\in\mathcal Q_c^+,
                         \ \mathcal F(q)=e^{-a}A_0\}.
\]
Then $0\le b_0\le\Ccost(q_0)$ and, for every $a\ge0$,
\begin{equation}\label{IIp7:hc:cost-sandwich}
 a+b_0\le C_*(a)
 \le\Ccost(q_0)+a+\varepsilon\min(a,1).
\end{equation}
In particular,
\begin{equation}\label{IIp7:hc:optimal-cost-limit}
 \lim_{a\to\infty}\frac{C_*(a)}a=1,
 \qquad
 \lim_{a\to\infty}\frac{\Ccost(q_a)}a=1
\end{equation}
for the family constructed in Theorem~\ref{IIp7:hc:anchored-lift}.
\end{proposition}

\begin{proof}
Write $q=c+v$. Every bridge satisfies
\[
 0\le\int_0^T v(t,B_t)\,dt\le\Ccost(q).
\]
Thus Feynman--Kac yields the entrywise bounds
\begin{equation}\label{IIp7:hc:cost-kernel-comparison}
 e^{-\Ccost(q)}(P_c)_{ij}
 \le\mathcal F(q)_{ij}\le(P_c)_{ij}.
\end{equation}
Applying them to $q_0$ proves $0\le b_0\le\Ccost(q_0)$.
If $\mathcal F(q)=e^{-a}A_0$, the first inequality gives
\[
 \Ccost(q)\ge
 a+\log\frac{(P_c)_{ij}}{(A_0)_{ij}}
\]
for every $(i,j)$. Taking the maximum and then the infimum proves
the lower bound in \eqref{IIp7:hc:cost-sandwich}. Theorem
\ref{IIp7:hc:anchored-lift} supplies an admissible potential and the
upper bound. Dividing the bounds by $a$ proves both limits in
\eqref{IIp7:hc:optimal-cost-limit}.
\end{proof}

\begin{proposition}[Spatial support order]\label{IIp7:hc:radius-optimal}
Fix $0<\tau<T/2$, and suppose that $q=c+v\in\mathcal Q_c^+$ obeys
\[
 \operatorname{supp}v
 \subset[\tau,T-\tau]\times[-S,S],\qquad S\ge0.
\]
Let $s=T-2\tau$, let
$M=\max_{i,j}(|x_i|,|y_j|)$, and define
\begin{equation}\label{IIp7:hc:escape-constants}
 \beta_s=\frac{e^{-1/(2s)}}{\sqrt{2\pi s}}
                   (1-e^{-2/s}),\qquad
 D_\tau=\frac{e^{-cT}\beta_s}{2\pi\tau}>0.
\end{equation}
Then
\begin{equation}\label{IIp7:hc:escape-bound}
 K_q(T,0;x_i,y_j)
 \ge D_\tau\exp\left(-\frac{(S+M+2)^2}{\tau}\right).
\end{equation}
Consequently, if $\mathcal F(q)=e^{-a}A_0$, then, for every $(i,j)$,
\begin{equation}\label{IIp7:hc:radius-lower-bound}
 S\ge
 \sqrt{\tau\left[a+\log\frac{D_\tau}{(A_0)_{ij}}\right]_+}
 -M-2,
 \qquad [u]_+=\max(u,0).
\end{equation}
In a fixed interior time window, every realizing family along this
ray has support radius of order at least $\sqrt a$ as
$a\to\infty$. Theorem~\ref{IIp7:hc:anchored-lift} attains this order.
\end{proposition}

\begin{proof}
Retain only paths that are at $u\in[S+1,S+2]$ at time $\tau$,
remain above $S$ until time $T-\tau$, and are then at
$w\in[S+1,S+2]$. Such paths encounter none of the additional
potential $v$: it vanishes outside the indicated time window,
and in the middle interval these paths lie outside its spatial
support. Their weight is exactly $e^{-cT}$.

By reflection, the absorbing transition density above $S$ over
duration $s$ is
\[
 p_s(u,w)-p_s(u,2S-w).
\]
Writing $u=S+u'$ and $w=S+w'$ with $u',w'\in[1,2]$, this is
\[
 p_s(u',w')\left(1-e^{-2u'w'/s}\right)
 \ge\frac{e^{-1/(2s)}}{\sqrt{2\pi s}}(1-e^{-2/s})
 =\beta_s.
\]
Both outer free segments satisfy
\[
 p_\tau(x_i,S+u'),\ p_\tau(S+w',y_j)
 \ge\frac{1}{\sqrt{2\pi\tau}}
       \exp\left(-\frac{(S+M+2)^2}{2\tau}\right).
\]
The Markov property, followed by integration over the unit square
$(u',w')\in[1,2]^2$, now yields
\[
 \begin{split}
 K_q(T,0;x_i,y_j)
 &\ge e^{-cT}\int_1^2\!\int_1^2
    p_\tau(x_i,S+u')\,
    \bigl[p_s(u',w')-p_s(u',-w')\bigr]\,
    p_\tau(S+w',y_j)\,du'\,dw'\\
 &\ge D_\tau
       \exp\left(-\frac{(S+M+2)^2}{\tau}\right).
 \end{split}
\]
This proves \eqref{IIp7:hc:escape-bound}. If the left side equals
$e^{-a}(A_0)_{ij}$, logarithms give
\[
 (S+M+2)^2\ge
 \tau\left(a+\log\frac{D_\tau}{(A_0)_{ij}}\right).
\]
The left side is nonnegative, so the right side may be replaced
by its positive part before taking square roots. This gives
\eqref{IIp7:hc:radius-lower-bound}. Finally, the fixed compact time
interval $I$ of Theorem~\ref{IIp7:hc:anchored-lift} lies in
$[\tau,T-\tau]$ for some $\tau>0$, while its spatial radius
$2R(a)$ is $O(\sqrt{1+a})$ by \eqref{IIp7:hc:radius-function}.
\end{proof}

\section{Gaussian circuits and exact matrix realization}\label{IIp7:sec:realization}

Set $n=\max(k,m)$.

\subsection{Positive matrix coordinates}

For $1\le i<n$, let $E_{ij}$, $1\le i,j\le n$, be the matrix unit and put
\[
 U_i(a)=I+aE_{i,i+1},\qquad L_i(a)=I+aE_{i+1,i}\quad(a>0).
\]
Write $N=n(n-1)/2$ and choose the reduced word
\[
 (i_1,\ldots,i_N)=(n-1;\ n-2,n-1;\ \ldots;\ 1,2,\ldots,n-1).
\]
Semicolons separate successive blocks. The classical Jacobi-coordinate theorem \cite[Theorems 5 and 13]{IIp7:FZ} states that
\begin{equation}\label{IIp7:eq:jacobichart}
 \Phi(\theta)=L_{i_1}(a_1)\cdots L_{i_N}(a_N)
 \diag(d_1,\ldots,d_n)
 U_{i_1}(b_1)\cdots U_{i_N}(b_N),
\end{equation}
where $\theta=(a_1,\ldots,a_N,d_1,\ldots,d_n,b_1,\ldots,b_N)$, is a real-analytic diffeomorphism
\[
 \Phi:(0,\infty)^{n^2}\longrightarrow\TP_{n,n}.
\]
For $n=1$, this means $\Phi(d_1)=(d_1)$. The inverse parameters are ratios of products of minors, so both $\Phi^{-1}$ and its derivatives are bounded on each compact subset of $\TP_{n,n}$. This precise coordinate theorem is the algebraic input to the construction.

\begin{lemma}[Rectangular completion]\label{IIp7:lem:completion}
For each compact $\mathcal K\subset\TP_{k,m}$ there is a neighborhood $U$ of $\mathcal K$ and a real-analytic map $\Psi:U\to\TP_{n,n}$ whose upper-left $k\times m$ block is $A$ at every $A\in U$.
\end{lemma}
\begin{proof}
If $k<m$, append the row $(R,R^2,\ldots,R^m)$. For any minor using that row and columns $j_1<\cdots<j_\ell$, expansion along the last row gives a polynomial in $R$. Its highest term is $R^{j_\ell}$ times the old minor using columns $j_1,\ldots,j_{\ell-1}$, with positive sign. For $\ell=1$, the coefficient is the empty minor, equal to $1$. All these leading coefficients have a positive common lower bound on $\mathcal K$, while all other coefficients have a common upper bound in absolute value. Thus one fixed sufficiently large $R$ makes every new minor positive throughout $\mathcal K$. Repeating this procedure appends all the missing rows, with one fixed constant at each step. The transposed argument appends columns when $m<k$. Each resulting entry is either an original entry or a fixed constant. The map is affine, and its finitely many positive minors remain positive on a neighborhood of $\mathcal K$.
\end{proof}

For this square completion, extend the source and target lists to strictly increasing lists of length $n$ by adding points after their last entries. We retain the notation $x,y$ for the extended lists until the final restriction to the original block.

\subsection{Elementary Gaussian factors}

Using the free kernel \eqref{IIp7:hc:free-kernel}, for two length-$n$ lists $u,v$ let $P_t(u,v)=(p_t(u_i,v_j))_{i,j}$. Fix the internal ports $z_j=j$. If $0<\varepsilon<1$ and $\tau=(2\log(1/\varepsilon))^{-1}$, then
\begin{equation}\label{IIp7:eq:Heps}
 P_\tau(z,z)=(2\pi\tau)^{-1/2}H_\varepsilon,
 \qquad (H_\varepsilon)_{rs}=\varepsilon^{(r-s)^2}.
\end{equation}
For a fixed index $i$, let $D_i(a,\varepsilon)$ have its first $i$ diagonal entries equal to $a/\varepsilon$ and the others equal to $1$. Directly,
\begin{equation}\label{IIp7:eq:gaussian-jacobi}
 D_iH_\varepsilon D_i^{-1}\longrightarrow U_i(a),\qquad
 D_i^{-1}H_\varepsilon D_i\longrightarrow L_i(a)
 \quad(\varepsilon\downarrow0).
\end{equation}
The diagonal entries equal $1$. In the first matrix, entry $(i,i+1)$ equals $a$, and entry $(i+1,i)$ equals $\varepsilon^2/a$. Within either diagonal block, every off-diagonal entry is $O(\varepsilon)$. An entry crossing from the first block to the second at distance at least two is $a\varepsilon^{(r-s)^2-1}=O(\varepsilon^3)$; a reverse entry is $a^{-1}\varepsilon^{(r-s)^2+1}$. These formulas also show uniform convergence of the first derivatives with respect to $a$ on every compact positive interval. The second limit follows by transposing the first matrix.

\begin{lemma}[Endpoint normalization]\label{IIp7:lem:endpoint}
For any strictly increasing length-$n$ lists $u,v$, there are positive diagonal matrices $D_s,E_s$ such that
\[
 D_sP_s(u,v)E_s\longrightarrow I\quad(s\downarrow0).
\]
\end{lemma}
\begin{proof}
Define $\phi(u_1)=0$ and
\[
 \phi(u_{j+1})-\phi(u_j)
 =\frac{v_j+v_{j+1}}2(u_{j+1}-u_j).
\]
For $i\ne j$ put
\[
 \gamma_{ij}=\phi(u_i)-\phi(u_j)-v_j(u_i-u_j).
\]
If $i>j$, every successive slope between $u_j$ and $u_i$ is strictly greater than $v_j$, so $\gamma_{ij}>0$. If $i<j$, those slopes are strictly less than $v_j$, and reversing the interval again gives $\gamma_{ij}>0$. Also $\gamma_{ii}=0$. Set
\begin{align*}
 (D_s)_{ii}&=\sqrt{2\pi s}\exp((u_i^2/2-\phi(u_i))/s),\\
 (E_s)_{jj}&=\exp((v_j^2/2+\phi(u_j)-u_jv_j)/s).
\end{align*}
The $(i,j)$ entry of their product with $P_s(u,v)$ is exactly $e^{-\gamma_{ij}/s}$, proving the claim.
\end{proof}

\begin{lemma}[A fixed-time finite circuit]\label{IIp7:lem:circuit}
Let $B$ be a compact box contained in $(0,\infty)^{n^2}$. Given $\epsilon>0$, there are positive times $h_1,\ldots,h_{L+1}$ with sum $T$ and positive diagonal matrices $D_0(\theta),\ldots,D_{L+1}(\theta)$, real analytic near $B$, such that
\begin{equation}\label{IIp7:eq:circuit}
 \mathcal B(\theta)=D_0P_{h_1}(x,z)D_1
 P_{h_2}(z,z)D_2\cdots D_LP_{h_{L+1}}(z,y)D_{L+1}
\end{equation}
satisfies $\norm{\mathcal B-\Phi}_{C^1(B)}<\epsilon$. All times are independent of $\theta$.
\end{lemma}
\begin{proof}
Replace the $n(n-1)$ off-diagonal factors in \eqref{IIp7:eq:jacobichart} by \eqref{IIp7:eq:gaussian-jacobi}. Insert the two endpoint factors from Lemma~\ref{IIp7:lem:endpoint}, using time $\tau$ for each. Each normalized Gaussian differs from its intended factor by a quantity tending to zero in $C^1(B)$. Multiplication of finitely many matrices is continuous in this norm, so the product converges to $\Phi$. Choose $\varepsilon$ small enough that this error is less than $\epsilon/2$ and that $(n(n-1)+2)\tau<T$.

Let $T_0=T-(n(n-1)+2)\tau>0$. Divide $T_0$ into $M$ equal intervals at the internal ports, and insert their normalized product. A single such factor is $H_{\alpha_M}$, where $\alpha_M=\exp(-M/(2T_0))$. In the maximum row-sum matrix norm,
\[
 \norm{H_{\alpha_M}-I}\le(n-1)\alpha_M,
 \qquad
 \norm{H_{\alpha_M}^M-I}
 \le \exp(M(n-1)\alpha_M)-1\longrightarrow0.
\]
Choose $M$ after fixing $\varepsilon$, so that its contribution, including multiplication by the already fixed remaining factors and their first derivatives, is less than $\epsilon/2$. Scalar Gaussian normalizations and adjacent positive diagonal matrices can be absorbed into the matrices $D_r$. The resulting product has the form \eqref{IIp7:eq:circuit}, and its propagation times sum exactly to $T$.
\end{proof}

\subsection{A finite circuit as a smooth killing potential}

\begin{proposition}[Uniform approximation by actual potentials]\label{IIp7:prop:approx}
Let $B$ be a compact positive parameter box. For every $\epsilon>0$ there are $\lambda_*>0$ and a real-analytic family $q_\theta\in\Qc$, defined near $B$, with a common compact spacetime support for $q_\theta-c$, such that
\begin{equation}\label{IIp7:eq:approx-main}
 \norm{\lambda_*^{-1}\F(q_\theta)-\Phi(\theta)}_{C^1(B)}<\epsilon.
\end{equation}
Here $\F$ uses the extended square endpoint lists.
\end{proposition}
\begin{proof}
First choose the circuit of Lemma~\ref{IIp7:lem:circuit}. We give the three further approximations, always keeping the circuit parameters in $B$.

\emph{Positive gates.} For each $r$, choose a constant $C_r>0$, independent of $\theta$, so large that
\[
 w_{rj}(\theta)=(D_r(\theta))_{jj}/C_r\in(0,1/2]
 \quad(\theta\in B).
\]
All these finitely many weights have a common positive lower bound. Put $C=\prod_{r=0}^{L+1}C_r$. Let $\chi\in C_c^\infty((-1/4,1/4))$ satisfy $0\le\chi\le1$, $\chi(0)=1$, and $\kappa=\int\chi>0$. For sufficiently small $\eta>0$, set $b_\eta=\eta^2$ and
\begin{equation}\label{IIp7:eq:windowgate}
 g_{r,\eta,\theta}(u)=b_\eta+
 \sum_{j=1}^n(w_{rj}(\theta)-b_\eta)
 \chi((u-z_j)/\eta),\qquad 1\le r\le L.
\end{equation}
The supports of the windows are disjoint, and $0<b_\eta\le g_{r,\eta,\theta}\le1$. For each endpoint list separately, choose fixed mutually disjoint bumps equal to $1$ at each endpoint. Interpolating the corresponding weights from a small fixed positive background gives smooth positive functions $g_{0,\theta},g_{L+1,\theta}\le1$ with
\[
 g_{0,\theta}(x_i)=w_{0i}(\theta),\qquad
 g_{L+1,\theta}(y_j)=w_{L+1,j}(\theta).
\]
These functions and the interior gates are real analytic in $\theta$.

Let $t_r=h_1+\cdots+h_r$ for $1\le r\le L$. Weight a Brownian bridge by its endpoint gates and the gates at times $t_r$. Its weighted transition density, including the factor $e^{-cT}$, is
\begin{align}
 Z_{\eta,\theta}(x_i,y_j)
 ={}&e^{-cT}w_{0i}w_{L+1,j}
 \int_{\R^L}p_{h_1}(x_i,u_1)
 \prod_{r=1}^L g_{r,\eta,\theta}(u_r)\nonumber\\[-2mm]
 &\hspace{22mm}\cdot\prod_{r=1}^{L-1}p_{h_{r+1}}(u_r,u_{r+1})
 p_{h_{L+1}}(u_L,y_j)\,du_1\cdots du_L.\label{IIp7:eq:gateintegral}
\end{align}
Set
\begin{equation}\label{IIp7:eq:lambdagate}
 \lambda_\eta=e^{-cT}(\kappa\eta)^L/C.
\end{equation}
Expanding the product in \eqref{IIp7:eq:gateintegral}, the terms selecting a window at every time converge, after division by $\lambda_\eta$, to the circuit matrix. Indeed, substitute $u_r=z_{j_r}+\eta v_r$ in each such term; the fixed Gaussian factors converge uniformly on the compact $v$-supports, and each window integral contributes $\kappa\eta$. The factors $w_{rj}-b_\eta$ converge to $w_{rj}$. Their first parameter derivatives have the same convergence.

A term selecting the background at exactly $j$ times contains the factor $b_\eta^j$. Integrating the unrestricted variables combines adjacent Gaussian transitions by the semigroup identity. The remaining Gaussian factors have fixed positive times and bounded values on the window supports. Consequently that term, and each of its first parameter derivatives, are bounded by a constant times $b_\eta^j\eta^{L-j}$. After normalization their bounds are $O((b_\eta/\eta)^j)=O(\eta^j)$. There are finitely many terms. We have proved
\begin{equation}\label{IIp7:eq:windowlimit}
 \lambda_\eta^{-1}Z_{\eta,\theta}\longrightarrow\mathcal B(\theta)
 \quad\hbox{in }C^1(B).
\end{equation}

\emph{Time pulses.} Fix $\eta$ so that the preceding error is as small as required. Write $V_r=-\log g_r\ge0$ for each gate. Choose nonnegative smooth unit-integral functions $\rho_{r,\delta}$ supported near $t_r$; for the endpoint gates use supports $(\delta,2\delta)$ and $(T-2\delta,T-\delta)$. Take $\delta$ small enough that all these intervals are disjoint and inside $(0,T)$. Consider
\[
 \widetilde q_{\theta,\delta}(t,z)
 =c+\sum_{r=0}^{L+1}\rho_{r,\delta}(t)V_{r,\theta}(z).
\]
Every continuous bridge path satisfies
\[
 \int_0^T\rho_{r,\delta}(t)V_{r,\theta}(B_t)\,dt
 \longrightarrow V_{r,\theta}(B_{t_r}),
\]
with $t_0=0,t_{L+1}=T$. For fixed $\eta$, the gate potentials and their first parameter derivatives are bounded uniformly on $\R\times B$. On each individual continuous path the convergence is uniform in $\theta$, by uniform continuity on the compact path range times $B$. The derivative of the Feynman--Kac weight is bounded by
\[
 \sum_r\norm{\partial_\theta V_{r,\theta}}_\infty,
\]
because the unperturbed exponential weight is at most $1$ and every pulse has integral $1$. Dominated convergence therefore gives
\[
 \F(\widetilde q_{\theta,\delta})\longrightarrow Z_{\eta,\theta}
 \quad\hbox{in }C^1(B).
\]

\emph{Spatial truncation.} Fix this $\delta$. Choose a fixed smooth cutoff $\zeta:\R\to[0,1]$, equal to $1$ on $[-1,1]$ and supported in $[-2,2]$. Put
\[
 q_{\theta,\delta,R}(t,z)
 =c+\zeta(z/R)\sum_r\rho_{r,\delta}(t)V_{r,\theta}(z).
\]
This is in $\Qc$. On each bridge path the truncated and untruncated integrals agree for all sufficiently large $R$. The same uniform bounds for the weights and their first parameter derivatives apply, giving convergence in $C^1(B)$ as $R\to\infty$.

These choices are sequential. After $\eta$ is fixed, $\lambda_\eta$ is a fixed positive number. Choose the pulse error and then the truncation error smaller than any prescribed multiple of this number. Combining the circuit error, \eqref{IIp7:eq:windowlimit} and the last two limits proves \eqref{IIp7:eq:approx-main}, with $\lambda_*=\lambda_\eta$ and the fixed final $\delta,R$. All gates are analytic in the finite parameters on a neighborhood of $B$, are bounded away from zero there, and have a common physical support after truncation. The logarithms and the final family are therefore analytic in every physical $C^r$ norm.
\end{proof}

\begin{lemma}[Stable inverse on a box]\label{IIp7:lem:stableinverse}
Let $B$ be a convex compact box in $\R^d$, and let $C\subset\interior B$ be compact. There is $\eta>0$ such that every $C^1$ map $G$ defined near $B$ satisfying
\[
 \sup_B\norm{G(\theta)-\theta}<\eta,
 \qquad \sup_B\norm{DG(\theta)-I}<\tfrac12
\]
has, for every $u\in C$, a unique solution in $B$ of $G(\theta)=u$. The solution is smooth whenever $G$ depends smoothly on additional parameters, and is analytic in analytic parameters.
\end{lemma}
\begin{proof}
Choose $r>0$ such that every closed radius-$r$ ball centered in $C$ is contained in $\interior B$, and choose $\eta<r/2$. On that ball, $\theta\mapsto\theta+u-G(\theta)$ has Lipschitz constant at most $1/2$ and displaces the center by less than $r/2$. It maps the ball into itself and has a fixed point. For $\theta,\nu\in B$, integrate $DG-I$ along the segment to obtain
\[
 \norm{G(\theta)-G(\nu)-(\theta-\nu)}
 \le\tfrac12\norm{\theta-\nu}.
\]
Thus $G$ is injective on $B$. Its derivative is invertible at each solution, with inverse norm at most $2$. The smooth and analytic implicit-function theorems give the asserted dependence, and uniqueness makes all local solutions agree.
\end{proof}

\section{Uniform sections at all small scales}\label{IIp7:sec:uniform}

We prove Theorem~\ref{IIp7:thm:compact-main}. Apply Lemma~\ref{IIp7:lem:completion} and shrink its neighborhood $U$ so that $\overline U$ is compact in its domain. Choose positive parameter boxes $B\subset\interior B^+$ such that
\[
 C=\Phi^{-1}(\Psi(\overline U))\subset\interior B.
\]
Proposition~\ref{IIp7:prop:approx}, applied on $B^+$, supplies a family $q_\theta\in\Qc$, a scale $\lambda_0>0$ and a normalized matrix map
\[
 F_0(\theta)=\lambda_0^{-1}\F(q_\theta)
\]
arbitrarily close to $\Phi$ in $C^1(B^+)$. Fix a nonnegative $f\in C_c^\infty((0,T))$ with $\int_0^Tf=1$, and a cutoff $\zeta$ as in Proposition~\ref{IIp7:prop:approx}. The support of $f$, together with the common support times of $q_\theta-c$, is contained in $[\tau,T-\tau]$ for some $\tau>0$.

For $a\ge0$ and $R>0$, set
\[
 q_{a,R,\theta}(t,z)=q_\theta(t,z)+af(t)\zeta(z/R),\qquad
 F_{a,R}(\theta)=(\lambda_0e^{-a})^{-1}\F(q_{a,R,\theta}).
\]
Let $M\ge\max_i|x_i|,\max_j|y_j|$. A bridge from these endpoints is its linear interpolation plus a centered bridge. Reflection at a level gives
\begin{equation}\label{IIp7:eq:uniformbridgetail}
 \Pprob\{\sup_{0\le t\le T}|B_t|>R\}
 \le2\exp(-2(R-M)^2/T),\qquad R\ge M.
\end{equation}
The truncated and untruncated damping weights agree when the bridge stays in $[-R,R]$. All original weights are bounded by $1$ after removing $e^{-cT}$. Differentiating with respect to $\theta$ inserts the bounded factor $-\int_0^T\partial_\theta q_\theta(t,B_t)\,dt$. Hence there is a constant $C_1$, uniform on $B^+$, such that
\begin{equation}\label{IIp7:eq:uniformC1tail}
 \norm{F_{a,R}-F_0}_{C^1(B^+)}
 \le\frac{2C_1}{\lambda_0}
 \exp\left(a-\frac{2(R-M)^2}{T}\right).
\end{equation}
The untruncated damping multiplies the kernel by exactly $e^{-a}$, which explains the comparison with $F_0$.

Choose $R_{\min}\ge\max(M,1)$, large enough to contain the spatial projections of the common supports of $q_\theta-c$, and put
\begin{equation}\label{IIp7:eq:uniformradius}
 R(a)=R_{\min}+\sqrt{\tfrac T2(a+L)},\qquad L>0.
\end{equation}
The right-hand side of \eqref{IIp7:eq:uniformC1tail} is at most $(2C_1/\lambda_0)e^{-L}$, uniformly for $a\ge0$. First choose the approximation in Proposition~\ref{IIp7:prop:approx} sufficiently accurate, and then choose $L$ sufficiently large. The maps
\[
 G_a=\Phi^{-1}\circ F_{a,R(a)}
\]
are then defined on $B^+$ and satisfy the hypotheses of Lemma~\ref{IIp7:lem:stableinverse} on $B$, with the same constants for every $a\ge0$. Indeed, $\Phi(B^+)$ is a compact subset of the open set $\TP_{n,n}$, and the first two derivatives of $\Phi^{-1}$ are bounded on a fixed neighborhood of it. The chain rule transfers the arbitrarily small $C^1$ error of the normalized matrices to an arbitrarily small $C^1$ error from the identity.

For each $A\in U$, solve uniquely
\[
 G_a(\theta(a,A))=\Phi^{-1}(\Psi(A)),\qquad \theta(a,A)\in B.
\]
The inverse lemma gives smooth dependence on $(a,A)$ and analytic dependence on $A$ for each fixed $a$. At $a=0$, the radius and kernel formulas extend to a small negative interval because $L>0$; bounded real intermediate potentials and the implicit function theorem give smoothness up to the endpoint. Analytic dependence on $A$ follows also directly from the analytic parameter dependence of the kernels: the exponential Feynman--Kac series is locally uniformly convergent in complexified finite parameters, since the potential and its parameter derivatives have a common bounded time integral.

For $0<\lambda\le\lambda_0$, put $a=\log(\lambda_0/\lambda)$ and define
\begin{equation}\label{IIp7:eq:sectionconstruction}
 \sigma(\lambda,A)=q_{\theta(a,A)}+af(t)\zeta(z/R(a)).
\end{equation}
Its square observation matrix is $\lambda\Psi(A)$; the original block is therefore $\lambda A$. Every term added to $c$ is nonnegative. The support is in $[\tau,T-\tau]\times[-2R(a),2R(a)]$. Since $R(a)\ge R_{\min}>0$ and $\theta(a,A)\in B$, each physical derivative of fixed order of the second term in \eqref{IIp7:eq:sectionconstruction} is bounded by a constant times $a$, while the corresponding derivatives of the first term have a uniform bound. Finally,
\[
 \Ccost(\sigma(\lambda,A))
 \le\sup_{\theta\in B}\Ccost(q_\theta)+a\int_0^Tf(t)\,dt
 =\sup_{\theta\in B}\Ccost(q_\theta)+a.
\]
This proves all estimates and regularity assertions in Theorem~\ref{IIp7:thm:compact-main}.

\section{The attainable matrix set}\label{IIp7:sec:topology}

We return to the original $k\times m$ endpoint lists and observation map $\F$.

\begin{lemma}[Strict contraction gives an interior point]\label{IIp7:lem:interiorray}
If $A\in\Omega_c$ and $0<r<1$, then $rA\in\interior\Omega_c$.
\end{lemma}
\begin{proof}
Choose $q\in\Qc$ with $\F(q)=A$, and let $a=-\log r>0$. By Theorem~\ref{IIp7:hc:full-rank}, choose finitely many nonnegative smooth compactly supported controls $h_\alpha$ such that $\theta\mapsto\F(q+\sum\theta_\alpha h_\alpha)$ has an invertible derivative at $0$. Let $S$ contain their supports, and choose $f\in C_c^\infty((0,T))$ with $f\ge0$, $\int f=1$ and $f\ge\mu>0$ on the time projection of $S$. Write $H=\sum_\alpha\norm{h_\alpha}_\infty$. For a sufficiently small parameter ball, $\norm\theta_\infty H<a\mu/2$.

Using the cutoff $\zeta$ from Section~\ref{IIp7:sec:realization}, consider
\[
 q_{R,\theta}=q+\sum_\alpha\theta_\alpha h_\alpha+af(t)\zeta(z/R).
\]
For $R$ large enough that $\zeta(z/R)=1$ on $S$, every member of this ball is in $\Qc$, with a positive margin on $S$. As $R\to\infty$, its observation map converges in $C^1$ to $r\F(q+\sum\theta_\alpha h_\alpha)$, by the bridge argument used in Proposition~\ref{IIp7:prop:approx}. The limiting map has an invertible derivative and takes $0$ to $rA$. The stable inverse argument, after composition with that derivative and restriction to a smaller ball, gives a root $\theta_R\to0$ with $\F(q_{R,\theta_R})=rA$. The derivative at this root is invertible. Its parameter neighborhood remains inside $\Qc$, so the inverse function theorem gives a matrix neighborhood of $rA$ inside $\Omega_c$.
\end{proof}

For $1\le i\le k$ and $1\le j\le m$, put $\ell_{ij}=\min(i,j)$ and define the initial solid minors
\begin{equation}\label{IIp7:eq:solidcoordinates}
 z_{ij}(A)=\det A_{[i-\ell_{ij}+1,i],\,[j-\ell_{ij}+1,j]}.
\end{equation}
Intervals in subscripts mean consecutive integer indices. The empty minor has value $1$.

\begin{lemma}[Positive coordinates and the scale quotient]\label{IIp7:lem:quotient}
The map $A\mapsto(z_{ij}(A))$ is a real-analytic diffeomorphism from $\TP_{k,m}$ onto $(0,\infty)^{km}$. Moreover,
\begin{equation}\label{IIp7:eq:raycoordinates}
 r=z_{11}(A),\qquad
 \xi_{ij}=\log z_{ij}(A)-\ell_{ij}\log z_{11}(A)\quad((i,j)\ne(1,1))
\end{equation}
identify $\TP_{k,m}$ with $\R^{km-1}\times(0,\infty)$, and scalar multiplication acts by $(\xi,r)\mapsto(\xi,sr)$.
\end{lemma}
\begin{proof}
For a square matrix, the initial-minor coordinate theorem is \cite[Theorem 5 and Lemmas 6--7]{IIp7:FZ}. The rectangular statement follows with no restriction on the missing coordinates. Extend arbitrary positive values of the $km$ minors in \eqref{IIp7:eq:solidcoordinates} to arbitrary positive values for the initial minors of an $n\times n$ square, $n=\max(k,m)$. The square theorem supplies a strictly totally positive matrix.

Its upper-left block is uniquely determined by the prescribed rectangular minors. Indeed, the coefficient of $A_{ij}$ in the determinant $z_{ij}$ is $z_{i-1,j-1}$, interpreted as $1$ when $i=1$ or $j=1$. Every other term uses entries $A_{ab}$ with $a+b<i+j$. Thus, in increasing order of $i+j$,
\[
 A_{ij}=\frac{z_{ij}-P_{ij}(\{A_{ab}:a+b<i+j\})}{z_{i-1,j-1}},
\]
where $P_{ij}$ is the remaining determinant polynomial. This gives uniqueness, independence of the arbitrary square extension and a real-analytic inverse. The forward map is polynomial. Finally $z_{ij}(sA)=s^{\ell_{ij}}z_{ij}(A)$, which proves the assertion about \eqref{IIp7:eq:raycoordinates}.
\end{proof}

Let $B(\xi)$ be the matrix with coordinates $(\xi,1)$, so every positive matrix is uniquely $rB(\xi)$. Define
\[
 \rho(\xi)=\sup\{r>0:rB(\xi)\in\Omega_c\}.
\]
Theorem~\ref{IIp7:thm:compact-main} gives $\rho(\xi)>0$. Feynman--Kac gives the entrywise bound
\begin{equation}\label{IIp7:eq:freeupper}
 \F(q)_{ij}\le e^{-cT}p_T(x_i,y_j),\qquad q\in\Qc.
\end{equation}
Since $B(\xi)_{11}=1$, this also gives $\rho(\xi)\le e^{-cT}p_T(x_1,y_1)<\infty$.

\begin{theorem}[Topology of the attainable set]\label{IIp7:thm:topology}
The function $\rho$ is positive, finite and lower semicontinuous. In the coordinates \eqref{IIp7:eq:raycoordinates}, the set $\Omega_c$ has on each ray either $(0,\rho(\xi))$ or $(0,\rho(\xi)]$, and
\[
 \interior\Omega_c=\{(\xi,r):0<r<\rho(\xi)\}.
\]
Both $\Omega_c$ and $\interior\Omega_c$ are contractible.
\end{theorem}
\begin{proof}
Lemma~\ref{IIp7:lem:interiorray} implies that every smaller point on an attainable ray is attainable and interior. If $r<\rho(\xi)$, the definition of the supremum supplies an attainable point higher on that ray, so $(\xi,r)$ is interior. A point with $r=\rho(\xi)$ cannot be interior, because every neighborhood contains a larger radial coordinate. This proves the asserted descriptions. For fixed $r<\rho(\xi)$, an open neighborhood of $(\xi,r)$ is contained in $\Omega_c$; hence $r<\rho(\eta)$ for all $\eta$ near $\xi$. This is lower semicontinuity.

Put $f(\xi)=\min(1,\rho(\xi)/2)$ and define
\[
 s(\xi)=\inf_{\eta\in\R^{km-1}}\{f(\eta)+\norm{\xi-\eta}\}.
\]
The triangle inequality shows that $s$ is $1$-Lipschitz. Also $s(\xi)\le f(\xi)<\rho(\xi)$. To prove positivity, fix $\xi$. Lower semicontinuity gives a radius $\delta>0$ such that $f(\eta)>f(\xi)/2$ for $\norm{\eta-\xi}<\delta$. Outside that ball the distance term is at least $\delta$. Thus $s(\xi)\ge\min(f(\xi)/2,\delta)>0$.

For either attainable set, the map
\[
 (\xi,r,t)\longmapsto\bigl(\xi,(1-t)r+ts(\xi)\bigr),\qquad0\le t\le1,
\]
is a strong deformation retraction onto the graph of $s$: each radial interval contains the entire segment between $r$ and $s(\xi)$. This graph is homeomorphic to $\R^{km-1}$ and is contracted by
\[
 (\xi,s(\xi),t)\longmapsto\bigl((1-t)\xi,s((1-t)\xi)\bigr).
\]
The same argument includes $km=1$, where the base consists of one point.
\end{proof}

\section{Positive Grassmannian coordinates}\label{IIp7:sec:cluster}

We describe explicitly the application with three source points. For $A\in\TP_{3,m}$, let
\[
 J=\begin{pmatrix}0&0&1\\0&-1&0\\1&0&0\end{pmatrix},
 \qquad R(A)=[I_3\mid JA].
\]
For a three-element subset $I\subset\{1,\ldots,m+3\}$, let $\Delta_I(A)$ be the determinant of the columns indexed by $I$, in increasing order.

\begin{lemma}[The signed matrix chart]\label{IIp7:lem:signedchart}
Every $\Delta_I(A)$ is a square minor of $A$ of order $0,1,2$ or $3$, with positive sign. Every square minor of $A$ occurs. In particular, $\Delta_{123}=1$ and all these Pl\"ucker coordinates are positive.
\end{lemma}
\begin{proof}
Let $I$ use $3-r$ identity columns with indices $C\subset\{1,2,3\}$ and $r$ columns of $JA$ with column indices $D\subset\{1,\ldots,m\}$. Expanding along the identity columns gives the minor $(JA)_{S,D}$, where $S=\{1,2,3\}\setminus C$, multiplied by
\[
 (-1)^{\sum_{j\in C}j+(3-r)(4-r)/2}.
\]
Write $S=\{s_1<\cdots<s_r\}$. Row $s$ of $JA$ is $(-1)^{s+1}$ times row $4-s$ of $A$. Reversing the resulting row order contributes $(-1)^{r(r-1)/2}$. The total exponent is
\[
 \sum_{j\in C}j+\frac{(3-r)(4-r)}2+
 \sum_{s\in S}(s+1)+\frac{r(r-1)}2
 =12-3r+r^2,
\]
which is even for each integer $r$. Thus the sign is positive. Conversely, for a prescribed row subset $H$ of $A$, choose $S=\{4-h:h\in H\}$ and $C=\{1,2,3\}\setminus S$, and choose the prescribed column subset $D$.
\end{proof}

The rectangular Grassmannian seed \cite{IIp7:Scott} consists of $\Delta_{123}$ and
\begin{equation}\label{IIp7:eq:rectseed}
 X_{r,s}=\Delta_{[1,3-r]\,\cup\,[3-r+s+1,3+s]},
 \qquad 1\le r\le3,\quad1\le s\le m.
\end{equation}
An interval with zero length is empty. Lemma~\ref{IIp7:lem:signedchart} gives
\begin{equation}\label{IIp7:eq:seedsolid}
 X_{r,s}=z_{r,s}(A).
\end{equation}
For completeness, if $s\ge r$, the last interval in \eqref{IIp7:eq:rectseed} lies in the $A$-columns and selects rows $1,\ldots,r$ and columns $s-r+1,\ldots,s$. If $s<r$, it also contains identity columns $3-r+s+1,\ldots,3$; expansion selects rows $r-s+1,\ldots,r$ and columns $1,\ldots,s$. These are exactly the minors in \eqref{IIp7:eq:solidcoordinates}.

The mutable indices are $r=1,2$ and $s<m$. Indices in the bottom row or last column, together with $0$ for $\Delta_{123}$, are frozen. The quiver has arrows upwards, leftwards and from $(r-1,s-1)$ to $(r,s)$, wherever these indices exist, and an arrow $(1,1)\to0$. Arrows between frozen vertices can be discarded. Mutation at a mutable vertex $v$ replaces $X_v$ by
\begin{equation}\label{IIp7:eq:clusterexchange}
 X_v'=\frac{\prod_{u\to v}X_u+\prod_{v\to w}X_w}{X_v},
\end{equation}
and changes the quiver by adding arrows along two-step paths through $v$, reversing its incident arrows and cancelling opposite pairs. This specifies the pattern and its coefficient convention.

Lemma~\ref{IIp7:lem:quotient} shows that \eqref{IIp7:eq:rectseed}, after setting $\Delta_{123}=1$, is a positive coordinate chart for the whole matrix space $\TP_{3,m}$. Every subsequent exchange \eqref{IIp7:eq:clusterexchange} is a positive analytic involution with the other coordinates fixed. Thus each seed reached by finitely many mutations is also a global positive chart.

\begin{proposition}[Simultaneous cluster observations]\label{IIp7:prop:cluster-realization}
Every mutable cluster variable $X$, and every frozen coordinate other than $\Delta_{123}$, specialized at $\Delta_{123}=1$, is a positive function on $\TP_{3,m}$ and a homogeneous polynomial in the entries of $A$. Its degree $w_X$ is a positive integer. For every compact $\mathcal K\subset\TP_{3,m}$, the potentials in Theorem~\ref{IIp7:thm:compact-main} satisfy simultaneously, for every such variable,
\begin{equation}\label{IIp7:eq:allclustervars}
 X(\F(\sigma(\lambda,A)))=\lambda^{w_X}X(A).
\end{equation}
The same statement holds for every complete subpattern obtained by freezing additional variables in any seed.
\end{proposition}
\begin{proof}
Scott's coordinate-ring theorem \cite[Theorem 3]{IIp7:Scott} places the cluster variables in the Grassmannian homogeneous coordinate ring, with polynomial frozen coefficients. Restriction to the chart $\Delta_{123}=1$ and substitution of $R(A)$ make each one a polynomial in the entries of $A$. Positivity follows inductively from \eqref{IIp7:eq:clusterexchange}.

We verify the relevant homogeneity directly. Give $X_{r,s}$ weight $w_{r,s}=\min(r,s)$ and $\Delta_{123}$ weight $0$. At each mutable vertex $(r,s)$ the incoming and outgoing total weights agree, since, with absent boundary terms read as zero,
\[
 \min(r+1,s)+\min(r,s+1)+\min(r-1,s-1)
 =\min(r-1,s)+\min(r,s-1)+\min(r+1,s+1).
\]
For $r=1$, this follows by considering $s=1$ and $s>1$; for $r=2$, it follows by considering $s=1$, $s=2$ and $s>2$. If $b_{uv}$ counts arrows $u\to v$ minus arrows $v\to u$, this is $\sum_u b_{uv}w_u=0$ for each mutable $v$. Upon mutation at $v$, set
\[
 w_v'=\sum_{u\to v}w_u-w_v
       =\sum_{v\to u}w_u-w_v,
\]
and keep the other weights. The usual exchange-matrix rule
\[
 b'_{ij}=
 \begin{cases}
 -b_{ij},&i=v\text{ or }j=v,\\
 b_{ij}+[b_{iv}]_+[b_{vj}]_+-[-b_{iv}]_+[-b_{vj}]_+,&i,j\ne v
 \end{cases}
\]
preserves $\sum_i b'_{ij}w'_i=0$. Indeed, put $P=\sum_i[b_{iv}]_+w_i=\sum_i[-b_{iv}]_+w_i$, so $w_v'=P-w_v$. For a mutable column $j\ne v$, substitution gives
\[
 \sum_i b'_{ij}w'_i
 =-b_{vj}(w_v+w'_v)+([b_{vj}]_+-[-b_{vj}]_+)P=0.
\]
For $j=v$, the new column is the negative of the old one. Therefore each exchange is homogeneous for the scaling $A\mapsto\lambda A$. Its weight is an integer and, being the degree of a nonzero polynomial, is nonnegative.

The specialized variable is nonconstant. Indeed, the extended cluster containing it and $\Delta_{123}$ is algebraically independent. Cluster variables are also homogeneous for ordinary Pl\"ucker degree: assign degree $1$ to every initial Pl\"ucker variable, observe that each initial exchange has equal total degrees on its two monomials, and use the same mutation calculation. If a variable of ordinary degree $D$ specialized to a constant at $\Delta_{123}=1$, it would equal that constant times $\Delta_{123}^D$ on the dense chart of the affine cone, contradicting algebraic independence. Thus $w_X\ge1$. Finally \eqref{IIp7:eq:allclustervars} follows from the matrix identity $\F(\sigma(\lambda,A))=\lambda A$ and homogeneity. Freezing restricts the permitted mutations of the same functions, so it preserves the conclusion.
\end{proof}

For $m=3,4,5$, the complete mutable types of these Grassmannians are respectively $D_4,E_6,E_8$ \cite{IIp7:Scott}. The uniform section realizes all the variables of each of these finite patterns with one potential. Scalar damping changes a frozen variable of degree $w$ by the factor $\lambda^w$.

The observation functions themselves have no polynomial relation: if a polynomial $P$ satisfies $P(\F(q))=0$ for every $q\in\Qc$, it vanishes on the nonempty open set $\interior\Omega_c$, hence is the zero polynomial. Thus the polynomial algebra of finite matrix observations is naturally $\R[A_{ij}]$. The Grassmannian presentation above is the familiar dehomogenized coordinate structure on this algebra.

\section{Further problems}

\begin{problem}
Determine the radial boundary function $\rho$ of Theorem~\ref{IIp7:thm:topology}. Is it continuous? For which directions is the endpoint $\rho(\xi)B(\xi)$ attained by a potential in $\Qc$?
\end{problem}

\begin{problem}
For an attainable matrix $A$, determine the connectedness of the inverse set $\{q\in\Qc:\F(q)=A\}$. More generally, determine the connectedness of the sets obtained by fixing the values of all frozen variables of a specified Grassmannian seed.
\end{problem}

\begin{problem}
Characterize smooth paths $A(s)\in\interior\Omega_c$ which admit a smooth lift $q_s\in\Qc$ from a prescribed initial potential, with common compact spacetime support on compact parameter intervals.
\end{problem}

\begin{problem}
Find effective lower bounds for the uniform scale $\lambda_0$ in terms of endpoint separation, $T$, upper bounds for the target entries and lower bounds for the target minors. Determine optimal finite-scale costs under simultaneous bounds on the support radius and time window.
\end{problem}

\endgroup

\clearpage
\part{Diffusions on positive cluster fibers}
\begingroup
\let\theorem\ClusterEighttheorem
\let\endtheorem\endClusterEighttheorem
\let\lemma\ClusterEightlemma
\let\endlemma\endClusterEightlemma
\let\proposition\ClusterEightproposition
\let\endproposition\endClusterEightproposition
\let\corollary\ClusterEightcorollary
\let\endcorollary\endClusterEightcorollary
\let\definition\ClusterEightdefinition
\let\enddefinition\endClusterEightdefinition
\let\problem\ClusterEightproblem
\let\endproblem\endClusterEightproblem
\let\remark\ClusterEightremark
\let\endremark\endClusterEightremark
\let\R\ClusterEightR
\let\Z\ClusterEightZ
\let\C\ClusterEightC
\let\E\ClusterEightE
\let\PP\ClusterEightPP
\let\cE\ClusterEightcE
\let\cL\ClusterEightcL
\let\cA\ClusterEightcA
\let\cV\ClusterEightcV
\let\norm\ClusterEightnorm
\let\conv\ClusterEightconv
\let\Vol\ClusterEightVol
\let\Var\ClusterEightVar
\let\diver\ClusterEightdiver
\let\tr\ClusterEighttr
\let\supp\ClusterEightsupp
\let\Inv\ClusterEightInv
\let\diag\ClusterEightdiag
\setlist{itemsep=3pt,topsep=5pt}
\ClusterPartContents{cpart8}

\section{Introduction}

Cluster algebras were introduced by Fomin and Zelevinsky \cite{IIp8:FZ1} to organize families of coordinate systems related by exchange relations. Their finite-type classification \cite{IIp8:FZ2} classifies cluster algebras with finitely many cluster variables by the finite Cartan--Killing types. In Lie theory, generalized minors supply concrete functions satisfying these relations. Berenstein, Fomin and Zelevinsky \cite{IIp8:BFZ} identify coordinate rings of double Bruhat cells with upper cluster algebras and describe the finite-type Coxeter-square examples. Geiss, Leclerc and Schr\"oer \cite{IIp8:GLS} construct cluster coordinates on unipotent cells and give a Chamber Ansatz relating them to positive factorization parameters. These results establish the algebraic spaces and the positive charts used below.

The positive charts also support probability measures. Exponential functionals of Brownian motion and Whittaker functions are linked in the work of Baudoin and O'Connell \cite{IIp8:BO}. Chhaibi \cite{IIp8:Chhaibi} gives the Lie-theoretic Brownian exit law in positive factorization coordinates as a product of gamma laws. The gamma shapes are indexed by the positive roots of a reduced word. Under braid moves, these descriptions give the corresponding beta--gamma identities. His work on Whittaker processes and Landau--Ginzburg potentials \cite{IIp8:ChhaibiW} places these probability laws in the geometry of positive flag varieties.

For a Coxeter-square cell, the dependence of the gamma density on the Brownian drift occurs through its frozen generalized minors. Conditioning on all frozen values leaves the density $e^{-\chi}$ against the logarithmic cluster volume, where $\chi$ is the sum of the simple additive characters. The resulting measures exist at every positive frozen value. The present paper studies their dynamics on the full finite-dimensional positive fibers. Every exchange edge gives a logarithmic coordinate direction that is defined up to sign at its two endpoints. Summing its square tensor over the finite exchange graph gives a common diffusion tensor on the fiber.

Two algebraic inputs are relevant to the analysis. The Chamber Ansatz of \cite{IIp8:GLS} supplies a global logarithmic chart with an integral inverse and fixes the volume normalization. Berenstein and Rupel \cite{IIp8:BR} relate the simple additive characters to cluster variables in the Coxeter-square cell. Their seed uses a changed frozen basis. We describe this change at the level of functions and retain the resulting frozen Laurent monomial factors. Laurent positivity \cite{IIp8:LS} then writes the actual fiber potential, in every seed, as a finite sum of positive exponentials. Its Newton polytope contains the origin in its interior. This proves the confinement needed for the diffusion and its spectrum, including the fibers obtained by additional freezing in type $A$.

The analytic methods have established antecedents. The Lyapunov approach to Poincar\'e inequalities in \cite{IIp8:BBCG}, together with the sharp local weighted inequality of Ferone, Nitsch and Trombetti \cite{IIp8:FNT}, yields an explicit fiberwise gap. Dirichlet-form theory \cite{IIp8:FOT} provides the self-adjoint realization of the generator. We prove conservativity by cutoff energies and then pass from almost-everywhere conservativity to nonexplosion from every point. For the high-energy spectrum, the classical fixed-domain Dirichlet and Neumann Weyl laws, in the form available in \cite{IIp8:NS}, are the local input.

The variable diffusion tensor affects the leading spectral constant. In a logarithmic seed chart it approaches different positive definite integral matrices in different tropical cones. A two-scale bracketing argument combines these limits with the exponential confinement of $\chi$. The resulting coefficient is a polytope volume weighted by the reciprocal square root of the determinant of each limiting matrix. Piecewise integral coordinate changes preserve this weighted volume. The underlying unweighted dual-volume mechanism is related to the mutation invariance studied by Akhtar, Coates, Galkin and Kasprzyk \cite{IIp8:ACGK}; the weight here comes from the full exchange-edge diffusion tensor.

\subsection{Main results}

Section~\ref{IIp8:sec:positive} defines the following models. For target type $D_n$ or $E_6,E_7,E_8$, use the positive unipotent cell of a bipartite Coxeter square in the root system of the same type. For target type $A_n$, use the ambient root system $A_{n+2}$ and freeze the two leaf variables in its initial Dynkin seed. Fix every frozen function at a positive value $h$, including these additional functions in type $A$. Denote the resulting fiber by $M_h$ and its dimension by $d\ge1$.

Every seed gives global logarithmic coordinates $y\in\R^d$ on $M_h$ and the same volume density $\Omega_h=|dy_1\cdots dy_d|$. We use the Euclidean norm $|y|$ and its induced matrix norm. Let $E$ be the edge set of the finite unlabelled exchange graph, fixed before specializing the frozen functions. For an edge $e$ in direction $k$ at seed $s$, let $X_e=\partial/\partial y_{s,k}$, with either endpoint chosen. Its sign may change with that choice; its square tensor is fixed. Put
\begin{equation}\label{IIp8:eq:main-defs}
 \begin{aligned}
 A_h&=\sum_{e\in E}X_e\otimes X_e,& V_h&=\chi|_{M_h},\\
 Z_h&=\int_{M_h}e^{-V_h}\Omega_h,& \nu_h&=Z_h^{-1}e^{-V_h}\Omega_h.
 \end{aligned}
\end{equation}

\begin{theorem}\label{IIp8:thm:diffusion}
The measure $\nu_h$ is a probability for every positive $h$. The closure on $L^2(\nu_h)$ of
\[
 \cE_h(f,g)=\int_{M_h}\sum_{e\in E}(X_ef)(X_eg)\,d\nu_h,
 \qquad f,g\in C_c^\infty(M_h),
\]
defines a conservative reversible diffusion with generator
\begin{equation}\label{IIp8:eq:main-generator}
 \cL_hf=\sum_{e\in E}\bigl(X_e^2f-(X_eV_h)X_ef\bigr).
\end{equation}
It is nonexplosive from every initial point, and $\nu_h$ is its unique invariant probability. In every seed chart, $I\le A_h\le C I$, where $C$ depends only on the finite pattern. Write
\begin{equation}\label{IIp8:eq:main-potential}
 V_h(y)=\sum_{q\in S}c_q(h)e^{q\cdot y},\qquad c_q(h)>0,
\end{equation}
for its positive Laurent expansion, supplied by Proposition~\ref{IIp8:prop:positive-laurent}. Its spectral gap is at least $C_P(h)^{-1}$, with the explicit constant in \eqref{IIp8:eq:CP}.
\end{theorem}

The finite set $S\subset\Z^d$ in \eqref{IIp8:eq:main-potential} is independent of $h$, and $0\in\operatorname{int}\conv S$. Define
\[
 H_S(y)=\max_{q\in S}q\cdot y,\qquad P_S=\{y:H_S(y)\le1\}.
\]
There is a finite rational fan for which $A_h(rz)$ tends to a constant integral matrix $A_\sigma$ in each full-dimensional cone $\sigma$. Write $\omega_d$ for the volume of the Euclidean unit ball and set
\begin{equation}\label{IIp8:eq:weightedvolume}
 \cV=\sum_\sigma\frac{\Vol_d(P_S\cap\sigma)}{\sqrt{\det A_\sigma}}.
\end{equation}

\begin{theorem}\label{IIp8:thm:weyl}
The nonnegative self-adjoint operator $\cA_h=-\cL_h$ has compact resolvent and a simple zero eigenvalue. Counting eigenvalues with multiplicity below $\lambda$ gives
\begin{equation}\label{IIp8:eq:main-weyl}
 N_h(\lambda)\sim
 \frac{\omega_d\cV}{(2\pi)^d2^d}
 \lambda^{d/2}(\log\lambda)^d\qquad(\lambda\to\infty).
\end{equation}
The coefficient $\cV$ is independent of the reference seed and of $h$. The asymptotic is uniform when $h$ ranges over a compact subset of the positive frozen parameter space.
\end{theorem}

The theorems concern the complete finite-dimensional fibers defined above. Section~\ref{IIp8:sec:mellin} separately studies the seed Langevin generator $\Delta-\nabla V_h\cdot\nabla$ and proves an entire finite-shift Mellin evolution for that process. Section~\ref{IIp8:sec:problems} records further questions.

\section{Positive Coxeter-square fibers}\label{IIp8:sec:positive}

\subsection{The cell, its seed and its frozen functions}

Let $\Psi$ be a finite simply-laced root system of rank $R$, with simple roots $\alpha_i$, simple coroots $\alpha_i^\vee$, fundamental weights $\omega_i$ and Cartan matrix $(a_{ij})$. Normalize roots to have squared length $2$. Let $G$ be the split simply connected group, let $B_+,B_-$ be its positive and negative Borel subgroups, let $U$ be the unipotent radical of $B_+$, and let $H=B_+\cap B_-$ be the Cartan subgroup. Fix a pinning with Chevalley generators $e_i,f_i$:
\[
 x_i(t)=\exp(te_i),\qquad y_i(t)=\exp(tf_i).
\]
Choose a bipartition $I_+\sqcup I_-$ of the Dynkin tree. Let $(a_1,\ldots,a_R)$ list first $I_+$ and then $I_-$, and put
\[
 c=s_{a_1}\cdots s_{a_R},\qquad
 w=c^2,\qquad \mathbf a=(a_1,\ldots,a_R,a_1,\ldots,a_R).
\]
The choices for the target patterns are
\begin{center}
\begin{tabular}{lll}
\toprule
Target & Ambient $\Psi$ & Additional frozen variables\\
\midrule
$A_n$, $n\ge1$ & $A_{n+2}$ & Two leaves of the initial mutable path\\
$D_n$, $n\ge4$ & $D_n$ & None\\
$E_6,E_7,E_8$ & Same type & None\\
\bottomrule
\end{tabular}
\end{center}
In these ambient types the Coxeter number is at least $4$. The bipartite reduced expression for the longest Weyl group element consists of alternating color blocks \cite[formula (2.23)]{IIp8:BFZ}; its first four blocks give $\mathbf a$. Thus $\ell(w)=2R$.

Set $U^w=U\cap B_-wB_-$ and define its positive part by
\begin{equation}\label{IIp8:eq:lusztig}
 U^w_{>0}=\left\{x_{a_1}(t_1)\cdots x_{a_{2R}}(t_{2R}):t_j>0\right\}.
\end{equation}
Positive factorization gives a bijective chart with coordinates $t_1,\ldots,t_{2R}$. The word seed of \cite[Section 2]{IIp8:BFZ}, restricted from $G^{e,w}$ to $U^w$, has $R$ mutable and $R$ nonconstant frozen functions. Its principal exchange matrix, in the first Coxeter order, has entries
\begin{equation}\label{IIp8:eq:principal-dynkin}
 b_{kl}=\begin{cases}
 a_{a_ka_l},&k<l,\\
 -a_{a_ka_l},&k>l,\\
 0,&k=l.
 \end{cases}
\end{equation}
Its Cartan companion is the Cartan matrix of $\Psi$. Freezing the two leaf directions in the ambient $A_{n+2}$ seed leaves the entire $A_n$ path as principal matrix. The finite-type theorem \cite{IIp8:FZ2} then gives the target finite exchange graph.

For weights $\gamma,\delta$ in the Weyl orbit of a fundamental weight, $\Delta_{\gamma,\delta}$ denotes the generalized minor with the pinned extremal vectors. The simple Tits representative is
\[
 \bar s_i=\varphi_i\begin{pmatrix}0&-1\\1&0\end{pmatrix},
\]
where $\varphi_i:SL_2\to G$ is fixed by the pinning. Products along reduced words define the representatives used for extremal vectors. Define
\begin{equation}\label{IIp8:eq:frozenminor}
 F_i(u)=\Delta_{\omega_i,w^{-1}\omega_i}(u),\qquad 1\le i\le R.
\end{equation}
The representative for $w^{-1}$ is the product for its reversed reduced word. The negative-index variables of the BFZ seed are exactly these $F_i$; the other frozen principal minors become $1$ on $U$.

\begin{lemma}\label{IIp8:lem:rootmonomial}
Let $u=x_{a_1}(t_1)\cdots x_{a_\ell}(t_\ell)$ be a reduced factorization for $w$, and set
\[
 \beta_j=s_{a_1}\cdots s_{a_{j-1}}\alpha_{a_j}.
\]
Then
\begin{equation}\label{IIp8:eq:rootmonomial}
 F_i(u)=\prod_{j=1}^{\ell}t_j^{\langle\omega_i,\beta_j^\vee\rangle}.
\end{equation}
\end{lemma}
\begin{proof}
Induct on $\ell$. Write $w=s_av$ and $u=x_a(t)u'$, where $\ell(w)=\ell(v)+1$. For $j\ne a$, $s_a\omega_j=\omega_j$ and the fundamental highest-weight string in the $a$ direction has length zero, so $F_j^w(u)=F_j^v(u')$. For $j=a$, that string has length one, and matrix-coefficient expansion gives
\[
 F_a^w(u)=\Delta_{\omega_a,v^{-1}s_a\omega_a}(u')
 +t\Delta_{s_a\omega_a,v^{-1}s_a\omega_a}(u').
\]
The first term vanishes. Write $u'=b_-\bar v b_-'$. The highest-weight row composed with $b_-$ is a scalar multiple of itself. If $b_-'$ takes the starting weight $v^{-1}s_a\omega_a$ to a weight detected by that row after $\bar v$, the required weight is $v^{-1}\omega_a$. This raises the starting weight by $v^{-1}\alpha_a$, a positive root because $\ell(s_av)=\ell(v)+1$. The negative Borel only lowers weights, so this contribution is zero. The generalized-minor identity of \cite[Theorem 1.17]{IIp8:FZBruhat}, applied with Weyl elements $e,v^{-1}$, therefore gives
\[
 F_a^v(u')\Delta_{s_a\omega_a,v^{-1}s_a\omega_a}(u')
 =\prod_{j\ne a}(F_j^v(u'))^{-a_{ja}}.
\]
Thus
\[
 F_a^w=t\,(F_a^v)^{-1}\prod_{j\ne a}(F_j^v)^{-a_{ja}}.
\]
Collecting the fundamental-weight values into a Cartan element, this is the recursion $F^w=t^{\alpha_a^\vee}s_a(F^v)$. Iteration yields $F^w=\prod_jt_j^{\beta_j^\vee}$, which is \eqref{IIp8:eq:rootmonomial}. The pinned simple-root coefficient in the expansion is $+t$.
\end{proof}

Let $B_{ij}=\langle\omega_i,\beta_j^\vee\rangle$ and $z_j=\log t_j$. Then
\begin{equation}\label{IIp8:eq:linear-frozen}
 \log F=Bz.
\end{equation}
Every column of $B$ is nonnegative and nonzero. Its first $R$ columns are triangular with diagonal entries $1$ in the Coxeter ordering: the $j$th root is $\alpha_{a_j}$ plus a combination of earlier simple roots. Consequently $B$ has rank $R$ and $F$ takes every positive value.

\subsection{Global positive charts and logarithmic volume}

A geometric seed consists of mutable functions $x_1,\ldots,x_d$, frozen functions $f_1,\ldots,f_r$ and an integral extended matrix $\widetilde B=(b_{ik})$ with skew-symmetric principal part. Mutation at $k$ replaces $x_k$ by
\begin{equation}\label{IIp8:eq:exchange}
 x_k' x_k=\prod_{i=1}^{d+r}X_i^{[b_{ik}]_+}
 +\prod_{i=1}^{d+r}X_i^{[-b_{ik}]_+},
\end{equation}
where $(X_1,\ldots,X_{d+r})=(x_1,\ldots,x_d,f_1,\ldots,f_r)$ and $[b]_+=\max(b,0)$. The other functions are retained. The extended matrix changes by
\[
 b'_{ij}=\begin{cases}
 -b_{ij},&i=k\text{ or }j=k,\\
 b_{ij}+[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+,&i,j\ne k.
 \end{cases}
\]
In logarithmic coordinates at fixed positive frozen values, \eqref{IIp8:eq:exchange} is
\begin{equation}\label{IIp8:eq:logmutation}
 y_k'=-y_k+\log\left(e^{a\cdot y+\alpha(h)}+e^{b\cdot y+\beta(h)}\right),
 \qquad y_j'=y_j\ (j\ne k),
\end{equation}
with integral $a,b$ satisfying $a_k=b_k=0$. This is an involutive global diffeomorphism of $\R^d$ with Jacobian determinant $-1$.

\begin{proposition}\label{IIp8:prop:globalcharts}
Every seed of the ambient Coxeter-square pattern gives global positive coordinates on $U^w_{>0}$. If
\[
 \omega=\left|\bigwedge_{j=1}^{2R}d\log t_j\right|,
\]
then in every such seed
\begin{equation}\label{IIp8:eq:dlog-volume}
 \omega=\left|\bigwedge_{i=1}^R d\log F_i\wedge
                    \bigwedge_{j=1}^R d\log x_j\right|.
\end{equation}
Every finite change of logarithmic seed coordinates and its inverse are globally Lipschitz, with bounded derivatives of every positive order.
\end{proposition}
\begin{proof}
Theorems 2--3 and Remark 4.6 of \cite{IIp8:GLS} give a reachable seed $W$ whose original functions are monomials of coefficient $1$ in the $t_j$, and an inverse Chamber Ansatz expressing each $t_j$ as an integral Laurent monomial in that seed. In their notation the normalized functions in the Ansatz have form $\varphi'_{V_k}=\varphi_{W_k}/\varphi_{P(V_k)}$, with $P(V_k)$ a direct sum of projective-injective objects. The denominator is therefore a monomial in the original frozen functions. It follows that the exponent matrix $D$ for the seed and its inverse $D'$ are integral and satisfy $D'D=I_{2R}$. Hence $D\in GL_{2R}(\Z)$. This proves both the global positive chart and \eqref{IIp8:eq:dlog-volume} for $W$.

Every positive exchange and its inverse are defined on the entire positive torus, and their logarithmic Jacobians have absolute determinant $1$. This proves the chart and volume claims for every reachable seed. For the derivative assertion, write $p(\ell)=(1+e^{-\ell})^{-1}$. The gradient of the logarithm in \eqref{IIp8:eq:logmutation} is
\[
 b+p((a-b)\cdot y+\alpha-\beta)(a-b).
\]
All higher derivatives are fixed tensors multiplied by derivatives of $p$. These derivatives are polynomials in $p$ and are bounded for $0\le p\le1$. The bounds depend on the exponent vectors and the derivative order, and not on $h$. The inverse mutation has the same form. The identical calculation applies when the frozen logarithms are included among the full coordinates, since each frozen logarithm enters the two exponents linearly. The chain rule along a finite path proves the result for both full charts and fixed-frozen charts; the first-derivative bound gives global Lipschitz continuity.
\end{proof}

Fix the $R$ original frozen functions and, if desired, a subset of mutable functions from one specified seed. The resulting collection is denoted $\mathcal F$, and a positive value of it is denoted $h$. Subsequent mutations take place only in the remaining directions. In the models of the introduction these are exactly the target ADE directions. Their common level set $M_h$ is nonempty and is $\R^d$ in the remaining seed logarithms. Equation~\eqref{IIp8:eq:dlog-volume} defines its common conditional density $\Omega_h=|dy|$.

\subsection{The conditional probability and its confinement}

Let $\chi_i:U\to\R$ be the additive character specified by $\chi_i(x_j(t))=\delta_{ij}t$, and put $\chi=\sum_i\chi_i$. Thus
\begin{equation}\label{IIp8:eq:character}
 \chi(u)=\sum_{j=1}^{2R}t_j=\sum_{j=1}^{2R}e^{z_j}.
\end{equation}

\begin{lemma}\label{IIp8:lem:proper}
For each positive $h$, in every target seed chart there are $\delta_h>0$ and $C_h<\infty$ such that
\begin{equation}\label{IIp8:eq:proper}
 V_h(y)=\chi(u(y,h))\ge\exp(\delta_h|y|-C_h).
\end{equation}
Consequently $0<Z_h=\int e^{-V_h}\Omega_h<\infty$, and $\nu_h$ has every linear exponential moment in that chart.
\end{lemma}
\begin{proof}
First fix only $F=e^f$. The corresponding logarithmic set is $L_f=\{z:Bz=f\}$. Since $a=B^T\mathbf1$ has all entries positive, a nonzero $v\in\ker B$ cannot have all entries nonpositive: otherwise $a\cdot v<0$, contradicting $a\cdot v=0$. Compactness of the unit sphere in $\ker B$ gives
\[
 \delta_B=\min_{|v|=1,\ Bv=0}\max_jv_j>0.
\]
Choose $z_0\in L_f$. For $z=z_0+rv$ with $r\ge0$ and $|v|=1$ in $\ker B$, \eqref{IIp8:eq:character} gives
\[
 \chi(z)\ge\exp(\delta_Br-\norm{z_0}_\infty).
\]
The full logarithmic map from $z$ to any ambient seed is globally bi-Lipschitz by Proposition~\ref{IIp8:prop:globalcharts}. On a fiber of the additional frozen coordinates, choose the point corresponding to remaining coordinates $y=0$. Its distance in the full seed logarithms from the point $y$ equals $|y|$. The Lipschitz bound in the forward direction therefore gives $|z(y)-z(0)|\ge c|y|$. Applying the preceding estimate proves \eqref{IIp8:eq:proper}. Integrating $e^{-\exp(\delta_h|y|-C_h)+p|y|}$ proves the assertions for every finite $p$.
\end{proof}

The probability $\nu_h$ is the conditional law of the classical gamma exit family. Indeed, choose a strictly dominant vector $\mu$, so that $\nu_i=\langle\alpha_i^\vee,\mu\rangle>0$ for every $i$, and take independent variables
\[
 t_j\sim\operatorname{Gamma}(\langle\beta_j^\vee,\mu\rangle,1).
\]
Extend $\mathbf a$ to the bipartite reduced word of the longest element $w_0$. In the notation of \cite[Theorems 2.12 and 2.16]{IIp8:Chhaibi}, the lower-unipotent Brownian exit is $N_\infty$, and $\Theta(g)=[g\bar w_0]_-$, where $[\cdot]_-$ denotes the lower-unipotent factor in Gauss decomposition. The theorem identifies the independent gamma variables as the positive factorization coordinates of $\Theta^{-1}(N_\infty)$. Retaining its first $2R$ factors defines the measure $\Gamma_\mu^w$ on $U^w_{>0}$. With $\Psi^+$ the positive roots and $\Psi^-=-\Psi^+$, the prefix root set is
\[
 \Inv(w)=\Psi^+\cap w\Psi^-=\{\beta\in\Psi^+:w^{-1}\beta<0\}.
\]
The product density and Lemma~\ref{IIp8:lem:rootmonomial} give
\begin{equation}\label{IIp8:eq:gamma-density}
 \frac{d\Gamma_\mu^w}{d\omega}(u)
 =\frac{\exp(\nu\cdot\log F(u)-\chi(u))}
 {\prod_{\beta\in\Inv(w)}\Gamma(\langle\beta^\vee,\mu\rangle)}.
\end{equation}
Disintegrating \eqref{IIp8:eq:gamma-density} in the coordinates \eqref{IIp8:eq:dlog-volume} gives $\nu_h$ on each complete frozen fiber. Lemma~\ref{IIp8:lem:proper} provides a normalized version at every positive $h$. Its formula is independent of $\mu$. In the original linear fiber the coarea factor is constant; after additional freezing the conditional density is the remaining seed logarithmic density.

\subsection{Positive Laurent expressions for the actual characters}

We record the frozen-basis calculation needed to connect the characters to the original functions.

\begin{lemma}[Frozen change of basis]\label{IIp8:lem:rebasing}
Let a seed have extended matrix $\binom{B_0}{C_0}$ and frozen functions $f_1,\ldots,f_r$. For $M\in GL_r(\Z)$ replace them by $\widetilde f_j=\prod_lf_l^{M_{lj}}$ and replace the frozen block by $M^{-1}C_0$, retaining the mutable functions. Along the same labelled mutation path, corresponding mutable functions differ by a Laurent monomial in the original frozen functions.
\end{lemma}
\begin{proof}
For a mutable direction $k$ define
\[
 \widehat y_k=\prod_i x_i^{b_{ik}}\prod_l f_l^{c_{lk}}.
\]
The two initial patterns have the same $\widehat y_k$. Write the exchange relation as $x'_k=x_k^{-1}M_{k,-}(1+\widehat y_k)$, where $M_{k,-}$ is the monomial formed from the negative entries of the extended column. Suppose inductively that the mutable ratios are frozen monomials and the hatted functions coincide. The principal matrices remain the same. The ratio of the two $M_{k,-}$ is then a frozen monomial, so the new ratio $\widetilde x'_k/x'_k$ is one as well. Direct substitution in the exchange and matrix mutation gives
\[
 \widehat y'_k=\widehat y_k^{-1},\qquad
 \widehat y'_j=\widehat y_j\widehat y_k^{[b_{kj}]_+}(1+\widehat y_k)^{-b_{kj}}\quad(j\ne k).
\]
Thus the hatted functions continue to coincide, completing the induction.
\end{proof}

\begin{proposition}\label{IIp8:prop:positive-laurent}
Each $\chi_i$ is a frozen Laurent monomial times a reachable cluster variable of the original Coxeter-square pattern. In every target seed it follows that
\begin{equation}\label{IIp8:eq:positive-V}
 V_h(y)=\sum_{q\in S}c_q(h)e^{q\cdot y},\qquad
 S\subset\Z^d\text{ finite},\quad c_q(h)>0,
 \quad0\in\operatorname{int}\conv S.
\end{equation}
The set $S$ is independent of positive $h$.
\end{proposition}
\begin{proof}
We specify the function correspondence in \cite{IIp8:BR}. Reverse the physical word and parameters:
\[
 i_k=a_{2R+1-k},\qquad s_k=t_{2R+1-k},\qquad
 \mathbf i=(b_1,\ldots,b_R,b_1,\ldots,b_R).
\]
For a highest-weight representation with normalized highest row $\ell_\lambda$, put $f_v(g)=\ell_\lambda(gv)$. At the classical parameter $q=1$, the action in \cite[Section 6.1]{IIp8:BR} satisfies $E_jf_v=f_{e_jv}$. Writing $\varepsilon(f)=f(1)$, its formula (6.12) becomes the finite Taylor expansion
\begin{align}
 \Psi_{\mathbf i}(f)(s)
 &=\sum_{n_1,\ldots,n_{2R}\ge0}
 \frac{\varepsilon(E_{i_{2R}}^{n_{2R}}\cdots E_{i_1}^{n_1}f)}
 {n_1!\cdots n_{2R}!}s_1^{n_1}\cdots s_{2R}^{n_{2R}}\nonumber\\
 &=f(x_{i_{2R}}(s_{2R})\cdots x_{i_1}(s_1))=f(u).\label{IIp8:eq:feigin-actual}
\end{align}
For the pinned extremal vector $v_{w\lambda}$, the denominator $f_{v_\lambda}(u)$ is $1$. Thus the functions in formula (6.14) of \cite{IIp8:BR} are the original minors
\begin{equation}\label{IIp8:eq:hatminor}
 \widehat X_k(u)=\Delta_{\omega_{i_k},s_{i_1}\cdots s_{i_k}\omega_{i_k}}(u).
\end{equation}
To compare with the physical BFZ numbering, set $j=2R+1-k$ and let $p(j)$ be the previous occurrence of $a_j$, using the negative index $-a_j$ if there is none. The reflections between $p(j)$ and $j$ fix $\omega_{a_j}$, and \eqref{IIp8:eq:hatminor} is the BFZ variable $\Delta(p(j);\mathbf a)$. These are also the original $\varphi_{V_k}$ in \cite[Section 9.3]{IIp8:GLS}. In particular, the last $R$ indices in the reversed word give $\widehat X_{R+k}=F_{b_k}$.

In this ordering the extended matrix from \cite[formula (4.7)]{IIp8:BR} is $\binom{B_0}{C_0}$ with
\[
 (B_0)_{pk}=\begin{cases}-a_{b_pb_k},&p<k,\\0,&p=k,\\a_{b_pb_k},&p>k,\end{cases}
 \qquad (C_0)_{pk}=\delta_{pk}+\mathbf1_{p<k}a_{b_pb_k}.
\]
Let $\widehat\Sigma_{\mathbf i}$ denote the seed consisting of the minors \eqref{IIp8:eq:hatminor} and this extended matrix. The same matrix entries follow from the horizontal and interlacing edges of the BFZ word seed. The matrix $C_0$ is integral upper triangular with diagonal $1$. The operation $\rho_{\mathbf i}^+$ in \cite[formula (4.15)]{IIp8:BR} retains the mutable functions and changes the frozen functions to
\[
 \widetilde F_k=F_{b_k}\prod_{p<k}F_{b_p}^{a_{b_pb_k}},
\]
with frozen matrix $I$. Denote this rebased seed by $\widehat\Sigma_{\mathbf i}^+$. Define $\Sigma_{\mathbf i}^-$ by applying the inverse path $\mu_1\cdots\mu_R$ to $\widehat\Sigma_{\mathbf i}^+$, with the rightmost mutation applied first. Lemma 7.7 of \cite{IIp8:BR} identifies it with the monomial seed used there, and gives
\[
 \widehat\Sigma_{\mathbf i}^+=\mu_R\cdots\mu_1(\Sigma_{\mathbf i}^-).
\]
Lemma 7.1 identifies the variable obtained from $\Sigma_{\mathbf i}^-$ by the $k$th mutation as
\[
 s_k+s_{R+k}=\chi_{b_k}(u).
\]
The right equality follows from additivity and the two occurrences of $b_k$. Hence $\chi_{b_k}$ is reached from the rebased hat seed by reversing the displayed path and making this mutation. Lemma~\ref{IIp8:lem:rebasing} transfers it to a frozen Laurent monomial times a variable in the original pattern. Equations~\eqref{IIp8:eq:feigin-actual}--\eqref{IIp8:eq:hatminor} fix the correspondence as actual functions on $U$.

Laurent positivity for skew-symmetric cluster algebras of geometric type \cite[Theorem 1.1]{IIp8:LS} gives a Laurent expansion with nonnegative integral coefficients in the mutable and frozen variables. Multiplication by a frozen Laurent monomial retains this property. Specialize all frozen values, including any additional frozen directions, to positive numbers and sum the characters. Combining equal exponents gives \eqref{IIp8:eq:positive-V} with positive coefficients. No coefficient can vanish for positive $h$, so the support is fixed. If $0$ were not in the interior of $\conv S$, separation would give a nonzero $v$ such that $q\cdot v\le0$ for every $q\in S$. Then $V_h(tv)$ would remain bounded for $t\ge0$, contradicting Lemma~\ref{IIp8:lem:proper}. This proves the interior assertion.
\end{proof}

In particular, $V_h$ is strictly convex in every seed chart. Indeed, for $\xi\ne0$,
\[
 \xi^TD^2V_h(y)\xi=\sum_{q\in S}c_q(h)e^{q\cdot y}(q\cdot\xi)^2>0,
\]
because $S$ spans $\R^d$.

\section{The diffusion over all exchange edges}\label{IIp8:sec:all-edge}

\subsection{An intrinsic tensor}

Fix $h$ and the finite unlabelled exchange graph of the target pattern. Each vertex is a cluster as a set of actual functions, and every undirected exchange edge is counted once. At one endpoint $s$ of $e$, in exchange direction $k$, choose $X_e=\partial_{y_{s,k}}$. On the opposite endpoint, \eqref{IIp8:eq:logmutation} gives $\partial_{y'_{s,k}}=-\partial_{y_{s,k}}$ when the common coordinates are fixed. Consequently $X_e\otimes X_e$, $X_e^2$ and $(X_ef)(X_eg)$ are independent of the chosen endpoint. A permutation of coordinates only relabels this construction.

The logarithmic coordinate field has divergence zero relative to $\Omega_h$ in its defining chart. Divergence relative to a density is coordinate invariant, hence
\begin{equation}\label{IIp8:eq:div-zero}
 \diver_{\Omega_h}X_e=0.
\end{equation}
Thus $A_h$ from \eqref{IIp8:eq:main-defs} is a well-defined positive contravariant tensor. In a fixed reference seed, if $T_s$ maps its coordinates to those at $s$ and $e_k$ is the $k$th standard coordinate vector, then
\begin{equation}\label{IIp8:eq:field-transform}
 X_e(y)=(DT_s(y))^{-1}e_k
 =D(T_s^{-1})(T_s(y))e_k.
\end{equation}
Proposition~\ref{IIp8:prop:globalcharts} and the chain rule show that these coefficients, and all their derivatives, are bounded. The number of edges is finite, and the $d$ edges incident to the reference seed contribute precisely the coordinate basis. Therefore
\begin{equation}\label{IIp8:eq:elliptic}
 I\le A_h(y)\le C I
\end{equation}
globally. The constant and derivative bounds can be chosen independently of positive $h$. In particular, the metric $A_h^{-1}$ is complete: its lengths lie between $C^{-1/2}$ times Euclidean length and Euclidean length.

By \eqref{IIp8:eq:div-zero}, integration by parts identifies the differential expression
\begin{equation}\label{IIp8:eq:divgen}
 \cL_hf=e^{V_h}\diver_{\Omega_h}(e^{-V_h}A_h(df))
 =\sum_{e\in E}\bigl(X_e^2f-(X_eV_h)X_ef\bigr).
\end{equation}
The invariant density is defined against $\Omega_h$; the Riemannian volume of $A_h^{-1}$ is $(\det A_h)^{-1/2}\Omega_h$.

\subsection{A rank-two tensor}

The construction of $A_h$ uses only the positive cluster atlas. For a concrete calculation, consider the coefficient-free $A_2$ atlas
\[
 x_1=x,\quad x_2=y,\quad x_3=\frac{1+y}{x},\quad
 x_4=\frac{1+x+y}{xy},\quad x_5=\frac{1+x}{y},
\]
whose five clusters are the consecutive pairs, cyclically. This example illustrates the tensor itself. Put $u=\log x$, $v=\log y$, $S=1+x+y$, $\alpha=x/(1+x)$ and $\beta=y/(1+y)$. Up to signs the five exchange-edge fields in the $(u,v)$ chart are
\begin{equation}\label{IIp8:eq:A2-fields}
 e_1,\qquad e_2,\qquad
 \binom{\beta}{1},\qquad
 \binom{(1+x)/S}{-(1+y)/S},\qquad
 \binom{1}{\alpha}.
\end{equation}
For the third field, keeping $x_3$ fixed gives $-du+\beta\,dv=0$, and its displayed normalization has $dv=1$. For the fourth, keeping $x_4$ fixed gives $(1+y)du+(1+x)dv=0$; the displayed vector differentiates $\log x_3$ to $-1$. For the fifth, keeping $x_5$ fixed gives $\alpha\,du-dv=0$, with $du=1$. The other two are the reference seed fields. These calculations give every entry of the tensor by summing the five outer products in \eqref{IIp8:eq:A2-fields}.

At $x=y=1$ this sum is
\[
 A(0,0)=\begin{pmatrix}97/36&5/9\\5/9&97/36\end{pmatrix},
 \qquad \det A(0,0)=1001/144.
\]
Along $(u,v)=r(u_0,v_0)$ with $u_0>v_0>0$, $\alpha,\beta\to1$, $(1+x)/S\to1$ and $(1+y)/S\to0$. Hence
\[
 A(r u_0,r v_0)\longrightarrow
 \begin{pmatrix}4&2\\2&3\end{pmatrix},\qquad \det A_\infty=8.
\]
Thus even this smallest pentagonal exchange graph yields a variable principal tensor in its seed coordinates.

\subsection{The closed form and every initial point}

\begin{proposition}\label{IIp8:prop:conservative}
The form in Theorem~\ref{IIp8:thm:diffusion} is closable and its closed form defines a conservative symmetric Markov semigroup. The Stratonovich equation
\begin{equation}\label{IIp8:eq:SDEall}
 dY_t=\sqrt2\sum_{e\in E}X_e(Y_t)\circ d\beta_t^e
       -\sum_{e\in E}(X_eV_h)(Y_t)X_e(Y_t)\,dt
\end{equation}
has a unique global strong solution from every point of $M_h$, and its semigroup is this form semigroup. Here the $\beta^e$ are independent standard real Brownian motions.
\end{proposition}
\begin{proof}
Use a global seed chart. The density $Z_h^{-1}e^{-V_h}$ is smooth and strictly positive. If $f_n\to0$ in $L^2(\nu_h)$ and their gradients are Cauchy in the energy norm, then on each compact set both the density and $A_h$ are bounded above and below by positive constants. Distributional integration by parts on that compact set shows that the limiting gradient is zero. Exhausting $\R^d$ proves closability. The chain rule for normal contractions gives the Markov property; the closure is regular and strongly local. The representation theorem for closed symmetric forms yields its self-adjoint semigroup, denoted $P_t$ \cite{IIp8:FOT}.

Let $\eta_R$ be a smooth cutoff equal to $1$ on the radius-$R$ ball, supported in the radius-$2R$ ball, with $|\nabla\eta_R|\le C_0/R$. Since $\nu_h$ is a probability, \eqref{IIp8:eq:elliptic} gives
\[
 \norm{\eta_R-1}_{L^2(\nu_h)}\longrightarrow0,
 \qquad \cE_h(\eta_R,\eta_R)\le CC_0^2/R^2\longrightarrow0.
\]
The cutoffs are Cauchy in the form norm. Thus $1$ belongs to its domain and has zero energy. Cauchy--Schwarz gives $\cE_h(1,f)=0$ for every form-domain $f$, so $1$ belongs to the operator domain with $\cA_h1=0$. Therefore $P_t1=1$ in $L^2(\nu_h)$.

Smooth local coefficients in \eqref{IIp8:eq:SDEall} give a unique maximal local strong solution with lifetime $\zeta$. On each bounded ball, the process killed on leaving the ball has the Dirichlet heat semigroup for the restriction of the form. Exhaustion by these balls identifies its minimal semigroup with the preceding form semigroup. This follows either from the monotone limit of the killed kernels or the corresponding increasing-domain form limit. Local elliptic regularity gives an absolutely continuous transition measure at every positive time before explosion.

Put $u_t(y)=\PP_y(\zeta\le t)$. Conservativity of the form semigroup gives $u_t=0$ for $\nu_h$-almost every point, hence for Lebesgue-almost every point. The Markov property and the absolute continuity just established imply, for every $y$,
\[
 u_t(y)=u_{t/2}(y)
 +\E_y[\mathbf1_{\{\zeta>t/2\}}u_{t/2}(Y_{t/2})]
 =u_{t/2}(y).
\]
Iteration gives $u_t(y)=u_{t/2^n}(y)$. Local existence at $y$ implies that the last expression tends to zero as $n\to\infty$. Hence the lifetime is infinite at every point. Pathwise uniqueness for the local equation now gives global strong uniqueness and the asserted semigroup identification.
\end{proof}

\begin{proposition}\label{IIp8:prop:unique}
The measure $\nu_h$ is the unique invariant probability, and
\begin{equation}\label{IIp8:eq:mixing}
 P_tf\longrightarrow\int f\,d\nu_h\quad\hbox{in }L^2(\nu_h)
 \qquad(t\to\infty).
\end{equation}
\end{proposition}
\begin{proof}
The form is symmetric, so $P_t$ is reversible. If a form-domain function has zero energy, \eqref{IIp8:eq:elliptic} forces all its weak derivatives to vanish. The chart is connected, so the function is constant. The spectral theorem for $\cA_h$ then gives \eqref{IIp8:eq:mixing}: $e^{-t\lambda}$ tends to zero for every positive spectral value and equals one at zero.

Let $\pi$ be any invariant probability. Absolute continuity of the positive-time transition measures implies $\pi=g\nu_h$ for some $g\ge0$ in $L^1(\nu_h)$ with integral $1$. Symmetry and invariance give $P_tg=g$ in $L^1$. The bounded increasing concave function $\phi(r)=r/(1+r)$ satisfies Jensen's inequality
\[
 P_t\phi(g)\le\phi(P_tg)=\phi(g).
\]
The two sides have equal integral, so equality holds almost everywhere. Since $\phi(g)\in L^2$, \eqref{IIp8:eq:mixing} makes it constant. Strict monotonicity of $\phi$ makes $g$ constant, and its integral gives $g=1$.
\end{proof}

\section{An explicit spectral gap}\label{IIp8:sec:gap}

We prove a quantitative inequality for a general positive exponential potential. It applies directly to \eqref{IIp8:eq:positive-V} in the actual seed coordinates.

\begin{proposition}\label{IIp8:prop:gap}
Let $V(y)=\sum_{q\in S}c_qe^{q\cdot y}$, with $c_q>0$ and $0\in\operatorname{int}\conv S\subset\R^d$. Choose
\[
 0<\delta\le\min\left(1,\min_{|v|=1}\max_{q\in S}q\cdot v\right),
\]
and define
\begin{align}
 C_0&=\max(0,-\log\min_qc_q),& V_0&=\sum_qc_q,\nonumber\\
 A_0&=V_0+d+4,&
 R_0&=\max\left(1,\frac2\delta\left[C_0+\log\frac{2A_0}\delta\right]\right),\nonumber\\
 b_0&=d+V_0+2,& C_P&=1+\frac{4b_0R_0^2}{\pi^2}.\label{IIp8:eq:CP}
\end{align}
For $\nu=Z^{-1}e^{-V}dy$,
\begin{equation}\label{IIp8:eq:poincare}
 \Var_\nu(f)\le C_P\int|\nabla f|^2\,d\nu.
\end{equation}
\end{proposition}
\begin{proof}
We have $V(y)\ge e^{\delta|y|-C_0}$. Convexity gives $y\cdot\nabla V(y)\ge V(y)-V_0$. Put $r=|y|$, $\rho=\sqrt{1+r^2}$, $W=e^\rho$ and $L_0=\Delta-\nabla V\cdot\nabla$. Direct differentiation yields
\begin{align*}
 \frac{L_0W}{W}
 &=\frac{r^2}{\rho^2}+\frac d\rho-\frac{r^2}{\rho^3}
   -\frac{y\cdot\nabla V}{\rho}\\
 &\le1+\frac{d+V_0-V}{\rho}.
\end{align*}
For $r\ge R_0$,
\[
 e^{\delta r-C_0}
 =e^{\delta r/2}e^{\delta r/2-C_0}
 \ge\frac{\delta r}{2}\frac{2A_0}{\delta}
 =A_0r\ge V_0+d+2\rho.
\]
The last inequality uses $r\ge1$ and $\rho\le r+1$. On the whole space the preceding formula also gives $L_0W/W\le1+d+V_0$. Consequently
\begin{equation}\label{IIp8:eq:lyapunov-ratio}
 -\frac{L_0W}{W}\ge1-b_0\mathbf1_{B_{R_0}}.
\end{equation}
For compactly supported smooth $g$, integration by parts and completion of a square give
\begin{align}
 \int-\frac{L_0W}{W}g^2\,d\nu
 &=\int|\nabla g|^2\,d\nu
  -\int|\nabla g-g\nabla\log W|^2\,d\nu\nonumber\\
 &\le\int|\nabla g|^2\,d\nu.\label{IIp8:eq:completed-square}
\end{align}
This is the Lyapunov estimate used in \cite{IIp8:BBCG}, with its constants displayed here.

On the convex ball $B_{R_0}$, the weight $e^{-V}$ is log concave. The weighted Poincar\'e inequality \cite[Theorem 1.1, $p=2$]{IIp8:FNT} gives
\begin{equation}\label{IIp8:eq:local-poincare}
 \int_{B_{R_0}}(f-\nu_{B_{R_0}}f)^2\,d\nu
 \le\frac{4R_0^2}{\pi^2}\int_{B_{R_0}}|\nabla f|^2\,d\nu,
\end{equation}
where $\nu_{B_{R_0}}f=\nu(B_{R_0})^{-1}\int_{B_{R_0}}f\,d\nu$. Apply \eqref{IIp8:eq:lyapunov-ratio}--\eqref{IIp8:eq:completed-square} to $g=f-\nu_{B_{R_0}}f$. For $f\in C_c^\infty$, multiply $g$ first by cutoffs equal to one on the ball. The resulting energy tends to the energy of $f$, since $\nu$ is finite and the cutoff gradients tend uniformly to zero. The integrand on the left of \eqref{IIp8:eq:completed-square} has a fixed lower bound times $g^2$, so Fatou's lemma gives the same inequality for this $g$. Therefore
\begin{align*}
 \Var_\nu(f)&\le\int g^2\,d\nu\\
 &\le\int|\nabla f|^2\,d\nu+b_0\int_{B_{R_0}}g^2\,d\nu\\
 &\le\left(1+\frac{4b_0R_0^2}{\pi^2}\right)\int|\nabla f|^2\,d\nu.
\end{align*}
Density in the closed form norm extends the estimate to its domain.
\end{proof}

Writing $\nu_hf=\int f\,d\nu_h$, the inequality $A_h\ge I$ and Proposition~\ref{IIp8:prop:gap} give
\begin{equation}\label{IIp8:eq:all-gap}
 \Var_{\nu_h}(f)\le C_P(h)\cE_h(f,f),\qquad
 \norm{P_tf-\nu_hf}_2\le e^{-t/C_P(h)}\norm{f-\nu_hf}_2.
\end{equation}
For positive frozen parameters in a compact set, the finitely many coefficients $c_q(h)$ have common positive lower and finite upper bounds. The constant $C_P(h)$ is therefore uniformly bounded on that set. Together with Section~\ref{IIp8:sec:all-edge}, this proves Theorem~\ref{IIp8:thm:diffusion}.

\section{Tropical limits of the diffusion tensor}\label{IIp8:sec:tropical}

Fix a reference seed. In \eqref{IIp8:eq:logmutation}, replace the logarithm of the sum by its homogeneous maximum:
\begin{equation}\label{IIp8:eq:tropical-mut}
 \tau_k(z)_j=z_j\ (j\ne k),\qquad
 \tau_k(z)_k=-z_k+\max(a\cdot z,b\cdot z).
\end{equation}
This map is involutive. On each linear piece its matrix is integral with determinant $-1$. If $a=b$, it is linear on the whole space. For real $u,v,\alpha,\beta$,
\[
 \left|\log(e^{u+\alpha}+e^{v+\beta})-\max(u,v)\right|
 \le\max(|\alpha|,|\beta|)+\log2.
\]
Since each tropical mutation is Lipschitz, induction along a finite path gives
\begin{equation}\label{IIp8:eq:tropical-bounded}
 \sup_y|T_s(y)-\tau_s(y)|<\infty,
\end{equation}
where $T_s$ is the actual logarithmic coordinate change and $\tau_s$ its tropical composition. The bound is uniform on positive compact sets of $h$. Each $\tau_s$ is a piecewise $GL_d(\Z)$ homogeneous homeomorphism, with inverse given by the reversed path.

\begin{proposition}\label{IIp8:prop:tensorlimits}
There is a finite rational fan such that, in the interior of every full-dimensional cone $\sigma$,
\begin{equation}\label{IIp8:eq:jacobianlimit}
 DT_s(rz)\longrightarrow M_{s,\sigma}=D\tau_s|_\sigma\in GL_d(\Z)
\end{equation}
locally uniformly, for all chosen edge-endpoint seeds $s$. Consequently
\begin{equation}\label{IIp8:eq:Alimit}
 A_h(rz)\longrightarrow A_\sigma
 =\sum_{e\in E}v_{e,\sigma}v_{e,\sigma}^T,
 \qquad v_{e,\sigma}=M_{s(e),\sigma}^{-1}e_{k(e)}\in\Z^d.
\end{equation}
The limits are positive definite integral matrices independent of $h$, and convergence is uniform when $h$ ranges over a positive compact set.
\end{proposition}
\begin{proof}
Choose one finite mutation path to the selected endpoint of each edge, and include all prefixes of these paths. Refine the linear cones after every step by the comparison hyperplanes of the next maximum. A finite number of finite refinements gives a finite rational fan. Add the coordinate hyperplanes if needed so that the origin lies in its walls.

Consider a prefix that is linear with matrix $M\in GL_d(\Z)$ on a full-dimensional cone. The next comparison is $(a-b)Mz$. If $a\ne b$, it cannot vanish identically on that cone, since $M$ is invertible. Refinement therefore separates its sign by a genuine hyperplane. If $a=b$, the derivative of the logarithmic sum is exactly $a$, independent of its additive constants. This treats every possible persistent tie.

On a compact subset of a full-dimensional refined cone, every nonzero comparison has absolute value at least some $\gamma>0$. By \eqref{IIp8:eq:tropical-bounded}, its actual exponent difference at $rz$ is $r$ times the comparison plus a uniformly bounded error. The logistic weight in the derivative therefore tends to the appropriate value $0$ or $1$ at rate $O(e^{-r\gamma})$. Applying the chain rule successively along the path proves \eqref{IIp8:eq:jacobianlimit}, with uniform convergence on that compact set. The bounded errors are uniform for $h$ in a positive compact set. Formula~\eqref{IIp8:eq:field-transform} gives \eqref{IIp8:eq:Alimit}. The reference seed edges contribute $I$, so $A_\sigma\ge I$ and $\det A_\sigma$ is a positive integer.
\end{proof}

\section{Exponential confinement and the spectral asymptotic}\label{IIp8:sec:spectral}

\subsection{The ground-state potential}

Consider temporarily any smooth symmetric matrix $A$ with
\[
 a_0I\le A(y)\le a_1I,\qquad \sup_y|\diver A(y)|=D_0<\infty,
\]
where $(\diver A)_j=\sum_i\partial_iA_{ij}$. Let $V=\sum_{q\in S}c_qe^{q\cdot y}$ satisfy the hypotheses of Proposition~\ref{IIp8:prop:gap}. Put
\[
 \delta=\min_{|v|=1}\max_{q\in S}q\cdot v>0,
 \quad Q=\max_{q\in S}|q|,
 \quad c_- =\min_qc_q,
 \quad C_+=\sum_qc_q.
\]
Then
\begin{equation}\label{IIp8:eq:V-envelope}
 \delta|y|\le H_S(y)\le Q|y|,\qquad
 c_-e^{H_S(y)}\le V(y)\le C_+e^{H_S(y)}.
\end{equation}

\begin{lemma}\label{IIp8:lem:gradient}
Outside a fixed ball,
\begin{equation}\label{IIp8:eq:gradient-growth}
 |\nabla V|\ge\frac\delta4 V.
\end{equation}
Everywhere, $|\nabla V|\le QV$, $D^2V\ge0$ and $\Delta V\le Q^2V$.
\end{lemma}
\begin{proof}
Write $y=rv$, $|v|=1$. Divide the exponents into $q\cdot v\ge\delta/2$ and $q\cdot v<\delta/2$, and let $V_{\rm low}$ be the sum in the second group. Then
\[
 V_{\rm low}(rv)\le C_+e^{\delta r/2},\qquad
 \partial_rV(rv)\ge\frac\delta2V-(Q+\delta/2)V_{\rm low}.
\]
By \eqref{IIp8:eq:V-envelope}, $V_{\rm low}/V\le(C_+/c_-)e^{-\delta r/2}$. Thus \eqref{IIp8:eq:gradient-growth} holds as soon as
\[
 r\ge\max\left(0,\frac2\delta\log\frac{4(Q+\delta/2)C_+}{\delta c_-}\right).
\]
The remaining estimates follow by differentiating the finite exponential sum and using $|q|\le Q$.
\end{proof}

Let $L_A=e^V\diver(e^{-V}A\nabla)$ with its closed-form realization. The unitary multiplication $\mathcal U f=Z^{-1/2}e^{-V/2}f$ maps $L^2(Z^{-1}e^{-V}dy)$ to $L^2(dy)$. Expansion on $C_c^\infty$ gives
\begin{equation}\label{IIp8:eq:groundstate}
 \mathcal U(-L_A)\mathcal U^{-1}=-\diver(A\nabla)+W_A,
 \qquad W_A=\tfrac14\nabla V^TA\nabla V-\tfrac12\diver(A\nabla V).
\end{equation}
For completeness, write $f=e^{V/2}u$; then $\nabla f=e^{V/2}(\nabla u+u\nabla V/2)$. Substitute this into $e^V\diver(e^{-V}A\nabla f)$. The two terms in $\nabla u\cdot A\nabla V$ cancel by symmetry of $A$, leaving \eqref{IIp8:eq:groundstate}. The constant $Z^{1/2}$ in $\mathcal U^{-1}$ cancels.

The second term satisfies
\begin{equation}\label{IIp8:eq:divAV}
 |\diver(A\nabla V)|
 \le|\diver A|\,|\nabla V|+|\tr(AD^2V)|
 \le(D_0Q+a_1Q^2)V.
\end{equation}
Here $D^2V\ge0$ gives $0\le\tr(AD^2V)\le a_1\Delta V$. Set $K_1=(D_0Q+a_1Q^2)/2$. Lemma~\ref{IIp8:lem:gradient} gives, outside a ball,
\[
 W_A\ge\frac{a_0\delta^2}{64}V^2-K_1V.
\]
For $V\ge128K_1/(a_0\delta^2)$ this is at least $a_0\delta^2V^2/128$. The upper bound follows from $W_A\le a_1Q^2V^2/4+K_1V$. Using \eqref{IIp8:eq:V-envelope} and increasing a constant on the remaining compact ball yields
\begin{equation}\label{IIp8:eq:W-envelope}
 a e^{2H_S(y)}-K\le W_A(y)\le b e^{2H_S(y)}+K
\end{equation}
for some $a,b>0$ and $K\ge0$. These constants can be chosen uniformly when the positive coefficients range over a compact set and the displayed bounds for $A$ are uniform.

The Schr\"odinger form in \eqref{IIp8:eq:groundstate} has domain
\begin{equation}\label{IIp8:eq:formdomain}
 H^1(\R^d)\cap L^2((W_A+K+1)dy).
\end{equation}
Indeed its shifted form norm is equivalent to the integral of $|\nabla u|^2+(W_A+K+1)|u|^2$. Spatial cutoff makes the tail of this integral small, and on a fixed compact set ordinary mollification approximates in this norm because the coefficients and weight are bounded there. Thus $C_c^\infty$ is a form core. Multiplication by $e^{-V/2}$ maps $C_c^\infty$ onto itself, so the two closed forms in \eqref{IIp8:eq:groundstate} agree under $\mathcal U$.

Since $W_A(y)\to\infty$, the form unit ball is precompact in $L^2$: on a large ball use the Rellich theorem, and outside use
\[
 \int_{|y|>R}|u|^2dy
 \le\bigl(\inf_{|y|>R}(W_A+K+1)\bigr)^{-1}
       \int(W_A+K+1)|u|^2dy.
\]
This proves compact resolvent. Applied to $A_h$, the constant-function argument of Section~\ref{IIp8:sec:all-edge} gives a simple zero eigenvalue, whose normalized image under $\mathcal U$ is $Z_h^{-1/2}e^{-V_h/2}$.

\subsection{A two-scale fixed-domain lemma}

For a self-adjoint operator $K$ with compact resolvent, write $N_K(E)$ for its eigenvalue count below $E$, including multiplicity. We use the classical fixed-domain Weyl law: for a bounded Lipschitz polytope $Q$ and a constant positive matrix $G$,
\begin{equation}\label{IIp8:eq:fixedWeyl}
 N_{-\diver(G\nabla),\,B,\,Q}(E)
 \sim\frac{\omega_d}{(2\pi)^d}
       \frac{\Vol_d(Q)}{\sqrt{\det G}}E^{d/2},
 \qquad B=D,N.
\end{equation}
Here $D$ and $N$ denote the Dirichlet and Neumann form domains $H_0^1(Q)$ and $H^1(Q)$. The linear substitution $y=G^{1/2}z$ reduces this statement to the Laplacian on the fixed polytope $G^{-1/2}Q$. The Laplacian statements follow, for example, from \cite[Corollaries 1.6 and 1.9]{IIp8:NS}; in dimension one they follow from the interval eigenvalues.

\begin{lemma}\label{IIp8:lem:twoscale}
Let $P$ be a fixed bounded convex polytope with nonempty interior. Suppose $A_r(z)=A(rz)$ obeys common bounds $a_0I\le A_r\le a_1I$ and converges locally uniformly, in the full-dimensional cones of a finite fan, to constant matrices $A_\sigma$. Let $K_{r,B}$ be the operator on $P$ for the form $\int_P\nabla u^TA_r\nabla u\,dz$, with $B=D$ or $N$. Then along every joint limit $r\to\infty$, $E\to\infty$,
\begin{equation}\label{IIp8:eq:twoscale}
 \frac{N_{K_{r,B}}(E)}{E^{d/2}}
 \longrightarrow c_d\int_P(\det A_\infty(z))^{-1/2}\,dz,
 \qquad c_d=\frac{\omega_d}{(2\pi)^d},
\end{equation}
where $A_\infty=A_\sigma$ on cone interiors and is assigned any value on their walls.
\end{lemma}
\begin{proof}
Take a finite set of hyperplanes $\ell_j(z)=0$ containing all fan walls and the coordinate hyperplanes. Fix $\eta>0$ and cut $P$ by these hyperplanes and their parallel translates $\ell_j=\pm\eta$. Discard lower-dimensional pieces. The remaining pieces are finitely many fixed convex Lipschitz polytopes. A piece is a bulk piece if $|\ell_j|\ge\eta$ on it for every $j$, and is a wall piece otherwise. Each bulk closure lies inside one full-dimensional cone. The union of wall pieces, denoted $P_{\rm wall}(\eta)$, has volume tending to zero as $\eta\downarrow0$.

Fix also $0<\theta<1$. On each bulk piece $Q_i$, local uniform convergence gives, for all sufficiently large $r$,
\[
 (1-\theta)G_i\le A_r(z)\le(1+\theta)G_i,
 \qquad G_i=A_{\sigma(i)}.
\]
One obtains this matrix comparison by requiring the operator norm difference to be at most $\theta a_0$. Imposing Dirichlet conditions on every internal cut, or releasing every matching condition to obtain Neumann pieces, gives the variational bounds
\begin{align}
 \sum_{i\,\mathrm{bulk}}N_{(1+\theta)G_i,D,Q_i}(E)
 &\le N_{K_{r,B}}(E),\label{IIp8:eq:bulk-lower}\\
 N_{K_{r,B}}(E)
 &\le\sum_{i\,\mathrm{bulk}}N_{(1-\theta)G_i,N,Q_i}(E)
 +\sum_{i\,\mathrm{wall}}N_{a_0I,N,Q_i}(E).\label{IIp8:eq:bulk-upper}
\end{align}
The notation on the right denotes constant-coefficient operators as in \eqref{IIp8:eq:fixedWeyl}. The lower bound drops all nonnegative wall counts. The upper bound uses only the ellipticity lower bound on wall pieces.

Put $I_{\rm bulk}(\eta)=\sum_{i\,\mathrm{bulk}}\Vol(Q_i)/\sqrt{\det G_i}$. For the fixed $\eta,\theta$, the matrix comparison has a threshold $r\ge r_0(\eta,\theta)$. Independently, the finitely many fixed-domain laws \eqref{IIp8:eq:fixedWeyl} have a common spectral threshold $E\ge E_0(\eta,\theta,\epsilon)$ for any desired normalized error $\epsilon>0$. Thus both thresholds hold along every joint limit in the statement. Dividing \eqref{IIp8:eq:bulk-lower}--\eqref{IIp8:eq:bulk-upper} by $E^{d/2}$ gives
\begin{align*}
 c_d(1+\theta)^{-d/2}I_{\rm bulk}(\eta)
 &\le\liminf \frac{N_{K_{r,B}}(E)}{E^{d/2}},\\
 \limsup \frac{N_{K_{r,B}}(E)}{E^{d/2}}
 &\le c_d(1-\theta)^{-d/2}I_{\rm bulk}(\eta)
   +c_da_0^{-d/2}\Vol(P_{\rm wall}(\eta)).
\end{align*}
Let $\theta\downarrow0$, then $\eta\downarrow0$. Since $a_0I\le A_\infty\le a_1I$, the omitted weighted wall volume tends to zero, and $I_{\rm bulk}(\eta)$ tends to the integral in \eqref{IIp8:eq:twoscale}. The squeeze proves the result.
\end{proof}

If the ellipticity bounds and cone-interior convergence are uniform in an additional parameter, the same thresholds can be chosen uniformly. This proves the corresponding uniform version of Lemma~\ref{IIp8:lem:twoscale}.

\subsection{Proof of the eigenvalue formula}

Apply \eqref{IIp8:eq:W-envelope} to $A_h$ and $V_h$. Fix $0<\epsilon<1$ and define
\[
 r_\pm(\lambda)=\tfrac12(1\pm\epsilon)\log\lambda,
 \qquad \Omega_\pm=r_\pm(\lambda)\operatorname{int}P_S.
\]
Since $H_S$ is homogeneous, on $\Omega_-$,
\[
 \sup W_{A_h}\le b\lambda^{1-\epsilon}+K=:b_\lambda=o(\lambda).
\]
On the complement of $\Omega_+$,
\[
 W_{A_h}\ge a\lambda^{1+\epsilon}-K>\lambda
\]
for all sufficiently large $\lambda$.

Perform the ground-state conjugation on the whole space first. For the resulting Schr\"odinger form, restriction to $H_0^1(\Omega_-)$ gives the lower bound. For the upper bound, release trace matching across $\partial\Omega_+$, obtaining interior and exterior Neumann forms. The exterior form is strictly greater than $\lambda$ times its $L^2$ norm and therefore has no spectral subspace below $\lambda$. The interior potential is bounded below by $-K$. The min--max principle gives
\begin{equation}\label{IIp8:eq:confinement-bracket}
 N_{A_h,D,\Omega_-}(\lambda-b_\lambda)
 \le N_h(\lambda)
 \le N_{A_h,N,\Omega_+}(\lambda+K),
\end{equation}
where the two outer counts are for the kinetic operator $-\diver(A_h\nabla)$.

The exact scaling $y=rz$ gives
\[
 N_{A_h,B,rP_S}(E)=N_{K_{r,B}}(r^2E).
\]
Proposition~\ref{IIp8:prop:tensorlimits} verifies the assumptions of Lemma~\ref{IIp8:lem:twoscale}, with the integral equal to \eqref{IIp8:eq:weightedvolume}. Apply it with $r=r_\pm(\lambda)$ and spectral parameter $r_\pm^2(\lambda+o(\lambda))$. Both parameters tend to infinity. We obtain
\begin{align*}
 \frac{c_d\cV}{2^d}(1-\epsilon)^d
 &\le\liminf_{\lambda\to\infty}
 \frac{N_h(\lambda)}{\lambda^{d/2}(\log\lambda)^d},\\
 \limsup_{\lambda\to\infty}
 \frac{N_h(\lambda)}{\lambda^{d/2}(\log\lambda)^d}
 &\le\frac{c_d\cV}{2^d}(1+\epsilon)^d.
\end{align*}
Letting $\epsilon\downarrow0$ proves \eqref{IIp8:eq:main-weyl}. Positive compact sets of $h$ give uniform coefficients in \eqref{IIp8:eq:W-envelope} and uniform cone convergence, so the entire argument is uniform on such sets.

\section{The spectral volume in different seeds}\label{IIp8:sec:invariance}

Let $z=T_h(y)$ be a transition from seed $s$ to seed $t$, and let $\tau$ be its tropicalization. Their positive Laurent supports may differ, denoted $S_s,S_t$. From \eqref{IIp8:eq:V-envelope} there are constants with
\[
 |\log V_s(y)-H_{S_s}(y)|\le C_s(h),\qquad
 |\log V_t(z)-H_{S_t}(z)|\le C_t(h).
\]
Since $V_s=V_t\circ T_h$, $T_h-\tau$ is bounded, and $H_{S_t}$ is Lipschitz, we obtain a globally bounded difference between $H_{S_s}$ and $H_{S_t}\circ\tau$. These functions are homogeneous of degree one. Replacing $y$ by $ry$ and dividing by $r$ proves
\begin{equation}\label{IIp8:eq:polytopechange}
 H_{S_s}=H_{S_t}\circ\tau,
 \qquad \tau(P_{S_s})=P_{S_t}.
\end{equation}

The actual tensor satisfies
\[
 A_t(T_h(y))=DT_h(y)A_s(y)DT_h(y)^T.
\]
Refine the two tropical fans so that $\tau$ has constant derivative $M\in GL_d(\Z)$ on each full-dimensional piece and its image avoids target walls in the piece interior. Outside a finite union of walls, Proposition~\ref{IIp8:prop:tensorlimits} gives
\begin{equation}\label{IIp8:eq:tensorcovariance}
 A_{t,\infty}(\tau(y))=M A_{s,\infty}(y)M^T.
\end{equation}
To justify the input on the left, write $T_h(ry)=r(\tau(y)+O(r^{-1}))$. For $y$ inside such a piece, these varying directions lie in a compact subset of the target cone for all large $r$. The locally uniform convergence of Proposition~\ref{IIp8:prop:tensorlimits} applies to them. Taking determinants in \eqref{IIp8:eq:tensorcovariance}, using $|\det M|=1$, and changing variables in \eqref{IIp8:eq:polytopechange} proves
\[
 \int_{P_{S_t}}\frac{dz}{\sqrt{\det A_{t,\infty}(z)}}
 =\int_{P_{S_s}}\frac{dy}{\sqrt{\det A_{s,\infty}(y)}}.
\]
This completes the seed-independence assertion of Theorem~\ref{IIp8:thm:weyl}. Independence of $h$ follows because both $S$ and all $A_\sigma$ are independent of $h$.

The coefficient is a finite algebraic expression. All cone inequalities and the inequalities defining $P_S$ have rational coefficients, so $\Vol(P_S\cap\sigma)$ is rational. Formula~\eqref{IIp8:eq:Alimit} gives integral positive definite $A_\sigma$. Thus
\begin{equation}\label{IIp8:eq:arithmeticvolume}
 \cV\in\left\{\sum_{j=1}^N\frac{r_j}{\sqrt{n_j}}:
 r_j\in\mathbb Q_{\ge0},\ n_j\in\mathbb Z_{>0},\ N<\infty\right\}.
\end{equation}
The finite construction consists of choosing the edge paths, refining their tropical branches, multiplying their integral branch matrices, and computing the volumes of the resulting rational polytope pieces. Finer subdivisions leave the sum unchanged.

\begin{corollary}\label{IIp8:cor:heattrace}
As $t\downarrow0$,
\begin{equation}\label{IIp8:eq:heattrace}
 \tr(e^{-t\cA_h})\sim
 \frac{\cV}{4^d\pi^{d/2}}t^{-d/2}(\log(1/t))^d.
\end{equation}
For $r,p>0$, $(I+\cA_h)^{-r}$ belongs to the Schatten class $\mathcal S_p$ if and only if $rp>d/2$.
\end{corollary}
\begin{proof}
Let $C_*={\omega_d\cV}/{((2\pi)^d2^d)}$ and $\alpha=d/2$. The counting law gives $N_h(\lambda)\sim C_*\lambda^\alpha(\log\lambda)^d$, and also an upper bound $N_h(\lambda)\le C(1+\lambda^\alpha(\log(2+\lambda))^d)$. Integration by parts for the counting measure gives
\[
 \tr(e^{-t\cA_h})=t\int_0^\infty e^{-t\lambda}N_h(\lambda)\,d\lambda
 =\int_0^\infty e^{-u}N_h(u/t)\,du.
\]
For fixed $u>0$, divide by $t^{-\alpha}(\log(1/t))^d$ and use the counting asymptotic. For $0<t\le e^{-1}$ the displayed upper bound gives a dominating integrable function of the form $C'e^{-u}(1+u^\alpha(1+|\log u|)^d)$. Dominated convergence gives the constant $C_*\Gamma(1+\alpha)$. The identity $\omega_d\Gamma(1+d/2)=\pi^{d/2}$ yields \eqref{IIp8:eq:heattrace}. Finally the Schatten condition is convergence of $\sum_j(1+\lambda_j)^{-rp}$. Integration against the counting measure reduces its tail to convergence of $\int^\infty \lambda^{\alpha-rp-1}(\log\lambda)^d\,d\lambda$, which holds precisely for $rp>\alpha$.
\end{proof}

\section{Mellin evolution for a seed Langevin process}\label{IIp8:sec:mellin}

Fix a seed and $h$. In this section the generator is
\begin{equation}\label{IIp8:eq:seedgenerator}
 L_0=\Delta-\nabla V_h\cdot\nabla,
 \qquad dY_t=\sqrt2\,dB_t-\nabla V_h(Y_t)\,dt.
\end{equation}
It has invariant measure $\nu_h$. This is the Euclidean logarithmic diffusion associated with the chosen seed; the generator over all exchange edges is \eqref{IIp8:eq:divgen}.

\begin{proposition}\label{IIp8:prop:Mellin}
For every starting point $y$ and every $t\ge0$, the solution of \eqref{IIp8:eq:seedgenerator} is global and
\[
 M_t(a;y)=\E_y e^{a\cdot Y_t},\qquad a\in\C^d,
\]
is entire in $a$. It satisfies
\begin{equation}\label{IIp8:eq:Mellin}
 \partial_tM_t(a;y)
 =(a\cdot a)M_t(a;y)
 -\sum_{q\in S}c_q(h)(a\cdot q)M_t(a+q;y),
 \qquad M_0(a;y)=e^{a\cdot y}.
\end{equation}
The dot product in the complex parameter is bilinear. The derivative at $t=0$ is the right derivative.
\end{proposition}
\begin{proof}
Use $\delta,C_0,V_0$ from Proposition~\ref{IIp8:prop:gap} and put $D=d+V_0$. For $p>0$ set $W_p(y)=e^{p\rho(y)}$, where $\rho=\sqrt{1+|y|^2}$. The same differentiation as before gives
\begin{equation}\label{IIp8:eq:Wpmoment}
 \frac{L_0W_p}{W_p}\le p^2+\frac{p(D-V_h)}\rho\le K_p,
 \qquad K_p=p^2+pD.
\end{equation}
Let $\tau_n$ be the first exit from the radius-$n$ ball. Stopped It\^o's formula applied to $e^{-K_p(t\wedge\tau_n)}W_p(Y_{t\wedge\tau_n})$ yields
\[
 \PP_y(\tau_n\le T)
 \le e^{K_pT}W_p(y)e^{-p\sqrt{1+n^2}}\longrightarrow0.
\]
This proves nonexplosion at every $y$.

For an arbitrary $\lambda>0$, set
\[
 \kappa=p+\lambda/p,\quad A_{p,\lambda}=D+2\kappa,
 \quad R_{p,\lambda}=\max\left(1,\frac2\delta\left[C_0+\log\frac{2A_{p,\lambda}}\delta\right]\right).
\]
As in the proof of Proposition~\ref{IIp8:prop:gap}, for $r\ge R_{p,\lambda}$,
\[
 V_h(y)\ge A_{p,\lambda}r\ge D+\kappa\rho.
\]
Thus \eqref{IIp8:eq:Wpmoment} gives $L_0W_p\le-\lambda W_p$ outside this ball. Inside it we obtain
\[
 L_0W_p\le-\lambda W_p+b_{p,\lambda}\mathbf1_{B_{R_{p,\lambda}}},
 \qquad b_{p,\lambda}=(K_p+\lambda)e^{p\sqrt{1+R_{p,\lambda}^2}}.
\]
The stopped formula for $e^{\lambda t}W_p$ and Fatou's lemma give
\begin{equation}\label{IIp8:eq:momentbound}
 \E_yW_p(Y_t)
 \le e^{-\lambda t}W_p(y)+\frac{b_{p,\lambda}}\lambda(1-e^{-\lambda t}).
\end{equation}
In particular, all exponential moments are bounded on finite time intervals. The same stopped estimate with larger $p$ gives uniform integrability when removing the stopping times.

For $f_a(y)=e^{a\cdot y}$, direct differentiation gives
\[
 L_0f_a=(a\cdot a)f_a-\sum_qc_q(h)(a\cdot q)f_{a+q}.
\]
On a compact set of $a\in\C^d$, the absolute values of $f_a$, $L_0f_a$, their parameter derivatives of any fixed order, and $|\nabla f_a|^2$ are bounded by a constant times $e^{p|y|}$ for some $p$. Equation~\eqref{IIp8:eq:momentbound} justifies all corresponding integrals. Stopped It\^o's formula therefore passes to the limit, the martingale term having zero mean, and gives
\[
 M_t(a;y)=e^{a\cdot y}+\int_0^t\E_y[L_0f_a(Y_s)]\,ds.
\]
Path continuity and a higher exponential moment make the integrand continuous in $s$. Differentiation gives \eqref{IIp8:eq:Mellin}. The same compact-parameter domination permits complex differentiation under the expectation to every order; equivalently, its power series is locally normally convergent. Hence $M_t$ is entire.
\end{proof}

At stationarity the Mellin transform $\mathcal M_h(a)=\int e^{a\cdot y}\,d\nu_h(y)$ is entire by Lemma~\ref{IIp8:lem:proper}, and integration by parts gives
\[
 (a\cdot a)\mathcal M_h(a)
 =\sum_{q\in S}c_q(h)(a\cdot q)\mathcal M_h(a+q).
\]
The same probability is stationary for the full exchange-edge process. Its $L^2$ correlations satisfy the decay estimate \eqref{IIp8:eq:all-gap}.

\section{Further questions}\label{IIp8:sec:problems}

\begin{problem}
Determine the weighted spectral volume \eqref{IIp8:eq:weightedvolume} in closed form for the type $A_n$ and $D_n$ families, and determine its dependence on the Dynkin rank. The finite integral-fan formula \eqref{IIp8:eq:Alimit} and rational-volume expression \eqref{IIp8:eq:arithmeticvolume} give a direct starting point.
\end{problem}

\begin{problem}
Determine the next term in \eqref{IIp8:eq:main-weyl}, including the contribution of tropical walls and the dependence on the positive frozen parameters.
\end{problem}

\begin{problem}
For an infinite-type positive cluster pattern, characterize positive edge weights for which the sum of exchange-edge square tensors converges to a smooth conservative diffusion tensor. Determine conditions giving compact resolvent and a spectral asymptotic for that operator.
\end{problem}

\endgroup

\par\bigskip
\noindent Zhili College, Tsinghua University, Beijing 100084, China\par
\noindent\textit{Email address:} \href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}

\end{document}